\documentclass[leqno]{article}

\usepackage[english]{babel}

\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{slashed}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}

\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\usepackage{comment}

\usepackage{accents}

\newlength{\dhatheight}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}

\newcommand{\E}{\ensuremath{\mathbb{E}}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\N}{\ensuremath{\mathbb{N}}}
\newcommand{\B}{\mathrm{B}}

\let\L\relax 
\newcommand{\L}{\mathrm{L}}

\newcommand{\M}{\mathrm{M}}

\newcommand{\diag}{\mathrm{diag}}

\let\cal\relax
\newcommand{\cal}{\mathcal}

\newcommand{\Z}{\ensuremath{\mathbb{Z}}}

\newcommand{\R}{\ensuremath{\mathbb{R}}}

\newcommand{\T}{\ensuremath{\mathbb{T}}}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}

\newcommand{\norm}[1]{\left\Vert#1\right\Vert}

\newcommand{\co}{\colon}

\newcommand{\ot}{\otimes}
\newcommand{\ovl}{\overline}
\newcommand{\otvn}{\ovl\ot}

\newcommand{\cb}{\mathrm{cb}}

\let\i\relax 
\newcommand{\i}{\mathrm{i}}

\newcommand{\ov}{\overset}

\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} 
\newcommand{\e}{\mathrm{e}} 
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}}

\DeclareMathOperator{\Tr}{Tr} 
\let\ker\relax 
\DeclareMathOperator{\ker}{Ker} 
 
\DeclareMathOperator{\dom}{dom} 
 
\let\Re\relax 
\DeclareMathOperator{\Re}{Re}

\DeclareMathOperator{\card}{card}

\newtheorem{thm}{Theorem}[section]
\newtheorem{defi}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\newcommand\reallywidehat[1]{\arraycolsep=0pt\relax
\begin{array}{c}
\stretchto{
  \scaleto{
    \scalerel*[\widthof{\ensuremath{#1}}]{\kern-.5pt\bigwedge\kern-.5pt}
    {\rule[-\textheight/2]{1ex}{\textheight}} 
  }{\textheight} 
}{0.5ex}\\           
#1\\                 
\rule{-1ex}{0ex}
\end{array}
}

\newcommand{\OH}{\mathrm{OH}}

\newcommand{\one}{\mathbf{1}}

\allowdisplaybreaks
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\sng}{\mathrm{s}}
\newcommand{\Rev}{\mathrm{Rev}}
\newcommand{\Ad}{\mathrm{Ad}}

\hypersetup{pdftitle={Absolutely continuous and singular parts of free Araki--Woods factors},pdfauthor={C\'edric Arhancet},pdfsubject={Operator algebras},pdfkeywords={free Araki--Woods factors, free quasi-free states, continuous core, free products}}

\begin{document}


\selectlanguage{english}
\title{\bfseries Absolutely continuous and singular parts of free Araki--Woods factors}
\date{}
\author{\bfseries C\'edric Arhancet}
\maketitle
\begin{abstract}
We study Shlyakhtenko's free Araki--Woods factors together with their free quasi-free states. We prove that the free Araki--Woods factor of every nonzero separable orthogonal representation of the real line with absolutely continuous spectral measure is isomorphic, by an isomorphism preserving the free quasi-free states, to the factor of the translations of infinite multiplicity. In particular the factor associated with Lebesgue measure on any interval $[-a,a]$ with $a > 0$ and with a constant multiplicity depends neither on the interval nor on the multiplicity, which answers a question listed as open by Vaes in 2016. The proof lifts unitaries intertwining the commutant of a reserved subalgebra and a total modular group to isomorphisms of free products, and decides the existence of such unitaries with a trace on a concrete model of the continuous core. Independently, we construct a proper state-preserving embedding, with a normal conditional expectation, of the translation model of infinite multiplicity into the one of multiplicity one; combined with the explicit construction of a companion paper, it provides fixed normal functionals whose closed linear span is a completely isometric copy of Pisier's operator Hilbert space in the predual of the latter. For arbitrary separable orthogonal representations of the real line, we show that the subalgebra generated by the elements whose vacuum vectors have singular modular spectral measure is exactly the free Araki--Woods algebra of the singular part of the representation, and that this construction commutes with free products. Consequently, up to state-preserving isomorphism, a free Araki--Woods pair is determined by its singular subpair and by the presence or absence of an absolutely continuous part. When the singular part is singular with respect to all its convolution powers of order at least two, its measure class and multiplicity are complete invariants of the mixed pairs. We give two mixed pairs, only one of which satisfies this condition, with trivial centralizers and unitarily equivalent modular data, which are not isomorphic with their states, and we characterize the pairs which are absorbed in free products by the translation model.
\end{abstract}
\makeatletter
\renewcommand{\@makefntext}[1]{#1}
\makeatother
{\small\tableofcontents}


\section{Introduction}
\label{sec:intro}

\paragraph{Free Araki--Woods factors.} To every strongly continuous orthogonal representation $(U_t)_{t \in \R}$ of the real line on a real Hilbert space $H_\R$, Shlyakhtenko associated in \cite{Shl97} a von Neumann algebra $\Gamma(H_\R,U_t)''$, generated by semicircular-type fields on a full Fock space, together with a faithful normal state $\varphi_U$, the free quasi-free state. We work with separable real Hilbert spaces. For $\dim H_\R \geq 2$ the algebra is a factor \cite[Theorem 6.1 p.~502]{HT21}, applied to the trivial group. In real dimension one, continuity forces the representation to be trivial, so that one semicircular variable generates a diffuse abelian algebra. In dimension zero the algebra consists of the scalars. The construction is a free analogue of the quasi-free constructions for the canonical commutation and anticommutation relations. The modular group of $\varphi_U$ is implemented by the second quantization of $(U_{-t})$ \cite[p.~341]{Shl97}. Up to orthogonal equivalence, the representation is described by a symmetric measure class $\mu$ on $\R$ and an even multiplicity function $m$, and one writes $\Gamma(\mu,m)''$ and $\varphi_{\mu,m}$ \cite{Shl03}, \cite[slide 9/17]{Vae16}. When $\mu$ is purely atomic and not concentrated at $0$, the pair $(\Gamma(\mu,m)'',\varphi_{\mu,m})$ depends, up to state-preserving isomorphism, only on the subgroup of $\R$ generated by the atoms \cite[Theorem 6.4 pp.~360--361]{Shl97}. Beyond the almost periodic case the classification is much less understood. Shlyakhtenko's invariants, the continuous cores and their dual actions \cite{Shl98,Shl04}, the survey \cite{Vae04}, and the deformation and rigidity methods of Houdayer, Shlyakhtenko and Vaes \cite{HSV} distinguish many continuous measures, but in 2003 it was still unknown in general whether the multiplicity function matters at all \cite[p.~1]{Shl03}. Shlyakhtenko proved that it does in the presence of an atom at zero, $\Gamma(\lambda+\delta_0,1)'' \not\simeq \Gamma(\lambda+\delta_0,2)''$ \cite[Theorem 1(a) p.~2]{Shl03}, see also \cite[Corollary D p.~3]{HSV}, where $\lambda$ is the Lebesgue measure; and when the atoms generate a nontrivial subgroup $\Lambda$ of $\R$, the multiplicity can be removed by a state-preserving isomorphism, $\Gamma(\mu,m)'' \simeq \Gamma(\mu*\delta_\Lambda,+\infty)''$ \cite[Theorem 4.1 p.~9]{HSV}. Here $\mu$ is taken finite and symmetric, and $\delta_\Lambda$ denotes a finite symmetric purely atomic measure whose set of atoms is exactly $\Lambda$. For instance, enumerate $\Lambda$ as $(r_n)_{n \geq 1}$ and take $\sum_{n \geq 1}2^{-n-1}(\delta_{r_n}+\delta_{-r_n})$. Among the intriguing open cases listed by Vaes in 2016 is the question whether $\Gamma(\lambda|_{[-a,a]},m)''$ depends on $a > 0$ or on $m \in \N$ \cite[slide 13/17]{Vae16}.

\paragraph{The absolutely continuous case.} A \emph{pair} is a von Neumann algebra with separable predual together with a faithful normal state, and a \emph{pointed isomorphism} is a state-preserving normal $*$-isomorphism (Definition \ref{def:pair}). For $m \in \{1,2,\ldots\} \cup \{\infty\}$, let $(\cal{P}_m,\varphi_m)$ be the free Araki--Woods factor of the translations of $\L^2(\R,\R^m)$ with its vacuum state (Definition \ref{def:translation}); in the notation above, $\mu$ is equivalent to the Lebesgue measure and $m$ is constant. Our first main result answers Vaes's question, and more.

\begin{thm}[Theorem \ref{thm:classification}]
\label{thm:intro-ac}
Let $(U_t)$ be a strongly continuous orthogonal representation of $\R$ on a nonzero separable real Hilbert space whose spectral measure is absolutely continuous with respect to the Lebesgue measure. Then
\[
(\Gamma(H_\R,U_t)'',\varphi_U) \simeq (\cal{P}_\infty,\varphi_\infty) .
\]
In particular $(\Gamma(\lambda|_{[-a,a]},m)'',\varphi_{\lambda|_{[-a,a]},m})$ does not depend, up to pointed isomorphism, on $a > 0$ nor on $m \in \{1,2,\ldots\} \cup \{\infty\}$, and the factors $\cal{P}_m$ are all isomorphic.
\end{thm}

No regularity of the density is required: the support may have empty interior, the multiplicity may be unbounded, and a reserved part of the representation may be kept fixed throughout (Theorem \ref{thm:classification}, Example \ref{example:sheets}). For the translation models, the abstract isomorphism $\cal{P}_1 \simeq \cal{P}_\infty$ would already follow by duality if the two dual actions were cocycle conjugate to the same trace-scaling action of R\u{a}dulescu \cite{Rad92,Shl98,Shl04,Vae04,Vae05,CN26}. We discuss the precise scope of this argument in Remark \ref{rem:priority} and claim no priority for the abstract isomorphism. Such identifications do not give the preservation of the states, and we are not aware of an identification of the dual action for measures like $\lambda|_{[-a,a]}$; what we add, to our knowledge, is the state-preserving form, a direct proof on the Fock space, and the case of an arbitrary absolutely continuous measure and multiplicity.

\paragraph{Multiplicity one and the operator Hilbert space.} One motivation for this work comes from the operator Hilbert space $\OH$ of Pisier \cite{Pis}. Junge proved that $\OH$ embeds completely isomorphically into the predual of a von Neumann algebra having the quotient weak expectation property (QWEP) \cite[Theorem 3]{Jun}, and a completely isometric embedding of $\OH$ into the predual of a von Neumann algebra was obtained in \cite{Arh} through an ultraproduct \cite[Theorem 1.1]{Arh}. In the companion article \cite{ArhA}, an explicit linear complete isometry of $\OH$ into the predual of $\cal{P}_\infty$ is given, each basis vector being sent to a multiple of the sum of two matrix coefficients pairing the vacuum with a fixed one-particle vector \cite[Theorem~5.2]{ArhA}; for $\cal{P}_m$ with $m$ finite, the same formula only gives $\OH_m$. Theorem \ref{thm:intro-ac} shows that every $\cal{P}_m$ has a predual containing $\OH$ completely isometrically (Corollary \ref{cor:oh-ac}). Before the classification, we give a direct and independent argument in multiplicity one.

\begin{thm}[Theorem \ref{thm:embed}, Corollary \ref{cor:oh-P1}, Theorem \ref{thm:iso}]
\label{thm:intro-P1}
There is a proper expected pointed embedding of $(\cal{P}_\infty,\varphi_\infty)$ into $(\cal{P}_1,\varphi_1)$: a normal unital injective $*$-homomorphism $\pi$ which preserves the vacuum states and intertwines the modular groups, whose range is the image of a normal conditional expectation preserving the vacuum state and is different from $\cal{P}_1$. Consequently there are fixed vectors $\xi_j$ in the Fock space of $\cal{P}_1$ such that the normal functionals $a \mapsto \la a\Omega,\xi_j\ra+\la a\xi_j,\Omega\ra$ have closed linear span completely isometric to a copy of $\OH$ in the predual of $\cal{P}_1$. Moreover, by a separate construction, $(\cal{P}_m,\varphi_m) \simeq (\cal{P}_\infty,\varphi_\infty)$ for every $m$.
\end{thm}

The vectors $\xi_j$ are fixed vectors given by a concrete construction, which requires neither an ultraproduct nor a choice of auxiliary states (Remark \ref{rem:explicit-choice}), and they lie in tensor degrees at least three (Remark \ref{rem:degree}). The embedding and the isomorphism rest on a family of isometries with orthogonal ranges in the algebra of a bounded band of frequencies, whose vacuum vectors have very negative modular spectrum (Lemma \ref{lem:isometries}). As control cases, the presence of $\OH$ in the predual does not separate the non-isomorphic factors $\Gamma(\lambda+\delta_0,1)''$ and $\Gamma(\lambda+\delta_0,2)''$ (Proposition \ref{prop:atom}), and a more naive pointed copy of $\cal{P}_\infty$ in $\cal{P}_1$, obtained by conjugating band algebras with Haar unitaries, is not the range of any normal conditional expectation (Proposition \ref{prop:naive}).

\paragraph{Singular parts and free products.} For a pair $(\cal{M},\varphi)$, let $\Sigma\cal{M}$ be the von Neumann algebra generated by the elements $x$ for which the spectral measure of $x\Omega$ with respect to the logarithm of the modular operator is singular with respect to the Lebesgue measure (Definition \ref{def:singular-algebra}). This subalgebra is intrinsic, invariant under the modular group, the range of a state-preserving conditional expectation, and functorial for expected pointed embeddings (Proposition \ref{prop:sigma-intrinsic}).

\begin{thm}[Theorems \ref{thm:recover}, \ref{thm:free-sigma} and \ref{thm:mixed}, Remark \ref{rem:complete-invariant}]
\label{thm:intro-singular}
\begin{enumerate}
\item If $\mu = \mu_\ac+\mu_\sng$ is the Lebesgue decomposition, then $\Sigma\Gamma(\mu,m)''$ is the free Araki--Woods algebra of the singular part, and every pointed isomorphism between two free Araki--Woods pairs restricts to a pointed isomorphism of their singular parts.
\item For every finite or countable family of pairs, $\Sigma(\ast_i\cal{M}_i) = \ast_i\Sigma\cal{M}_i$ inside the reduced free product.
\item If $\mu_{\ac} \neq 0$, then $(\Gamma(\mu,m)'',\varphi_{\mu,m}) \simeq (\cal{P}_\infty,\varphi_\infty) \ast S$, where $S$ is its singular part, by a pointed isomorphism which restricts to the canonical embedding on $S$. Two free Araki--Woods pairs are pointed isomorphic if and only if their singular parts are, and either both or none of them have a nonzero absolutely continuous part. When both, or none, of them have a nonzero absolutely continuous part, every pointed isomorphism of the singular parts extends to a pointed isomorphism of the pairs.
\end{enumerate}
\end{thm}

The classification of free Araki--Woods pairs up to pointed isomorphism is thus reduced to that of the singular ones. The recovery of the singular subalgebra must not be confused with a classification of singular pairs: individual letters are not recovered in general. Under a disjointness assumption they are.

\begin{thm}[Theorem \ref{thm:first-chaos}, Proposition \ref{prop:separating-example}]
\label{thm:intro-rigidity}
If the singular part $\mu_\sng$ is singular with respect to $\bigvee_{n \geq 2}\mu_\sng^{*n}$, a condition which is intrinsic, then every pointed isomorphism maps the singular first chaos onto the singular first chaos by an orthogonal equivalence of the singular parts of the representations; for pairs with nonzero absolutely continuous part, the measure class of $\mu_\sng$ and the multiplicity on the singular part are then complete invariants. There are two free Araki--Woods pairs with nonzero absolutely continuous part, only one of which satisfies this condition, with trivial centralizers and unitarily equivalent modular data, which are not pointed isomorphic.
\end{thm}

The example uses Riesz products with singular continuous laws $\eta$ whose third convolution power is absolutely continuous; it is closely related to, but differs from, the construction in the proof of \cite[Theorem 7.1 p.~18]{HSV}, which involves atoms. Finally we study free absorption by $P \ov{\mathrm{def}}{=} (\cal{P}_\infty,\varphi_\infty)$: a pair $Y$ satisfies $P \ast Y \simeq P$ if and only if $Y$ is a pointed free component of $P$ (Theorem \ref{thm:free-component}); among free Araki--Woods pairs this happens exactly when the spectral measure is absolutely continuous (Corollary \ref{cor:P-absorbs-faw}), and $P$ can be cancelled from free products with singularly generated pairs (Theorem \ref{thm:cancel}). In particular $(\cal{P}_1,\varphi_1) \ast (\cal{P}_1,\varphi_1) \simeq (\cal{P}_1,\varphi_1)$. The tensor square $P \otvn P$ has a centered modular representation unitarily equivalent to that of $P$, but it is not absorbed, since it does not even embed with a faithful normal conditional expectation into $\cal{P}_\infty$ (Theorem \ref{thm:tensor-obstruction}).

\paragraph{Distinctions.} We stress some distinctions which are easily blurred. Our classification results concern isomorphisms preserving the free quasi-free states. On forgetting the states, a pointed isomorphism always gives an abstract isomorphism of the underlying algebras. The converse is not assumed. The obstruction in Theorem \ref{thm:tensor-obstruction} holds even without a prescribed state. The specific embedding of Theorem \ref{thm:intro-P1} is proper. Its range has a free complement, whereas this can fail for other expected inclusions (Propositions~\ref{prop:complement-embedding} and~\ref{prop:even-range}). Equality of spectral data of the vacuum, even with the modular conjugation, does not imply pointed isomorphism (Theorem \ref{thm:intro-rigidity}, Theorem \ref{thm:tensor-obstruction}).

\paragraph{Approach of the paper.} The absolutely continuous classification proceeds by comparison over a fixed reserve. Write the representation as a reserve $(\cal{B},\psi)$, itself a free Araki--Woods pair of a nonzero absolutely continuous subrepresentation, free product with the remaining letters, and mark one of each pair of reflected letters $\pm s$. A unitary $V$ from the marked letters tensored with $\L^2(\cal{B},\psi)$ to another such space, which commutes with the commutant of $\cal{B}$ and intertwines the total modular groups, lifts to a pointed isomorphism of the free products fixing $\cal{B}$ (Lemma \ref{lem:lift}). The lift applies $V$ to each marked letter together with the reserve slot which follows it, and the reflected unitary to each reflected letter together with the slot which precedes it; when two operations share a slot, their matrix entries lie in $\cal{B}$ and in $\cal{B}'$ and commute. The transported fields are shown to belong to the target algebra by averaging over measurable cells, using the closed graph of the Tomita operator of the reserve. The existence of $V$ is equivalent to the equivalence of two projections in the amplified continuous core of the reserve, realized concretely, and a trace computation shows that, when the core is a factor, it is decided by the masses $\int_E\e^s\d s$ of the marked sheets (Theorem \ref{thm:criterion}). The decisive observation is that changing which of the two letters $\pm s$ is marked does not change the algebra: a piece $E$ of small finite mass $c$ with $0 < c < 1$ is first replaced by the negative half-line $(-\infty,\log c)$ of the same mass, which is then re-marked as the positive half-line $(-\log c,\infty)$, of infinite mass (Theorem \ref{thm:relative}). No cancellation of free products is needed. The multiplicity one results of Section \ref{sec:translation} use instead isometries with one-sided modular spectrum in a band algebra, filtered by the modular group, to encode letters of infinite multiplicity in $\cal{P}_1$; the companion theorem on matrix norms is quoted from \cite{ArhA}; it is used only for the corollaries on $\OH$ (Corollaries \ref{cor:oh-P1}, \ref{cor:constant} and \ref{cor:oh-ac}, and Proposition \ref{prop:atom}), not in the proofs of the isomorphism theorems. Sections \ref{sec:singular}--\ref{sec:absorption} rely on spectral disjointness: a null-set spectral projection of the modular operator kills every word containing an absolutely continuous letter, and bounded slices of singular vectors are represented by elements of the components through analytic elements.

\paragraph{Structure of the paper.} Section \ref{sec:prelim} collects the preliminaries on modular theory, conditional expectations, reduced free products and free Araki--Woods algebras, in a concrete model on measurable sheets. Section \ref{sec:translation} constructs the expected copy of infinite multiplicity in multiplicity one and the corresponding copy of $\OH$, together with two control cases. Section \ref{sec:lifting} proves the lifting lemma and the isomorphism theorem for constant multiplicities. Section \ref{sec:ac} contains the comparison criterion and the absolutely continuous classification, with its consequences. Section \ref{sec:singular} introduces the singular subalgebra and recovers the singular part of a free Araki--Woods pair. Section \ref{sec:free} computes the modular theory of free products, proves the free product formula for the singular subalgebra and the mixed classification. Section \ref{sec:rigidity} proves the rigidity of the singular first chaos and gives the examples based on Riesz products. Section \ref{sec:absorption} studies free absorption by the translation model. 


\section{Preliminaries}
\label{sec:prelim}

\subsection{Conventions and pairs}
\label{subsec:conventions}

Inner products are linear in the first variable. All Hilbert spaces are complex and separable, except when the contrary is explicitly stated. We denote by $\lambda$ the Lebesgue measure on $\R$. A null set is a Borel subset of $\R$ (or of $\R^n$) of Lebesgue measure zero, and statements holding outside a null set hold almost everywhere. For a subset $E$ of $\R$ we put $-E \ov{\mathrm{def}}{=} \{-s : s \in E\}$ and $E+a \ov{\mathrm{def}}{=} \{s+a : s \in E\}$, and we say that $E$ is symmetric if $E = -E$. A Borel measure $\mu$ on $\R$ is symmetric if $\mu(-E) = \mu(E)$ for every Borel set $E$, and a function $m$ on $\R$ is even if $m(-s) = m(s)$ for every $s \in \R$.

\begin{defi}
\label{def:pair}
A \emph{pair} $(\cal{M},\varphi)$ consists of a von Neumann algebra $\cal{M}$ with separable predual and of a faithful normal state $\varphi$ on $\cal{M}$. For pairs $(\cal{M}_1,\varphi_1)$ and $(\cal{M}_2,\varphi_2)$:
\begin{enumerate}
\item a \emph{pointed isomorphism} $\Theta \co (\cal{M}_1,\varphi_1) \to (\cal{M}_2,\varphi_2)$ is a normal unital $*$-isomorphism $\Theta \co \cal{M}_1 \to \cal{M}_2$ such that $\varphi_2 \circ \Theta = \varphi_1$. We write $(\cal{M}_1,\varphi_1) \simeq (\cal{M}_2,\varphi_2)$ if such a map exists;
\item an \emph{expected pointed embedding} $\Theta \co (\cal{M}_1,\varphi_1) \to (\cal{M}_2,\varphi_2)$ is a normal unital injective $*$-homomorphism $\Theta \co \cal{M}_1 \to \cal{M}_2$ such that $\varphi_2 \circ \Theta = \varphi_1$, for which there exists a normal conditional expectation $\E$ from $\cal{M}_2$ onto the von Neumann subalgebra $\Theta(\cal{M}_1)$ satisfying $\varphi_2 \circ \E = \varphi_2$.
\end{enumerate}
\end{defi}

A conditional expectation from a von Neumann algebra $\cal{M}$ onto a von Neumann subalgebra $\cal{N}$ is a linear projection of norm one from $\cal{M}$ onto $\cal{N}$. By Tomiyama's theorem \cite[Theorem III.3.4]{Tak1}, it is positive and satisfies $\E(axb) = a\E(x)b$ for $a,b \in \cal{N}$ and $x \in \cal{M}$. If $\varphi$ is a faithful normal state on $\cal{M}$ and if $\varphi \circ \E = \varphi$, then $\E$ is faithful, since $\E(x^*x) = 0$ implies $\varphi(x^*x) = \varphi(\E(x^*x)) = 0$, and $\E$ is normal: if $(x_\alpha)$ is a bounded increasing net of positive elements with supremum $x$, then $(\E(x_\alpha))$ is increasing with a supremum $y \leq \E(x)$, and $\varphi(\E(x)-y) = \varphi(x)-\sup_\alpha\varphi(x_\alpha) = 0$ by normality of $\varphi$, whence $y = \E(x)$.

For a pair $(\cal{M},\varphi)$ and $x \in \cal{M}$ we put $x^\circ \ov{\mathrm{def}}{=} x-\varphi(x)1$, and $\cal{M}^\circ \ov{\mathrm{def}}{=} \{x \in \cal{M} : \varphi(x) = 0\}$. We denote by $(\L^2(\cal{M},\varphi),\Omega_\varphi)$ the GNS space and the cyclic vector of $\varphi$, and we identify $\cal{M}$ with its image in the GNS representation, which is faithful and normal. Since $\varphi$ is faithful, the vector $\Omega_\varphi$ is cyclic and separating for $\cal{M}$. When no confusion can arise we write $\Omega$ instead of $\Omega_\varphi$.

\subsection{Modular theory and conditional expectations}
\label{subsec:modular}

We refer to \cite{Tak2} and \cite{Str} for Tomita--Takesaki theory. Let $(\cal{M},\varphi)$ be a pair with GNS space $\L^2(\cal{M},\varphi)$ and vacuum $\Omega$. The antilinear map $x\Omega \mapsto x^*\Omega$, $x \in \cal{M}$, is closable, and its closure $S_\varphi$ has the polar decomposition $S_\varphi = J_\varphi\Delta_\varphi^{\frac{1}{2}}$, where the modular operator $\Delta_\varphi$ is positive, selfadjoint and nonsingular and the modular conjugation $J_\varphi$ is an antiunitary involution. We put
\begin{equation}
\label{eq:D-def}
D_\varphi \ov{\mathrm{def}}{=} \log\Delta_\varphi ,
\end{equation}
a selfadjoint operator with $D_\varphi\Omega = 0$ and $J_\varphi D_\varphi J_\varphi = -D_\varphi$. For every $x \in \cal{M}$ the vector $x\Omega$ belongs to the domain of $\e^{\frac{D_\varphi}{2}}$ and
\begin{equation}
\label{eq:tomita-vector}
x^*\Omega = J_\varphi\e^{\frac{D_\varphi}{2}}x\Omega .
\end{equation}
We have $J_\varphi\cal{M}J_\varphi = \cal{M}'$ \cite[Theorem VI.1.19 p.~13]{Tak2}, and the modular group $\sigma_t^\varphi(x) \ov{\mathrm{def}}{=} \e^{\i tD_\varphi}x\e^{-\i tD_\varphi}$, $t \in \R$, leaves $\cal{M}$ and $\cal{M}'$ globally invariant \cite[Theorem VI.1.19 p.~13]{Tak2}. The centralizer of $\varphi$ is the fixed point algebra $\cal{M}^\varphi \ov{\mathrm{def}}{=} \{x \in \cal{M} : \sigma_t^\varphi(x) = x \text{ for all } t \in \R\}$. We denote by $E_{D_\varphi}$ the projection-valued spectral measure of $D_\varphi$ and, for a vector $\xi$, by
\begin{equation}
\label{eq:nu-xi}
\nu_\xi(B) \ov{\mathrm{def}}{=} \norm{E_{D_\varphi}(B)\xi}^2 ,\quad B \subset \R \text{ Borel},
\end{equation}
the spectral measure of $\xi$, a positive Borel measure of total mass $\norm{\xi}^2$. When the pair is clear from the context we drop the index $\varphi$ and write $S$, $J$, $\Delta$, $D$ and $\sigma_t$.

\begin{lemma}
\label{lem:centralizer-kernel}
Let $(\cal{M},\varphi)$ be a pair. If $\ker D_\varphi = \Cbb\Omega$, then the centralizer $\cal{M}^\varphi$ is $\Cbb 1$.
\end{lemma}

\begin{proof}
Let $x \in \cal{M}^\varphi$. For every $t \in \R$ we have $\e^{\i tD_\varphi}x\Omega = \e^{\i tD_\varphi}x\e^{-\i tD_\varphi}\Omega = \sigma_t^\varphi(x)\Omega = x\Omega$, where we used $\e^{-\i tD_\varphi}\Omega = \Omega$. Hence the spectral measure of $D_\varphi$ at $x\Omega$ is concentrated on $\{0\}$, that is $x\Omega \in \ker D_\varphi$. By assumption $x\Omega = c\Omega$ for some $c \in \Cbb$, so that $(x-c1)\Omega = 0$, and $x = c1$ since $\Omega$ is separating.
\end{proof}

The following lemma gathers the facts on state-preserving conditional expectations which are used throughout the paper. The equivalence between the first two conditions is Takesaki's theorem.

\begin{lemma}
\label{lem:expectation}
Let $(\cal{M},\varphi)$ be a pair and let $\cal{Q} \subset \cal{M}$ be a unital von Neumann subalgebra. Denote by $e_{\cal{Q}}$ the orthogonal projection of $\L^2(\cal{M},\varphi)$ onto the closed subspace $\L_{\cal{Q}} \ov{\mathrm{def}}{=} \ovl{\cal{Q}\Omega}$.
\begin{enumerate}
\item The following are equivalent: (a) $\sigma_t^\varphi(\cal{Q}) = \cal{Q}$ for every $t \in \R$; (b) there exists a normal conditional expectation $\E_{\cal{Q}} \co \cal{M} \to \cal{Q}$ with $\varphi \circ \E_{\cal{Q}} = \varphi$.
\item There is at most one conditional expectation $\E \co \cal{M} \to \cal{Q}$ with $\varphi \circ \E = \varphi$. If it exists, it is faithful and normal, and for every $x \in \cal{M}$
\begin{equation}
\label{eq:expectation-projection}
\E(x)\Omega = e_{\cal{Q}}x\Omega ,\qquad e_{\cal{Q}}xe_{\cal{Q}} = \E(x)e_{\cal{Q}} .
\end{equation}
In particular, whenever this expectation exists, if $x \in \cal{M}$ and $x\Omega \in \L_{\cal{Q}}$, then $x \in \cal{Q}$, and $\E$ is completely positive.
\item Assume (a). Then $e_{\cal{Q}}$ commutes with $J_\varphi$ and with every bounded Borel function of $D_\varphi$, and $e_{\cal{Q}}$ maps the domain of $S_\varphi$ into itself, with $S_\varphi e_{\cal{Q}} \xi = e_{\cal{Q}}S_\varphi \xi$ for $\xi$ in this domain. The restriction of the representation of $\cal{Q}$ to $\L_{\cal{Q}}$ is a GNS representation of $(\cal{Q},\varphi|_{\cal{Q}})$ with cyclic vector $\Omega$, and the Tomita operator, the modular operator and the modular conjugation of $\varphi|_{\cal{Q}}$ are the restrictions of $S_\varphi$, $\Delta_\varphi$ and $J_\varphi$ to $\L_{\cal{Q}}$. In particular $\nu_\xi$ is the same for $D_\varphi$ and for $D_{\varphi|_{\cal{Q}}}$ when $\xi \in \L_{\cal{Q}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. This is the theorem of \cite[p.~309]{Tak72}, applied to the faithful normal state $\varphi$, whose restriction to $\cal{Q}$ is a finite, hence semifinite, positive functional. The projection of norm one given there is $\sigma$-weakly continuous and satisfies $\varphi = \varphi \circ \E$.

2. Let $\E$ be a conditional expectation onto $\cal{Q}$ with $\varphi \circ \E = \varphi$. It is faithful and normal by Subsection \ref{subsec:conventions}. For $x \in \cal{M}$ and $b \in \cal{Q}$, the module property gives
\[
\la x\Omega-\E(x)\Omega,b\Omega\ra
= \varphi(b^*x)-\varphi(b^*\E(x))
= \varphi(b^*x)-\varphi(\E(b^*x))
= 0 .
\]
Since $\E(x)\Omega \in \L_{\cal{Q}}$ and $\cal{Q}\Omega$ is dense in $\L_{\cal{Q}}$, this proves $\E(x)\Omega = e_{\cal{Q}}x\Omega$. For $b \in \cal{Q}$ we then have $e_{\cal{Q}}xb\Omega = \E(xb)\Omega = \E(x)b\Omega$, so that the bounded operators $e_{\cal{Q}}xe_{\cal{Q}}$ and $\E(x)e_{\cal{Q}}$ coincide on the dense subspace $\cal{Q}\Omega$ of $\L_{\cal{Q}}$ and vanish on $\L_{\cal{Q}}^\perp$. If $\E'$ is a second such expectation, then $\E(x)\Omega = e_{\cal{Q}}x\Omega = \E'(x)\Omega$, hence $\E(x) = \E'(x)$ because $\Omega$ is separating. Finally, if $x\Omega \in \L_{\cal{Q}}$ and $\E$ exists, then $\E(x)\Omega = x\Omega$, so that $x = \E(x) \in \cal{Q}$. The subspace $\L_{\cal{Q}}$ is invariant under $\cal{Q}$, and the restriction map $\cal{Q} \to \B(\L_{\cal{Q}})$, $b \mapsto b|_{\L_{\cal{Q}}}$, is an injective $*$-homomorphism since $b|_{\L_{\cal{Q}}} = 0$ implies $b\Omega = 0$. By \eqref{eq:expectation-projection}, $\E(x)|_{\L_{\cal{Q}}}$ is the compression of $x$ to $\L_{\cal{Q}}$, which depends completely positively on $x$. Composing with the inverse of the restriction map on its range, which is a $*$-isomorphism of C$^*$-algebras, shows that $\E$ is completely positive.

3. Write $e = e_{\cal{Q}}$, $S = S_\varphi$, $\Delta = \Delta_\varphi$ and $J = J_\varphi$. For $t \in \R$ and $b \in \cal{Q}$ we have $\Delta^{\i t}b\Omega = \sigma_t^\varphi(b)\Omega \in \cal{Q}\Omega$, so that $\L_{\cal{Q}}$ is invariant under the unitary group $(\Delta^{\i t})_{t \in \R}$. Hence $e$ commutes with every $\Delta^{\i t}$, and therefore with the spectral measure of $D = \log\Delta$ and with every bounded Borel function of $D$. It follows that $e$ maps the domain of $\Delta^{\frac{1}{2}}$ into itself and that $\Delta^{\frac{1}{2}}e\xi = e\Delta^{\frac{1}{2}}\xi$ on this domain. Next, by the second part, for $x \in \cal{M}$
\[
e x\Omega = \E_{\cal{Q}}(x)\Omega \in \cal{Q}\Omega ,\quad
S e x\Omega = \E_{\cal{Q}}(x)^*\Omega = \E_{\cal{Q}}(x^*)\Omega = e x^*\Omega = e S x\Omega ,
\]
where we used that the positive map $\E_{\cal{Q}}$ is selfadjoint. If $\xi$ is in the domain of $S$, choose $x_n \in \cal{M}$ with $x_n\Omega \to \xi$ and $x_n^*\Omega \to S\xi$. Then $e x_n\Omega \to e\xi$ and $S e x_n\Omega = e x_n^*\Omega \to eS\xi$, so that $e\xi$ belongs to the domain of the closed operator $S$ and $S e\xi = eS\xi$. For $\xi$ in the domain of $\Delta^{\frac{1}{2}}$, which is the domain of $S$, we obtain
\[
J\Delta^{\frac{1}{2}}e\xi = Se\xi = eS\xi = eJ\Delta^{\frac{1}{2}}\xi ,
\qquad \Delta^{\frac{1}{2}}e\xi = e\Delta^{\frac{1}{2}}\xi ,
\]
hence $J e\eta = e J\eta$ for every $\eta = \Delta^{\frac{1}{2}}\xi$ in the range of $\Delta^{\frac{1}{2}}$. This range is dense since $\Delta^{\frac{1}{2}}$ is selfadjoint and injective, and $J$ and $e$ are bounded, so that $Je = eJ$.

The representation of $\cal{Q}$ on $\L_{\cal{Q}}$ is normal, it has the cyclic vector $\Omega$ with $\la b\Omega,\Omega\ra = \varphi(b)$, and it is faithful since $b|_{\L_{\cal{Q}}} = 0$ implies $b\Omega = 0$, hence $b = 0$. Thus it is a GNS representation of $(\cal{Q},\varphi|_{\cal{Q}})$. Let $S_{\cal{Q}}$ be the closure of $b\Omega \mapsto b^*\Omega$, $b \in \cal{Q}$. Since $S_{\cal{Q}}$ and $S$ agree on $\cal{Q}\Omega$ and $S$ is closed, $S_{\cal{Q}} \subset S$. Conversely, if $\xi \in \L_{\cal{Q}}$ belongs to the domain of $S$, choose $x_n \in \cal{M}$ with $x_n\Omega \to \xi$ and $x_n^*\Omega \to S\xi$. Then $\E_{\cal{Q}}(x_n) \in \cal{Q}$, $\E_{\cal{Q}}(x_n)\Omega = ex_n\Omega \to e\xi = \xi$ and $\E_{\cal{Q}}(x_n)^*\Omega = ex_n^*\Omega \to eS\xi = Se\xi = S\xi$. Hence $\xi$ belongs to the domain of $S_{\cal{Q}}$ and $S_{\cal{Q}}\xi = S\xi$. We have proved that $S_{\cal{Q}}$ is the restriction of $S$ to $\L_{\cal{Q}}$, with domain $\L_{\cal{Q}} \cap \dom S$. Since $e$ commutes with $J$ and with $\Delta$, the restriction $J|_{\L_{\cal{Q}}}$ is an antiunitary involution of $\L_{\cal{Q}}$ and the restriction $\Delta|_{\L_{\cal{Q}}}$, with domain $\L_{\cal{Q}} \cap \dom\Delta$, is a positive selfadjoint nonsingular operator on $\L_{\cal{Q}}$, whose square root is the restriction of $\Delta^{\frac{1}{2}}$. Since $S_{\cal{Q}} = J|_{\L_{\cal{Q}}}\Delta^{\frac{1}{2}}|_{\L_{\cal{Q}}}$, the uniqueness of the polar decomposition of the closed operator $S_{\cal{Q}}$ shows that $J|_{\L_{\cal{Q}}}$ and $\Delta|_{\L_{\cal{Q}}}$ are the modular conjugation and the modular operator of $\varphi|_{\cal{Q}}$. The spectral measure of $D|_{\L_{\cal{Q}}}$ is the restriction of $E_D$ to $\L_{\cal{Q}}$, which gives the last assertion.
\end{proof}

\begin{lemma}
\label{lem:gns-intertwine}
Let $\Theta \co (\cal{M}_1,\varphi_1) \to (\cal{M}_2,\varphi_2)$ be a pointed isomorphism, with vacua $\Omega_1,\Omega_2$. The map $x\Omega_1 \mapsto \Theta(x)\Omega_2$, $x \in \cal{M}_1$, extends to a unitary $U_\Theta \co \L^2(\cal{M}_1,\varphi_1) \to \L^2(\cal{M}_2,\varphi_2)$ such that $\Theta(x) = U_\Theta xU_\Theta^*$ for $x \in \cal{M}_1$, $U_\Theta S_{\varphi_1} = S_{\varphi_2}U_\Theta$, $U_\Theta J_{\varphi_1} = J_{\varphi_2}U_\Theta$ and $U_\Theta g(D_{\varphi_1}) = g(D_{\varphi_2})U_\Theta$ for every bounded Borel function $g$. Consequently $\Theta \circ \sigma_t^{\varphi_1} = \sigma_t^{\varphi_2} \circ \Theta$ for $t \in \R$, and $\nu_{U_\Theta\xi} = \nu_\xi$ for every $\xi \in \L^2(\cal{M}_1,\varphi_1)$.
\end{lemma}

\begin{proof}
For $x,y \in \cal{M}_1$ we have $\la\Theta(x)\Omega_2,\Theta(y)\Omega_2\ra = \varphi_2(\Theta(y^*x)) = \varphi_1(y^*x) = \la x\Omega_1,y\Omega_1\ra$, so that the map is well defined and isometric on $\cal{M}_1\Omega_1$; its range $\cal{M}_2\Omega_2$ is dense, which gives the unitary $U_\Theta$. For $x,y \in \cal{M}_1$, $U_\Theta xy\Omega_1 = \Theta(x)\Theta(y)\Omega_2 = \Theta(x)U_\Theta y\Omega_1$, hence $U_\Theta x = \Theta(x)U_\Theta$. Moreover $U_\Theta$ maps the graph of $x\Omega_1 \mapsto x^*\Omega_1$ onto the graph of $y\Omega_2 \mapsto y^*\Omega_2$, since $\Theta(x)^* = \Theta(x^*)$. Taking closures of the graphs gives $U_\Theta S_{\varphi_1}U_\Theta^* = S_{\varphi_2}$. The operator $U_\Theta J_{\varphi_1}U_\Theta^*$ is an antiunitary involution and $U_\Theta\Delta_{\varphi_1}^{\frac{1}{2}}U_\Theta^*$ is positive selfadjoint, and their product is $S_{\varphi_2}$. By uniqueness of the polar decomposition, $U_\Theta J_{\varphi_1}U_\Theta^* = J_{\varphi_2}$ and $U_\Theta\Delta_{\varphi_1}U_\Theta^* = \Delta_{\varphi_2}$. The remaining assertions follow from the functional calculus, since $U_\Theta E_{D_{\varphi_1}}(B)U_\Theta^* = E_{D_{\varphi_2}}(B)$ for every Borel set $B$.
\end{proof}

\subsection{Spectral measures of tensor products}
\label{subsec:spectral}

Let $T$ be a selfadjoint operator on a Hilbert space $H$ with spectral measure $E_T$. A vector $\xi \in H$ is \emph{absolutely continuous} for $T$ if its spectral measure $\nu_\xi(B) = \norm{E_T(B)\xi}^2$ is absolutely continuous with respect to $\lambda$, and \emph{singular} for $T$ if $\nu_\xi$ is concentrated on a null set. Recall that the Fourier transform $\widehat{\nu}(t) \ov{\mathrm{def}}{=} \int_{\R}\e^{\i ts}\d\nu(s)$ of a finite positive Borel measure $\nu$ on $\R$ determines $\nu$, and that $\widehat{\nu_\xi}(t) = \la\e^{\i tT}\xi,\xi\ra$.

\begin{lemma}
\label{lem:spectral-tensor}
Let $T_1,\ldots,T_n$ be selfadjoint operators on Hilbert spaces $H_1,\ldots,H_n$, and let $T$ be the selfadjoint operator on $H_1 \ot \cdots \ot H_n$ such that $\e^{\i tT} = \e^{\i tT_1} \ot \cdots \ot \e^{\i tT_n}$ for $t \in \R$. For $\xi_k \in H_k$, the spectral measure of $\xi_1 \ot \cdots \ot \xi_n$ for $T$ is the convolution $\nu_{\xi_1} * \cdots * \nu_{\xi_n}$ of the spectral measures of the $\xi_k$ for $T_k$. If $\alpha$ is a finite positive Borel measure absolutely continuous with respect to $\lambda$ and $\beta$ is any finite positive Borel measure, then $\alpha*\beta$ is absolutely continuous with respect to $\lambda$.
\end{lemma}

\begin{proof}
The operator $T$ exists by Stone's theorem, since $t \mapsto \e^{\i tT_1} \ot \cdots \ot \e^{\i tT_n}$ is a strongly continuous unitary group. For $t \in \R$,
\[
\widehat{\nu_{\xi_1 \ot \cdots \ot \xi_n}}(t)
= \la\e^{\i tT}(\xi_1 \ot \cdots \ot \xi_n),\xi_1 \ot \cdots \ot \xi_n\ra
= \prod_{k=1}^{n}\la\e^{\i tT_k}\xi_k,\xi_k\ra
= \prod_{k=1}^{n}\widehat{\nu_{\xi_k}}(t)
= \widehat{\nu_{\xi_1} * \cdots * \nu_{\xi_n}}(t) ,
\]
and the first assertion follows from the injectivity of the Fourier transform on finite measures. For the second, if $B$ is a null set, then $B-t$ is a null set for every $t \in \R$, and Tonelli's theorem gives $(\alpha*\beta)(B) = \int_{\R}\alpha(B-t)\d\beta(t) = 0$.
\end{proof}

\subsection{Reduced free products}
\label{subsec:free-products}

Let $I$ be a finite or countably infinite set and let $(\cal{M}_i,\varphi_i)_{i \in I}$ be a family of pairs. Put $H_i \ov{\mathrm{def}}{=} \L^2(\cal{M}_i,\varphi_i)$ with vacuum $\Omega_i$, and $K_i \ov{\mathrm{def}}{=} H_i \ominus \Cbb\Omega_i$. For $\zeta \in H_i$ we write $\zeta^\circ \ov{\mathrm{def}}{=} \zeta-\la\zeta,\Omega_i\ra\Omega_i \in K_i$, so that $(x\Omega_i)^\circ = x^\circ\Omega_i$ for $x \in \cal{M}_i$. For $n \geq 1$ let $\cal{W}_n(I)$ be the set of $n$-tuples $(i_1,\ldots,i_n) \in I^n$ with $i_k \neq i_{k+1}$ for $1 \leq k \leq n-1$. The free product Hilbert space is
\begin{equation}
\label{eq:free-product-space}
H \ov{\mathrm{def}}{=} \Cbb\Omega \oplus \bigoplus_{n \geq 1}\ \bigoplus_{(i_1,\ldots,i_n) \in \cal{W}_n(I)} K_{i_1} \ot \cdots \ot K_{i_n} ,
\end{equation}
where $\Omega$ is a unit vector. The vectors of the summand $K_{i_1} \ot \cdots \ot K_{i_n}$ are called words of length $n$ with indices $i_1,\ldots,i_n$; $\Omega$ is the empty word. For $i \in I$ let $H(l,i)$ be the closed span of $\Omega$ and of the words whose first index is different from $i$. The map
\[
V_i \co H_i \ot H(l,i) \to H ,\quad
\Omega_i \ot \eta \mapsto \eta ,\quad
\xi \ot \Omega \mapsto \xi ,\quad
\xi \ot \eta \mapsto \xi \ot \eta ,
\]
where $\xi \in K_i$, the first rule applies to every $\eta \in H(l,i)$ (in particular $V_i(\Omega_i \ot \Omega) = \Omega$), and in the last rule $\eta$ is a nonempty word in $H(l,i)$, is a unitary: it maps the orthogonal decomposition $H_i \ot H(l,i) = (\Omega_i \ot H(l,i)) \oplus (K_i \ot \Cbb\Omega) \oplus (K_i \ot (H(l,i) \ominus \Cbb\Omega))$ isometrically onto the orthogonal decomposition of $H$ into $H(l,i)$, the words of length one with index $i$, and the words of length at least two with first index $i$. We put
\[
\lambda_i(x) \ov{\mathrm{def}}{=} V_i(x \ot 1)V_i^* ,\quad x \in \cal{M}_i ,
\]
a normal unital injective $*$-homomorphism $\lambda_i \co \cal{M}_i \to \B(H)$. The reduced free product $(\cal{M},\varphi) = \ast_{i \in I}(\cal{M}_i,\varphi_i)$ is the von Neumann algebra $\cal{M} \ov{\mathrm{def}}{=} (\bigcup_{i \in I}\lambda_i(\cal{M}_i))''$ with the vector state $\varphi \ov{\mathrm{def}}{=} \la\cdot \Omega,\Omega\ra$. Unwinding the definition of $V_i$, we obtain for a word $\omega = \xi_1 \ot \cdots \ot \xi_n$ with $\xi_k \in K_{i_k}$:
\begin{equation}
\label{eq:left-action}
\lambda_i(x)\omega =
\begin{cases}
\la x\xi_1,\Omega_i\ra \xi_2 \ot \cdots \ot \xi_n+(x\xi_1)^\circ \ot \xi_2 \ot \cdots \ot \xi_n & \text{if } n \geq 1 \text{ and } i_1 = i,\\
\varphi_i(x) \omega+(x\Omega_i)^\circ \ot \omega & \text{if } n = 0 \text{ or } i_1 \neq i ,
\end{cases}
\end{equation}
with the conventions $\xi_2 \ot \cdots \ot \xi_n = \Omega$ if $n = 1$ and $\zeta \ot \Omega = \zeta$. Subalgebras $\cal{A}_i$, $i \in I$, of a von Neumann algebra $\cal{N}$ with a faithful normal state $\psi$ are \emph{free} with respect to $\psi$ if $\psi(a_1 \cdots a_n) = 0$ whenever $n \geq 1$, $(i_1,\ldots,i_n) \in \cal{W}_n(I)$ and $a_k \in \cal{A}_{i_k}$ with $\psi(a_k) = 0$ for $1 \leq k \leq n$.

\begin{lemma}
\label{lem:free-product}
With the above notation:
\begin{enumerate}
\item For $n \geq 1$, $(i_1,\ldots,i_n) \in \cal{W}_n(I)$ and $x_k \in \cal{M}_{i_k}^\circ$, we have $\lambda_{i_1}(x_1) \cdots \lambda_{i_n}(x_n)\Omega = x_1\Omega_{i_1} \ot \cdots \ot x_n\Omega_{i_n}$. Consequently $\Omega$ is cyclic for $\cal{M}$, $\varphi \circ \lambda_i = \varphi_i$ for $i \in I$, and the subalgebras $\lambda_i(\cal{M}_i)$ are free with respect to $\varphi$.
\item The vector $\Omega$ is separating for $\cal{M}$. Hence $(\cal{M},\varphi)$ is a pair and $H$ is identified with $\L^2(\cal{M},\varphi)$.
\item Let $(\cal{N},\psi)$ be a pair and let $\cal{N}_i$, $i \in I$, be unital von Neumann subalgebras of $\cal{N}$ which are free with respect to $\psi$ and generate $\cal{N}$ as a von Neumann algebra. There is a unique pointed isomorphism $\Theta \co \ast_{i \in I}(\cal{N}_i,\psi|_{\cal{N}_i}) \to (\cal{N},\psi)$ such that $\Theta(\lambda_i(a)) = a$ for $i \in I$ and $a \in \cal{N}_i$.
\item Let $\theta_i \co (\cal{M}_i,\varphi_i) \to (\cal{N}_i,\psi_i)$, $i \in I$, be pointed isomorphisms. There is a unique pointed isomorphism $\ast_i\theta_i \co \ast_{i \in I}(\cal{M}_i,\varphi_i) \to \ast_{i \in I}(\cal{N}_i,\psi_i)$ with $(\ast_i\theta_i) \circ \lambda_i = \lambda_i' \circ \theta_i$ for $i \in I$, where $\lambda_i'$ denotes the canonical embeddings of the second free product. It is implemented by the unitary which fixes $\Omega$ and acts on each word space by the tensor product of the restrictions to $K_{i_k}$ of the unitaries $U_{\theta_{i_k}}$ of Lemma \ref{lem:gns-intertwine}.
\item Let $I = \bigsqcup_{r \in R}I_r$ be a partition into nonempty sets. The von Neumann subalgebras $\cal{M}_{I_r} \ov{\mathrm{def}}{=} (\bigcup_{i \in I_r}\lambda_i(\cal{M}_i))''$ of $\cal{M}$ are free with respect to $\varphi$, the pair $(\cal{M}_{I_r},\varphi|_{\cal{M}_{I_r}})$ is pointed isomorphic to $\ast_{i \in I_r}(\cal{M}_i,\varphi_i)$ by an isomorphism compatible with the canonical embeddings of the $\cal{M}_i$, and $(\cal{M},\varphi)$ is pointed isomorphic to $\ast_{r \in R}(\cal{M}_{I_r},\varphi|_{\cal{M}_{I_r}})$ by an isomorphism compatible with the canonical embeddings of the $\cal{M}_{I_r}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. We argue by induction on $n$. For $n = 1$, $x_1\Omega_{i_1} \in K_{i_1}$ since $\la x_1\Omega_{i_1},\Omega_{i_1}\ra = \varphi_{i_1}(x_1) = 0$, and \eqref{eq:left-action} applied to $\omega = \Omega$ gives $\lambda_{i_1}(x_1)\Omega = x_1\Omega_{i_1}$. If $n \geq 2$, the vector $\eta \ov{\mathrm{def}}{=} \lambda_{i_2}(x_2) \cdots \lambda_{i_n}(x_n)\Omega = x_2\Omega_{i_2} \ot \cdots \ot x_n\Omega_{i_n}$ is a word with first index $i_2 \neq i_1$, and the second line of \eqref{eq:left-action} gives $\lambda_{i_1}(x_1)\eta = \varphi_{i_1}(x_1)\eta+x_1\Omega_{i_1} \ot \eta = x_1\Omega_{i_1} \ot \eta$. Since $\cal{M}_i\Omega_i$ is dense in $H_i$, the vectors $x^\circ\Omega_i = (x\Omega_i)^\circ$, $x \in \cal{M}_i$, are dense in $K_i$, so the vectors $x_1\Omega_{i_1} \ot \cdots \ot x_n\Omega_{i_n}$ with $x_k \in \cal{M}_{i_k}^\circ$ are total in $K_{i_1} \ot \cdots \ot K_{i_n}$, and $\Omega$ is cyclic for $\cal{M}$. We have $\varphi(\lambda_i(x)) = \la V_i(x\Omega_i \ot \Omega),V_i(\Omega_i \ot \Omega)\ra = \varphi_i(x)$. Finally, for $x_k$ as in the statement, $\varphi(\lambda_{i_1}(x_1) \cdots \lambda_{i_n}(x_n))$ is the inner product of $\Omega$ with a word of length $n \geq 1$, hence vanishes, which is the freeness.

2. For $i \in I$ let $H(r,i)$ be the closed span of $\Omega$ and of the words whose last index is different from $i$, and let $W_i \co H(r,i) \ot H_i \to H$ be the unitary defined by $\eta \ot \Omega_i \mapsto \eta$, $\Omega \ot \xi \mapsto \xi$ and $\eta \ot \xi \mapsto \eta \ot \xi$ for $\xi \in K_i$, with $\eta \in H(r,i)$ arbitrary in the first rule and a nonempty word in the last. Thus $W_i(\Omega \ot \Omega_i) = \Omega$. The same orthogonal decomposition as for $V_i$, now at the right end, proves unitarity. For $y \in \cal{M}_i'$, where the commutant is taken in $\B(H_i)$, put $\rho_i(y) \ov{\mathrm{def}}{=} W_i(1 \ot y)W_i^*$. As in \eqref{eq:left-action}, for a word $\omega = \xi_1 \ot \cdots \ot \xi_n$ with indices $i_1,\ldots,i_n$,
\begin{equation}
\label{eq:right-action}
\rho_k(y)\omega =
\begin{cases}
\la y\xi_n,\Omega_k\ra \xi_1 \ot \cdots \ot \xi_{n-1}+\xi_1 \ot \cdots \ot \xi_{n-1} \ot (y\xi_n)^\circ & \text{if } n \geq 1 \text{ and } i_n = k,\\
\la y\Omega_k,\Omega_k\ra \omega+\omega \ot (y\Omega_k)^\circ & \text{if } n = 0 \text{ or } i_n \neq k .
\end{cases}
\end{equation}
We claim that $\lambda_i(x)\rho_k(y) = \rho_k(y)\lambda_i(x)$ for all $i,k \in I$, $x \in \cal{M}_i$ and $y \in \cal{M}_k'$. Both sides are bounded, so it suffices to compare them on words. 

\emph{Words of length $n \geq 2$.} By \eqref{eq:left-action}, $\lambda_i(x)\omega$ is a sum of vectors of the form $\pi \ot \xi_2 \ot \cdots \ot \xi_n$ in which the last letter $\xi_n$, with its index $i_n$, is unchanged, the prefix $\pi$ being $\la x\xi_1,\Omega_i\ra\Omega$ and $(x\xi_1)^\circ$ in the first case, and $\varphi_i(x)\xi_1$ and $(x\Omega_i)^\circ \ot \xi_1$ in the second case. Since \eqref{eq:right-action} only involves the last letter and its index, $\rho_k(y)$ acts on each of these vectors by the same rule as on $\omega$, replacing $\xi_n$ by $\la y\xi_n,\Omega_k\ra$ and $(y\xi_n)^\circ$, or by $\la y\Omega_k,\Omega_k\ra\xi_n$ and $\xi_n \ot (y\Omega_k)^\circ$, while keeping the prefix. Symmetrically, $\rho_k(y)\omega$ is a sum of vectors with unchanged first letter $\xi_1$, of length at least one, on which $\lambda_i(x)$ acts by the same rule as on $\omega$. Both compositions are therefore obtained by applying simultaneously the rule of $\lambda_i(x)$ to the first letter and the rule of $\rho_k(y)$ to the last letter, and they coincide. For $n = 2$ the two deletions are allowed simultaneously when $i = i_1$ and $k = i_2$. In either order they yield the vacuum term $\la x\xi_1,\Omega_i\ra\la y\xi_2,\Omega_k\ra\Omega$.

\emph{Words of length one.} Let $\omega = \xi \in K_l$. If $l = i = k$, then under the identification of $\Cbb\Omega \oplus K_i$ with $H_i$ given by $\Omega \mapsto \Omega_i$, both operators act on this subspace as $x$ and $y$ act on $H_i$, and $xy = yx$. If $l = i \neq k$, then
\[
\lambda_i(x)\rho_k(y)\xi = \la y\Omega_k,\Omega_k\ra\big(\la x\xi,\Omega_i\ra\Omega+(x\xi)^\circ\big)+\la x\xi,\Omega_i\ra(y\Omega_k)^\circ+(x\xi)^\circ \ot (y\Omega_k)^\circ ,
\]
and $\rho_k(y)\lambda_i(x)\xi$ is the same vector, as one checks by applying \eqref{eq:right-action} to $\Omega$ and to $(x\xi)^\circ$. For $l = k \neq i$ both orders give $\varphi_i(x)(\la y\xi,\Omega_k\ra\Omega+(y\xi)^\circ)+\la y\xi,\Omega_k\ra(x\Omega_i)^\circ+(x\Omega_i)^\circ \ot (y\xi)^\circ$. If $l \neq i$ and $l \neq k$, then $\lambda_i(x)$ prepends and $\rho_k(y)$ appends a letter, and both compositions equal $\la y\Omega_k,\Omega_k\ra\big(\varphi_i(x)\xi+(x\Omega_i)^\circ \ot \xi\big)+\varphi_i(x)\xi \ot (y\Omega_k)^\circ+(x\Omega_i)^\circ \ot \xi \ot (y\Omega_k)^\circ$.

\emph{The empty word.} If $i = k$, both compositions applied to $\Omega$ give the image of $xy\Omega_i = yx\Omega_i$ under the identification of $H_i$ with $\Cbb\Omega \oplus K_i$. If $i \neq k$, both give $\varphi_i(x)\la y\Omega_k,\Omega_k\ra\Omega+\varphi_i(x)(y\Omega_k)^\circ+\la y\Omega_k,\Omega_k\ra(x\Omega_i)^\circ+(x\Omega_i)^\circ \ot (y\Omega_k)^\circ$.

This proves the claim, so that $\rho_k(\cal{M}_k') \subset \cal{M}'$ for every $k$. Since $\varphi_k$ is faithful, $\Omega_k$ is separating for $\cal{M}_k$, hence cyclic for $\cal{M}_k'$, so that the vectors $(y\Omega_k)^\circ$, $y \in \cal{M}_k'$, are dense in $K_k$. By \eqref{eq:right-action}, for $(i_1,\ldots,i_n) \in \cal{W}_n(I)$ and $y_k \in \cal{M}_{i_k}'$ with $\la y_k\Omega_{i_k},\Omega_{i_k}\ra = 0$, we get $\rho_{i_n}(y_n) \cdots \rho_{i_1}(y_1)\Omega = y_1\Omega_{i_1} \ot \cdots \ot y_n\Omega_{i_n}$, by induction on $n$. Hence $\Omega$ is cyclic for $\cal{M}'$, that is separating for $\cal{M}$. The predual of $\cal{M}$ is separable since $H$ is separable.

3. Realize the GNS space of $(\cal{N}_i,\psi|_{\cal{N}_i})$ as $H_i = \ovl{\cal{N}_i\Omega_\psi} \subset \L^2(\cal{N},\psi)$, with vacuum $\Omega_\psi$. We first show, for $x = x_1 \cdots x_n$ and $y = y_1 \cdots y_m$ with $x_k \in \cal{N}_{i_k}^\circ$, $(i_1,\ldots,i_n) \in \cal{W}_n(I)$, $y_k \in \cal{N}_{j_k}^\circ$, $(j_1,\ldots,j_m) \in \cal{W}_m(I)$, and the conventions that an empty product is $1$ and $\cal{W}_0(I)$ has one element, that
\begin{equation}
\label{eq:free-inner}
\psi(y^*x) =
\begin{cases}
\displaystyle\prod_{k=1}^{n}\delta_{i_k,j_k}\psi(y_k^*x_k) & \text{if } n = m ,\\
0 & \text{if } n \neq m .
\end{cases}
\end{equation}
We argue by induction on $n+m$. If $n = m = 0$ both sides equal one. If exactly one of $n,m$ vanishes, the left-hand side is $\psi$ of an alternating product of centered elements, hence zero. If $n,m \geq 1$ and $i_1 \neq j_1$, then $y_m^* \cdots y_1^*x_1 \cdots x_n$ is an alternating product of centered elements (note that $y_k^* \in \cal{N}_{j_k}^\circ$), hence $\psi(y^*x) = 0$. If $i_1 = j_1$, write $y_1^*x_1 = \psi(y_1^*x_1)1+(y_1^*x_1)^\circ$. The term $y_m^* \cdots y_2^*(y_1^*x_1)^\circ x_2 \cdots x_n$ is an alternating product of centered elements, since $j_1 = i_1$, $j_2 \neq j_1$ when $m \geq 2$, and $i_1 \neq i_2$ when $n \geq 2$, so that $\psi(y^*x) = \psi(y_1^*x_1)\psi((y_2 \cdots y_m)^*(x_2 \cdots x_n))$, and the induction hypothesis gives \eqref{eq:free-inner}. Now let $\Theta_0$ be the linear map from the algebraic span of $\Omega$ and of the simple tensors $x_1\Omega_\psi \ot \cdots \ot x_n\Omega_\psi$ ($x_k \in \cal{N}_{i_k}^\circ$) in the free product Hilbert space $H$ of the $H_i$ to $\L^2(\cal{N},\psi)$, sending $\Omega$ to $\Omega_\psi$ and $x_1\Omega_\psi \ot \cdots \ot x_n\Omega_\psi$ to $x_1 \cdots x_n\Omega_\psi$. By \eqref{eq:free-inner}, $\Theta_0$ preserves inner products of simple tensors, hence is well defined and isometric on the span, which is dense in $H$ by the first part. It extends to an isometry $U \co H \to \L^2(\cal{N},\psi)$. Every product of elements of $\bigcup_i\cal{N}_i$ is a linear combination of $1$ and of alternating products of centered elements, by writing each factor as a scalar plus a centered element and multiplying consecutive factors from the same subalgebra. Hence the range of $U$ contains $\cal{A}\Omega_\psi$, where $\cal{A}$ is the unital $*$-algebra generated by the $\cal{N}_i$, which is $\sigma$-weakly dense in $\cal{N}$. Indeed, if $\eta \perp \cal{A}\Omega_\psi$, the normal functional $x \mapsto \la x\Omega_\psi,\eta\ra$ vanishes on $\cal{A}$ and then on $\cal{N}$, so $\eta = 0$. The range of an isometry is closed. Thus $U$ is unitary. For $a \in \cal{N}_i$ and a word $\omega = x_1\Omega_\psi \ot \cdots \ot x_n\Omega_\psi$ as above, \eqref{eq:left-action} gives, if $n \geq 1$ and $i_1 = i$, $U\lambda_i(a)\omega = \psi(ax_1)x_2 \cdots x_n\Omega_\psi+(ax_1)^\circ x_2 \cdots x_n\Omega_\psi = ax_1 \cdots x_n\Omega_\psi = aU\omega$, and otherwise $U\lambda_i(a)\omega = \psi(a)x_1 \cdots x_n\Omega_\psi+a^\circ x_1 \cdots x_n\Omega_\psi = aU\omega$. Hence $U\lambda_i(a)U^* = a$ for every $a \in \cal{N}_i$. The map $\Theta \ov{\mathrm{def}}{=} U(\cdot)U^*$ is a normal $*$-isomorphism from $\ast_i\cal{N}_i$ onto the von Neumann algebra generated by the $\cal{N}_i$, which is $\cal{N}$, and $\psi(\Theta(z)) = \la Uz\Omega,U\Omega\ra = \la z\Omega,\Omega\ra$. Uniqueness holds since $\Theta$ is prescribed on generators.

4. The unitaries $U_{\theta_i}$ fix the vacua, hence map $K_i$ onto the corresponding space $K_i'$. Let $U$ be the unitary between the free product Hilbert spaces which fixes $\Omega$ and acts as $U_{\theta_{i_1}}|_{K_{i_1}} \ot \cdots \ot U_{\theta_{i_n}}|_{K_{i_n}}$ on words. It maps $H(l,i)$ onto the corresponding space $H'(l,i)$, and $UV_i = V_i'(U_{\theta_i} \ot U|_{H(l,i)})$ by inspection on the three types of vectors defining $V_i$. Hence $U\lambda_i(x)U^* = V_i'(U_{\theta_i}xU_{\theta_i}^* \ot 1)V_i'^* = \lambda_i'(\theta_i(x))$ by Lemma \ref{lem:gns-intertwine}. Thus $\Ad U$ maps $\ast_i\cal{M}_i$ onto $\ast_i\cal{N}_i$, and it preserves the vacuum states since $U\Omega = \Omega$. Uniqueness holds since the map is prescribed on generators.

5. Let $\cal{A}_r$ be the unital $*$-algebra generated by the $\lambda_i(\cal{M}_i)$, $i \in I_r$. As in the third part, $\cal{A}_r$ is spanned by $1$ and by alternating products of centered elements with indices in $I_r$, and the latter have zero state by the first part, so that the centered elements of $\cal{A}_r$ are exactly the linear combinations of such products. If $r_1,\ldots,r_n \in R$ with $r_k \neq r_{k+1}$ and $a_k \in \cal{A}_{r_k}$ are centered, then $a_1 \cdots a_n$ is a linear combination of alternating products of centered elements with indices in $I$, since the last index of a product from $I_{r_k}$ and the first index of a product from $I_{r_{k+1}}$ belong to disjoint sets. Hence $\varphi(a_1 \cdots a_n) = 0$. Now let $a_k \in \cal{M}_{I_{r_k}}$ be centered. By the Kaplansky density theorem \cite[Theorem II.4.8]{Tak1}, and since bounded parts of $\B(H)$ are metrizable for the strong topology, there are sequences $(a_k^{(p)})_{p \geq 1}$ in $\cal{A}_{r_k}$ with $\norm{a_k^{(p)}} \leq \norm{a_k}$ and $a_k^{(p)} \to a_k$ strongly. The centered elements $a_k^{(p)}-\varphi(a_k^{(p)})1$ also converge strongly to $a_k$ and are bounded by $2\norm{a_k}$. Since multiplication is jointly strongly continuous on bounded sets, $\varphi(a_1 \cdots a_n)$ is the limit of the values of $\varphi$ on the products of these centered approximants, which vanish. Thus the $\cal{M}_{I_r}$ are free. The pair $(\cal{M},\varphi)$ is generated by the free subalgebras $\cal{M}_{I_r}$, and each pair $(\cal{M}_{I_r},\varphi|_{\cal{M}_{I_r}})$ is generated by the subalgebras $\lambda_i(\cal{M}_i)$, $i \in I_r$, which are free by the first part. Two applications of the third part give the last two assertions.
\end{proof}

\begin{remark}
\normalfont
\label{rem:free-modular}
For two components, the modular group of the free product state is the free product of the modular groups, $\sigma_t^\varphi \circ \lambda_i = \lambda_i \circ \sigma_t^{\varphi_i}$, and there is a unique faithful normal conditional expectation $\E_i \co \cal{M} \to \lambda_i(\cal{M}_i)$ with $\varphi \circ \E_i = \varphi$; it vanishes on alternating products of centered elements other than those of length one with index $i$ \cite[Section 2.1 and Lemma 2.1 p.~2649]{Ued11}. For a singleton index set this is immediate. For at least two indices, by the fifth part of Lemma \ref{lem:free-product}, applied to the partition $I = \{i\} \sqcup (I \setminus \{i\})$, the same holds for each component of a countable free product. A direct computation of the modular operator and conjugation of a countable free product is given in Proposition \ref{prop:free-modular} below.
\end{remark}


\subsection{Free Araki--Woods algebras}
\label{subsec:faw}

We recall the construction of Shlyakhtenko \cite[Section 2]{Shl97}, see also \cite[Section 2.1]{Vae04}. Let $H_\R$ be a separable real Hilbert space and let $(U_t)_{t \in \R}$ be a strongly continuous group of orthogonal transformations of $H_\R$. On the complexification write $U_t = A^{\i t}$ by Stone's theorem, where $A$ is a positive nonsingular selfadjoint operator. Let $H_U$ be the completion of the complexification for the inner product $\la 2(1+A^{-1})^{-1}\xi,\eta\ra$. Then $H_\R$ embeds isometrically as a closed real subspace $K_U$ of $H_U$ with $K_U \cap \i K_U = \{0\}$ and $K_U+\i K_U$ dense in $H_U$ \cite[pp.~331--333]{Shl97}. Let $\F(H) \ov{\mathrm{def}}{=} \Cbb\Omega \oplus \bigoplus_{n \geq 1}H^{\ot n}$ be the full Fock space of a Hilbert space $H$, with vacuum $\Omega$, and let $\ell(\xi)$, $\xi \in H$, be the left creation operators, $\ell(\xi)\Omega \ov{\mathrm{def}}{=} \xi$ and $\ell(\xi)(\xi_1 \ot \cdots \ot \xi_n) \ov{\mathrm{def}}{=} \xi \ot \xi_1 \ot \cdots \ot \xi_n$. They satisfy $\ell(\xi)^*\ell(\eta) = \la\eta,\xi\ra 1$, $\ell(\xi)^*\Omega = 0$ and $\norm{\ell(\xi)} = \norm{\xi}$. The free Araki--Woods algebra $\Gamma(H_\R,U_t)''$ is the von Neumann algebra on $\F(H_U)$ generated by the selfadjoint operators $\ell(\xi)+\ell(\xi)^*$, $\xi \in K_U$, and the free quasi-free state is the vacuum state $\varphi_U \ov{\mathrm{def}}{=} \la\cdot \Omega,\Omega\ra$. Shlyakhtenko uses the fields $s(\xi) = \tfrac{1}{2}(\ell(\xi)+\ell(\xi)^*)$ \cite[Definition 2.3 p.~334]{Shl97} and inner products linear in the second variable; neither change affects the generated algebra. The state $\varphi_U$ is faithful \cite[Proposition 2.2 p.~937-09]{Vae04} (we use only the faithfulness assertion here and derive the modular sign below from the Tomita operator), so that $(\Gamma(H_\R,U_t)'',\varphi_U)$ is a pair. By \cite[Lemma 3.2 p.~340]{Shl97}, the Tomita operator of $\varphi_U$ satisfies
\begin{equation}
\label{eq:shl-tomita}
S(\xi_1 \ot \cdots \ot \xi_n) = \xi_n \ot \cdots \ot \xi_1 ,\quad \xi_1,\ldots,\xi_n \in K_U .
\end{equation}
If $H_\R \neq \{0\}$ and the unitary group $(U_t)$ on the complexification of $H_\R$ has no eigenvector, then $\Gamma(H_\R,U_t)''$ is a factor of type $\mathrm{III}_1$ \cite[Theorem 6.10 p.~366]{Shl97}. The group on the complexification and the one on $H_U$ are unitarily equivalent. Indeed, $[2(1+A^{-1})^{-1}]^{\frac{1}{2}}$ intertwines the groups and defines an isometry for the modified norm into the original complexification, with dense range by injectivity and selfadjointness. If $H_\R = \{0\}$ the Fock space is $\Cbb\Omega$ and the algebra is $\Cbb 1$. Finally, if $(H_\R,U_t) = \bigoplus_{k}(H_\R^{(k)},U_t^{(k)})$ is a finite or countable orthogonal direct sum, then the pair associated with the sum is the reduced free product of the pairs associated with the summands \cite[Theorem 2.11 p.~339]{Shl97}, \cite[Proposition 2.3 p.~937-10]{Vae04}. We shall use a concrete form of this fact, proved in Lemma \ref{lem:sheet-free} below.

\paragraph{The sheet model.} We use the following concrete realization. A \emph{sheet datum} $(\mu,\Sigma)$ consists of a $\sigma$-finite symmetric Borel measure $\mu$ on $\R$ and of a family $\Sigma = (\Sigma_j)_{j \in I}$ of symmetric Borel subsets of $\R$ indexed by a finite or countable set $I$. We put
\begin{equation}
\label{eq:sheet-space}
H_{\mu,\Sigma} \ov{\mathrm{def}}{=} \bigoplus_{j \in I}\L^2(\Sigma_j,\mu) ,
\end{equation}
and we write an element $f$ of $H_{\mu,\Sigma}$ as a family $(f_j)_{j \in I}$ of functions, $f_j$ being defined on $\Sigma_j$. The set $\Sigma_j$ is called the $j$th sheet. For a Borel function $h \co \R \to \Cbb$ we denote by $h(L)$ the operator of multiplication by $h$ on each sheet, $(h(L)f)_j(s) \ov{\mathrm{def}}{=} h(s)f_j(s)$, with its maximal domain $\{f : h(L)f \in H_{\mu,\Sigma}\}$; thus $L$ is the selfadjoint operator of multiplication by the variable $s$. Since $\mu$ and the sheets are symmetric, the formula
\begin{equation}
\label{eq:conj-j}
(jf)_j(s) \ov{\mathrm{def}}{=} \ovl{f_j(-s)} ,\quad s \in \Sigma_j ,\ j \in I ,
\end{equation}
defines an antiunitary involution $j$ of $H_{\mu,\Sigma}$, and $j h(L) j = \tilde{h}(L)$ with $\tilde{h}(s) \ov{\mathrm{def}}{=} \ovl{h(-s)}$, including domains. In particular $j$ commutes with $\e^{\i tL}$ for $t \in \R$, and $j\e^{\frac{L}{2}}j = \e^{-\frac{L}{2}}$. We put
\begin{equation}
\label{eq:S1}
\begin{aligned}
S_1 &\ov{\mathrm{def}}{=} j\e^{\frac{L}{2}} ,\quad (S_1f)_j(s) = \e^{-\frac{s}{2}}\ovl{f_j(-s)} , \\
\dom S_1 &\ov{\mathrm{def}}{=} \dom\e^{\frac{L}{2}} = \Big\{f : \sum_{j \in I}\int_{\Sigma_j}\e^{s}|f_j(s)|^2\d\mu(s) < \infty\Big\} ,
\end{aligned}
\end{equation}
and
\begin{equation}
\label{eq:K-real}
K_{\mu,\Sigma} \ov{\mathrm{def}}{=} \{f \in \dom S_1 : S_1f = f\} .
\end{equation}
For $f \in \dom S_1$ we define the field
\begin{equation}
\label{eq:field}
W(f) \ov{\mathrm{def}}{=} \ell(f)+\ell(S_1f)^* \in \B(\F(H_{\mu,\Sigma})) .
\end{equation}
The algebra $\Gamma_{\mu,\Sigma}$ is the von Neumann algebra on $\F(H_{\mu,\Sigma})$ generated by the operators $W(f)$, $f \in K_{\mu,\Sigma}$, and $\varphi_{\mu,\Sigma} \ov{\mathrm{def}}{=} \la\cdot \Omega,\Omega\ra$ is the vacuum state. When $\Sigma_j = \{s : m(s) \geq j\}$ for $j \in I = \{1,2,\ldots\}$, where $m \co \R \to \{1,2,\ldots\} \cup \{\infty\}$ is an even Borel function, we write $\Gamma(\mu,m)''$ and $\varphi_{\mu,m}$ for $\Gamma_{\mu,\Sigma}$ and $\varphi_{\mu,\Sigma}$. On the $n$th tensor power we use the identification
\begin{equation}
\label{eq:tensor-sheets}
H_{\mu,\Sigma}^{\ot n} = \bigoplus_{(j_1,\ldots,j_n) \in I^n}\L^2(\Sigma_{j_1} \times \cdots \times \Sigma_{j_n},\mu^{\ot n}) ,
\end{equation}
and we write $F = (F_{j_1,\ldots,j_n})$ for its elements. We denote by $\Rev_n$ the antiunitary involution $(\Rev_nF)_{j_1,\ldots,j_n}(s_1,\ldots,s_n) \ov{\mathrm{def}}{=} \ovl{F_{j_n,\ldots,j_1}(-s_n,\ldots,-s_1)}$ of $H_{\mu,\Sigma}^{\ot n}$, with $\Rev_0$ the complex conjugation of $\Cbb\Omega$.

\begin{lemma}
\label{lem:sheet-model}
Let $(\mu,\Sigma)$ be a sheet datum and write $H = H_{\mu,\Sigma}$, $K = K_{\mu,\Sigma}$.
\begin{enumerate}
\item The operator $S_1$ is a closed antilinear involution of $\dom S_1$, with $\norm{S_1f} = \norm{\e^{\frac{L}{2}}f}$ and
\begin{equation}
\label{eq:graph-norm}
\norm{f}^2+\norm{S_1f}^2 = \sum_{j \in I}\int_{\Sigma_j}(1+\e^s)|f_j(s)|^2\d\mu(s) ,\quad f \in \dom S_1 .
\end{equation}
The set $K$ is a closed real subspace of $H$ with $K \cap \i K = \{0\}$ and $K+\i K = \dom S_1$; more precisely every $f \in \dom S_1$ is $f_1+\i f_2$ with $f_1 \ov{\mathrm{def}}{=} \tfrac{1}{2}(f+S_1f) \in K$ and $f_2 \ov{\mathrm{def}}{=} \tfrac{1}{2\i}(f-S_1f) \in K$.
\item Put $H_\R \ov{\mathrm{def}}{=} \{f \in H : jf = f\}$ and $U_t \ov{\mathrm{def}}{=} \e^{-\i tL}|_{H_\R}$. Then $(H_\R,U_t)$ is a strongly continuous orthogonal representation of $\R$, and the multiplication operator by $a(s) \ov{\mathrm{def}}{=} (\tfrac{2}{1+\e^s})^{\frac{1}{2}}$ extends to a unitary $V_a \co H_U \to H$ with $V_a(K_U) = K$.
\item The second quantization of $V_a$ is a pointed isomorphism from $(\Gamma(H_\R,U_t)'',\varphi_U)$ onto $(\Gamma_{\mu,\Sigma},\varphi_{\mu,\Sigma})$. For $f \in \dom S_1$ we have $W(f) \in \Gamma_{\mu,\Sigma}$, $W(f)^* = W(S_1f)$, $W(f)\Omega = f$ and $\norm{W(f)} \leq \norm{f}+\norm{S_1f}$, and $f \mapsto W(f)$ is complex linear. If $\cal{D} \subset \dom S_1$ is dense for the graph norm \eqref{eq:graph-norm}, then $\Gamma_{\mu,\Sigma}$ is generated by the operators $W(f)$, $f \in \cal{D}$.
\item The vacuum is cyclic and separating for $\Gamma_{\mu,\Sigma}$. With respect to \eqref{eq:tensor-sheets}, the logarithm $D$ of the modular operator of $\varphi_{\mu,\Sigma}$ and its modular conjugation $J$ are given on $H^{\ot n}$, $n \geq 0$, by
\begin{equation}
\label{eq:modular-fock}
(DF)_{j_1,\ldots,j_n}(s_1,\ldots,s_n) = (s_1+\cdots+s_n)F_{j_1,\ldots,j_n}(s_1,\ldots,s_n) ,\qquad J|_{H^{\ot n}} = \Rev_n ,
\end{equation}
with $D\Omega = 0$ and $J\Omega = \Omega$. For $f \in \dom S_1$ and $t \in \R$ we have $\sigma_t^{\varphi_{\mu,\Sigma}}(W(f)) = W(\e^{\i tL}f)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The operator $\e^{\frac{L}{2}}$ is selfadjoint, hence closed, and $j$ is antiunitary, so that $S_1 = j\e^{\frac{L}{2}}$ is closed and antilinear with $\norm{S_1f} = \norm{\e^{\frac{L}{2}}f}$, which gives \eqref{eq:graph-norm}. For $f \in \dom S_1$, the function $S_1f$ satisfies $\e^{\frac{s}{2}}(S_1f)_j(s) = \ovl{f_j(-s)}$, and $\ovl{f_j(-\cdot)}$ belongs to $\L^2(\Sigma_j,\mu)$ by symmetry, so that $S_1f \in \dom S_1$ and $(S_1S_1f)_j(s) = \e^{-\frac{s}{2}}\ovl{\e^{\frac{s}{2}}\ovl{f_j(s)}} = f_j(s)$. Thus $S_1$ is an antilinear involution of $\dom S_1$. The set $K$ is a real subspace, closed since $S_1$ is closed. If $f \in K \cap \i K$, then $f = S_1f$ and $\i f = S_1(\i f) = -\i S_1f = -\i f$, so that $f = 0$. For $f \in \dom S_1$, antilinearity and $S_1^2 = \Id$ give $S_1f_1 = f_1$ and $S_1f_2 = \ovl{(2\i)^{-1}}(S_1f-f) = f_2$, and $f_1+\i f_2 = f$. The domain $\dom S_1$ is dense since it contains every $f$ supported on a common bounded interval on all sheets. Indeed, $\one_{[-r,r]}(L)f \to f$ in $H$ as $r \to \infty$ and $\norm{\e^{\frac{L}{2}}\one_{[-r,r]}(L)f} \leq \e^{\frac{r}{2}}\norm{f}$.

2. The operator $j$ commutes with $\e^{-\i tL}$, so $U_t$ maps $H_\R$ into itself, and it is orthogonal for the real inner product $\Re\la\cdot,\cdot\ra$; strong continuity follows from dominated convergence. The map $\xi+\i\eta \mapsto \xi+\i\eta$, $\xi,\eta \in H_\R$, identifies the complexification of $H_\R$ with $H$, since $H = H_\R \oplus \i H_\R$ as real spaces (write $f = \tfrac{1}{2}(f+jf)+\i\tfrac{1}{2\i}(f-jf)$). Under this identification $U_t = \e^{-\i tL}$, so that $A = \e^{-L}$, and the inner product defining $H_U$ is $\la 2(1+\e^{L})^{-1}f,g\ra = \la a(L)f,a(L)g\ra$. Hence $f \mapsto a(L)f$ is isometric from the complexification, with this inner product, into $H$. Its range contains every $g$ whose components vanish outside a bounded set, since $a$ is bounded below on bounded sets; these $g$ are dense, so the map extends to a unitary $V_a \co H_U \to H$. Let $\xi \in H_\R$ and $g \ov{\mathrm{def}}{=} a(L)\xi$. Since $a(-s) = \e^{\frac{s}{2}}a(s)$, we get $\e^{\frac{s}{2}}g_j(s) = a(-s)\xi_j(s) = a(-s)\ovl{\xi_j(-s)} = \ovl{g_j(-s)}$, that is $g \in \dom S_1$ and $S_1g = g$. Conversely, let $g \in K$ and put $\xi \ov{\mathrm{def}}{=} a(L)^{-1}g$, that is $\xi_j(s) = (\tfrac{1+\e^s}{2})^{\frac{1}{2}}g_j(s)$. Then $\norm{\xi}^2 = \tfrac{1}{2}(\norm{g}^2+\norm{\e^{\frac{L}{2}}g}^2) < \infty$, and the computation above, read backwards, gives $j\xi = \xi$. Since $K_U$ is by definition the image of $H_\R$ in $H_U$ \cite[pp.~331--333]{Shl97}, we obtain $V_a(K_U) = K$.

3. The second quantization $\F(V_a) \ov{\mathrm{def}}{=} 1 \oplus \bigoplus_n V_a^{\ot n}$ is a unitary $\F(H_U) \to \F(H)$ fixing $\Omega$ with $\F(V_a)\ell(\xi)\F(V_a)^* = \ell(V_a\xi)$. It maps the generators $\ell(\xi)+\ell(\xi)^*$, $\xi \in K_U$, onto the generators $W(f) = \ell(f)+\ell(f)^*$, $f \in K$, which proves the first assertion. For $f \in \dom S_1$, write $f = f_1+\i f_2$ as in the first part. Then $\ell(f_1+\i f_2) = \ell(f_1)+\i\ell(f_2)$ and $\ell(f_1-\i f_2)^* = \ell(f_1)^*+\i\ell(f_2)^*$, so that
\[
W(f) = \ell(f)+\ell(f_1-\i f_2)^* = W(f_1)+\i W(f_2) \in \Gamma_{\mu,\Sigma} ,
\]
where we used $S_1f = S_1f_1+S_1(\i f_2) = f_1-\i f_2$. The map $f \mapsto W(f)$ is complex linear since $f \mapsto \ell(f)$ is linear and $f \mapsto \ell(S_1f)^*$ is linear (composition of two antilinear maps). We have $W(f)^* = \ell(f)^*+\ell(S_1f) = W(S_1f)$ since $S_1S_1f = f$, and $W(f)\Omega = f$ since $\ell(S_1f)^*\Omega = 0$. Moreover $\norm{W(f)} \leq \norm{\ell(f)}+\norm{\ell(S_1f)} = \norm{f}+\norm{S_1f}$. Consequently, if $f_n \to f$ in the graph norm, then $W(f_n) \to W(f)$ in norm, which proves the last assertion of this part.

4. The vacuum is separating since $\varphi_U$ is faithful, and cyclic since the vectors $\xi_1 \ot \cdots \ot \xi_n$, $\xi_k \in K$, are total in $\F(H)$ by the density of $K+\i K$ and since $W(\xi_1) \cdots W(\xi_n)\Omega$ equals $\xi_1 \ot \cdots \ot \xi_n$ plus a combination of shorter tensors of the same form. Let $T$ be the antilinear operator on $\F(H)$ acting on $H^{\ot n}$ as $T_n \ov{\mathrm{def}}{=} \Rev_n\e^{\frac{D_n}{2}}$, where $D_n$ is the multiplication by $s_1+\cdots+s_n$, with domain the vectors $\zeta = (\zeta_n)_n$ such that $\sum_n\norm{\e^{\frac{D_n}{2}}\zeta_n}^2 < \infty$. It is closed, as the product of an antiunitary operator and a positive selfadjoint operator. For $\xi_1,\ldots,\xi_n \in K$, the relation $\e^{\frac{L}{2}}\xi_k = j\xi_k$ gives $\e^{\frac{D_n}{2}}(\xi_1 \ot \cdots \ot \xi_n) = j\xi_1 \ot \cdots \ot j\xi_n$ and $T(\xi_1 \ot \cdots \ot \xi_n) = \xi_n \ot \cdots \ot \xi_1$, since $\Rev_n(g_1 \ot \cdots \ot g_n) = jg_n \ot \cdots \ot jg_1$. Let $\cal{D}_0$ be the complex span of $\Omega$ and of the tensors $\xi_1 \ot \cdots \ot \xi_n$, $\xi_k \in K$. By \eqref{eq:shl-tomita} transported by $\F(V_a)$, the Tomita operator $S$ of $\varphi_{\mu,\Sigma}$ coincides with $T$ on $\cal{D}_0$.

We claim that $\cal{D}_0$ is a core for $S$ and for $T$. For $S$: let $\cal{A}$ be the unital $*$-algebra generated by the $W(\xi)$, $\xi \in K$. As above, $\cal{A}\Omega = \cal{D}_0$, and $S(a\Omega) = a^*\Omega$ for $a \in \cal{A}$. For $x \in \Gamma_{\mu,\Sigma}$, the Kaplansky density theorem \cite[Theorem II.4.8]{Tak1} and the metrizability of bounded parts for the strong$^*$ topology give $a_n \in \cal{A}$ with $a_n \to x$ and $a_n^* \to x^*$ strongly, so that $(a_n\Omega,a_n^*\Omega) \to (x\Omega,x^*\Omega)$, and the graph of $S|_{\cal{D}_0}$ is dense in the graph of $S$. For $T$, whose graph norm is $\zeta \mapsto (\norm{\zeta}^2+\norm{\e^{\frac{D}{2}}\zeta}^2)^{\frac{1}{2}}$ with $D \ov{\mathrm{def}}{=} \bigoplus_nD_n$: given $\zeta$ in its domain, the truncations to finitely many tensor degrees and then the vectors $\one_{[-r,r]^n}(s_1,\ldots,s_n)\zeta_n$ converge to $\zeta$ in graph norm as $r \to \infty$, by dominated convergence. On the subspace of $H^{\ot n}$ of functions supported in $[-r,r]^n$, the operator $\e^{\frac{D_n}{2}}$ is bounded by $\e^{\frac{nr}{2}}$, and the algebraic tensor product of the space of $f \in H$ supported in $[-r,r]$ is dense in it. Each such $f$ lies in $\dom S_1 = K+\i K$, so the simple tensors of such vectors lie in $\cal{D}_0$, by expanding multilinearly. This proves the claim. Hence $S = T$. The operator $\Rev = \bigoplus_n\Rev_n$ is an antiunitary involution and $\e^{\frac{D}{2}}$ is positive selfadjoint and injective, so that $S = \Rev \e^{\frac{D}{2}}$ is the polar decomposition of $S$, and \eqref{eq:modular-fock} follows from its uniqueness. Finally $\e^{\i tD}$ is the second quantization of $\e^{\i tL}$, so that $\sigma_t(W(f)) = \ell(\e^{\i tL}f)+\ell(\e^{\i tL}S_1f)^* = W(\e^{\i tL}f)$, because $\e^{\i tL}$ commutes with $j$ and with $\e^{\frac{L}{2}}$, hence with $S_1$.
\end{proof}

\begin{remark}
\normalfont
\label{rem:normal-form}
Every strongly continuous orthogonal representation $(H_\R,U_t)$ of $\R$ on a separable real Hilbert space is equivalent to the representation of the second part of Lemma \ref{lem:sheet-model} for some finite symmetric Borel measure $\mu$ and some even Borel function $m \co \R \to \{1,2,\ldots\} \cup \{\infty\}$, with $\Sigma_j = \{m \geq j\}$; see \cite[slide 9/17]{Vae16} for this formulation. For the reader's convenience we indicate the argument. Let $c$ be the complex conjugation of the complexification $H_\R \oplus \i H_\R$ and write $U_t = \e^{-\i tL_0}$ with $L_0$ selfadjoint. Since $c$ is antiunitary and commutes with $U_t$, we have $c\e^{-\i tL_0}c = \e^{\i tcL_0c} = \e^{-\i tL_0}$, that is $cL_0c = -L_0$, and $c$ exchanges the spectral subspaces $H_+ \ov{\mathrm{def}}{=} \one_{(0,\infty)}(L_0)(H_\R \oplus \i H_\R)$ and $H_- \ov{\mathrm{def}}{=} \one_{(-\infty,0)}(L_0)(H_\R \oplus \i H_\R)$ and preserves $H_0 \ov{\mathrm{def}}{=} \ker L_0$. The Hahn--Hellinger theorem gives a unitary $W_+$ from $H_+$ onto $\bigoplus_j\L^2(\{m_+ \geq j\},\mu_+)$ carrying $L_0$ to the multiplication by $s$, for a finite Borel measure $\mu_+$ on $(0,\infty)$ and a Borel function $m_+ \co (0,\infty) \to \{0,1,2,\ldots\} \cup \{\infty\}$. Replacing $\mu_+$ by its restriction to $\{m_+ \geq 1\}$, which changes none of the spaces $\L^2(\{m_+ \geq j\},\mu_+)$, $j \geq 1$, we may assume that $\mu_+(\{m_+ = 0\}) = 0$, and then that $m_+ \geq 1$ everywhere after putting $m_+ = 1$ on $\{m_+ = 0\}$. Then the first sheet $\{m_+ \geq 1\}$ carries $\mu_+$, so that $\one_B(L_0)H_+ \simeq \bigoplus_j\L^2(B \cap \{m_+ \geq j\},\mu_+)$ vanishes if and only if $\mu_+(B) = 0$, for every Borel set $B \subset (0,\infty)$. An orthonormal basis $(e_k)$ of the real Hilbert space $\{\xi \in H_0 : c\xi = \xi\}$ is an orthonormal basis of $H_0$. Put $\mu(E) \ov{\mathrm{def}}{=} \mu_+(E \cap (0,\infty))+\mu_+((-E) \cap (0,\infty))+\delta_0(E)\one_{H_0 \neq \{0\}}$, $m(s) \ov{\mathrm{def}}{=} m_+(|s|)$ for $s \neq 0$ and $m(0) \ov{\mathrm{def}}{=} \dim H_0$ (or $1$ if $H_0 = \{0\}$), and define $W$ by $W_+$ on $H_+$, by $\eta \mapsto jW_+(c\eta)$ on $H_-$, and by $\sum_ka_ke_k \mapsto (a_k)_k$ at $s = 0$ on $H_0$. Then $W$ is unitary, $Wc = jW$ and $WL_0W^* = L$, so that $W$ carries $(H_\R,U_t)$ onto the representation of Lemma \ref{lem:sheet-model}. When $(U_t)$ has absolutely continuous spectral measure, $H_0 = \{0\}$, and $\one_B(L_0) = 0$ for every Lebesgue null set $B$, so that $\mu_+(B) = 0$ for every Lebesgue null set $B \subset (0,\infty)$ by the last property of $\mu_+$; hence $\mu \ll \lambda$.
\end{remark}

The free Araki--Woods pair depends only on the measure class of $\mu$ and on the number of sheets through $\mu$-almost every point, as the next two lemmas make precise.

\begin{lemma}
\label{lem:density-change}
Let $(\mu,\Sigma)$ be a sheet datum and let $\mu_1$ be a $\sigma$-finite symmetric Borel measure on $\R$ such that $\mu$ is absolutely continuous with respect to $\mu_1$. Let $w \co \R \to [0,\infty)$ be an even Borel version of the Radon--Nikodym derivative $\tfrac{\d\mu}{\d\mu_1}$ (first make a nonnegative Borel version $w_0$ finite everywhere by changing it on its $\mu_1$-null set of infinite values, which is possible by $\sigma$-finiteness of $\mu$, then replace $w_0$ by $\tfrac{1}{2}(w_0+w_0(-\cdot))$, which is again a version by symmetry of $\mu$ and $\mu_1$), and put $\Sigma_j' \ov{\mathrm{def}}{=} \Sigma_j \cap \{w > 0\}$. The map $(f_j)_j \mapsto (w^{\frac{1}{2}}f_j)_j$ is a unitary $H_{\mu,\Sigma} \to H_{\mu_1,\Sigma'}$ which commutes with $j$ and with $h(L)$ for every Borel function $h$, including domains. Its second quantization is a pointed isomorphism $(\Gamma_{\mu,\Sigma},\varphi_{\mu,\Sigma}) \to (\Gamma_{\mu_1,\Sigma'},\varphi_{\mu_1,\Sigma'})$ sending $W(f)$ to $W(w^{\frac{1}{2}}f)$ for $f \in \dom S_1$.
\end{lemma}

\begin{proof}
For $f \in H_{\mu,\Sigma}$ we have $\int_{\Sigma_j'}w|f_j|^2\d\mu_1 = \int_{\Sigma_j}|f_j|^2\d\mu$, since $\mu(\{w = 0\}) = 0$, so the map $V$ is isometric. It is onto: for $g \in \L^2(\Sigma_j',\mu_1)$, the function $w^{-\frac{1}{2}}g$, defined $\mu$-almost everywhere on $\Sigma_j$, belongs to $\L^2(\Sigma_j,\mu)$ and is mapped to $g$. Since $w$ is even and real, $V$ commutes with $j$, and it commutes with $h(L)$ together with the maximal domains, because $\int|h|^2w|f_j|^2\d\mu_1 = \int|h|^2|f_j|^2\d\mu$. Hence $V$ maps $\dom S_1$ onto $\dom S_1$, intertwines the two operators $S_1$ and maps the real subspace of \eqref{eq:K-real} onto the corresponding real subspace. The second quantization $\F(V)$ fixes $\Omega$ and satisfies $\F(V)W(f)\F(V)^* = \ell(Vf)+\ell(VS_1f)^* = W(Vf)$, which proves the last assertion.
\end{proof}

\begin{lemma}
\label{lem:enumeration}
Let $(\mu,\Sigma)$ be a sheet datum with index set $I \subset \{1,2,\ldots\}$, let $N(s) \ov{\mathrm{def}}{=} \card\{j \in I : s \in \Sigma_j\} \in \{0,1,\ldots\} \cup \{\infty\}$, and put $\Sigma_k' \ov{\mathrm{def}}{=} \{s : N(s) \geq k\}$ for $k \geq 1$. There is a unitary $H_{\mu,\Sigma} \to H_{\mu,\Sigma'}$ commuting with $j$ and with $h(L)$ for every Borel function $h$, including domains. Consequently $(\Gamma_{\mu,\Sigma},\varphi_{\mu,\Sigma}) \simeq (\Gamma_{\mu,\Sigma'},\varphi_{\mu,\Sigma'})$ by the second quantization of this unitary.
\end{lemma}

\begin{proof}
The function $N$ is Borel and even, as a countable sum of indicators of symmetric Borel sets. For $s \in \R$ and $1 \leq k \leq N(s)$ let $\iota_k(s)$ be the $k$th smallest element of $\{j \in I : s \in \Sigma_j\}$. For $j \in I$ we have $\{s : \iota_k(s) = j\} = \Sigma_j \cap \{s : \sum_{i \in I, i < j}\one_{\Sigma_i}(s) = k-1\}$, a symmetric Borel set, and $\iota_k(-s) = \iota_k(s)$. Define $(Vf)_k(s) \ov{\mathrm{def}}{=} f_{\iota_k(s)}(s)$ for $s \in \Sigma_k'$. For every $s$, $k \mapsto \iota_k(s)$ is a bijection from $\{k : 1 \leq k \leq N(s)\}$ onto $\{j \in I : s \in \Sigma_j\}$, so Tonelli's theorem gives
\[
\norm{Vf}^2 = \int_{\R}\sum_{k=1}^{N(s)}|f_{\iota_k(s)}(s)|^2\d\mu(s) = \int_{\R}\sum_{j \in I, s \in \Sigma_j}|f_j(s)|^2\d\mu(s) = \norm{f}^2 .
\]
The inverse is $(V^{-1}g)_j(s) = g_{\kappa_j(s)}(s)$ for $s \in \Sigma_j$, where $\kappa_j(s) \ov{\mathrm{def}}{=} \card\{i \in I : i \leq j,\ s \in \Sigma_i\}$, so $V$ is unitary. Since $\iota_k$ is even and $V$ acts fibrewise, it commutes with $j$ and with all $h(L)$, including domains. The last assertion follows as in the proof of Lemma \ref{lem:density-change}.
\end{proof}

The concrete form of the identification between direct sums and free products is the following.

\begin{lemma}
\label{lem:sheet-free}
Let $(\mu,\Sigma)$ be a sheet datum with index set $I$, and let $I = \bigsqcup_{r \in R}I_r$ be a partition into nonempty sets indexed by a finite or countable set $R$. For $r \in R$ let $\Sigma^{(r)} \ov{\mathrm{def}}{=} (\Sigma_j)_{j \in I_r}$, $H_r \ov{\mathrm{def}}{=} H_{\mu,\Sigma^{(r)}} \subset H \ov{\mathrm{def}}{=} H_{\mu,\Sigma}$, and let $\Gamma_r \subset \Gamma_{\mu,\Sigma}$ be the von Neumann algebra generated by the fields $W(f)$, $f \in K_{\mu,\Sigma} \cap H_r$. There is a unitary $U_R$ from $\F(H)$ onto the free product Hilbert space $\ast_{r \in R}(\F(H_r),\Omega)$, which is the identity on $\Omega$ and on simple tensors, such that $U_R W(f)U_R^* = \lambda_r(W_r(f))$ for $r \in R$ and $f \in H_r \cap \dom S_1$, where $W_r(f)$ is the field of $f$ on $\F(H_r)$. Consequently the subalgebras $\Gamma_r$ are free with respect to $\varphi_{\mu,\Sigma}$, they generate $\Gamma_{\mu,\Sigma}$, each $(\Gamma_r,\varphi_{\mu,\Sigma}|_{\Gamma_r})$ is pointed isomorphic to $(\Gamma_{\mu,\Sigma^{(r)}},\varphi_{\mu,\Sigma^{(r)}})$ by $W(f) \mapsto W_r(f)$, and $(\Gamma_{\mu,\Sigma},\varphi_{\mu,\Sigma}) \simeq \ast_{r \in R}(\Gamma_{\mu,\Sigma^{(r)}},\varphi_{\mu,\Sigma^{(r)}})$.
\end{lemma}

\begin{proof}
We have $H = \bigoplus_rH_r$, so that $H^{\ot n} = \bigoplus_{(r_1,\ldots,r_n) \in R^n}H_{r_1} \ot \cdots \ot H_{r_n}$. Every $(r_1,\ldots,r_n) \in R^n$ decomposes uniquely into maximal runs of equal consecutive entries, $(\rho_1,\ldots,\rho_1,\rho_2,\ldots,\rho_2,\ldots,\rho_p,\ldots,\rho_p)$ with $\rho_q$ repeated $n_q \geq 1$ times and $\rho_q \neq \rho_{q+1}$, and then $H_{r_1} \ot \cdots \ot H_{r_n} = H_{\rho_1}^{\ot n_1} \ot \cdots \ot H_{\rho_p}^{\ot n_p}$. Summing over the $n_q \geq 1$ for fixed $(\rho_1,\ldots,\rho_p) \in \cal{W}_p(R)$ and using $\F(H_\rho) \ominus \Cbb\Omega = \bigoplus_{n \geq 1}H_\rho^{\ot n}$, we obtain the decomposition \eqref{eq:free-product-space} of the free product Hilbert space of the $(\F(H_\rho),\Omega)$, which defines $U_R$. The formula $V_\rho(x \ot 1)V_\rho^*$ of Subsection \ref{subsec:free-products} defines a $*$-homomorphism $\lambda_\rho$ on all of $\B(\F(H_\rho))$, and the derivation of \eqref{eq:left-action} applies verbatim to every bounded operator $x$ on $\F(H_\rho)$, with $\varphi_\rho(x)$ replaced by $\la x\Omega,\Omega\ra$. Let $f \in H_\rho$ and let $\omega$ be a word. If the first block of $\omega$ is a vector $\xi_1 \in \F(H_\rho) \ominus \Cbb\Omega$, then the first line of \eqref{eq:left-action} gives $\lambda_\rho(\ell_\rho(f))\omega = (f \ot \xi_1) \ot \xi_2 \ot \cdots$, since $\ell_\rho(f)\xi_1 \perp \Omega$; otherwise the second line gives $\lambda_\rho(\ell_\rho(f))\omega = \la f,\Omega\ra\omega+f \ot \omega = f \ot \omega$. In both cases this is $U_R\ell(f)U_R^*\omega$. Hence $U_R\ell(f)U_R^* = \lambda_\rho(\ell_\rho(f))$, and taking adjoints, $U_R\ell(g)^*U_R^* = \lambda_\rho(\ell_\rho(g)^*)$ for $g \in H_\rho$. Since the sheets are symmetric, $S_1$ maps $H_\rho \cap \dom S_1$ into $H_\rho$, and $U_RW(f)U_R^* = \lambda_\rho(W_\rho(f))$ for $f \in H_\rho \cap \dom S_1$. Thus $U_R\Gamma_\rho U_R^* = \lambda_\rho(\Gamma_{\mu,\Sigma^{(\rho)}})$. The vectors of $\dom S_1$ with finitely many nonzero components are dense in $\dom S_1$ for the graph norm, and for such $f$ the field $W(f)$ is a finite sum of fields of vectors of the $H_\rho \cap \dom S_1$; by the third part of Lemma \ref{lem:sheet-model}, the $\Gamma_\rho$ generate $\Gamma_{\mu,\Sigma}$. Hence $\Ad U_R$ maps $\Gamma_{\mu,\Sigma}$ onto the reduced free product of the $(\Gamma_{\mu,\Sigma^{(\rho)}},\varphi_{\mu,\Sigma^{(\rho)}})$ and fixes the vacuum, and the remaining assertions follow from the first part of Lemma \ref{lem:free-product}.
\end{proof}

\subsection{Lebesgue sheets and translation models}
\label{subsec:lebesgue-sheets}

A \emph{Lebesgue sheet datum} is a sheet datum $(\lambda,\Sigma)$ whose measure is the Lebesgue measure. We then write $H_\Sigma$, $K_\Sigma$, $\Gamma_\Sigma$ and $\varphi_\Sigma$. If $\mu$ is a $\sigma$-finite symmetric Borel measure absolutely continuous with respect to $\lambda$, choose an even Borel representative $w \co \R \to [0,\infty)$ of $\tfrac{\d\mu}{\d\lambda}$. Lemma \ref{lem:density-change} with $\mu_1 = \lambda$ gives
\begin{equation}
\label{eq:ac-to-lebesgue}
(\Gamma(\mu,m)'',\varphi_{\mu,m}) \simeq (\Gamma_\Sigma,\varphi_\Sigma) ,\quad \Sigma_j \ov{\mathrm{def}}{=} \{s : w(s) > 0,\ m(s) \geq j\} .
\end{equation}
In particular the pair depends only on the measure class of $\mu$ and on $m$ almost everywhere on $\{w > 0\}$. In a Lebesgue sheet model, the sets $\Sigma_j$ matter only up to null sets, since $\L^2(\Sigma_j,\lambda)$ does.

\begin{lemma}
\label{lem:lebesgue-sheets}
Let $(\lambda,\Sigma)$ be a Lebesgue sheet datum. Every vector of $H_\Sigma^{\ot n}$, $n \geq 1$, is absolutely continuous for the modular logarithm $D$ of $\varphi_\Sigma$. Consequently $\ker D = \Cbb\Omega$ and the centralizer of $\varphi_\Sigma$ is trivial. If some $\Sigma_j$ has positive measure, then $\Gamma_\Sigma$ is a factor of type $\mathrm{III}_1$.
\end{lemma}

\begin{proof}
Let $F \in H_\Sigma^{\ot n}$ with $n \geq 1$ and let $B$ be a null set. By \eqref{eq:modular-fock}, $\nu_F(B) = \sum_{j_1,\ldots,j_n}\int\one_B(s_1+\cdots+s_n)|F_{j_1,\ldots,j_n}(s)|^2\d s$, and the set $\{s \in \R^n : s_1+\cdots+s_n \in B\}$ is a null set of $\R^n$ by Fubini's theorem, since for fixed $(s_2,\ldots,s_n)$ the set of admissible $s_1$ is the null set $B-(s_2+\cdots+s_n)$. Hence $\nu_F(B) = 0$. If $DF = 0$ then $\nu_F$ is concentrated on $\{0\}$, which forces $F = 0$; thus $\ker D = \Cbb\Omega$, and Lemma \ref{lem:centralizer-kernel} gives the triviality of the centralizer. The one-particle group $\e^{-\i tL}$ has no eigenvector, because an eigenvector would be supported on a single point $\{s\}$ of the sheets, which is a null set. If some sheet has positive measure, $H_\R \neq \{0\}$ and \cite[Theorem 6.10 p.~366]{Shl97}, transported by Lemma \ref{lem:sheet-model}, shows that $\Gamma_\Sigma$ is a factor of type $\mathrm{III}_1$.
\end{proof}

\paragraph{Markings.} Let $(\lambda,\Sigma)$ be a Lebesgue sheet datum. A \emph{marking} of $\Sigma$ is a family $A = (A_j)_{j \in I}$ of Borel sets with $A_j \cap (-A_j) = \emptyset$ and $\Sigma_j = A_j \cup (-A_j)$ up to a null set; for instance $A_j = \Sigma_j \cap (0,\infty)$, since $\{0\}$ is a null set. Put
\begin{equation}
\label{eq:marked-space}
H_A \ov{\mathrm{def}}{=} \bigoplus_{j \in I}\L^2(A_j) ,\qquad H_\Sigma = H_A \oplus jH_A ,\qquad jH_A = \bigoplus_{j \in I}\L^2(-A_j) .
\end{equation}
The letters of $H_A$ are called marked and those of $jH_A$ reflected. Since $\e^{\frac{L}{2}}$ is a multiplication operator, $\dom S_1 = (H_A \cap \dom S_1) \oplus (jH_A \cap \dom S_1)$, and $S_1$ maps $H_A \cap \dom S_1$ bijectively onto $jH_A \cap \dom S_1$. For $g \in jH_A \cap \dom S_1$ we have $W(g) = W(S_1f)= W(f)^*$ with $f \ov{\mathrm{def}}{=} S_1g \in H_A$. Hence, by linearity of $W$ and Lemma \ref{lem:sheet-model}, $\Gamma_\Sigma$ is generated by the operators $W(f)$ and $W(f)^*$, $f \in H_A \cap \dom S_1$. The word \emph{marked} carries no sign condition: $A_j$ may contain negative numbers.

\begin{defi}
\label{def:translation}
For $m \in \{1,2,\ldots\} \cup \{\infty\}$ let $E_m$ be the complex Hilbert space with orthonormal basis $(\delta_j)_{1 \leq j \leq m}$, the index set being $\{1,2,\ldots\}$ when $m = \infty$, and let $E_m^\R$ be the closed real span of this basis, that is, the real Hilbert space of square summable real coordinates. The \emph{translation model of multiplicity $m$} is the pair $(\cal{P}_m,\varphi_m) \ov{\mathrm{def}}{=} (\Gamma(\L^2(\R,E_m^\R),\tau_t)'',\varphi_\tau)$, where $(\tau_tf)(v) \ov{\mathrm{def}}{=} f(v-t)$.
\end{defi}

The Fourier transform $(\mathscr{F}f)(u) \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}\e^{-\i uv}f(v)\d v$ is initially defined by this integral for $f \in \L^1(\R,E_m) \cap \L^2(\R,E_m)$ and extends by Plancherel to a unitary on $\L^2(\R,E_m)$, satisfies $\mathscr{F}\tau_t\mathscr{F}^{-1} = \e^{-\i tu}$, and maps the functions with values in $E_m^\R$ onto the functions $g$ with $g(-u) = \ovl{g(u)}$, the conjugation of $E_m$ being taken with respect to $(\delta_j)$. Thus it carries $(\L^2(\R,E_m^\R),\tau_t)$ onto the representation of the second part of Lemma \ref{lem:sheet-model} for the Lebesgue sheet datum with $\Sigma_j = \R$ for $1 \leq j \leq m$, where we identify $\bigoplus_{j}\L^2(\R)$ with $\L^2(\R,E_m)$ through the basis $(\delta_j)$. We always use this realization: $(\cal{P}_m,\varphi_m)$ acts on $\F(\L^2(\R,E_m))$, it is generated by the fields $W(f)$, $f \in \L^2(\R,E_m)$, with $\e^{\frac{u}{2}}f \in \L^2(\R,E_m)$, and its real one-particle vectors are the $f$ with $f(u) = \e^{-\frac{u}{2}}\ovl{f(-u)}$ almost everywhere. By Lemma \ref{lem:lebesgue-sheets}, $\cal{P}_m$ is a factor of type $\mathrm{III}_1$ and the centralizer of $\varphi_m$ is trivial. By \eqref{eq:ac-to-lebesgue}, $(\cal{P}_m,\varphi_m) \simeq (\Gamma(\mu,m)'',\varphi_{\mu,m})$ for every finite symmetric Borel measure $\mu$ equivalent to $\lambda$, the multiplicity function being the constant $m$.

\begin{lemma}
\label{lem:semicircle}
Let $(\mu,\Sigma)$ be a sheet datum and let $h \in K_{\mu,\Sigma}$ with $\norm{h} = 1$. The vacuum distribution of the selfadjoint operator $W(h)$ is the semicircular law $\tfrac{1}{2\pi}(4-t^2)^{\frac{1}{2}}\one_{[-2,2]}(t)\d t$. Its distribution function $\Phi$ is continuous and strictly increasing on $[-2,2]$, and $u \ov{\mathrm{def}}{=} \exp(2\pi\i\Phi(W(h)))$ is a unitary of the von Neumann algebra generated by $W(h)$ with $\varphi_{\mu,\Sigma}(u^k) = 0$ for every $k \in \Z \setminus \{0\}$.
\end{lemma}

\begin{proof}
Since $S_1h = h$, we have $W(h) = \ell(h)+\ell(h)^*$. The vectors $e_k \ov{\mathrm{def}}{=} h^{\ot k}$, $k \geq 0$, with $e_0 = \Omega$, are orthonormal, and $W(h)e_k = e_{k+1}+e_{k-1}$ with $e_{-1} \ov{\mathrm{def}}{=} 0$, since $\ell(h)^*(h \ot \zeta) = \la h,h\ra\zeta = \zeta$. Let $V$ be the unitary from the closed span of the $e_k$ onto $\L^2([0,\pi])$ sending $e_k$ to $(\tfrac{2}{\pi})^{\frac{1}{2}}\sin((k+1)\theta)$; these functions form an orthonormal basis of $\L^2([0,\pi])$. The identity $2\cos\theta\sin((k+1)\theta) = \sin((k+2)\theta)+\sin(k\theta)$ shows that $V$ carries the restriction of $W(h)$ to this invariant subspace onto the multiplication by $2\cos\theta$. Hence, for every bounded Borel function $g$ on $\R$, the substitution $t = 2\cos\theta$ gives
\[
\la g(W(h))\Omega,\Omega\ra = \frac{2}{\pi}\int_0^\pi g(2\cos\theta)\sin^2\theta\d\theta = \frac{1}{2\pi}\int_{-2}^{2}g(t)(4-t^2)^{\frac{1}{2}}\d t .
\]
The density is positive on $(-2,2)$, so that $\Phi$ is continuous and strictly increasing on $[-2,2]$, and the image of the semicircular law under $\Phi$ is the uniform distribution on $[0,1]$. Therefore $\varphi_{\mu,\Sigma}(u^k) = \int_0^1\e^{2\pi\i kx}\d x = 0$ for $k \neq 0$.
\end{proof}


\section{From multiplicity one to infinite multiplicity}
\label{sec:translation}

In this section we construct, inside the translation model $(\cal{P}_1,\varphi_1)$ of multiplicity one, a copy of the translation model $(\cal{P}_\infty,\varphi_\infty)$ of infinite multiplicity which is the range of a state-preserving normal conditional expectation and which is a proper subalgebra (Theorem \ref{thm:embed}). Combined with the explicit complete isometry of \cite[Theorem~5.2]{ArhA}, this gives fixed normal functionals on $\cal{P}_1$ spanning a completely isometric copy of $\OH$ (Corollary \ref{cor:oh-P1}). The construction rests on a family of isometries with orthogonal ranges in the algebra generated by the fields of a bounded band of frequencies, whose vacuum vectors have very negative modular spectrum (Lemma \ref{lem:isometries}). The same isometries will be used in Section \ref{sec:lifting} to prove that $(\cal{P}_m,\varphi_m) \simeq (\cal{P}_\infty,\varphi_\infty)$ for every $m$. The section ends with two control cases.

\subsection{Band algebras and isometries with one-sided modular spectrum}
\label{subsec:bands}

We use the realization of $(\cal{P}_1,\varphi_1)$ of Subsection \ref{subsec:lebesgue-sheets} on $\F(H_1)$, where $H_1 \ov{\mathrm{def}}{=} \L^2(\R)$, and we write $\varphi \ov{\mathrm{def}}{=} \varphi_1$ and $D$ for the logarithm of its modular operator. Put
\begin{equation}
\label{eq:band}
B_0 \ov{\mathrm{def}}{=} [-6,6] ,\qquad A_0 \ov{\mathrm{def}}{=} \R \setminus B_0 .
\end{equation}
Both sets are symmetric and $\L^2(\R) = \L^2(B_0) \oplus \L^2(A_0)$, the decomposition commuting with $j$ and with all multiplication operators $h(L)$. Thus the Lebesgue sheet datum with the single sheet $\R$ and the one with the two sheets $B_0,A_0$ define the same Hilbert space, the same operator $S_1$ and the same algebra. Let $\cal{B} \subset \cal{P}_1$ be the \emph{band algebra}, generated by the fields $W(f)$, $f \in K_{(\R)} \cap \L^2(B_0)$, and let $\cal{K} \ov{\mathrm{def}}{=} \F(\L^2(B_0)) \subset \F(H_1)$, the closed span of $\Omega$ and of the tensors of functions supported in $B_0$. By Lemma \ref{lem:sheet-free}, applied to the partition of the two sheets, $\cal{K}$ is invariant under $\cal{B}$, the restriction map $b \mapsto b|_{\cal{K}}$ is a pointed isomorphism from $(\cal{B},\varphi|_{\cal{B}})$ onto the free Araki--Woods pair of the Lebesgue sheet datum with the single sheet $B_0$, and $\cal{K} = \ovl{\cal{B}\Omega}$. Moreover $\F(H_1)$ is the free product Hilbert space of $(\cal{K},\Omega)$ and $(\F(\L^2(A_0)),\Omega)$, the action of $b \in \cal{B}$ being the left action $\lambda_1(b|_{\cal{K}})$ of \eqref{eq:left-action}. By Lemma \ref{lem:sheet-model}, the logarithm $D_B$ of the modular operator of the vacuum state on the band model is the restriction of $D$ to $\cal{K}$, that is the multiplication by $s_1+\cdots+s_n$ on $\L^2(B_0)^{\ot n}$, and $\ker D_B = \Cbb\Omega$ by Lemma \ref{lem:lebesgue-sheets}. Let $J_B$ be the modular conjugation of the band model.

Until the end of this subsection we work on $\cal{K}$, we identify $\cal{B}$ with its restriction to $\cal{K}$ and we denote by $\cal{B}'$ its commutant in $\B(\cal{K})$. For a Borel set $I \subset \R$ we put
\begin{equation}
\label{eq:band-spectral}
E(I) \ov{\mathrm{def}}{=} \one_I(D_B) ,\qquad \cal{K}_I \ov{\mathrm{def}}{=} E(I)\cal{K} .
\end{equation}
We use the Fourier transform $\widehat{g}(t) \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}g(r)\e^{-\i tr}\d r$ on the Schwartz space $\cal{S}(\R)$, with inversion formula $g(r) = (2\pi)^{-\frac{1}{2}}\int_{\R}\widehat{g}(t)\e^{\i tr}\d t$. By \cite[Theorem VI.1.19 p.~13]{Tak2}, the unitaries $\e^{\i tD_B}$ normalize $\cal{B}$ and $\cal{B}'$.

\begin{defi}
\label{def:filter}
Let $\cal{R}$ be $\cal{B}$ or $\cal{B}'$. For $x \in \cal{R}$ and $g \in \cal{S}(\R)$ we define the bounded operator $x[g]$ on $\cal{K}$ by
\begin{equation}
\label{eq:filter-def}
x[g]\zeta \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}\widehat{g}(t)\e^{\i tD_B}x\e^{-\i tD_B}\zeta\d t ,\quad \zeta \in \cal{K} ,
\end{equation}
the integral being a Bochner integral of a continuous bounded function multiplied by the integrable function $\widehat{g}$.
\end{defi}

\begin{lemma}
\label{lem:filter}
Let $\cal{R}$, $x$ and $g$ be as in Definition \ref{def:filter}.
\begin{enumerate}
\item $x[g] \in \cal{R}$, $\norm{x[g]} \leq (2\pi)^{-\frac{1}{2}}\norm{\widehat{g}}_{\L^1}\norm{x}$, and $g \mapsto x[g]$ is linear.
\item $x[g]\Omega = g(D_B)x\Omega$.
\item $x[g]^* = (x^*)[\tilde{g}]$, where $\tilde{g}(r) \ov{\mathrm{def}}{=} \ovl{g(-r)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The function $t \mapsto \e^{\i tD_B}x\e^{-\i tD_B}\zeta$ is continuous and bounded by $\norm{x}\norm{\zeta}$, which gives the existence of the integral and the norm bound. Each $\e^{\i tD_B}x\e^{-\i tD_B}$ belongs to $\cal{R}$, hence commutes with every element $y$ of the commutant $\cal{R}'$, and so does $x[g]$, since $y$ can be taken inside the integral. Thus $x[g] \in \cal{R}'' = \cal{R}$. Linearity in $g$ is clear.

2. Since $\e^{-\i tD_B}\Omega = \Omega$, we have $x[g]\Omega = (2\pi)^{-\frac{1}{2}}\int_{\R}\widehat{g}(t)\e^{\i tD_B}x\Omega\d t$. For $\eta \in \cal{K}$, let $\mu_{x\Omega,\eta}$ be the complex measure $B \mapsto \la E(B)x\Omega,\eta\ra$, of total variation at most $\norm{x\Omega}\norm{\eta}$. Since $\widehat{g}$ is integrable, Fubini's theorem and the inversion formula give
\[
\la x[g]\Omega,\eta\ra = (2\pi)^{-\frac{1}{2}}\int_{\R}\widehat{g}(t)\int_{\R}\e^{\i tr}\d\mu_{x\Omega,\eta}(r)\d t
= \int_{\R}g(r)\d\mu_{x\Omega,\eta}(r) = \la g(D_B)x\Omega,\eta\ra .
\]

3. Taking adjoints inside the integral, $x[g]^* = (2\pi)^{-\frac{1}{2}}\int_{\R}\ovl{\widehat{g}(t)}\e^{\i tD_B}x^*\e^{-\i tD_B}\d t$ in the weak sense, and $\widehat{\tilde{g}}(t) = (2\pi)^{-\frac{1}{2}}\int_{\R}\ovl{g(-r)}\e^{-\i tr}\d r = (2\pi)^{-\frac{1}{2}}\int_{\R}\ovl{g(r)\e^{-\i tr}}\d r = \ovl{\widehat{g}(t)}$.
\end{proof}

The next lemma says that an element of $\cal{B}$ or of $\cal{B}'$ whose vacuum vector has modular spectrum below $-c$ lowers the modular spectrum of every vector by at least $c$.

\begin{lemma}
\label{lem:shift}
Let $c \in \R$ and let $x \in \cal{B}$ or $x \in \cal{B}'$ with $x\Omega \in \cal{K}_{(-\infty,-c]}$. Then $x\cal{K}_{(-\infty,h]} \subset \cal{K}_{(-\infty,h-c]}$ for every $h \in \R$.
\end{lemma}

\begin{proof}
Let $\cal{R} \in \{\cal{B},\cal{B}'\}$ be the algebra containing $x$. In both cases $\Omega$ is separating for $\cal{R}$: for $\cal{B}$ since the vacuum state is faithful, and for $\cal{B}'$ since $\Omega$ is cyclic for $\cal{B}$.

\emph{Step 1: filters supported above $-c$ kill $x$.} Let $g \in \cal{S}(\R)$ vanish on $(-\infty,-c]$. Since $x\Omega$ belongs to the range of $E((-\infty,-c])$, Lemma \ref{lem:filter} gives $x[g]\Omega = g(D_B)x\Omega = 0$. Since $x[g] \in \cal{R}$ and $\Omega$ is separating for $\cal{R}$, we get $x[g] = 0$.

\emph{Step 2: coefficients between compact spectral windows.} Let $I,I'$ be compact intervals with $\inf I'-\sup I > -c$, and let $\xi \in \cal{K}_I$ and $\eta \in \cal{K}_{I'}$. The set $I'-I = \{r'-r : r \in I,\ r' \in I'\}$ is a compact subset of $(-c,\infty)$, so there is $g \in C_c^\infty(\R)$ vanishing on $(-\infty,-c]$ with $g = 1$ on $I'-I$. We claim that $\la x[g]\xi,\eta\ra = \la x\xi,\eta\ra$. Let $\delta > 0$, let $I = \bigsqcup_pI_p$ and $I' = \bigsqcup_qI'_q$ be finite partitions into intervals of length at most $\delta$, and choose $r_p \in I_p$ and $r'_q \in I'_q$. Put $\xi_p \ov{\mathrm{def}}{=} E(I_p)\xi$ and $\eta_q \ov{\mathrm{def}}{=} E(I'_q)\eta$. For $t \in \R$, since $|\e^{-\i ts}-\e^{-\i tr_p}| \leq |t|\delta$ for $s \in I_p$, and since the vectors $(\e^{-\i tD_B}-\e^{-\i tr_p})\xi_p$ are pairwise orthogonal,
\[
\Big\|\e^{-\i tD_B}\xi-\sum_p\e^{-\i tr_p}\xi_p\Big\|^2 = \sum_p\norm{(\e^{-\i tD_B}-\e^{-\i tr_p})\xi_p}^2 \leq |t|^2\delta^2\norm{\xi}^2 ,
\]
and similarly for $\eta$. Hence, writing $\la\e^{\i tD_B}x\e^{-\i tD_B}\xi,\eta\ra = \la x\e^{-\i tD_B}\xi,\e^{-\i tD_B}\eta\ra$,
\[
\Big|\la\e^{\i tD_B}x\e^{-\i tD_B}\xi,\eta\ra-\sum_{p,q}\e^{\i t(r'_q-r_p)}\la x\xi_p,\eta_q\ra\Big|
\leq \norm{x}\norm{\xi}\norm{\eta}(2|t|\delta+|t|^2\delta^2) .
\]
Multiplying by $(2\pi)^{-\frac{1}{2}}\widehat{g}(t)$, integrating, and using the inversion formula, $g(r'_q-r_p) = 1$ and $\sum_{p,q}\la x\xi_p,\eta_q\ra = \la x\xi,\eta\ra$, we obtain
\[
|\la x[g]\xi,\eta\ra-\la x\xi,\eta\ra| \leq (2\pi)^{-\frac{1}{2}}\norm{x}\norm{\xi}\norm{\eta}\int_{\R}|\widehat{g}(t)|(2|t|\delta+|t|^2\delta^2)\d t .
\]
The integral is finite since $\widehat{g}$ is a Schwartz function, and the right-hand side tends to zero as $\delta \to 0$. This proves the claim, and Step 1 gives $\la x\xi,\eta\ra = 0$.

\emph{Step 3: exhaustion.} Let $h \in \R$, $\xi \in \cal{K}_{(-\infty,h]}$ and $\eta \in \cal{K}_{(h-c,\infty)}$. For all sufficiently large $n$ the nonempty compact intervals $I_n \ov{\mathrm{def}}{=} [-n,h]$ and $I'_n \ov{\mathrm{def}}{=} [h-c+\tfrac{1}{n},n]$ satisfy $\inf I'_n-\sup I_n = -c+\tfrac{1}{n} > -c$, so Step 2 gives $\la xE(I_n)\xi,E(I'_n)\eta\ra = 0$. As $n \to \infty$, $E(I_n)\xi \to \xi$ and $E(I'_n)\eta \to E((h-c,\infty))\eta = \eta$, hence $\la x\xi,\eta\ra = 0$. Thus $x\xi$ is orthogonal to $\cal{K}_{(h-c,\infty)}$, that is $x\xi \in \cal{K}_{(-\infty,h-c]}$.
\end{proof}

\begin{lemma}
\label{lem:isometries}
There exist elements $v_j \in \cal{B}$, $j \geq 1$, such that
\begin{equation}
\label{eq:isometries}
v_i^*v_j = \delta_{ij}1 \quad (i,j \geq 1) ,\qquad v_j\Omega \in \cal{K}_{(-\infty,-8]} \quad (j \geq 1) .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: a row of two fields bounded below.} Choose orthonormal functions $\xi_1,\xi_2 \in \L^2([-5,-4])$, for instance the normalized indicators of $[-5,-\tfrac{9}{2})$ and $[-\tfrac{9}{2},-4]$. They belong to $\dom S_1$, and $S_1\xi_i$ is supported in $[4,5]$ with $\norm{S_1\xi_i}^2 = \int_{-5}^{-4}\e^{s}|\xi_i(s)|^2\d s \leq \e^{-4}$. Put $x_i \ov{\mathrm{def}}{=} W(\xi_i) \in \cal{B}$, $i = 1,2$, and define $X \co \cal{K} \oplus \cal{K} \to \cal{K}$ by $X(\zeta_1,\zeta_2) \ov{\mathrm{def}}{=} x_1\zeta_1+x_2\zeta_2$. We have $X = X_c+X_a$ with $X_c(\zeta_1,\zeta_2) \ov{\mathrm{def}}{=} \ell(\xi_1)\zeta_1+\ell(\xi_2)\zeta_2$ and $X_a(\zeta_1,\zeta_2) \ov{\mathrm{def}}{=} \ell(S_1\xi_1)^*\zeta_1+\ell(S_1\xi_2)^*\zeta_2$. Since $\ell(\xi_i)^*\ell(\xi_k) = \la\xi_k,\xi_i\ra 1 = \delta_{ik}1$, the operator $X_c$ is isometric. By the Cauchy--Schwarz inequality, $\norm{X_a} \leq (\norm{S_1\xi_1}^2+\norm{S_1\xi_2}^2)^{\frac{1}{2}} \leq \sqrt{2}\e^{-2} < 1$. Hence
\begin{equation}
\label{eq:bounded-below}
\norm{X(\zeta_1,\zeta_2)} \geq (1-\sqrt{2}\e^{-2})\norm{(\zeta_1,\zeta_2)} ,
\end{equation}
so that $X$ is injective and maps closed subspaces onto closed subspaces.

\emph{Step 2: a two-dimensional wandering space.} Put $\cal{K}_- \ov{\mathrm{def}}{=} \cal{K}_{(-\infty,0)}$, which is orthogonal to $\Omega$ since $\Cbb\Omega = \ker D_B = \cal{K}_{\{0\}}$, and consider the closed subspaces
\[
\cal{L} \ov{\mathrm{def}}{=} X\big((\Cbb\Omega \oplus \cal{K}_-) \oplus (\Cbb\Omega \oplus \cal{K}_-)\big) ,\qquad
\cal{L}_0 \ov{\mathrm{def}}{=} X(\cal{K}_- \oplus \cal{K}_-) .
\]
By \eqref{eq:bounded-below}, $X$ restricts to a linear homeomorphism from $(\Cbb\Omega \oplus \cal{K}_-)^{\oplus 2}$ onto $\cal{L}$, which maps the closed subspace $\cal{K}_-^{\oplus 2}$ of codimension two onto $\cal{L}_0$. Hence $\cal{L}_0$ has codimension two in $\cal{L}$, and $\dim(\cal{L} \ominus \cal{L}_0) = 2$. This uses the quotient of the two closed ranges. The lower bound on $X$ need not make $X(\Omega,0)$ and $X(0,\Omega)$ orthogonal to $\cal{L}_0$. More precisely, the classes of $x_1\Omega = X(\Omega,0)$ and $x_2\Omega = X(0,\Omega)$ form a basis of $\cal{L}/\cal{L}_0$. Since $x_i\Omega = \xi_i$ is a one-letter vector supported in $[-5,-4]$, we have $x_i\Omega \in \cal{K}_{[-5,-4]} \subset \cal{K}_{(-\infty,-4]}$, and Lemma \ref{lem:shift} with $c = 4$ gives $x_i(\Cbb\Omega \oplus \cal{K}_-) \subset x_i\cal{K}_{(-\infty,0]} \subset \cal{K}_{(-\infty,-4]}$. Therefore
\begin{equation}
\label{eq:L-spectrum}
\cal{L} \subset \cal{K}_{(-\infty,-4]} .
\end{equation}
Let $(\eta_1,\eta_2)$ be an orthonormal basis of $\cal{L} \ominus \cal{L}_0$.

\emph{Step 3: the commutant does not see the wandering space.} We prove that
\begin{equation}
\label{eq:commutant-coefficients}
\la b'\eta_k,\eta_i\ra = \delta_{ik}\la b'\Omega,\Omega\ra ,\qquad b' \in \cal{B}' ,\quad i,k \in \{1,2\} .
\end{equation}
Fix $b' \in \cal{B}'$. First let $g \in C_c^\infty(\R)$ be supported in $(-\infty,-c]$ for some $c > 0$. By Lemma \ref{lem:filter}, $b'[g] \in \cal{B}'$ and $b'[g]\Omega = g(D_B)b'\Omega \in \cal{K}_{(-\infty,-c]}$, so Lemma \ref{lem:shift} gives $b'[g]\cal{K}_{(-\infty,0]} \subset \cal{K}_{(-\infty,-c]} \subset \cal{K}_-$. Here the action on the commutant is conjugation by the same $\e^{\i tD_B}$ as on $\cal{B}$. No reversal of the spectral variable is involved in applying Lemma \ref{lem:shift}. Since $b'[g]$ commutes with $x_1,x_2 \in \cal{B}$, we get, for $\zeta_1,\zeta_2 \in \Cbb\Omega \oplus \cal{K}_-$,
\[
b'[g]X(\zeta_1,\zeta_2) = X(b'[g]\zeta_1,b'[g]\zeta_2) \in X(\cal{K}_- \oplus \cal{K}_-) = \cal{L}_0 .
\]
Hence $b'[g]\cal{L} \subset \cal{L}_0$ and $\la b'[g]\eta_k,\eta_i\ra = 0$. Next let $g \in C_c^\infty(\R)$ be supported in $[c,\infty)$ for some $c > 0$. Then $\tilde{g}$ is supported in $(-\infty,-c]$, and by the third part of Lemma \ref{lem:filter} and the case just treated, applied to $b'^*$, $\la b'[g]\eta_k,\eta_i\ra = \ovl{\la(b'^*)[\tilde{g}]\eta_i,\eta_k\ra} = 0$. By linearity, $\la b'[g]\eta_k,\eta_i\ra = 0$ for every $g \in C_c^\infty(\R)$ vanishing on a neighbourhood of $0$, since such a $g$ is the sum of its restrictions to $(0,\infty)$ and to $(-\infty,0)$, extended by zero, which are smooth with compact support away from $0$.

Choose an even real function $\chi \in C_c^\infty(\R)$ with $\chi = 1$ on $[-1,1]$, and for $\rho > 0$ put $\chi_\rho(r) \ov{\mathrm{def}}{=} \chi(\tfrac{r}{\rho})$, so that $\widehat{\chi_\rho}(t) = \rho\widehat{\chi}(\rho t)$ and $\norm{\widehat{\chi_\rho}}_{\L^1} = \norm{\widehat{\chi}}_{\L^1}$. For $0 < \epsi < 1 < R$, the function $\chi_R-\chi_\epsi$ vanishes on $[-\epsi,\epsi]$, hence
\begin{equation}
\label{eq:two-cutoffs}
\la b'[\chi_R]\eta_k,\eta_i\ra = \la b'[\chi_\epsi]\eta_k,\eta_i\ra .
\end{equation}
As $R \to \infty$, the substitution $s = Rt$ gives $b'[\chi_R]\zeta = (2\pi)^{-\frac{1}{2}}\int_{\R}\widehat{\chi}(s)\e^{\i\frac{s}{R}D_B}b'\e^{-\i\frac{s}{R}D_B}\zeta\d s$, which tends to $(2\pi)^{-\frac{1}{2}}\int_{\R}\widehat{\chi}(s)\d s b'\zeta = \chi(0)b'\zeta = b'\zeta$ by strong continuity of $t \mapsto \e^{\i tD_B}$ and dominated convergence. An integrable majorant for the norm of the integrand, including the normalization, is $(2\pi)^{-\frac{1}{2}}|\widehat{\chi}(s)|\norm{b'}\norm{\zeta}$. As $\epsi \to 0$, the operators $b'[\chi_\epsi] \in \cal{B}'$ are bounded by $(2\pi)^{-\frac{1}{2}}\norm{\widehat{\chi}}_{\L^1}\norm{b'}$, and $b'[\chi_\epsi]\Omega = \chi(\tfrac{D_B}{\epsi})b'\Omega$ tends to $E(\{0\})b'\Omega = \la b'\Omega,\Omega\ra\Omega$, because $\chi(\tfrac{r}{\epsi}) \to \one_{\{0\}}(r)$ boundedly for every $r$ and $E(\{0\})$ is the projection onto $\Cbb\Omega$. For $b \in \cal{B}$ we deduce $b'[\chi_\epsi]b\Omega = b b'[\chi_\epsi]\Omega \to \la b'\Omega,\Omega\ra b\Omega$. By density of $\cal{B}\Omega$ and the uniform bound, $b'[\chi_\epsi] \to \la b'\Omega,\Omega\ra 1$ strongly. Explicitly, write $C = (2\pi)^{-\frac{1}{2}}\norm{\widehat{\chi}}_{\L^1}\norm{b'}$ and $\alpha = \la b'\Omega,\Omega\ra$. For $\zeta \in \cal{K}$ and $b \in \cal{B}$,
\[
\norm{(b'[\chi_\epsi]-\alpha 1)\zeta}
\leq (C+|\alpha|)\norm{\zeta-b\Omega}+\norm{b}\norm{(\chi_\epsi(D_B)-E(\{0\}))b'\Omega}.
\]
The square of the last vector norm is $\int_{\R}|\chi_\epsi(r)-\one_{\{0\}}(r)|^2\d\nu_{b'\Omega}(r)$, which tends to zero by dominated convergence. First fix $b$ with $b\Omega$ arbitrarily close to $\zeta$ and then let $\epsi \to 0$. This argument permits continuous spectrum accumulating at zero. Letting $R \to \infty$ and $\epsi \to 0$ in \eqref{eq:two-cutoffs} gives $\la b'\eta_k,\eta_i\ra = \la b'\Omega,\Omega\ra\la\eta_k,\eta_i\ra$, which is \eqref{eq:commutant-coefficients}.

\emph{Step 4: two isometries and their words.} For $k = 1,2$ and $b',c' \in \cal{B}'$, \eqref{eq:commutant-coefficients} applied to $c'^*b'$ gives
\[
\la b'\eta_k,c'\eta_i\ra = \la c'^*b'\eta_k,\eta_i\ra = \delta_{ik}\la c'^*b'\Omega,\Omega\ra = \delta_{ik}\la b'\Omega,c'\Omega\ra .
\]
Since $\Omega$ is cyclic for $\cal{B}'$, the maps $u_k(b'\Omega) \ov{\mathrm{def}}{=} b'\eta_k$ are well defined and extend to isometries $u_1,u_2$ of $\cal{K}$ with $u_i^*u_k = \delta_{ik}1$. For $b',c' \in \cal{B}'$ we have $u_kc'b'\Omega = c'b'\eta_k = c'u_kb'\Omega$, so that $u_k \in \cal{B}'' = \cal{B}$. Moreover $u_k\Omega = \eta_k \in \cal{L} \subset \cal{K}_{(-\infty,-4]}$ by \eqref{eq:L-spectrum}, so that Lemma \ref{lem:shift} gives $u_k\cal{K}_{(-\infty,h]} \subset \cal{K}_{(-\infty,h-4]}$ for every $h$. Put $v_j \ov{\mathrm{def}}{=} u_1^ju_2$ for $j \geq 1$. Then $v_j^*v_j = u_2^*(u_1^*)^ju_1^ju_2 = 1$, and for $i < j$ we have $v_i^*v_j = u_2^*u_1^{j-i}u_2 = (u_2^*u_1)u_1^{j-i-1}u_2 = 0$; the case $i > j$ follows by taking adjoints. Finally $v_j\Omega = u_1^j\eta_2$, and $j$ applications of Lemma \ref{lem:shift} starting from $\eta_2 \in \cal{K}_{(-\infty,-4]}$ give $v_j\Omega \in \cal{K}_{(-\infty,-4(j+1)]} \subset \cal{K}_{(-\infty,-8]}$.
\end{proof}

\begin{remark}
\normalfont
\label{rem:explicit-choice}
All choices in the proof can be made explicit: with $\xi_1,\xi_2$ the normalized indicators of the two halves of $[-5,-4]$, one may take for $(\eta_1,\eta_2)$ the Gram--Schmidt orthonormalization of the orthogonal projections of $x_1\Omega$ and $x_2\Omega$ onto $\cal{L} \ominus \cal{L}_0$, since the classes of $x_1\Omega$ and $x_2\Omega$ form a basis of $\cal{L}/\cal{L}_0$. The choices are made in the original representation with its given vacuum state. The two cutoff limits above are used to verify \eqref{eq:commutant-coefficients}.
\end{remark}


\subsection{An expected copy of infinite multiplicity}
\label{subsec:embed}

We return to the whole Fock space $\F(H_1)$, on which $\cal{B}$ acts by the left action $\lambda_1$ of Subsection \ref{subsec:bands}, and we fix the isometries $v_j \in \cal{B}$ of Lemma \ref{lem:isometries}. We write $\sigma_t \ov{\mathrm{def}}{=} \sigma_t^{\varphi_1}$; on $\cal{B}$ it restricts to the modular group of the band model, implemented on $\cal{K}$ by $\e^{\i tD_B}$. For $f \in C_c^\infty((0,\infty))$, extended by zero to $\R$, for $j \geq 1$ and $u \in \R$ we put
\begin{equation}
\label{eq:filtered-isometry}
b_j(f,u) \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}\widehat{f}(t)\e^{\i tu}\sigma_t(v_j)\d t \in \cal{B} ,
\end{equation}
a strong integral as in Definition \ref{def:filter}; in that notation $b_j(f,u) = v_j[f(u+\cdot)]$. Indeed the Fourier transform of $r \mapsto f(u+r)$ is $t \mapsto \e^{\i tu}\widehat{f}(t)$. The integral on the whole Fock space restricts on $\cal{K}$ to the band integral, and this restriction determines the element of $\cal{B}$ by faithfulness. The map $u \mapsto b_j(f,u)$ is continuous for the operator norm, since $\norm{b_j(f,u)-b_j(f,u')} \leq (2\pi)^{-\frac{1}{2}}\int_{\R}|\widehat{f}(t)||\e^{\i tu}-\e^{\i tu'}|\d t$, which tends to zero as $u' \to u$ by dominated convergence. By the second part of Lemma \ref{lem:filter}, computed in $\cal{K}$,
\begin{equation}
\label{eq:filtered-vacuum}
b_j(f,u)\Omega = f(u+D_B)v_j\Omega .
\end{equation}
Since $v_j\Omega \in \cal{K}_{(-\infty,-8]}$ and $f$ vanishes on $(-\infty,0]$, the vector $f(u+D_B)v_j\Omega$ vanishes when $u+r \leq 0$ for every $r \leq -8$, that is when $u \leq 8$. As $\Omega$ is separating for $\cal{P}_1 \supset \cal{B}$, we obtain
\begin{equation}
\label{eq:filter-vanishes}
b_j(f,u) = 0 \qquad \text{for } u \leq 8 .
\end{equation}
Substituting $t+s$ for $t$ in \eqref{eq:filtered-isometry} and using $\widehat{\e^{\i s\cdot}f}(t) = \widehat{f}(t-s)$, where $(\e^{\i s\cdot}f)(r) \ov{\mathrm{def}}{=} \e^{\i sr}f(r)$, we get the covariance relation
\begin{equation}
\label{eq:filter-covariance}
b_j(\e^{\i s\cdot}f,u) = \e^{\i su}\sigma_s(b_j(f,u)) ,\qquad s,u \in \R .
\end{equation}

We use two orthogonal closed subspaces of $\F(H_1)$. The first one, $\cal{X}_+$, is the closed span of the tensors whose first letter is a function supported in $(6,\infty)$; it is the range of the isometry $\L^2((6,\infty)) \ot \F(H_1) \to \F(H_1)$, $\xi \ot \zeta \mapsto \xi \ot \zeta$, and we identify it with $\L^2((6,\infty);\F(H_1))$. The second one, $\cal{X}_-$, is the closed span of the tensors $\kappa \ot \xi \ot \zeta$ with $\kappa \in \cal{K}$ (with the convention $\Omega \ot \xi = \xi$), $\xi \in \L^2((-\infty,-6))$ and $\zeta \in \F(H_1)$. In the coordinates of $\L^2(\R^n)$, the tensors of length $n$ in $\cal{X}_-$ are the functions supported on the union over $0 \leq k \leq n-1$ of the sets where $s_1,\ldots,s_k \in B_0$ and $s_{k+1} < -6$; the index $k+1$ is the position of the first letter outside $B_0$ and is uniquely determined. Hence the map $\kappa \ot \xi \ot \zeta \mapsto \kappa \ot \xi \ot \zeta$ is an isometry from $\cal{K} \ot \L^2((-\infty,-6)) \ot \F(H_1)$ onto $\cal{X}_-$, and we identify $\cal{X}_-$ with $\L^2((-\infty,-6);\cal{K} \ot \F(H_1))$, the variable being the frequency of the first outside letter. The two subspaces are orthogonal, since the first letter outside $B_0$ is above $6$ in $\cal{X}_+$ and below $-6$ in $\cal{X}_-$, and both are orthogonal to $\Omega$.

\begin{lemma}
\label{lem:creation}
For $j \geq 1$ and $f \in C_c^\infty((0,\infty))$ there are bounded operators $L_j(f)$ and $R_j(f)$ on $\F(H_1)$, with $f \mapsto L_j(f)$ linear and $f \mapsto R_j(f)$ antilinear, such that for all $i,j \geq 1$ and $f,g \in C_c^\infty((0,\infty))$:
\begin{enumerate}
\item $L_j(f)^*\Omega = R_j(f)^*\Omega = 0$;
\item $L_i(f)^*L_j(g) = \delta_{ij}\la g,f\ra 1$, $\ L_i(f)^*R_j(g) = 0$ and
\begin{equation}
\label{eq:RR}
R_i(f)^*R_j(g) = \delta_{ij}\Big(\int_0^\infty\e^sf(s)\ovl{g(s)}\d s\Big)1 ;
\end{equation}
\item the operator $X_j(f) \ov{\mathrm{def}}{=} L_j(f)+R_j(f)^*$ belongs to $\cal{P}_1$;
\item $\sigma_s(L_j(f)) = L_j(\e^{\i s\cdot}f)$ and $\sigma_s(R_j(f)) = R_j(\e^{\i s\cdot}f)$ for $s \in \R$, where $\sigma_s(T) \ov{\mathrm{def}}{=} \e^{\i sD}T\e^{-\i sD}$ for every bounded operator $T$. In particular $\sigma_s(X_j(f)) = X_j(\e^{\i s\cdot}f)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Definitions.} For $\zeta \in \F(H_1)$ we define $L_j(f)\zeta \in \cal{X}_+$ and $R_j(f)\zeta \in \cal{X}_-$ by
\begin{equation}
\label{eq:LR-def}
(L_j(f)\zeta)(u) \ov{\mathrm{def}}{=} b_j(f,u)\zeta ,\qquad
(R_j(f)\zeta)(-u) \ov{\mathrm{def}}{=} \e^{\frac{u}{2}} b_j(f,u)^*\Omega \ot \zeta ,\qquad u > 6 .
\end{equation}
In the second formula $b_j(f,u)^*\Omega \in \cal{K}$, since $\cal{K}$ is invariant under $\cal{B}$. Both functions of $u$ are continuous by norm continuity of $u \mapsto b_j(f,u)$, and we now show that they are square integrable. Linearity of $L_j$ and antilinearity of $R_j$ in $f$ follow from \eqref{eq:filtered-isometry}.

\emph{The first operator.} Let $\zeta,\zeta' \in \F(H_1)$. The function $u \mapsto b_j(g,u)\zeta$ is the inverse Fourier transform $k \mapsto (2\pi)^{-\frac{1}{2}}\int_{\R}k(t)\e^{\i tu}\d t$ of the integrable and square integrable function $t \mapsto \widehat{g}(t)\sigma_t(v_j)\zeta$ with values in $\F(H_1)$. By the Plancherel theorem for functions with values in a Hilbert space, and by \eqref{eq:filter-vanishes},
\begin{align*}
\int_6^\infty\la b_j(g,u)\zeta,b_i(f,u)\zeta'\ra\d u
&= \int_{\R}\la b_j(g,u)\zeta,b_i(f,u)\zeta'\ra\d u
= \int_{\R}\widehat{g}(t)\ovl{\widehat{f}(t)}\la\sigma_t(v_j)\zeta,\sigma_t(v_i)\zeta'\ra\d t \\
&= \int_{\R}\widehat{g}(t)\ovl{\widehat{f}(t)}\la\sigma_t(v_i^*v_j)\zeta,\zeta'\ra\d t
\ov{\eqref{eq:isometries}}{=} \delta_{ij}\la g,f\ra\la\zeta,\zeta'\ra .
\end{align*}
With $i = j$, $f = g$ and $\zeta = \zeta'$, this shows that $L_j(f)\zeta \in \cal{X}_+$ is well defined with $\norm{L_j(f)\zeta} = \norm{f}\norm{\zeta}$, and in general it gives $L_i(f)^*L_j(g) = \delta_{ij}\la g,f\ra 1$.

\emph{The second operator.} Let $\mu_{ij}$ be the complex Borel measure $F \mapsto \la E(F)v_i\Omega,v_j\Omega\ra$ on $\R$, where $E$ is the spectral measure of $D_B$. It is concentrated on $(-\infty,-8]$, its total mass is $\la v_i\Omega,v_j\Omega\ra = \la v_j^*v_i\Omega,\Omega\ra = \delta_{ij}$, which for $i \neq j$ only asserts vanishing of the total mass, and its total variation is at most $\norm{v_i\Omega}\norm{v_j\Omega} = 1$, since for every finite Borel partition $(F_k)$ of $\R$ the Cauchy--Schwarz inequality gives
\[
\sum_k|\la E(F_k)v_i\Omega,E(F_k)v_j\Omega\ra| \leq \Big(\sum_k\norm{E(F_k)v_i\Omega}^2\Big)^{\frac{1}{2}}\Big(\sum_k\norm{E(F_k)v_j\Omega}^2\Big)^{\frac{1}{2}} = 1 .
\] By \eqref{eq:tomita-vector} for the band model, $b^*\Omega = J_B\e^{\frac{D_B}{2}}b\Omega$ for $b \in \cal{B}$. In particular $b_i(f,u)\Omega$ belongs to the domain of $\e^{\frac{D_B}{2}}$. This also follows from \eqref{eq:filtered-vacuum}, since $\e^{r/2}$ is bounded on $(-\infty,-8]$. Since $J_B$ is antiunitary, \eqref{eq:filtered-vacuum} gives, for $u > 6$,
\[
\la b_j(g,u)^*\Omega,b_i(f,u)^*\Omega\ra = \la\e^{\frac{D_B}{2}}b_i(f,u)\Omega,\e^{\frac{D_B}{2}}b_j(g,u)\Omega\ra
= \int_{\R}\e^{r}f(u+r)\ovl{g(u+r)}\d\mu_{ij}(r) .
\]
The function $(u,r) \mapsto \e^{u+r}|f(u+r)||g(u+r)|$ is integrable for $\d u \ot \d|\mu_{ij}|$ on $(6,\infty) \times \R$, since its integral is at most $|\mu_{ij}|(\R)\int_{\R}\e^s|f(s)||g(s)|\d s < \infty$. By Fubini's theorem and the substitution $s = u+r$,
\begin{align*}
\int_6^\infty\e^u\la b_j(g,u)^*\Omega,b_i(f,u)^*\Omega\ra\d u
&= \int_{(-\infty,-8]}\int_{6+r}^{\infty}\e^sf(s)\ovl{g(s)}\d s\d\mu_{ij}(r) \\
&= \mu_{ij}(\R)\int_0^\infty\e^sf(s)\ovl{g(s)}\d s = \delta_{ij}\int_0^\infty\e^sf(s)\ovl{g(s)}\d s ,
\end{align*}
where we used that $6+r \leq -2 < 0$ for $r \leq -8$ while $f$ and $g$ vanish on $(-\infty,0]$. Consequently, for $\zeta,\zeta' \in \F(H_1)$,
\[
\la R_j(g)\zeta,R_i(f)\zeta'\ra = \int_6^\infty\e^u\la b_j(g,u)^*\Omega,b_i(f,u)^*\Omega\ra\d u \la\zeta,\zeta'\ra = \delta_{ij}\Big(\int_0^\infty\e^sf(s)\ovl{g(s)}\d s\Big)\la\zeta,\zeta'\ra ,
\]
which shows that $R_j(f)$ is well defined and bounded and proves \eqref{eq:RR}. Since the ranges of $L_i(f)$ and $R_j(g)$ lie in the orthogonal subspaces $\cal{X}_+$ and $\cal{X}_-$, both orthogonal to $\Omega$, we obtain $L_i(f)^*R_j(g) = 0$, $L_j(f)^*\Omega = 0$ and $R_j(f)^*\Omega = 0$.

\emph{Membership in $\cal{P}_1$.} Fix $T > 8$ and let $L_j^T(f)$ and $R_j^T(f)$ be defined by \eqref{eq:LR-def} with $u$ restricted to $(6,T)$ and the value $0$ for $u \geq T$. Let $(I_p)$ be a finite partition of $(6,T)$ into intervals of length at most $\delta$, choose $u_p \in I_p$, and put $b_p \ov{\mathrm{def}}{=} b_j(f,u_p) \in \cal{B}$ and $\epsi_\delta \ov{\mathrm{def}}{=} \sup\{\norm{b_j(f,u)-b_p} : u \in I_p,\ p\}$, which tends to zero as $\delta \to 0$ by uniform continuity of $u \mapsto b_j(f,u)$ on $[6,T]$. The indicator $\one_{I_p}$ belongs to $\dom S_1$ and $(S_1\one_{I_p})(s) = \e^{-\frac{s}{2}}\one_{-I_p}(s)$, so that $W(\one_{I_p}) \in \cal{P}_1$ and
\begin{equation}
\label{eq:step-approximant}
Y_\delta \ov{\mathrm{def}}{=} \sum_pW(\one_{I_p})b_p = \sum_p\ell(\one_{I_p})b_p+\Big(\sum_pb_p^*\ell(S_1\one_{I_p})\Big)^* \in \cal{P}_1 .
\end{equation}
The vector $\sum_p\ell(\one_{I_p})b_p\zeta = \sum_p\one_{I_p} \ot b_p\zeta$ is the function $u \mapsto b_{p(u)}\zeta$ on $(6,T)$, where $p(u)$ is the index with $u \in I_{p(u)}$, so that $\norm{L_j^T(f)\zeta-\sum_p\ell(\one_{I_p})b_p\zeta} \leq (T-6)^{\frac{1}{2}}\epsi_\delta\norm{\zeta}$. Next, $\ell(S_1\one_{I_p})\zeta$ belongs to the closed span of the words starting in the outside component, since $S_1\one_{I_p}$ is supported in $-I_p$. For a tail that is a simple tensor of band and outside letters, group consecutive letters from the same component. The second line of \eqref{eq:left-action} then applies even if the first outside block has length greater than one. By linearity and continuity, for every tail $\zeta$ we obtain $b_p^*\ell(S_1\one_{I_p})\zeta = (b_p^*\Omega) \ot S_1\one_{I_p} \ot \zeta$, the vector $b_p^*\Omega \in \cal{K}$ being prefixed together with its vacuum component. Since $(S_1\one_{I_p})(-u) = \e^{\frac{u}{2}}\one_{I_p}(u)$, the vector $\sum_pb_p^*\ell(S_1\one_{I_p})\zeta \in \cal{X}_-$ is the function $-u \mapsto \e^{\frac{u}{2}}b_{p(u)}^*\Omega \ot \zeta$ on $(-T,-6)$, and
\[
\Big\|R_j^T(f)\zeta-\sum_pb_p^*\ell(S_1\one_{I_p})\zeta\Big\| \leq \e^{\frac{T}{2}}(T-6)^{\frac{1}{2}}\epsi_\delta\norm{\zeta} .
\]
Hence $Y_\delta$ converges in norm to $L_j^T(f)+R_j^T(f)^*$ as $\delta \to 0$, and this operator belongs to $\cal{P}_1$. As $T \to \infty$, $L_j^T(f) \to L_j(f)$ strongly, since $\norm{(L_j(f)-L_j^T(f))\zeta}^2 = \int_T^\infty\norm{b_j(f,u)\zeta}^2\d u \to 0$, and $R_j^T(f) \to R_j(f)$ in norm, since $\norm{R_j(f)-R_j^T(f)}^2 = \int_T^\infty\e^u\norm{b_j(f,u)^*\Omega}^2\d u \to 0$ by the computation above with $g = f$ and $i = j$. Indeed the squared norm of $(R_j(f)-R_j^T(f))\zeta$ equals this tail integral times $\norm{\zeta}^2$. Thus the adjoints of the truncated $R_j(f)$ converge in norm as well. The limits are successive, first $\delta \to 0$ at fixed $T$, then $T \to \infty$. Thus $X_j(f)$ is a strong limit of elements of $\cal{P}_1$ and belongs to $\cal{P}_1$.

\emph{Covariance.} By Lemma \ref{lem:sheet-model}, $\e^{\i sD}$ is the second quantization of $\e^{\i sL}$. On $\cal{X}_+$ it acts by $(\e^{\i sD}h)(u) = \e^{\i su}\e^{\i sD}(h(u))$, and on $\cal{X}_-$ by $(\e^{\i sD}h)(-u) = \e^{-\i su}(\e^{\i sD_B} \ot \e^{\i sD})(h(-u))$, the first factor acting on the band word $\kappa \in \cal{K}$ and the second one on the tail. Hence, by \eqref{eq:filter-covariance},
\[
(\e^{\i sD}L_j(f)\e^{-\i sD}\zeta)(u) = \e^{\i su}\sigma_s(b_j(f,u))\zeta = b_j(\e^{\i s\cdot}f,u)\zeta = (L_j(\e^{\i s\cdot}f)\zeta)(u) ,
\]
and, using $\e^{\i sD_B}b^*\Omega = \sigma_s(b)^*\Omega$ for $b \in \cal{B}$,
\begin{align*}
(\e^{\i sD}R_j(f)\e^{-\i sD}\zeta)(-u)
&= \e^{-\i su}\e^{\frac{u}{2}}\sigma_s(b_j(f,u))^*\Omega \ot \zeta
= \e^{\frac{u}{2}}\big(\e^{\i su}\sigma_s(b_j(f,u))\big)^*\Omega \ot \zeta \\
&\ov{\eqref{eq:filter-covariance}}{=} (R_j(\e^{\i s\cdot}f)\zeta)(-u) .
\end{align*}
Taking adjoints in the second relation gives $\sigma_s(R_j(f)^*) = R_j(\e^{\i s\cdot}f)^*$, and the last assertion follows.
\end{proof}

\begin{thm}
\label{thm:embed}
There exist a normal unital injective $*$-homomorphism $\pi \co \cal{P}_\infty \to \cal{P}_1$ and an isometry $U \co \F(\L^2(\R,E_\infty)) \to \F(H_1)$ with $U\Omega = \Omega$ such that:
\begin{enumerate}
\item $\pi(x)U = Ux$ for $x \in \cal{P}_\infty$, $\varphi_1 \circ \pi = \varphi_\infty$ and $\sigma_t^{\varphi_1} \circ \pi = \pi \circ \sigma_t^{\varphi_\infty}$ for $t \in \R$;
\item there is a faithful normal conditional expectation $\E \co \cal{P}_1 \to \pi(\cal{P}_\infty)$ with $\varphi_1 \circ \E = \varphi_1$, and $\pi^{-1}(\E(a)) = U^*aU$ for $a \in \cal{P}_1$;
\item the inclusion is proper: $\pi(\cal{P}_\infty) \neq \cal{P}_1$. More precisely, the range of $U$ is orthogonal to every tensor of length at least one whose letters are all supported in $B_0$.
\end{enumerate}
\end{thm}

In particular $\pi$ is an expected pointed embedding of $(\cal{P}_\infty,\varphi_\infty)$ into $(\cal{P}_1,\varphi_1)$ in the sense of Definition \ref{def:pair}.

\begin{proof}
Write $H_\infty \ov{\mathrm{def}}{=} \L^2(\R,E_\infty)$, with the orthonormal basis $(\delta_j)_{j \geq 1}$ of $E_\infty$, and use the marking of $H_\infty$ by the positive half-lines. Let $\cal{D}$ be the linear span of the vectors $f\delta_j$ and $S_1(f\delta_j)$, $j \geq 1$, $f \in C_c^\infty((0,\infty))$, where $(S_1(f\delta_j))(u) = \e^{-\frac{u}{2}}\ovl{f(-u)}\delta_j$ is supported in $(-\infty,0)$.

\emph{Step 1: $\cal{D}$ is a core.} By \eqref{eq:graph-norm}, the graph norm of $S_1$ on functions supported in $(0,\infty)$ is the norm of $\L^2((0,\infty),(1+\e^s)\d s;E_\infty)$, in which the span of the $f\delta_j$ is dense. To see this, truncate to finitely many coordinates and to $[1/r,r]$ for $r > 1$. The errors tend to zero by dominated convergence. Each remaining coordinate can be approximated in ordinary $\L^2$ by smooth functions compactly supported in $(1/(2r),2r)$, where the weight is bounded. Since $S_1$ is a graph-norm isometry from the domain vectors supported in $(0,\infty)$ onto those supported in $(-\infty,0)$, and since $\dom S_1$ is the direct sum of these two spaces, $\cal{D}$ is dense in $\dom S_1$ for the graph norm. By Lemma \ref{lem:sheet-model}, $\cal{P}_\infty$ is generated by the fields $W(\xi)$, $\xi \in \cal{D}$.

\emph{Step 2: a creation map.} Define a linear map $\cal{T}$ from $\cal{D}$ into $\B(\F(H_1))$ by
\[
\cal{T}(f\delta_j) \ov{\mathrm{def}}{=} L_j(f) ,\qquad \cal{T}(S_1(f\delta_j)) \ov{\mathrm{def}}{=} R_j(f) .
\]
It is well defined and linear: the vectors $f\delta_j$ and $S_1(f\delta_j)$ are supported on disjoint half-lines, the first assignment is linear in $f$, and the second is the composition of the antilinear map $S_1(f\delta_j) \mapsto f$ with the antilinear map $f \mapsto R_j(f)$. For $\xi,\eta \in \cal{D}$ we claim that
\begin{equation}
\label{eq:T-relations}
\cal{T}(\xi)^*\cal{T}(\eta) = \la\eta,\xi\ra 1 ,\qquad \cal{T}(\xi)^*\Omega = 0 .
\end{equation}
By sesquilinearity it suffices to check the first relation on the generating vectors. For $\xi = f\delta_i$ and $\eta = g\delta_j$ it is the second part of Lemma \ref{lem:creation}. For $\xi = S_1(f\delta_i)$ and $\eta = S_1(g\delta_j)$, we have $\la S_1(g\delta_j),S_1(f\delta_i)\ra = \la\e^{\frac{L}{2}}f\delta_i,\e^{\frac{L}{2}}g\delta_j\ra = \delta_{ij}\int_0^\infty\e^sf(s)\ovl{g(s)}\d s$, since $\la jx,jy\ra = \la y,x\ra$, and this agrees with \eqref{eq:RR}. The mixed cases give $0$ on both sides. The second relation is the first part of Lemma \ref{lem:creation}. By \eqref{eq:T-relations}, $\norm{\cal{T}(\xi)\zeta} = \norm{\xi}\norm{\zeta}$, so $\cal{T}$ extends by continuity to a linear map on $H_\infty$, still denoted $\cal{T}$, satisfying \eqref{eq:T-relations} for all $\xi,\eta \in H_\infty$.

\emph{Step 3: the Fock isometry.} Define $U$ on simple tensors by $U\Omega \ov{\mathrm{def}}{=} \Omega$ and $U(\xi_1 \ot \cdots \ot \xi_n) \ov{\mathrm{def}}{=} \cal{T}(\xi_1) \cdots \cal{T}(\xi_n)\Omega$. By \eqref{eq:T-relations}, for $n,m \geq 1$,
\[
\la\cal{T}(\xi_1) \cdots \cal{T}(\xi_n)\Omega,\cal{T}(\eta_1) \cdots \cal{T}(\eta_m)\Omega\ra = \la\xi_1,\eta_1\ra\la\cal{T}(\xi_2) \cdots \cal{T}(\xi_n)\Omega,\cal{T}(\eta_2) \cdots \cal{T}(\eta_m)\Omega\ra ,
\]
and $\la\cal{T}(\xi_1) \cdots \cal{T}(\xi_n)\Omega,\Omega\ra = \la\cal{T}(\xi_2) \cdots \cal{T}(\xi_n)\Omega,\cal{T}(\xi_1)^*\Omega\ra = 0$. By induction, $U$ preserves the inner products of simple tensors, hence extends to an isometry of $\F(H_\infty)$ into $\F(H_1)$. By definition $U\ell(\xi) = \cal{T}(\xi)U$, and \eqref{eq:T-relations} gives $\cal{T}(\xi)^*\cal{T}(\xi_1) \cdots \cal{T}(\xi_n)\Omega = \la\xi_1,\xi\ra\cal{T}(\xi_2) \cdots \cal{T}(\xi_n)\Omega$ and $\cal{T}(\xi)^*\Omega = 0$, that is $U\ell(\xi)^* = \cal{T}(\xi)^*U$. For $f \in C_c^\infty((0,\infty))$ we obtain
\begin{equation}
\label{eq:X-intertwine}
X_j(f)U = \big(\cal{T}(f\delta_j)+\cal{T}(S_1(f\delta_j))^*\big)U = U\big(\ell(f\delta_j)+\ell(S_1(f\delta_j))^*\big) = UW(f\delta_j) ,
\end{equation}
and similarly $X_j(f)^*U = UW(f\delta_j)^*$. Let $\cal{U} \ov{\mathrm{def}}{=} U\F(H_\infty)$, a closed subspace containing $\Omega$.

\emph{Step 4: the homomorphism.} Let $\cal{N} \subset \cal{P}_1$ be the von Neumann algebra generated by the operators $X_j(f)$, $j \geq 1$, $f \in C_c^\infty((0,\infty))$. By \eqref{eq:X-intertwine}, $\cal{U}$ is invariant under the generators of $\cal{N}$ and their adjoints, hence reduces $\cal{N}$, and $\rho(y) \ov{\mathrm{def}}{=} U^*yU$ defines a normal $*$-homomorphism $\rho \co \cal{N} \to \B(\F(H_\infty))$, because $UU^*$ commutes with $\cal{N}$. It is injective: if $U^*yU = 0$ then $yU = UU^*yU = 0$, so $y\Omega = 0$ and $y = 0$, since $\Omega$ is separating for $\cal{P}_1$. By \eqref{eq:X-intertwine}, $\rho(X_j(f)) = W(f\delta_j)$ and $\rho(X_j(f)^*) = W(f\delta_j)^* = W(S_1(f\delta_j))$. Let $\cal{A}_{\cal{N}}$ be the unital $*$-algebra generated by the $X_j(f)$ and $\cal{A}$ the one generated by the $W(\xi)$, $\xi \in \cal{D}$; then $\rho(\cal{A}_{\cal{N}}) = \cal{A}$. Since $\rho$ is normal and $\cal{A}_{\cal{N}}$ is $\sigma$-weakly dense in $\cal{N}$, $\rho(\cal{N})$ is contained in the $\sigma$-weak closure of $\cal{A}$, which is $\cal{P}_\infty$ by Step 1. Conversely, the unit ball of $\cal{N}$ is $\sigma$-weakly compact and $\rho$ is $\sigma$-weakly continuous and isometric, so $\rho$ maps the unit ball of $\cal{N}$ onto a $\sigma$-weakly compact set containing the unit ball of $\cal{A}$. By the Kaplansky density theorem \cite[Theorem II.4.8]{Tak1}, the unit ball of $\cal{A}$ is strongly dense in the unit ball of $\cal{P}_\infty$, and bounded strong convergence implies $\sigma$-weak convergence by approximating trace class functionals by finite sums of vector functionals, so the image of the unit ball of $\cal{N}$ contains the unit ball of $\cal{P}_\infty$. Hence $\rho(\cal{N}) = \cal{P}_\infty$. Let $\pi \ov{\mathrm{def}}{=} \rho^{-1} \co \cal{P}_\infty \to \cal{N} \subset \cal{P}_1$. It is a unital $*$-isomorphism onto $\cal{N}$, and it is normal, since a $*$-isomorphism between von Neumann algebras preserves suprema of bounded increasing nets of selfadjoint elements.

\emph{Step 5: state and modular group.} For $x \in \cal{P}_\infty$ we have $U^*\pi(x)U = x$, and since $\cal{U}$ reduces $\pi(x)$, $\pi(x)U = UU^*\pi(x)U = Ux$. Hence $\varphi_1(\pi(x)) = \la\pi(x)U\Omega,U\Omega\ra = \la Ux\Omega,U\Omega\ra = \varphi_\infty(x)$. By Lemma \ref{lem:creation} and Lemma \ref{lem:sheet-model},
\[
\sigma_t^{\varphi_1}(\pi(W(f\delta_j))) = \sigma_t^{\varphi_1}(X_j(f)) = X_j(\e^{\i t\cdot}f) = \pi(W(\e^{\i t\cdot}f\delta_j)) = \pi(\sigma_t^{\varphi_\infty}(W(f\delta_j))) .
\]
The normal $*$-homomorphisms $\sigma_t^{\varphi_1} \circ \pi$ and $\pi \circ \sigma_t^{\varphi_\infty}$ agree on the generators $W(f\delta_j)$ and on their adjoints, hence on $\cal{P}_\infty$.

\emph{Step 6: the expectation.} By Step 5, $\cal{N} = \pi(\cal{P}_\infty)$ is globally invariant under $\sigma^{\varphi_1}$, so Lemma \ref{lem:expectation} gives a faithful normal conditional expectation $\E \co \cal{P}_1 \to \cal{N}$ with $\varphi_1 \circ \E = \varphi_1$. The closure of $\cal{N}\Omega = \pi(\cal{P}_\infty)U\Omega = U\cal{P}_\infty\Omega$ is $\cal{U}$, so the projection $e_{\cal{N}}$ of Lemma \ref{lem:expectation} is $UU^*$, and \eqref{eq:expectation-projection} gives, for $a \in \cal{P}_1$,
\[
U^*aU = U^*(UU^*)a(UU^*)U = U^*\E(a)UU^*U = U^*\E(a)U = U^*\pi(\pi^{-1}(\E(a)))U = \pi^{-1}(\E(a)) .
\]

\emph{Step 7: properness.} For $\xi \in H_\infty$, the range of $\cal{T}(\xi)$ is contained in the closed subspace $\cal{X}_+ \oplus \cal{X}_-$, since this holds for $\xi \in \cal{D}$ by \eqref{eq:LR-def}. Hence $\cal{U}$ is contained in $\Cbb\Omega \oplus \cal{X}_+ \oplus \cal{X}_-$. Every tensor of $\cal{X}_+ \oplus \cal{X}_-$ has a letter outside $B_0$, so a tensor of length at least one with all letters supported in $B_0$, for instance a nonzero function of $\L^2(B_0) \subset H_1$, is orthogonal to $\cal{U}$. Thus $\cal{N}\Omega$ is not dense in $\F(H_1)$. Since $\Omega$ is cyclic for $\cal{P}_1$, we get $\cal{N} \neq \cal{P}_1$. In fact, for every $b \in \cal{B}$ we have $b\Omega-\varphi_1(b)\Omega \in \cal{K} \ominus \Cbb\Omega$. Hence $\E(b)\Omega \ov{\eqref{eq:expectation-projection}}{=} UU^*b\Omega = \varphi_1(b)\Omega$, so $\E(b) = \varphi_1(b)1$ by separation. In particular $\cal{B} \cap \cal{N} = \Cbb 1$.
\end{proof}

We now deduce the presence of $\OH$ in the predual of $\cal{P}_1$. Recall that the predual $\cal{M}_*$ of a von Neumann algebra $\cal{M}$ carries the operator space structure induced by $\cal{M}^*$: the norm of $[\theta_{kl}] \in \M_s(\cal{M}_*)$ is the completely bounded norm of $\cal{M} \to \M_s$, $z \mapsto [\theta_{kl}(z)]$ \cite{ER}. If $\Psi \co \cal{N} \to \cal{M}$ is a normal unital completely positive map, then $\norm{\Psi}_\cb = \norm{\Psi(1)} = 1$, so that $\theta \mapsto \theta \circ \Psi$ is a complete contraction $\cal{M}_* \to \cal{N}_*$, at every matrix level, by composition of completely bounded maps. The operator Hilbert space $\OH$ with its canonical basis $(e_j)_{j \geq 1}$ is defined in \cite{Pis}.

\begin{cor}
\label{cor:oh-P1}
For $j \geq 1$ put $g_j(u) \ov{\mathrm{def}}{=} \sqrt{\tfrac{3}{2}}\one_{(-\infty,0)}(u)\e^{\frac{u}{4}}\delta_j \in \L^2(\R,E_\infty)$, let $c_* > 0$ be the constant of \cite[Theorem~5.2]{ArhA}, and let $U$ be the isometry of Theorem \ref{thm:embed}. The normal functionals on $\cal{P}_1$ defined by
\begin{equation}
\label{eq:oh-P1}
f_j(a) \ov{\mathrm{def}}{=} \frac{2}{c_*}\big(\la a\Omega,Ug_j\ra+\la aUg_j,\Omega\ra\big) ,\quad a \in \cal{P}_1 ,
\end{equation}
satisfy, for all $s,d \geq 1$ and $x_1,\ldots,x_d \in \M_s$,
\[
\bigg\|\sum_{j=1}^{d}x_j \ot f_j\bigg\|_{\M_s((\cal{P}_1)_*)} = \bigg\|\sum_{j=1}^{d}x_j \ot \ovl{x_j}\bigg\|^{\frac{1}{2}} .
\]
Hence $e_j \mapsto f_j$ extends to a linear complete isometry from $\OH$ into the predual $(\cal{P}_1)_*$.
\end{cor}

\begin{proof}
By \cite[Theorem~5.2]{ArhA}, applied with infinite multiplicity, the map $e_j \mapsto \tfrac{2}{c_*}\rho_j$, where $\rho_j(x) \ov{\mathrm{def}}{=} \la x\Omega,g_j\ra+\la xg_j,\Omega\ra$ for $x \in \cal{P}_\infty$, extends to a linear complete isometry from $\OH$ into $(\cal{P}_\infty)_*$; by the formula for the matrix norms of $\OH$ \cite[Theorem 1.1(iii) p.~12]{Pis}, this means that $\|\sum_jx_j \ot \tfrac{2}{c_*}\rho_j\|_{\M_s((\cal{P}_\infty)_*)} = \|\sum_jx_j \ot \ovl{x_j}\|^{\frac{1}{2}}$ for all $s$ and all finite families $(x_j)$. Let $F \co \cal{P}_1 \to \cal{P}_\infty$, $F(a) \ov{\mathrm{def}}{=} U^*aU = \pi^{-1}(\E(a))$. It is normal, unital and completely positive, and $F \circ \pi = \Id_{\cal{P}_\infty}$ since $U^*\pi(x)U = x$. For $a \in \cal{P}_1$, using $U\Omega = \Omega$,
\[
\rho_j(F(a)) = \la U^*aU\Omega,g_j\ra+\la U^*aUg_j,\Omega\ra = \la a\Omega,Ug_j\ra+\la aUg_j,\Omega\ra ,
\]
so that $f_j = \tfrac{2}{c_*}\rho_j \circ F$. For any matrix $\theta \in \M_s((\cal{P}_\infty)_*)$, the matrix $\theta \circ F \in \M_s((\cal{P}_1)_*)$ satisfies
\[
\norm{\theta}_{\M_s((\cal{P}_\infty)_*)} = \norm{\theta \circ F \circ \pi}_{\M_s((\cal{P}_\infty)_*)} \leq \norm{\theta \circ F}_{\M_s((\cal{P}_1)_*)} \leq \norm{\theta}_{\M_s((\cal{P}_\infty)_*)} ,
\]
because $F$ and $\pi$ are normal unital completely positive. Applying this to $\theta = \sum_jx_j \ot \tfrac{2}{c_*}\rho_j$ gives the displayed equality, and the last assertion follows since the span of the $e_j$ is dense in $\OH$ and the norms coincide at every matrix level.
\end{proof}

\begin{remark}
\normalfont
\label{rem:degree}
The vectors $Ug_j$ of \eqref{eq:oh-P1} can be described explicitly. We have $g_j = S_1(h\delta_j)$ with $h(s) \ov{\mathrm{def}}{=} \sqrt{\tfrac{3}{2}}\e^{-\frac{3s}{4}}$ for $s > 0$ and $h(s) = 0$ otherwise. Indeed, for $u < 0$ we have $\e^{-u/2}\ovl{h(-u)} = \sqrt{\frac{3}{2}}\e^{u/4}$, while this function vanishes for $u \geq 0$. Moreover $\int_0^\infty\e^s|h(s)|^2\d s = 3 = \norm{g_j}^2$. If $h_n \in C_c^\infty((0,\infty))$ converge to $h$ in $\L^2((0,\infty),\e^s\d s)$, then $S_1(h_n\delta_j) \to g_j$ in $H_\infty$, and \eqref{eq:RR} gives $Ug_j = \cal{T}(g_j)\Omega = \lim_nR_j(h_n)\Omega$. By \eqref{eq:LR-def} each $R_j(h_n)\Omega$ is the function $-u \mapsto \e^{\frac{u}{2}}b_j(h_n,u)^*\Omega$ on $(-\infty,-6)$, that is a band word followed by one letter below $-6$. By \eqref{eq:tomita-vector} and \eqref{eq:filtered-vacuum}, $b_j(h_n,u)^*\Omega = J_B\e^{\frac{D_B}{2}}h_n(u+D_B)v_j\Omega$ belongs to $\cal{K}_{[8,\infty)}$, because $v_j\Omega \in \cal{K}_{(-\infty,-8]}$ and $J_BE(I)J_B = E(-I)$. A band tensor of length $n$ has modular spectrum in $[-6n,6n]$, so this band word has no component of length $0$ or $1$. Consequently $Ug_j$ lies in the closed span of the tensors of length at least three. In particular the vectors $Ug_j$ have no component in the vacuum and one-particle spaces, in contrast with the one-particle vectors $g_j$ defining the functionals $\rho_j$ on $\cal{P}_\infty$.
\end{remark}


\subsection{Two control cases}
\label{subsec:controls}

The first proposition shows that the presence of $\OH$ in the predual does not distinguish two free Araki--Woods factors which are known to be non-isomorphic. The second one shows that a simpler construction of a state-preserving copy of $(\cal{P}_\infty,\varphi_\infty)$ inside $(\cal{P}_1,\varphi_1)$, by conjugating band algebras with Haar unitaries, admits no normal conditional expectation, in contrast with Theorem \ref{thm:embed}.

\begin{prop}
\label{prop:atom}
Let $\lambda_0$ be a finite symmetric Borel measure on $\R$ equivalent to the Lebesgue measure, let $\delta_0$ be the Dirac measure at $0$, and for $m \in \{1,2\}$ let $(\cal{A}_m,\phi_m) \ov{\mathrm{def}}{=} (\Gamma(\lambda_0+\delta_0,m)'',\varphi_{\lambda_0+\delta_0,m})$, the multiplicity function being the constant $m$. There is an expected pointed embedding of $(\cal{P}_\infty,\varphi_\infty)$ into $(\cal{A}_m,\phi_m)$. Consequently the predual of $\cal{A}_m$ contains $\OH$ completely isometrically. The factors $\cal{A}_1$ and $\cal{A}_2$ are not isomorphic \cite[Theorem 1(a) p.~2]{Shl03}, \cite[Corollary D p.~3]{HSV}.
\end{prop}

\begin{proof}
\emph{Step 1: decomposition.} Put $\mu \ov{\mathrm{def}}{=} \lambda_0+\delta_0$, so that $\lambda_0(\{0\}) = 0$. For $1 \leq k \leq m$, the space $\L^2(\R,\mu)$ of the $k$th sheet is the orthogonal sum of $\L^2(\R \setminus \{0\},\mu)$ and $\L^2(\{0\},\mu) \cong \Cbb$, both invariant under $j$ and under multiplication operators. Thus the sheet datum of $(\cal{A}_m,\phi_m)$ coincides with the one having the $2m$ sheets $\R \setminus \{0\}$ (continuous sheets) and $\{0\}$ (atomic sheets), each $m$ times. By Lemma \ref{lem:sheet-free}, the subalgebra $\cal{P}$ generated by the fields of the first continuous sheet and the subalgebra $\cal{Q}$ generated by the fields of the first atomic sheet are free with respect to $\phi_m$. On the continuous sheet the restriction of $\mu$ is exactly that of $\lambda_0$, so we may first replace $\mu$ there by $\lambda_0$ without changing any of the operators. We then have $\lambda_0 \ll \lambda$ with strictly positive density almost everywhere. By Lemma \ref{lem:sheet-free} and Lemma \ref{lem:density-change}, $(\cal{P},\phi_m|_{\cal{P}})$ is pointed isomorphic to the free Araki--Woods pair of the Lebesgue sheet datum with one sheet $\R$, that is to $(\cal{P}_1,\varphi_1)$. Moreover $\cal{P}$ is globally invariant under $\sigma^{\phi_m}$, since $\sigma_t^{\phi_m}(W(f)) = W(\e^{\i tL}f)$ by Lemma \ref{lem:sheet-model} and $\e^{\i tL}$ preserves the first continuous sheet.

\emph{Step 2: a Haar unitary in the centralizer.} Let $e$ be the indicator function of $\{0\}$ on the first atomic sheet. Then $\norm{e}^2 = \mu(\{0\}) = 1$, $(S_1e)(0) = \e^{0}\ovl{e(0)} = 1$, so that $e \in K$, and $\e^{\i tL}e = e$ for every $t$. Hence $s \ov{\mathrm{def}}{=} W(e) \in \cal{Q}$ satisfies $\sigma_t^{\phi_m}(s) = W(\e^{\i tL}e) = s$, and the von Neumann algebra $W^*(s)$ generated by $s$ is contained in the centralizer of $\phi_m$. By Lemma \ref{lem:semicircle}, the unitary $w \ov{\mathrm{def}}{=} \exp(2\pi\i\Phi(s)) \in W^*(s)$ satisfies $\phi_m(w^k) = 0$ for $k \neq 0$. By \cite[2.21(2) p.~27]{Str}, every element $v$ of the centralizer satisfies $\phi_m(vy) = \phi_m(yv)$ for $y \in \cal{A}_m$; in particular $\phi_m(w^kyw^{-k}) = \phi_m(yw^{-k}w^k) = \phi_m(y)$ for $k \in \Z$.

\emph{Step 3: free conjugates.} For $k \geq 1$ put $\cal{P}_{(k)} \ov{\mathrm{def}}{=} w^k\cal{P}w^{-k}$. By Step 2, $\Ad(w^k) \co (\cal{P},\phi_m|_{\cal{P}}) \to (\cal{P}_{(k)},\phi_m|_{\cal{P}_{(k)}})$ is a pointed isomorphism. We claim that the algebras $\cal{P}_{(k)}$, $k \geq 1$, are free with respect to $\phi_m$. Let $n \geq 1$, let $k_1,\ldots,k_n \geq 1$ with $k_l \neq k_{l+1}$ for $1 \leq l < n$, and let $y_l \in \cal{P}_{(k_l)}$ be centered. Then $y_l = w^{k_l}a_lw^{-k_l}$ with $a_l \in \cal{P}$ and $\phi_m(a_l) = \phi_m(y_l) = 0$, and
\[
y_1 \cdots y_n = w^{k_1}a_1\Big(\prod_{l=2}^{n} w^{k_l-k_{l-1}}a_l\Big)w^{-k_n} .
\]
The product is taken in increasing order and equals $1$ when $n = 1$. The exponents $k_1$, $k_{l+1}-k_l$ and $-k_n$ are nonzero, so the powers of $w$ appearing here are centered elements of $W^*(s) \subset \cal{Q}$. The right-hand side is therefore an alternating product of centered elements of the free algebras $\cal{Q}$ and $\cal{P}$, and $\phi_m(y_1 \cdots y_n) = 0$.

\emph{Step 4: the embedding and the expectation.} Let $\cal{N}$ be the von Neumann algebra generated by the $\cal{P}_{(k)}$, $k \geq 1$. By the third and fourth parts of Lemma \ref{lem:free-product} and Steps 1 and 3,
\[
(\cal{N},\phi_m|_{\cal{N}}) \simeq \ast_{k \geq 1}(\cal{P}_{(k)},\phi_m|_{\cal{P}_{(k)}}) \simeq \ast_{k \geq 1}(\cal{P}_1,\varphi_1) \simeq (\cal{P}_\infty,\varphi_\infty) ,
\]
the last isomorphism being Lemma \ref{lem:sheet-free} applied to the Lebesgue sheet datum of $\cal{P}_\infty$, whose sheets are countably many copies of $\R$, partitioned into singletons. Since $\sigma_t^{\phi_m}(w^kaw^{-k}) = w^k\sigma_t^{\phi_m}(a)w^{-k}$ and $\cal{P}$ is invariant, each $\cal{P}_{(k)}$, hence $\cal{N}$, is globally invariant under $\sigma^{\phi_m}$. Lemma \ref{lem:expectation} gives a normal conditional expectation $\E \co \cal{A}_m \to \cal{N}$ with $\phi_m \circ \E = \phi_m$, which is completely positive. Thus the isomorphism $\Theta \co \cal{P}_\infty \to \cal{N}$ is an expected pointed embedding into $(\cal{A}_m,\phi_m)$.

\emph{Step 5: $\OH$.} Put $F \ov{\mathrm{def}}{=} \Theta^{-1} \circ \E$, a normal unital completely positive map $\cal{A}_m \to \cal{P}_\infty$ with $F \circ \Theta = \Id$. As in the proof of Corollary \ref{cor:oh-P1}, $\theta \mapsto \theta \circ F$ is a complete isometry from $(\cal{P}_\infty)_*$ into $(\cal{A}_m)_*$, and composing it with the complete isometry $\OH \to (\cal{P}_\infty)_*$ of \cite[Theorem~5.2]{ArhA} gives the second assertion. The last assertion is quoted from the cited references; the measure class of $\lambda_0+\delta_0$ is that of $\lambda+\delta_0$, and for fixed multiplicity the algebra depends only on the measure class by Lemma \ref{lem:density-change}.
\end{proof}

A more general statement, for every representation which is the direct sum of the translations of multiplicity one and of a representation with a nonzero fixed vector, is \cite[Proposition~5.16]{ArhA}. In the proof above, the construction of the embedding in Steps 1--4 uses the sheet model, the results of Section \ref{sec:prelim} and \cite[2.21(2) p.~27]{Str}; Step 5 uses \cite[Theorem~5.2]{ArhA}, and the non-isomorphism of $\cal{A}_1$ and $\cal{A}_2$ is quoted from \cite{Shl03,HSV}.

\begin{remark}
\normalfont
\label{rem:atom}
According to \cite[Corollary C p.~3]{HSV}, the factor $\cal{A}_1$ has all its centralizers amenable while $\cal{A}_2$ does not, which is the argument given for \cite[Corollary D]{HSV}. Proposition \ref{prop:atom} shows that the presence of a completely isometric copy of $\OH$, or of $\OH_2$, in the predual does not separate these two factors. The centralizer of the free quasi-free state of $\cal{A}_1$ contains the diffuse algebra $W^*(s)$, whereas the vacuum state of $\cal{P}_1$ has a trivial centralizer (Lemma \ref{lem:lebesgue-sheets}); thus $(\cal{A}_1,\phi_1)$ and $(\cal{P}_1,\varphi_1)$ are not pointed isomorphic, as already observed in \cite[slide 13/17]{Vae16}. Whether $\cal{A}_1$ and $\cal{P}_1$ are isomorphic as von Neumann algebras is not decided here; this question appears in \cite[slide 13/17]{Vae16}.
\end{remark}

\begin{prop}
\label{prop:naive}
Let $\cal{B} \subset \cal{P}_1$ be the band algebra of Subsection \ref{subsec:bands}, and let $\cal{A} \subset \cal{P}_1$ be the von Neumann algebra generated by the fields $W(f)$, $f \in K_{(\R)} \cap \L^2(A_0)$. Choose real unit vectors $h_{\cal{B}} \in K_{(\R)} \cap \L^2(B_0)$ and $h_{\cal{A}} \in K_{(\R)} \cap \L^2(A_0)$ and let $u \in \cal{B}$ and $v \in \cal{A}$ be the unitaries associated with $W(h_{\cal{B}})$ and $W(h_{\cal{A}})$ by Lemma \ref{lem:semicircle}. Let $\cal{N}_0$ be the von Neumann algebra generated by the subalgebras
\[
\cal{A}_{(k)} \ov{\mathrm{def}}{=} u^k\cal{A}u^{-k} \quad\text{and}\quad \cal{B}_{(k)} \ov{\mathrm{def}}{=} v^k\cal{B}v^{-k} ,\qquad k \geq 1 .
\]
Then $(\cal{N}_0,\varphi_1|_{\cal{N}_0}) \simeq (\cal{P}_\infty,\varphi_\infty)$, but there is no normal conditional expectation from $\cal{P}_1$ onto $\cal{N}_0$. In particular, there is no faithful normal state $\psi$ on $\cal{P}_1$ such that $\cal{N}_0$ is globally invariant under $\sigma^\psi$.
\end{prop}

For instance one may take $h_{\cal{B}}$ proportional to $\one_{[1,2]}+S_1\one_{[1,2]}$ and $h_{\cal{A}}$ proportional to $\one_{[7,8]}+S_1\one_{[7,8]}$, which are fixed by $S_1$ by the first part of Lemma \ref{lem:sheet-model}.

\begin{proof}
Write $\varphi \ov{\mathrm{def}}{=} \varphi_1$. By Lemma \ref{lem:sheet-free} applied to the two sheets $B_0$ and $A_0$, the algebras $\cal{A}$ and $\cal{B}$ are free, generate $\cal{P}_1$, and are free Araki--Woods algebras of Lebesgue sheet data with a non-null sheet; by Lemma \ref{lem:lebesgue-sheets} they are factors of type $\mathrm{III}$, so they have no minimal projection. By Lemma \ref{lem:semicircle}, $\varphi(u^k) = \varphi(v^k) = 0$ for $k \neq 0$.

\emph{Step 1: the conjugations preserve the state.} For $a \in \cal{A}$ and $k \geq 1$, the element $u^ka^\circ u^{-k}$ is an alternating product of the centered elements $u^k \in \cal{B}$, $a^\circ \in \cal{A}$ and $u^{-k} \in \cal{B}$, so that $\varphi(u^kau^{-k}) = \varphi(a)$. Thus $\Ad(u^k)$ is a pointed isomorphism from $(\cal{A},\varphi|_{\cal{A}})$ onto $(\cal{A}_{(k)},\varphi|_{\cal{A}_{(k)}})$, and similarly $\Ad(v^k)$ from $(\cal{B},\varphi|_{\cal{B}})$ onto $(\cal{B}_{(k)},\varphi|_{\cal{B}_{(k)}})$.

\emph{Step 2: freeness.} Consider a product $y_1 \cdots y_n$ of centered elements taken from members of the family $\{\cal{A}_{(k)},\cal{B}_{(k)} : k \geq 1\}$, with consecutive factors in different members. Each factor is either $u^kau^{-k}$ with $a \in \cal{A}$ centered, or $v^kbv^{-k}$ with $b \in \cal{B}$ centered (Step 1). Expand the product as a word in the letters $u^{\pm k} \in \cal{B}$, $a \in \cal{A}$, $v^{\pm k} \in \cal{A}$, $b \in \cal{B}$. Two consecutive factors $u^kau^{-k}$ and $u^{k'}a'u^{-k'}$ produce the letter $u^{k'-k}$ with $k' \neq k$, and two consecutive factors $v^kbv^{-k}$ and $v^{k'}b'v^{-k'}$ produce $v^{k'-k}$ with $k' \neq k$. At a change of type no merging occurs, and the junction is $u^{-k}v^{k'}$ or $v^{-k}u^{k'}$, with letters in $\cal{B}$ and $\cal{A}$ respectively, or in $\cal{A}$ and $\cal{B}$. Inspecting the four cases, the resulting word alternates between $\cal{A}$ and $\cal{B}$, and all its letters are centered, the powers of $u$ and $v$ having nonzero exponents. Hence $\varphi(y_1 \cdots y_n) = 0$, and the family is free.

\emph{Step 3: the isomorphism type.} By Lemma \ref{lem:free-product} and Step 1, $(\cal{N}_0,\varphi|_{\cal{N}_0})$ is pointed isomorphic to the free product over $k \geq 1$ of the pairs $(\cal{A}_{(k)}) \ast (\cal{B}_{(k)}) \simeq (\cal{A},\varphi|_{\cal{A}}) \ast (\cal{B},\varphi|_{\cal{B}}) \simeq (\cal{P}_1,\varphi_1)$, hence to $\ast_{k \geq 1}(\cal{P}_1,\varphi_1) \simeq (\cal{P}_\infty,\varphi_\infty)$ as in the proof of Proposition \ref{prop:atom}.

\emph{Step 4: uniqueness of the expectation onto $\cal{A}$.} The algebra $\cal{A}$ is globally invariant under $\sigma^\varphi$, so Lemma \ref{lem:expectation} gives a normal conditional expectation $\E_{\cal{A}} \co \cal{P}_1 \to \cal{A}$ with $\varphi \circ \E_{\cal{A}} = \varphi$. We show that every normal conditional expectation $F \co \cal{P}_1 \to \cal{A}$ equals $\E_{\cal{A}}$. Let $x = x_1 \cdots x_d$ be an alternating product of centered elements of $\cal{A}$ and $\cal{B}$ with $x_1,x_d \in \cal{B}$, and put $a \ov{\mathrm{def}}{=} F(x) \in \cal{A}$. By Zorn's lemma there is a maximal abelian von Neumann subalgebra $\cal{C}_0$ of $\cal{A}$ containing $aa^*$. It has no minimal projection: if $p$ were one, then for $y \in p\cal{A}p$ and $c \in \cal{C}_0$, writing $cp = \gamma_cp$ with $\gamma_c \in \Cbb$, we would have $cy = \gamma_cy = yc$, so $y \in \cal{C}_0' \cap \cal{A} = \cal{C}_0$ and $y \in \cal{C}_0p = \Cbb p$; then $p$ would be a minimal projection of $\cal{A}$. Since $\cal{C}_0$ has separable predual, it is $*$-isomorphic to $\L^\infty([0,1])$ \cite[Theorem III.1.22]{Tak1}; let $w_n \in \cal{C}_0$ correspond to the function $t \mapsto \e^{2\pi\i nt}$. The isomorphism is normal and every normal functional on $\L^\infty([0,1])$ is given by an integrable function, so the Riemann--Lebesgue lemma shows that $\omega(w_n) \to 0$ for every normal functional $\omega$ on $\cal{P}_1$. We claim that $w_nxa^*w_n^* \to 0$ $\sigma$-weakly. As the sequence is bounded and $\Omega$ is cyclic for $\cal{P}_1'$, it suffices to show that $w_nxa^*w_n^*\Omega \to 0$ weakly. Indeed, writing $z_n = w_nxa^*w_n^*$, we have $\la z_nb'\Omega,\eta\ra = \la z_n\Omega,(b')^*\eta\ra$ for $b' \in \cal{P}_1'$ and every $\eta$. Density and boundedness then give weak operator convergence to zero, which implies $\sigma$-weak convergence on this bounded set. Put $c_n \ov{\mathrm{def}}{=} a^*w_n^* \in \cal{A}$, so that $c_n\Omega = \varphi(c_n)\Omega+c_n^\circ\Omega$ with $|\varphi(c_n)| \leq \norm{a}$ and $\norm{c_n^\circ\Omega} \leq 2\norm{a}$. In the free product Hilbert space of $\cal{B}$ and $\cal{A}$, the first part of Lemma \ref{lem:free-product} gives $xc_n^\circ\Omega = x_1\Omega \ot \cdots \ot x_d\Omega \ot c_n^\circ\Omega$, and \eqref{eq:left-action} applied to words beginning with a letter of $\cal{B}$ gives
\[
w_nxa^*w_n^*\Omega = \varphi(c_n)\big(\varphi(w_n)x\Omega+w_n^\circ\Omega \ot x\Omega\big)+\varphi(w_n)xc_n^\circ\Omega+w_n^\circ\Omega \ot x\Omega \ot c_n^\circ\Omega .
\]
After expanding the parentheses, the first and third terms tend to zero in norm since $\varphi(w_n) \to 0$. The vectors $w_n^\circ\Omega = w_n\Omega-\varphi(w_n)\Omega$ tend weakly to zero, because $\la w_n\Omega,\zeta\ra \to 0$ for every $\zeta$. Testing against simple tensors, which are total, and using the uniform bounds, the second and fourth terms tend weakly to zero. For example, against a simple tensor $\alpha \ot \beta \ot \gamma$ with the matching blocks of lengths $1,d,1$, the coefficient of the fourth term is $\la w_n^\circ\Omega,\alpha\ra\la x\Omega,\beta\ra\la c_n^\circ\Omega,\gamma\ra$. The first factor tends to zero and the last stays bounded, even though it also depends on $n$. This proves the claim. Since $F$ is normal and $\cal{A}$-bimodular, and $w_n$ commutes with $aa^*$,
\[
aa^* = w_naa^*w_n^* = w_nF(x)a^*w_n^* = F(w_nxa^*w_n^*) \to 0
\]
$\sigma$-weakly, so that $a = 0$. The same argument applies to $\E_{\cal{A}}$. Every element of the unital $*$-algebra generated by $\cal{A}$ and $\cal{B}$ is a linear combination of elements of $\cal{A}$ and of products $a'xa''$ with $a',a'' \in \cal{A}$ and $x$ as above, on which $F$ and $\E_{\cal{A}}$ both vanish by the module property. Hence $F$ and $\E_{\cal{A}}$ coincide on a $\sigma$-weakly dense subalgebra, and $F = \E_{\cal{A}}$ by normality. Consequently, for every $k \geq 1$, the only normal conditional expectation of $\cal{P}_1$ onto $\cal{A}_{(k)}$ is $\Ad(u^k) \circ \E_{\cal{A}} \circ \Ad(u^{-k})$, since conjugating such an expectation by $\Ad(u^{-k})$ gives a normal conditional expectation onto $\cal{A}$.

\emph{Step 5: no expectation onto $\cal{N}_0$.} Suppose that $F \co \cal{P}_1 \to \cal{N}_0$ is a normal conditional expectation. For $k \geq 1$, the fifth part of Lemma \ref{lem:free-product} writes $(\cal{N}_0,\varphi|_{\cal{N}_0})$ as the free product of $\cal{A}_{(k)}$ and of the von Neumann algebra generated by the other members of the family, so that Remark \ref{rem:free-modular} gives a normal conditional expectation $\E_k \co \cal{N}_0 \to \cal{A}_{(k)}$ with $\varphi \circ \E_k = \varphi$ on $\cal{N}_0$. The composition $\E_k \circ F$ is a normal conditional expectation of $\cal{P}_1$ onto $\cal{A}_{(k)}$, hence equals $\Ad(u^k) \circ \E_{\cal{A}} \circ \Ad(u^{-k})$ by Step 4. For $y \in \cal{P}_1$, Step 1 and $\varphi \circ \E_{\cal{A}} = \varphi$ give
\[
\varphi(F(y)) = \varphi(\E_k(F(y))) = \varphi\big(u^k\E_{\cal{A}}(u^{-k}yu^k)u^{-k}\big) = \varphi(u^{-k}yu^k) .
\]
Comparing $k = 1$ and $k = 2$ gives $\varphi(u^{-1}yu) = \varphi(u^{-2}yu^2)$ for every $y \in \cal{P}_1$, and replacing $y$ by $uzu^{-1}$ gives $\varphi(z) = \varphi(u^{-1}zu)$ for every $z$. With $z = uy$ this reads $\varphi(uy) = \varphi(yu)$ for every $y \in \cal{P}_1$, so that $u$ belongs to the centralizer of $\varphi$ by \cite[2.21(2) p.~27]{Str}. By Lemma \ref{lem:lebesgue-sheets} this centralizer is $\Cbb 1$, so that $u = \varphi(u)1 = 0$, which contradicts the unitarity of $u$. The last assertion follows from Lemma \ref{lem:expectation}.
\end{proof}


\section{Lifting intertwiners over a reserve}
\label{sec:lifting}

This section contains the mechanism shared by the isomorphism theorem for constant multiplicities (Theorem \ref{thm:iso}) and by the classification of Section \ref{sec:ac}. We fix a pair $(\cal{B},\psi)$, called the \emph{reserve}, and consider its free product with a free Araki--Woods pair. A unitary between the spaces of marked letters tensored with the reserve, intertwining the commutant of the reserve and the total modular groups, is lifted to a pointed isomorphism of the free products fixing the reserve (Lemma \ref{lem:lift}). The lift transforms each marked letter together with the reserve slot that follows it, and each reflected letter together with the slot that precedes it.

\subsection{The slot model}
\label{subsec:slots}

Let $(\cal{B},\psi)$ be a pair, $\cal{K} \ov{\mathrm{def}}{=} \L^2(\cal{B},\psi)$ with vacuum $\Omega_B$, $\cal{K}^\circ \ov{\mathrm{def}}{=} \cal{K} \ominus \Cbb\Omega_B$, and let $D \ov{\mathrm{def}}{=} D_\psi$, $J \ov{\mathrm{def}}{=} J_\psi$ and $S_B \ov{\mathrm{def}}{=} S_\psi = J\e^{\frac{D}{2}}$. An \emph{oriented sheet family} is a family $A = (A_j)_{j \in I}$ of Borel subsets of $\R$, indexed by a finite or countable set $I$, such that $A_j \cap (-A_j)$ is a null set for every $j$. Removing $A_j \cap (-A_j)$ from each $A_j$ changes none of the Hilbert spaces, and we do so throughout. The resulting family is a marking of the Lebesgue sheet datum $\Sigma_A \ov{\mathrm{def}}{=} (A_j \cup (-A_j))_{j \in I}$, and we use the notation \eqref{eq:marked-space}: $H_{A,+} \ov{\mathrm{def}}{=} H_A = \bigoplus_j\L^2(A_j)$ and $H_{A,-} \ov{\mathrm{def}}{=} jH_A = \bigoplus_j\L^2(-A_j)$. The word \emph{oriented} carries no sign condition. We put
\begin{equation}
\label{eq:MA}
(\cal{G}_A,\omega_A) \ov{\mathrm{def}}{=} (\Gamma_{\Sigma_A},\varphi_{\Sigma_A}) ,\qquad
(\cal{M}_A,\Phi_A) \ov{\mathrm{def}}{=} (\cal{B},\psi) \ast (\cal{G}_A,\omega_A) .
\end{equation}
All integrations on a family of sheets are on their disjoint union with the sum of the Lebesgue measures. Thus a point of the $j$th sheet is a pair $(j,s)$ even when we suppress $j$ in the notation. We identify $H_A \ot \cal{K}$ with $\bigoplus_j\L^2(A_j;\cal{K})$, and similarly $\cal{K} \ot H_{A,-}$ with $\bigoplus_j\L^2(-A_j;\cal{K})$, a simple tensor $g \ot \zeta$ or $\zeta \ot g$ being the function $s \mapsto g(s)\zeta$. On $H_A \ot \cal{K}$ we consider the unitary group $\e^{\i tL} \ot \e^{\i tD}$, whose selfadjoint generator we denote by $\Lambda_A$, and the representation $b' \mapsto 1 \ot b'$ of the commutant $\cal{B}'$.

For $n \geq 0$ and a sign string $\epsi = (\epsi_1,\ldots,\epsi_n) \in \{+,-\}^n$ put
\begin{equation}
\label{eq:slots}
\cal{S}_A(\epsi) \ov{\mathrm{def}}{=} \cal{K} \ot H_{A,\epsi_1} \ot \cal{K} \ot H_{A,\epsi_2} \ot \cdots \ot H_{A,\epsi_n} \ot \cal{K} ,\qquad
\cal{S}_A \ov{\mathrm{def}}{=} \bigoplus_{n \geq 0}\bigoplus_{\epsi \in \{+,-\}^n}\cal{S}_A(\epsi) .
\end{equation}
The $n+1$ copies of $\cal{K}$ in $\cal{S}_A(\epsi)$ are called the slots $0,1,\ldots,n$, and the factors $H_{A,\epsi_k}$ the letters $1,\ldots,n$; letter $k$ lies between the slots $k-1$ and $k$. For $n = 0$, $\cal{S}_A(\emptyset) = \cal{K}$. A vector of the form $\zeta_0 \ot \tau$ with $\zeta_0$ in slot $0$ and $\tau$ in the remaining factors will be written in this way.

\begin{lemma}
\label{lem:slots}
There is a unitary $\Xi_A$ from $\cal{S}_A$ onto the free product Hilbert space of $(\cal{K},\Omega_B)$ and $(\F(H_{\Sigma_A}),\Omega)$, mapping $\Omega_B \in \cal{S}_A(\emptyset)$ to the vacuum, such that, after conjugation by $\Xi_A$:
\begin{enumerate}
\item every $b \in \cal{B}$ acts on $\cal{S}_A$ as $b$ on slot $0$;
\item for $f \in H_{\Sigma_A} = H_{A,+} \oplus H_{A,-}$, the creation operator $\ell(f)$ acts by
\begin{equation}
\label{eq:slot-creation}
\tilde{\ell}(f)(\zeta_0 \ot \tau) \ov{\mathrm{def}}{=} \Omega_B \ot f \ot \zeta_0 \ot \tau ,
\end{equation}
where for $f \in H_{A,\pm}$ the new letter has sign $\pm$, and the general case follows by linearity; consequently $\tilde{\ell}(f)^*$ vanishes on $\cal{S}_A(\emptyset)$ and $\tilde{\ell}(f)^*(\zeta_0 \ot g \ot \zeta_1 \ot \tau) = \la\zeta_0,\Omega_B\ra\la g,f\ra \zeta_1 \ot \tau$;
\item the field $W(f)$, $f \in \dom S_1$, acts as $\tilde{W}(f) \ov{\mathrm{def}}{=} \tilde{\ell}(f)+\tilde{\ell}(S_1f)^*$, and $\cal{M}_A$ acts as the von Neumann algebra generated by $\cal{B}$ acting on slot $0$ and by the operators $\tilde{W}(f)$, $\tilde{W}(f)^*$, $f \in H_{A,+} \cap \dom S_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each slot decomposes as $\cal{K} = \Cbb\Omega_B \oplus \cal{K}^\circ$; a slot vector equal to $\Omega_B$ is called empty. Accordingly, $\cal{S}_A(\epsi)$ is the orthogonal sum of $2^{n+1}$ subspaces indexed by the set $Z \subset \{0,\ldots,n\}$ of nonempty slots. On the summand indexed by $(n,\epsi,Z)$, delete the empty slots and group each maximal run of consecutive letters between two nonempty slots (or before the first, or after the last, nonempty slot) into one tensor of $\F(H_{\Sigma_A}) \ominus \Cbb\Omega = \bigoplus_{r \geq 1}H_{\Sigma_A}^{\ot r}$, with $H_{\Sigma_A}^{\ot r} = \bigoplus_{\epsi' \in \{+,-\}^r}H_{A,\epsi'_1} \ot \cdots \ot H_{A,\epsi'_r}$. The nonempty slots give letters of $\cal{K}^\circ$, and two of them are never adjacent after the grouping, since they are separated by at least one letter. We obtain a word of the free product Hilbert space \eqref{eq:free-product-space} of $(\cal{K},\Omega_B)$ and $(\F(H_{\Sigma_A}),\Omega)$, and the map is unitary from each summand onto the corresponding summand of the word space, being a regrouping of tensor factors. Conversely, a word of the free product, together with the sign string of each of its Fock blocks, determines $n$, $\epsi$ and $Z$ uniquely: insert empty slots between adjacent letters of a Fock block and at the missing ends. Hence the regroupings define a unitary $\Xi_A$, which maps the empty-slot vector $\Omega_B$ of $\cal{S}_A(\emptyset)$ to the vacuum.

1. Let $b \in \cal{B}$ act by the left action \eqref{eq:left-action} of the reserve. On a word beginning with a reserve letter $\zeta_0 \in \cal{K}^\circ$, it replaces $\zeta_0$ by $\la b\zeta_0,\Omega_B\ra\Omega_B+(b\zeta_0)^\circ = b\zeta_0$, the first term giving the word with this letter deleted, that is with an empty slot $0$. On a word beginning with a Fock block, or on the vacuum, slot $0$ is empty and $b$ produces $\psi(b)\Omega_B+(b\Omega_B)^\circ = b\Omega_B$ in slot $0$. In both cases $b$ acts as $b$ on slot $0$.

2. As in the proof of Lemma \ref{lem:sheet-free}, the left action of $\ell(f)$ prepends $f$ to the first Fock block when the word begins with a Fock block, and otherwise creates the new Fock block $f$ in front of the word. In the slot picture this is \eqref{eq:slot-creation} in both cases: when slot $0$ is empty, the new letter is followed by the empty slot $1$ and then by the old first letter; when slot $0$ contains $\zeta_0 \in \cal{K}^\circ$, the new letter is followed by $\zeta_0$ in slot $1$. By linearity in $\zeta_0$, \eqref{eq:slot-creation} holds for every $\zeta_0 \in \cal{K}$. The formula for the adjoint follows by taking inner products with vectors $\Omega_B \ot f' \ot \eta$, and the range of $\tilde{\ell}(f)$ is orthogonal to $\cal{S}_A(\emptyset)$.

3. The first assertion follows from the second, and the second from the first part, from the definition of the reduced free product and from the description of the generators of $\cal{G}_A$ given in Subsection \ref{subsec:lebesgue-sheets}. For example, on the one-particle space the two summands of $f = f_+ + f_-$ obtained by cutting along the marking both belong to $\dom S_1$ when $f$ does. Thus $W(f) = W(f_+) + W(S_1f_-)^*$ and $S_1 f_- \in H_{A,+} \cap \dom S_1$.
\end{proof}

From now on we identify the free product Hilbert space with $\cal{S}_A$ by means of $\Xi_A$. If the reserve is itself the free Araki--Woods pair of a Lebesgue sheet datum $\Sigma_B$, then Lemma \ref{lem:sheet-free} identifies $(\cal{M}_A,\Phi_A)$ with the free Araki--Woods pair of the concatenated sheet datum $\Sigma_B \sqcup \Sigma_A$, the sheets keeping their labels even when their sets overlap.

\subsection{The lifting lemma}
\label{subsec:lift}

\begin{lemma}
\label{lem:lift}
Let $(\cal{B},\psi)$ be a pair and let $A$ and $F$ be oriented sheet families. Let $V \co H_A \ot \cal{K} \to H_F \ot \cal{K}$ be a unitary such that
\begin{equation}
\label{eq:lift-hyp}
V(1 \ot b') = (1 \ot b')V \quad (b' \in \cal{B}') ,\qquad
V\e^{\i t\Lambda_A} = \e^{\i t\Lambda_F}V \quad (t \in \R) .
\end{equation}
There is a unitary $\cal{U} \co \cal{S}_A \to \cal{S}_F$ which maps $\cal{S}_A(\epsi)$ onto $\cal{S}_F(\epsi)$ for every sign string $\epsi$, is the identity on $\cal{S}_A(\emptyset) = \cal{K} = \cal{S}_F(\emptyset)$, commutes with the action of $\cal{B}$ on slot $0$, and satisfies $\cal{U}\cal{M}_A\cal{U}^* = \cal{M}_F$. Consequently $\Ad \cal{U}$ is a pointed isomorphism from $(\cal{M}_A,\Phi_A)$ onto $(\cal{M}_F,\Phi_F)$ which restricts to the identity on the canonical copies of $\cal{B}$.
\end{lemma}

The lemma requires neither factoriality of the reserve nor any mass condition in addition to the existence of the stated unitary between the two spaces of oriented sheets tensored with $\cal{K}$. The existence of $V$ is studied in Theorem \ref{thm:criterion} below.

\begin{proof}
\emph{Step 1: the two local operations.} Let $(e_\alpha)$ and $(e'_\beta)$ be orthonormal bases of $H_A$ and $H_F$. For each pair $(\alpha,\beta)$ let $v_{\beta\alpha} \in \B(\cal{K})$ be the operator with $\la v_{\beta\alpha}\zeta,\zeta'\ra = \la V(e_\alpha \ot \zeta),e'_\beta \ot \zeta'\ra$, so that $V(e_\alpha \ot \zeta) = \sum_\beta e'_\beta \ot v_{\beta\alpha}\zeta$. By the first relation of \eqref{eq:lift-hyp}, $v_{\beta\alpha}b' = b'v_{\beta\alpha}$ for $b' \in \cal{B}'$, so that $v_{\beta\alpha} \in \cal{B}'' = \cal{B}$. Define the antiunitary
\[
\cal{R}_A \co H_A \ot \cal{K} \to \cal{K} \ot H_{A,-} ,\qquad \cal{R}_A(g \ot \zeta) \ov{\mathrm{def}}{=} J\zeta \ot jg ,
\]
extended by antilinearity; it is well defined since $(g,\zeta) \mapsto J\zeta \ot jg$ is biadditive and satisfies $J\zeta \ot j(cg) = J(c\zeta) \ot jg$ for $c \in \Cbb$, and it is antiunitary since $\la J\zeta \ot jg,J\zeta' \ot jg'\ra = \ovl{\la g \ot \zeta,g' \ot \zeta'\ra}$ and $j$ maps $H_A$ onto $H_{A,-}$. In the function picture, $(\cal{R}_Ah)(-s) = J(h(s))$. Define $\cal{R}_F$ in the same way and the linear unitary
\begin{equation}
\label{eq:V-minus}
V_- \ov{\mathrm{def}}{=} \cal{R}_FV\cal{R}_A^{-1} \co \cal{K} \ot H_{A,-} \to \cal{K} \ot H_{F,-} .
\end{equation}
Since $\cal{R}_A^{-1}(\zeta \ot je_\alpha) = e_\alpha \ot J\zeta$, we get $V_-(\zeta \ot je_\alpha) = \sum_\beta Jv_{\beta\alpha}J\zeta \ot je'_\beta$; the matrix entries of $V_-$ in the bases $(je_\alpha)$, $(je'_\beta)$ are the operators $Jv_{\beta\alpha}J \in J\cal{B}J = \cal{B}'$.

\emph{Step 2: commutation on a shared slot.} Consider the two unitaries $V \ot 1$ and $1 \ot V_-$ on the threefold tensor products $H_{\pm} \ot \cal{K} \ot H_{\pm}$, namely the compositions
\[
(V \ot 1_{H_{F,-}})(1_{H_{A,+}} \ot V_-) \quad\text{and}\quad (1_{H_{F,+}} \ot V_-)(V \ot 1_{H_{A,-}})
\]
from $H_{A,+} \ot \cal{K} \ot H_{A,-}$ to $H_{F,+} \ot \cal{K} \ot H_{F,-}$. We claim that they are equal. For basis vectors, the operator $\zeta \mapsto (e'^*_\beta \ot 1 \ot (je'_\delta)^*)(\cdots)(e_\alpha \ot \zeta \ot je_\gamma)$ on $\cal{K}$ equals $v_{\beta\alpha}Jv_{\delta\gamma}J$ for the first composition and $Jv_{\delta\gamma}Jv_{\beta\alpha}$ for the second, since each letter is transformed only once, so that no summation over an intermediate letter occurs. Indeed, the projection onto the output vector $je'_\delta$ selects the coefficient $Jv_{\delta\gamma}J$ even when $V_-$ is applied first, and the projection onto $e'_\beta$ selects $v_{\beta\alpha}$ even when $V$ is applied first. Taking either of these coefficients leaves the other letter untouched. These operators coincide because $v_{\beta\alpha} \in \cal{B}$ and $Jv_{\delta\gamma}J \in \cal{B}'$. Two bounded operators with the same matrix coefficients between the total families $(e_\alpha \ot \zeta \ot je_\gamma)$ and $(e'_\beta \ot \zeta' \ot je'_\delta)$ are equal, which proves the claim.

\emph{Step 3: the lift.} Fix $\epsi \in \{+,-\}^n$. For $1 \leq k \leq n$, the local operation $O_k$ is the application of $V$ to letter $k$ and slot $k$ if $\epsi_k = +$, and of $V_-$ to slot $k-1$ and letter $k$ if $\epsi_k = -$, the other factors being unchanged; it maps a space in which some letters are already in $H_{F,\pm}$ to the space in which letter $k$ is also. Two operations $O_k$ and $O_{k'}$, $k < k'$, act on disjoint sets of factors, and then commute, unless $k' = k+1$, $\epsi_k = +$ and $\epsi_{k+1} = -$, in which case they share slot $k$ and commute by Step 2. Hence the composition of $O_1,\ldots,O_n$ does not depend on the order of application: any two of the operations commute, and any two orders of application differ by a sequence of transpositions of two operations applied consecutively. We let $\cal{U}_\epsi \co \cal{S}_A(\epsi) \to \cal{S}_F(\epsi)$ be this composition, a unitary, and $\cal{U} \ov{\mathrm{def}}{=} \bigoplus_\epsi\cal{U}_\epsi$, with $\cal{U}_\emptyset = \Id_{\cal{K}}$. Slot $0$ is touched only by $O_1$ when $\epsi_1 = -$, and then through $V_-$, whose matrix entries lie in $\cal{B}'$; hence $\cal{U}$ commutes with $b \in \cal{B}$ acting on slot $0$.

\emph{Step 4: transport of the two creations.} Let $f \in H_A \cap \dom S_1$, so that $S_1f = j\e^{\frac{L}{2}}f \in H_{A,-}$. Define the column $T_f \co \cal{K} \to H_F \ot \cal{K}$ by $T_f\zeta \ov{\mathrm{def}}{=} V(f \ot \zeta)$; it satisfies $\norm{T_f\zeta} = \norm{f}\norm{\zeta}$. For $\zeta_0 \ot \tau \in \cal{S}_A(\epsi)$, the vector $\tilde{\ell}(f)(\zeta_0 \ot \tau) = \Omega_B \ot f \ot \zeta_0 \ot \tau$ lies in $\cal{S}_A((+,\epsi))$, in which the old letter $k$ has become letter $k+1$ with the same neighbouring slots. By order independence we may first apply the operations of the old letters, which act exactly as $\cal{U}_\epsi$ on $\zeta_0 \ot \tau$, and then the operation of the new letter, which applies $V$ to the new letter and to slot $1$. Therefore
\begin{equation}
\label{eq:transport-C}
\cal{U}\tilde{\ell}(f) = C_f\cal{U} ,\qquad C_f(\eta_0 \ot \tau') \ov{\mathrm{def}}{=} \Omega_B \ot T_f\eta_0 \ot \tau' ,
\end{equation}
where $T_f\eta_0 \in H_{F,+} \ot \cal{K}$ occupies letter $1$ and slot $1$. Similarly $\tilde{\ell}(S_1f)(\zeta_0 \ot \tau) = \Omega_B \ot S_1f \ot \zeta_0 \ot \tau \in \cal{S}_A((-,\epsi))$; the operation of the new reflected letter uses only slot $0$ and the new letter, while the old operations act as $\cal{U}_\epsi$ on $\zeta_0 \ot \tau$. Hence
\begin{equation}
\label{eq:transport-P}
\cal{U}\tilde{\ell}(S_1f) = P_{\cal{G}} \cal{U} ,\qquad P_{\cal{G}}(\eta) \ov{\mathrm{def}}{=} \cal{G} \ot \eta ,\qquad \cal{G} \ov{\mathrm{def}}{=} V_-(\Omega_B \ot S_1f) .
\end{equation}
Since $\cal{R}_A(\e^{\frac{L}{2}}f \ot \Omega_B) = J\Omega_B \ot j\e^{\frac{L}{2}}f = \Omega_B \ot S_1f$, we have $\cal{G} = \cal{R}_F(h)$ with $h \ov{\mathrm{def}}{=} V(\e^{\frac{L}{2}}f \ot \Omega_B)$, that is
\begin{equation}
\label{eq:G-def}
\cal{G}(-u) = G(u) \ov{\mathrm{def}}{=} J(h(u)) ,\qquad \norm{G}_{\L^2} = \norm{h} = \norm{\e^{\frac{L}{2}}f} .
\end{equation}
Consequently $\cal{U}\tilde{W}(f)\cal{U}^* = C_f+P_{\cal{G}}^*$. The operator $P_{\cal{G}}$ maps each summand $\cal{S}_F(\epsi')$ into $\cal{S}_F((-,\epsi'))$ and multiplies norms by $\norm{\cal{G}}$, so that $\norm{P_{\cal{G}}} = \norm{\cal{G}}$, and more generally $\norm{P_{\cal{G}}-P_{\cal{G}'}} = \norm{\cal{G}-\cal{G}'}$.

We now relate $G$ to the column $T_f$. By the functional calculus of the strongly commuting operators $L \ot 1$ and $1 \ot D$, every bounded Borel function $\phi(\Lambda_F)$ acts on $\bigoplus_k\L^2(F_k;\cal{K})$ fibrewise by $(\phi(\Lambda_F)h)(u) = \phi(u+D)h(u)$: this holds for $\phi(r) = \e^{\i tr}$ by definition of $\Lambda_F$, hence for Schwartz functions $\phi$ by the Fourier inversion formula, and then for bounded Borel functions by bounded pointwise limits and the monotone class theorem. Indeed, the class for which the formula holds is a vector space containing the constants and the algebra of Schwartz functions, which separates points and generates the Borel sets. For uniformly bounded pointwise convergent sequences the spectral theorem gives strong convergence both on the full space and in each fibre. In the latter case the integrable majorant for the squared norm of the difference applied to $h(u)$ is $4M^2\norm{h(u)}^2$, where $M$ bounds the functions. The domain assertion below uses monotone convergence of the integrals of the squared norms of the truncated vectors, first for the spectral measure in each fibre and then over the sheets. For a positive Borel function $\phi$, applying this to the truncations $\min(\phi,N)$, $N \to \infty$, shows that $h$ belongs to the domain of $\phi(\Lambda_F)$ if and only if $h(u) \in \dom\phi(u+D)$ for almost every $u$ and $\int\norm{\phi(u+D)h(u)}^2\d u < \infty$, and then $(\phi(\Lambda_F)h)(u) = \phi(u+D)h(u)$. The same holds for $\Lambda_A$. Since $D\Omega_B = 0$, the vector $f \ot \Omega_B$ belongs to the domain of $\e^{\frac{\Lambda_A}{2}}$ and $\e^{\frac{\Lambda_A}{2}}(f \ot \Omega_B) = \e^{\frac{L}{2}}f \ot \Omega_B$. By the second relation of \eqref{eq:lift-hyp}, $V$ intertwines the spectral measures of $\Lambda_A$ and $\Lambda_F$, hence the operators $\e^{\frac{\Lambda_A}{2}}$ and $\e^{\frac{\Lambda_F}{2}}$ together with their domains. Thus $H_0 \ov{\mathrm{def}}{=} T_f\Omega_B = V(f \ot \Omega_B)$ belongs to the domain of $\e^{\frac{\Lambda_F}{2}}$ and $\e^{\frac{\Lambda_F}{2}}H_0 = h$. In the fibres: for almost every $u$, $H_0(u) \in \dom\e^{\frac{D}{2}}$ and $\e^{\frac{u}{2}}\e^{\frac{D}{2}}H_0(u) = h(u)$, so that
\begin{equation}
\label{eq:graph-relation}
S_BH_0(u) = J\e^{\frac{D}{2}}H_0(u) = \e^{-\frac{u}{2}}G(u) \qquad \text{for almost every } u .
\end{equation}

\emph{Step 5: membership by measurable averaging.} Enumerate the index set of $F$ as a subset of $\{1,2,\ldots\}$. For $n \geq 1$, the cells of level $n$ are the sets $I = F_k \cap [\tfrac{l}{n},\tfrac{l+1}{n})$ of positive measure, where $k \leq n$ and $l$ is an integer with $-n^2 \leq l < n^2$; they are finitely many, pairwise disjoint in the labelled union, and each is contained in a bounded interval of length $\tfrac{1}{n}$. For a cell $I \subset F_k$ we denote by $\one_I \in H_F$ its indicator function on the $k$th sheet, which belongs to $\dom S_1$, and by $(T_f\zeta)(v)$ the value at $v \in I$ of the $k$th component of $T_f\zeta$. Define $b_I \in \B(\cal{K})$ by the Bochner integral
\[
b_I\zeta \ov{\mathrm{def}}{=} \frac{1}{\lambda(I)}\int_I(T_f\zeta)(v)\d v .
\]
By the Cauchy--Schwarz inequality $\norm{b_I\zeta} \leq \lambda(I)^{-\frac{1}{2}}\norm{f}\norm{\zeta}$. For $b' \in \cal{B}'$, the first relation of \eqref{eq:lift-hyp} gives $(T_fb'\zeta)(v) = b'(T_f\zeta)(v)$, almost everywhere for each fixed $b'$ and $\zeta$. Integrating gives $b_Ib' = b'b_I$ and $b_I \in \cal{B}$. Therefore
\[
X_n \ov{\mathrm{def}}{=} \sum_IW(\one_I)b_I \in \cal{M}_F ,
\]
the sum running over the cells of level $n$. Let $E_n$ be the orthogonal projection of $H_F \ot \cal{K}$ onto the functions which are constant on each cell of level $n$ and vanish outside these cells, given by $(E_nk)(v) = \lambda(I)^{-1}\int_Ik$ for $v \in I$. The projections need not increase. We claim that $E_n \to 1$ strongly. Since $\norm{E_n} \leq 1$, it suffices to check this on the total set of functions $v \mapsto \phi(v)\zeta$ on a single sheet $F_k$, with $\phi$ continuous with compact support in $[-R,R]$ and $\zeta \in \cal{K}$. For $n \geq \max(k,R+1)$, the cells of level $n$ in $F_k$ cover $F_k \cap [-R,R]$ up to a null set, and on each cell $|\lambda(I)^{-1}\int_I\phi-\phi(v)| \leq \omega_\phi(\tfrac{1}{n})$, where $\omega_\phi$ is the modulus of continuity of $\phi$; hence $\norm{(E_n-1)\phi\zeta} \leq (2R+2)^{\frac{1}{2}}\omega_\phi(\tfrac{1}{n})\norm{\zeta} \to 0$. The same holds for the analogous projections on $\cal{K} \ot H_{F,-}$, defined with the reflected cells $-I$, which we also denote by $E_n$.

By Lemma \ref{lem:slots}, $X_n = \sum_I\tilde{\ell}(\one_I)b_I+\big(\sum_Ib_I^*\tilde{\ell}(S_1\one_I)\big)^*$, with $b_I$ acting on slot $0$. For the first sum, $\sum_I\tilde{\ell}(\one_I)b_I(\eta_0 \ot \tau) = \Omega_B \ot \sum_I\one_I \ot b_I\eta_0 \ot \tau = \Omega_B \ot E_nT_f\eta_0 \ot \tau$. Comparing with \eqref{eq:transport-C}, the difference with $C_f$ is $\Omega_B \ot ((E_n-1)T_f \ot 1)$ on each summand; it tends to zero strongly, since $(E_n-1)T_f \to 0$ strongly, the operators are bounded by $2\norm{f}$ and the summands are mapped to orthogonal summands. For the second sum, $b_I^*\tilde{\ell}(S_1\one_I)\eta = b_I^*\Omega_B \ot S_1\one_I \ot \eta$, so that $\sum_Ib_I^*\tilde{\ell}(S_1\one_I) = P_{\cal{G}_n}$ with $\cal{G}_n \ov{\mathrm{def}}{=} \sum_Ib_I^*\Omega_B \ot S_1\one_I$. We compute $b_I^*\Omega_B$. The graph $\{(\xi,S_B\xi) : \xi \in \dom S_B\}$ is a closed real subspace of $\cal{K} \oplus \cal{K}$. By \eqref{eq:graph-relation}, the function $v \mapsto (H_0(v),\e^{-\frac{v}{2}}G(v))$ takes its values in this graph for almost every $v \in I$, and it is Bochner integrable on $I$ since $I$ is bounded and $H_0$ and $G$ are square integrable. Its average over $I$, which has a real weight, therefore lies in the graph. Indeed the orthogonal projection in the underlying real Hilbert space onto this graph commutes with the Bochner integral, as follows by approximation by simple functions. The multiplier $\e^{-\frac{v}{2}}$ in \eqref{eq:graph-relation} is real, so moving it through $J$ introduces no change. Since $b_I\Omega_B = \lambda(I)^{-1}\int_IH_0(v)\d v$ and $b_I^*\Omega_B = S_Bb_I\Omega_B$, we get
\begin{equation}
\label{eq:average-adjoint}
b_I^*\Omega_B = \frac{1}{\lambda(I)}\int_I\e^{-\frac{v}{2}}G(v)\d v .
\end{equation}
Since $(S_1\one_I)(-u) = \e^{\frac{u}{2}}\one_I(u)$, we have
\[
\cal{G}_n(-u) = G_n(u) \ov{\mathrm{def}}{=} \frac{1}{\lambda(I)}\int_I\e^{\frac{u-v}{2}}G(v)\d v \quad (u \in I).
\]
The vector $\cal{G}_n$ vanishes outside the reflected cells. For $u,v$ in the same cell, $|\e^{\frac{u-v}{2}}-1| \leq \e^{\frac{1}{2n}}-1$, so the Cauchy--Schwarz inequality on each cell gives
\begin{align*}
\norm{\cal{G}_n-E_n\cal{G}}^2
&= \sum_I\int_I\Big\|\frac{1}{\lambda(I)}\int_I(\e^{\frac{u-v}{2}}-1)G(v)\d v\Big\|^2\d u \\
&\leq (\e^{\frac{1}{2n}}-1)^2\sum_I\int_I\frac{1}{\lambda(I)}\left(\int_I\norm{G(v)}^2\d v\right)\d u \\
&\leq (\e^{\frac{1}{2n}}-1)^2\sum_I\int_I\norm{G(v)}^2\d v \leq (\e^{\frac{1}{2n}}-1)^2\norm{G}^2 .
\end{align*}
Together with $E_n\cal{G} \to \cal{G}$, this gives $\cal{G}_n \to \cal{G}$, hence $P_{\cal{G}_n} \to P_{\cal{G}}$ and $P_{\cal{G}_n}^* \to P_{\cal{G}}^*$ in norm. We conclude that $X_n \to C_f+P_{\cal{G}}^* = \cal{U}\tilde{W}(f)\cal{U}^*$ strongly, so that $\cal{U}\tilde{W}(f)\cal{U}^* \in \cal{M}_F$, and also $\cal{U}\tilde{W}(f)^*\cal{U}^* \in \cal{M}_F$. Here we used closure of the von Neumann algebra under adjoints after obtaining the strong limit. The creation terms only had to converge strongly. Since $\cal{U}$ commutes with $\cal{B}$ on slot $0$, the third part of Lemma \ref{lem:slots} gives $\cal{U}\cal{M}_A\cal{U}^* \subset \cal{M}_F$.

\emph{Step 6: surjectivity.} The unitary $V^* \co H_F \ot \cal{K} \to H_A \ot \cal{K}$ satisfies \eqref{eq:lift-hyp} with the roles of $A$ and $F$ exchanged, and its reflected operation is $\cal{R}_AV^*\cal{R}_F^{-1} = (\cal{R}_FV\cal{R}_A^{-1})^{-1} = V_-^*$. For every $\epsi$, the inverse of $\cal{U}_\epsi$ is the composition of the inverses of the local operations, which are the local operations built from $V^*$ and $V_-^*$; by order independence for $V^*$, this is the lift of $V^*$ on $\cal{S}_F(\epsi)$. Hence the lift of $V^*$ is $\cal{U}^*$, and Step 5 applied to $V^*$ gives $\cal{U}^*\cal{M}_F\cal{U} \subset \cal{M}_A$. Thus $\cal{U}\cal{M}_A\cal{U}^* = \cal{M}_F$. The map $\Ad \cal{U}$ is a normal unital $*$-isomorphism, and its implementing unitary $\cal{U}$ fixes the vacuum $\Omega_B$, hence $\Phi_F \circ \Ad \cal{U} = \Phi_A$, and it restricts to the identity on $\cal{B}$.
\end{proof}

\begin{remark}
\normalfont
\label{rem:lift-structure}
The lift preserves the number and the order of marked and reflected letters, relative to the chosen markings, but not the length of words in the Fock space of the free Araki--Woods algebra: a letter is transformed together with a reserve vector, and when the reserve is itself a free Araki--Woods algebra, this reserve vector may contain several letters. In particular, the isomorphisms produced below do not map the first chaos onto the first chaos in general. By Lemma \ref{lem:gns-intertwine}, they nevertheless intertwine the modular groups and the modular conjugations.
\end{remark}


\subsection{Constant multiplicities}
\label{subsec:iso}

We now combine the isometries of Lemma \ref{lem:isometries} with Lemma \ref{lem:lift}. In this subsection the reserve is the band model: $(\cal{B},\psi)$ is the free Araki--Woods pair of the Lebesgue sheet datum with the single sheet $B_0 = [-6,6]$, acting on $\cal{K} = \F(\L^2(B_0))$ with $D = D_B$, and $v_j \in \cal{B}$, $j \geq 1$, are the isometries of Lemma \ref{lem:isometries}. For $f,g \in C_c^\infty((0,\infty))$ and $u \in \R$ we use the operators $b_j(f,u) \ov{\mathrm{def}}{=} v_j[f(u+\cdot)] \in \cal{B}$ of Definition \ref{def:filter}, which are given on $\cal{K}$ by \eqref{eq:filtered-isometry}, depend continuously on $u$ in norm, and satisfy \eqref{eq:filtered-vacuum}, \eqref{eq:filter-vanishes} and \eqref{eq:filter-covariance}. The first computation in the proof of Lemma \ref{lem:creation} only uses \eqref{eq:isometries} and the Plancherel theorem; it holds verbatim for vectors $\zeta,\zeta' \in \cal{K}$ and gives
\begin{equation}
\label{eq:plancherel-band}
\int_6^\infty\la b_j(g,u)\zeta,b_i(f,u)\zeta'\ra\d u = \delta_{ij}\la g,f\ra\la\zeta,\zeta'\ra ,\qquad \zeta,\zeta' \in \cal{K} .
\end{equation}

\begin{thm}
\label{thm:iso}
For every $m \in \{1,2,\ldots\} \cup \{\infty\}$, the pairs $(\cal{P}_m,\varphi_m)$ and $(\cal{P}_\infty,\varphi_\infty)$ are pointed isomorphic.
\end{thm}

\begin{proof}
\emph{Step 1: two free product decompositions.} Let $\Sigma^\infty$ be the Lebesgue sheet datum with the sheet $B_0$, labelled $0$, and the sheets $\R$, labelled $j \geq 1$. For the enumeration here and below, shift the labels by one so that they start at $1$, then restore the displayed labels. Every point of $\R$ belongs to infinitely many sheets, so Lemma \ref{lem:enumeration} gives $(\Gamma_{\Sigma^\infty},\varphi_{\Sigma^\infty}) \simeq (\cal{P}_\infty,\varphi_\infty)$. Mark the sheets $\R$ by the oriented sheet family $A \ov{\mathrm{def}}{=} ((0,\infty))_{j \geq 1}$, so that $H_A = \L^2((0,\infty),E_\infty)$ with the basis $(\delta_j)$ of $E_\infty$. By Lemma \ref{lem:sheet-free} applied to the partition of the labels into $\{0\}$ and $\{1,2,\ldots\}$, we have $(\Gamma_{\Sigma^\infty},\varphi_{\Sigma^\infty}) \simeq (\cal{B},\psi) \ast (\cal{G}_A,\omega_A) = (\cal{M}_A,\Phi_A)$ in the notation \eqref{eq:MA}.

Let $\Sigma^m$ be the Lebesgue sheet datum with the sheet $B_0$, labelled $0$, the sheet $A_0 = \R \setminus B_0$, labelled $1$, and, if $m \geq 2$, the sheets $\R$ labelled $j$ with $2 \leq j \leq m$. Every point of $\R$ belongs to exactly $m$ sheets, so Lemma \ref{lem:enumeration} gives $(\Gamma_{\Sigma^m},\varphi_{\Sigma^m}) \simeq (\cal{P}_m,\varphi_m)$. Mark the sheets with labels $j \geq 1$ by the oriented sheet family $F$ with $F_1 \ov{\mathrm{def}}{=} (6,\infty)$ and $F_j \ov{\mathrm{def}}{=} (0,\infty)$ for $2 \leq j \leq m$, so that $H_F = \L^2((6,\infty)) \oplus \bigoplus_{2 \leq j \leq m}\L^2((0,\infty))$. As before, $(\Gamma_{\Sigma^m},\varphi_{\Sigma^m}) \simeq (\cal{M}_F,\Phi_F)$. By Lemma \ref{lem:lift}, it suffices to construct a unitary $V \co H_A \ot \cal{K} \to H_F \ot \cal{K}$ satisfying \eqref{eq:lift-hyp}.

\emph{Step 2: two intertwining isometries.} Put $\cal{K}_1 \ov{\mathrm{def}}{=} H_A \ot \cal{K}$ and $\cal{K}_2 \ov{\mathrm{def}}{=} H_F \ot \cal{K}$. We say that a bounded operator between these spaces intertwines if it intertwines the representations $b' \mapsto 1 \ot b'$ of $\cal{B}'$ and the unitary groups $\e^{\i t\Lambda_A}$, $\e^{\i t\Lambda_F}$. On the algebraic span of the vectors $f\delta_j \ot \zeta$, $f \in C_c^\infty((0,\infty))$, $j \geq 1$, $\zeta \in \cal{K}$, which is dense in $\cal{K}_1$, define $i_0(f\delta_j \ot \zeta) \in \cal{K}_2$ as the function $u \mapsto b_j(f,u)\zeta$ on the sheet $F_1 = (6,\infty)$, and zero on the other sheets of $F$. By \eqref{eq:plancherel-band}, $\la i_0(g\delta_j \ot \zeta),i_0(f\delta_i \ot \zeta')\ra = \delta_{ij}\la g,f\ra\la\zeta,\zeta'\ra = \la g\delta_j \ot \zeta,f\delta_i \ot \zeta'\ra$, so that $i_0$ is well defined and extends to an isometry $i_0 \co \cal{K}_1 \to \cal{K}_2$. It intertwines: for $b' \in \cal{B}'$ we have $b_j(f,u)b'\zeta = b'b_j(f,u)\zeta$, and for $t \in \R$,
\begin{align*}
i_0(\e^{\i t\Lambda_A}(f\delta_j \ot \zeta))(u)
&= b_j(\e^{\i t\cdot}f,u)\e^{\i tD}\zeta
\ov{\eqref{eq:filter-covariance}}{=} \e^{\i tu}\sigma_t^\psi(b_j(f,u))\e^{\i tD}\zeta \\
&= \e^{\i tu}\e^{\i tD}b_j(f,u)\zeta = (\e^{\i t\Lambda_F}i_0(f\delta_j \ot \zeta))(u) .
\end{align*}
Next, let $r_0 \co H_F \to H_A$ be the isometry which maps $\L^2((6,\infty))$ into the first coordinate $\L^2((0,\infty))\delta_1$ by extension by zero, and the sheet labelled $j \geq 2$ onto $\L^2((0,\infty))\delta_j$. It commutes with the multiplication by the variable, so that $r \ov{\mathrm{def}}{=} r_0 \ot 1 \co \cal{K}_2 \to \cal{K}_1$ is an intertwining isometry. Since the intertwined operators are unitary groups and a representation of a selfadjoint set, the adjoints $i_0^*$ and $r^*$ also intertwine; for instance, if $U_tr = rU'_t$ for all $t$, then $r^*U_t = (U_{-t}r)^* = (rU'_{-t})^* = U'_tr^*$.

\emph{Step 3: a wandering subspace.} Put $Y \ov{\mathrm{def}}{=} ri_0$, an intertwining isometry of $\cal{K}_1$, and $\cal{W}_0 \ov{\mathrm{def}}{=} \cal{K}_1 \ominus r\cal{K}_2$. Since $rr^*$ commutes with the intertwined operators, $\cal{W}_0$ reduces them. For $0 \leq n < n'$ we have $Y^{n'}\cal{W}_0 = Y^n(ri_0Y^{n'-n-1}\cal{W}_0) \subset Y^n(r\cal{K}_2)$, which is orthogonal to $Y^n\cal{W}_0$ because $Y^n$ is isometric. Hence the subspaces $Y^n\cal{W}_0$, $n \geq 0$, are pairwise orthogonal, and
\[
\cal{Z} \ov{\mathrm{def}}{=} \bigoplus_{n \geq 0}Y^n\cal{W}_0
\]
is a closed subspace which reduces the intertwined operators, since the projection onto $Y^n\cal{W}_0$ is $Y^n(1-rr^*)(Y^*)^n$ and each factor commutes with them. It satisfies $\cal{Z} = \cal{W}_0 \oplus Y\cal{Z}$. Since $i_0$ is isometric, $i_0\cal{Z}$ is closed and $r\cal{K}_2 = ri_0\cal{Z} \oplus r(\cal{K}_2 \ominus i_0\cal{Z}) = Y\cal{Z} \oplus r(\cal{K}_2 \ominus i_0\cal{Z})$. Therefore
\[
\cal{K}_1 = \cal{W}_0 \oplus Y\cal{Z} \oplus r(\cal{K}_2 \ominus i_0\cal{Z}) = \cal{Z} \oplus r(\cal{K}_2 \ominus i_0\cal{Z}) ,
\]
that is $\cal{K}_1 \ominus \cal{Z} = r(\cal{K}_2 \ominus i_0\cal{Z})$.

\emph{Step 4: the unitary.} Define $V \co \cal{K}_1 \to \cal{K}_2$ by $V \ov{\mathrm{def}}{=} i_0$ on $\cal{Z}$ and $V \ov{\mathrm{def}}{=} r^*$ on $\cal{K}_1 \ominus \cal{Z}$. The first map is isometric from $\cal{Z}$ onto $i_0\cal{Z}$, and the second one is isometric from $r(\cal{K}_2 \ominus i_0\cal{Z})$ onto $\cal{K}_2 \ominus i_0\cal{Z}$, since $r^*r = 1$. Hence $V$ is unitary. It intertwines, because $i_0$ and $r^*$ intertwine and $\cal{Z}$ and its orthogonal complement reduce the intertwined operators. Thus $V$ satisfies \eqref{eq:lift-hyp}, and Lemma \ref{lem:lift} gives a pointed isomorphism $(\cal{M}_A,\Phi_A) \simeq (\cal{M}_F,\Phi_F)$. With Step 1, $(\cal{P}_\infty,\varphi_\infty) \simeq (\cal{P}_m,\varphi_m)$.
\end{proof}

\begin{cor}
\label{cor:constant}
Let $\mu$ be a nonzero finite symmetric Borel measure on $\R$ equivalent to the Lebesgue measure and let $m \in \{1,2,\ldots\} \cup \{\infty\}$. Then $(\Gamma(\mu,m)'',\varphi_{\mu,m}) \simeq (\cal{P}_\infty,\varphi_\infty)$, and the predual of $\Gamma(\mu,m)''$ contains $\OH$ completely isometrically.
\end{cor}

\begin{proof}
The first assertion follows from \eqref{eq:ac-to-lebesgue} and Theorem \ref{thm:iso}. If $\Theta \co \Gamma(\mu,m)'' \to \cal{P}_\infty$ is a pointed isomorphism, then $\theta \mapsto \theta \circ \Theta$ is a complete isometry from $(\cal{P}_\infty)_*$ onto $(\Gamma(\mu,m)'')_*$, since $\Theta$ and $\Theta^{-1}$ are normal unital $*$-homomorphisms, and the second assertion follows from \cite[Theorem~5.2]{ArhA}.
\end{proof}

\begin{remark}
\normalfont
\label{rem:two-constructions}
Theorem \ref{thm:embed} and Theorem \ref{thm:iso} rest on the same isometries $v_j$ and the same filtered operators $b_j(f,u)$, but use them differently. In Theorem \ref{thm:embed} a new letter of multiplicity $j$ is encoded inside $\cal{P}_1$ as a creation of a letter above $6$ followed by the operator $b_j(f,u)$, or as a band word $b_j(f,u)^*\Omega$ followed by a letter below $-6$; the resulting copy of $\cal{P}_\infty$ is the range of an expectation and is a proper subalgebra. In Theorem \ref{thm:iso} the same operators define the isometry $i_0$ between the letter spaces tensored with the band, a unitary is obtained from two isometries going in opposite directions, and it is lifted to an isomorphism by Lemma \ref{lem:lift}. Proposition \ref{prop:naive} shows that a third, more naive, construction of a pointed copy of $\cal{P}_\infty$ in $\cal{P}_1$ does not even admit a normal conditional expectation. For $(\cal{P}_1,\varphi_1)$, Corollary \ref{cor:oh-P1} provides explicit normal functionals, given by fixed vectors in $\F(H_1)$, spanning a completely isometric copy of $\OH$; Corollary \ref{cor:constant} gives a copy which depends on the isomorphism of Theorem \ref{thm:iso}. The relation of Theorem \ref{thm:iso} with earlier identifications of the continuous cores is discussed in Remark \ref{rem:priority}.
\end{remark}


\section{The absolutely continuous classification}
\label{sec:ac}

In this section we prove that every free Araki--Woods pair of a nonzero purely absolutely continuous orthogonal representation is pointed isomorphic to $(\cal{P}_\infty,\varphi_\infty)$ (Theorem \ref{thm:classification}). For the comparison of one addition with a fixed model, the proof uses Lemma \ref{lem:lift} twice, over a reserve whose continuous core is a factor. The existence of the required intertwiner is decided by a trace on a concrete model of the core (Theorem \ref{thm:criterion}): for a fixed marking, an intertwiner exists exactly when the masses $\int\e^s\d s$ of the marked sheets agree. A change of marking which does not change the algebra converts a piece of small finite mass into a half-line of infinite mass.

\subsection{The comparison space}
\label{subsec:core}

Let $(\cal{B},\psi)$ be a pair, with $\cal{K}$, $\Omega_B$, $D$ and $J$ as in Subsection \ref{subsec:slots}. On $\cal{H} \ov{\mathrm{def}}{=} \L^2(\R,\d y;\cal{K}) = \L^2(\R) \ot \cal{K}$ let $Y$ be the multiplication by the variable $y$, let $x \in \B(\cal{K})$ act by $1 \ot x$, which we still denote by $x$, and let $Q$ be the selfadjoint generator of the unitary group $\e^{\i tY} \ot \e^{\i tD}$. Put
\begin{equation}
\label{eq:core-def}
\lambda_t \ov{\mathrm{def}}{=} \e^{\i tQ} = \e^{\i tY} \ot \e^{\i tD} ,\qquad \cal{C} \ov{\mathrm{def}}{=} (\cal{B} \cup \{\lambda_t : t \in \R\})'' .
\end{equation}
Since $\e^{\i tY}$ commutes with $1 \ot b$, we have the covariance relation
\begin{equation}
\label{eq:core-covariance}
\lambda_tb\lambda_{-t} = \sigma_t^\psi(b) ,\qquad b \in \cal{B} ,\ t \in \R .
\end{equation}
Consequently the linear span of the operators $b\lambda_t$, $b \in \cal{B}$, $t \in \R$, is a unital $*$-algebra, which is $\sigma$-weakly dense in $\cal{C}$. Every generator of $\cal{C}$ commutes with the multiplication operators by bounded Borel functions of $y$. The cyclic GNS space $\cal{K}$ is separable since $\cal{B}$ has separable predual. Indeed the unit ball of $\cal{B}$ is compact metrizable in the $\sigma$-weak topology, and the linear span of the images of $\Omega_B$ under a countable dense subset of this ball is weakly dense, hence norm dense. By \cite[Theorem IV.7.10 p.~259]{Tak1}, every $X \in \cal{C}$ is decomposable: there is a bounded weakly measurable function $y \mapsto X(y) \in \B(\cal{K})$, unique up to a null set, with $(Xh)(y) = X(y)h(y)$ almost everywhere for $h \in \cal{H}$. We have $b(y) = b$ for $b \in \cal{B}$ and, for every bounded Borel function $g$ on $\R$, $g(Q)(y) = g(y+D)$.

To compute with these operators we fix, by the spectral theorem in multiplication form \cite[Theorem VIII.4 pp.~260--261]{RS80}, a $\sigma$-finite measure space $(Z,\nu)$, a real measurable function $d$ on $Z$ and a unitary identification $\cal{K} = \L^2(Z,\nu)$ under which $D$ is the multiplication by $d$. Then $\cal{H} = \L^2(\R \times Z,\d y \ot \nu)$, the operators $Y$, $1 \ot D$ and $Q$ are the multiplications by $y$, $d(z)$ and $y+d(z)$, and for a bounded Borel function $c$ on $\R^2$ and $\zeta \in \cal{K}$, the function $y \mapsto c(y,D)\zeta$ is the function $(y,z) \mapsto c(y,d(z))\zeta(z)$, whenever it is square integrable. Since $D\Omega_B = 0$, the function $\Omega_B$ vanishes outside $\{d = 0\}$ up to a null set. We call
\begin{equation}
\label{eq:vacuum-functions}
\cal{V} \ov{\mathrm{def}}{=} \L^2(\R) \ot \Omega_B
\end{equation}
the subspace of vacuum-valued functions. On $\cal{V}$ the operator $Q$ acts as $Y$, that is $g(Q)(f \ot \Omega_B) = gf \ot \Omega_B$.

\begin{lemma}
\label{lem:change}
Let $T$ be the operator on $\cal{H}$ defined by $(Th)(y,z) \ov{\mathrm{def}}{=} h(-y-d(z),z)$.
\begin{enumerate}
\item $T$ is a unitary involution, $TYT = -Q$, $TQT = -Y$, $T(1 \ot g(D))T = 1 \ot g(D)$ for bounded Borel functions $g$, and $T(f \ot \Omega_B) = \check{f} \ot \Omega_B$ with $\check{f}(y) \ov{\mathrm{def}}{=} f(-y)$.
\item With $\widehat{h}(t) \ov{\mathrm{def}}{=} (2\pi)^{-\frac{1}{2}}\int_{\R}\e^{-\i ty}h(y)\d y$, extended to $\cal{H}$ by the Plancherel theorem, we have $\widehat{Th}(t) = \e^{\i tD}\widehat{h}(-t)$, and for $b' \in \cal{B}'$ the operator $Tb'T$ is the multiplication of the Fourier transform by $M_{b'}(t) \ov{\mathrm{def}}{=} \e^{\i tD}b'\e^{-\i tD} \in \cal{B}'$.
\item For $b' \in \cal{B}'$ and $s \in \R$, the operators $Tb'T$ and $\e^{\i sY}$ commute with $\cal{C}$.
\item If $X \in \cal{C}$ and $X\cal{V} = \{0\}$, then $X = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. For each $z$, the map $y \mapsto -y-d(z)$ is an involutive bijection of $\R$ preserving the Lebesgue measure, so $T$ is a unitary involution. In particular $Th \in \dom Y$ if and only if $h \in \dom Q$, since, with either side allowed to be infinite,
\[
\int_Z\int_\R |y|^2 |(Th)(y,z)|^2\d y\d\nu(z)
= \int_Z\int_\R |y+d(z)|^2 |h(y,z)|^2\d y\d\nu(z) .
\]
For $h \in \dom Q$, $(TYTh)(y,z) = (-y-d(z))(Th)(-y-d(z),z) = -(y+d(z))h(y,z)$, and the domains correspond under $T$, which gives $TYT = -Q$; the relation $TQT = -Y$ is the same computation read backwards, and $T$ commutes with multiplications by functions of $z$ alone. Finally $(T(f \ot \Omega_B))(y,z) = f(-y-d(z))\Omega_B(z) = f(-y)\Omega_B(z)$ since $\Omega_B(z) = 0$ when $d(z) \neq 0$.

2. For $h$ in the dense subspace of square integrable functions which are integrable in $y$ for almost every $z$, the substitution $y' = -y-d(z)$ gives
\[
\widehat{Th}(t,z) = (2\pi)^{-\frac{1}{2}}\int_{\R}\e^{\i t(y'+d(z))}h(y',z)\d y' = \e^{\i td(z)}\widehat{h}(-t,z) ,
\]
and the formula extends to $\cal{H}$ by continuity. Hence the Fourier transform of $Tb'Th$ is $t \mapsto \e^{\i tD}b'\big(\e^{-\i tD}\widehat{h}(t)\big)$, as claimed. By \cite[Theorem VI.1.19 p.~13]{Tak2}, $M_{b'}(t) \in \cal{B}'$.

3. The operator $\e^{\i sY}$ commutes with $1 \ot b$ and with $\lambda_t$. In the Fourier picture, $b \in \cal{B}$ acts as the constant multiplication by $b$, which commutes with $M_{b'}(t) \in \cal{B}'$, and $\lambda_s$ acts by $(\widehat{\lambda_sh})(t) = \e^{\i sD}\widehat{h}(t-s)$, by the definition of the Fourier transform. Since
\[
\e^{\i sD}M_{b'}(t-s)k(t-s) = \e^{\i sD}\e^{\i(t-s)D}b'\e^{-\i(t-s)D}k(t-s) = M_{b'}(t)\e^{\i sD}k(t-s) ,
\]
the operator $\lambda_s$ commutes with $Tb'T$. Hence $Tb'T$ and $\e^{\i sY}$ commute with the generators of $\cal{C}$, and so with $\cal{C}$.

4. By the first part, $Tb'T(f \ot \Omega_B) = T(\check{f} \ot b'\Omega_B)$. Since $\Omega_B$ is cyclic for $\cal{B}'$ and $T$ is unitary, these vectors span a dense subspace of $\cal{H}$. If $X \in \cal{C}$ vanishes on $\cal{V}$, the third part gives $XTb'T(f \ot \Omega_B) = Tb'TX(f \ot \Omega_B) = 0$, so that $X = 0$.
\end{proof}

For $X \in \cal{C}$ we put
\begin{equation}
\label{eq:kX}
k_X(y) \ov{\mathrm{def}}{=} \la X(y)\Omega_B,\Omega_B\ra ,\quad y \in \R ,
\end{equation}
a bounded measurable function, defined almost everywhere; equivalently, $(1 \ot P_{\Omega_B})X(f \ot \Omega_B) = k_Xf \ot \Omega_B$ for $f \in \L^2(\R)$, where $P_{\Omega_B}$ is the projection onto $\Cbb\Omega_B$. If $X \geq 0$, then $X(y) \geq 0$ and $k_X(y) \geq 0$ for almost every $y$. For bounded Borel functions $g,h$ on $\R$, since $h(y+D)\Omega_B = h(y)\Omega_B$ and $g(y+D)^* = \ovl{g}(y+D)$,
\begin{equation}
\label{eq:bimod}
k_{g(Q)Xh(Q)}(y) = g(y)k_X(y)h(y) ,\qquad k_{g(Q)} = g .
\end{equation}

\begin{prop}
\label{prop:trace}
For $X \in \cal{C}$ with $X \geq 0$ put
\begin{equation}
\label{eq:trace}
\tau(X) \ov{\mathrm{def}}{=} \int_{\R}\e^{-y}k_X(y)\d y \in [0,\infty] .
\end{equation}
\begin{enumerate}
\item $\tau$ is a faithful normal semifinite trace on $\cal{C}$.
\item $\tau(g(Q)) = \int_{\R}\e^{-y}g(y)\d y \in [0,\infty]$ for every bounded Borel function $g \co \R \to [0,\infty)$; in particular
\begin{equation}
\label{eq:mass}
\tau(\one_{-E}(Q)) = \int_E\e^s\d s
\end{equation}
for every Borel set $E \subset \R$.
\item $\cal{C}' = (T\cal{B}'T \cup \{\e^{\i sY} : s \in \R\})''$.
\end{enumerate}
\end{prop}

\begin{proof}
\emph{Step 1: normality and faithfulness.} For $m \in \Z$ put $\xi_{[m]} \ov{\mathrm{def}}{=} \one_{[m,m+1)}\e^{-\frac{y}{2}} \ot \Omega_B \in \cal{V}$. Then $\la X\xi_{[m]},\xi_{[m]}\ra = \int_m^{m+1}\e^{-y}k_X(y)\d y$, so that $\tau = \sum_{m \in \Z}\omega_{\xi_{[m]}}$ is a sum of positive normal functionals, hence a normal weight. More explicitly, on an increasing bounded net of positive operators one may interchange the supremum over the net with the supremum of the sums over finite subsets of $\Z$, using normality of each finite sum. If $\tau(X^*X) = 0$, then $X\xi_{[m]} = 0$ for every $m$, that is $X(y)\Omega_B = 0$ for almost every $y$, so that $X$ vanishes on $\cal{V}$ and $X = 0$ by Lemma \ref{lem:change}.

\emph{Step 2: corners.} For $n \geq 1$ put $I_n \ov{\mathrm{def}}{=} [-n,n]$, $P_n \ov{\mathrm{def}}{=} \one_{I_n}(Q) \in \cal{C}$, $R_n \ov{\mathrm{def}}{=} \one_{I_n}(Y)$ and $\xi_n \ov{\mathrm{def}}{=} \one_{I_n}\e^{-\frac{y}{2}} \ot \Omega_B$. By \eqref{eq:bimod}, for $X \in P_n\cal{C}P_n$ with $X \geq 0$ we have $k_X = \one_{I_n}k_X$, hence $\tau(X) = \la X\xi_n,\xi_n\ra < \infty$. In particular $\tau(P_n) = \int_{I_n}\e^{-y}\d y < \infty$, and $\tau$ restricted to $P_n\cal{C}P_n$ is the vector functional of $\xi_n$. Note that $P_n\xi_n = R_n\xi_n = \xi_n$, since $Q$ acts as $Y$ on $\cal{V}$.

\emph{Step 3: a conjugation.} Let $L_c$ be the unitary $(L_ch)(y,z) \ov{\mathrm{def}}{=} h(y-d(z),z)$, let $\hat{J}$ be the antiunitary $\hat{J}(f \ot \zeta) \ov{\mathrm{def}}{=} \ovl{f} \ot J\zeta$, that is $(\hat{J}h)(y) = J(h(y))$, and put $J_c \ov{\mathrm{def}}{=} \hat{J}L_c$. In the Fourier picture of Lemma \ref{lem:change}, $L_c$ is the multiplication by $\e^{-\i tD}$ and $\hat{J}$ acts by $k \mapsto (t \mapsto Jk(-t))$, so that $\hat{J}L_c\hat{J}$ is the multiplication by $J\e^{-\i(-t)D}J = \e^{\i tD}$, using $JDJ = -D$; thus $\hat{J}L_c\hat{J} = L_c^*$ and $J_c^2 = L_c^*L_c = 1$. Moreover $L_cQL_c^* = Y$, $L_c$ commutes with $1 \ot D$, and $\hat{J}$ commutes with $Y$ and anticommutes with $1 \ot D$, so that, using $J_c = J_c^{-1} = L_c^*\hat{J}$,
\begin{equation}
\label{eq:Jc-Q}
J_cg(Q)J_c = \hat{J}g(Y)\hat{J} = \ovl{g}(Y)
\end{equation}
for every bounded Borel function $g$; in particular $J_cP_nJ_c = R_n$.

We claim that $J_cX\xi_n = X^*\xi_n$ for every $X \in P_n\cal{C}P_n$. First let $X = P_nb\lambda_tP_n$ with $b \in \cal{B}$ and $t \in \R$. Since $\lambda_t\xi_n = (\e^{\i ty}\one_{I_n}\e^{-\frac{y}{2}}) \ot \Omega_B$, we get $(X\xi_n)(y) = c(y,D)b\Omega_B$ with $c(y,r) \ov{\mathrm{def}}{=} \one_{I_n}(y+r)\one_{I_n}(y)\e^{-\frac{y}{2}}\e^{\i ty}$. Hence $(L_cX\xi_n)(y) = c(y-D,D)b\Omega_B$, and for fixed $y$ the function $r \mapsto c(y-r,r)$ is bounded, since it vanishes unless $y-r \in I_n$. Also $b^*\Omega_B \in \dom \e^{\frac{D}{2}}$ since $b^* \in \cal{B}$. For fixed $y$ the factor $\one_{I_n}(y+D)$ restricts the spectral variable of $D$ to $[-n-y,n-y]$, on which both exponential multipliers in the following product are bounded. Using $Jg(D)J = \ovl{g}(-D)$ and $Jb\Omega_B = \e^{\frac{D}{2}}b^*\Omega_B$, which is \eqref{eq:tomita-vector} applied to $b^*$, we obtain
\begin{align*}
(J_cX\xi_n)(y) &= J c(y-D,D)b\Omega_B = \ovl{c}(y+D,-D)\e^{\frac{D}{2}}b^*\Omega_B \\
&= \one_{I_n}(y)\one_{I_n}(y+D)\e^{-\frac{y+D}{2}}\e^{-\i t(y+D)}\e^{\frac{D}{2}}b^*\Omega_B \\
&= \one_{I_n}(y)\one_{I_n}(y+D)\e^{-\frac{y}{2}}\e^{-\i t(y+D)}b^*\Omega_B .
\end{align*}
On the other hand $X^* = P_n\lambda_{-t}b^*P_n$ and $P_n\xi_n = \xi_n$, so that $(X^*\xi_n)(y) = \one_{I_n}(y+D)\e^{-\i t(y+D)}\one_{I_n}(y)\e^{-\frac{y}{2}}b^*\Omega_B$, which is the same vector. Both sides of the claim are antilinear in $X$, so the claim holds on the linear span $P_n\cal{A}P_n$, where $\cal{A}$ is the span of the $b\lambda_t$. Since $\cal{A}$ is $\sigma$-weakly dense in $\cal{C}$ and $X \mapsto P_nXP_n$ is $\sigma$-weakly continuous, $P_n\cal{A}P_n$ is $\sigma$-weakly dense in $P_n\cal{C}P_n$. If $X_\alpha \to X$ $\sigma$-weakly, then $X_\alpha\xi_n \to X\xi_n$ and $X_\alpha^*\xi_n \to X^*\xi_n$ weakly, and $J_cX_\alpha\xi_n \to J_cX\xi_n$ weakly since $J_c$ is antiunitary. This proves the claim.

\emph{Step 4: traciality and semifiniteness.} For $X \in P_n\cal{C}P_n$, Steps 2 and 3 give $\tau(X^*X) = \norm{X\xi_n}^2 = \norm{J_cX\xi_n}^2 = \norm{X^*\xi_n}^2 = \tau(XX^*)$. Now let $X \in \cal{C}$. For $m,n \geq 1$, the operator $P_nXP_m$ belongs to the corner $P_k\cal{C}P_k$ with $k = \max(m,n)$. By \eqref{eq:bimod} and monotone convergence, $\tau(A) = \sup_m\tau(P_mAP_m)$ for $A \in \cal{C}_+$. Moreover $P_mX^*P_nXP_m$ increases to $P_mX^*XP_m$ as $n \to \infty$, so normality gives
\begin{align*}
\tau(X^*X) &= \sup_m\tau(P_mX^*XP_m) = \sup_m\sup_n\tau\big((P_nXP_m)^*(P_nXP_m)\big) \\
&= \sup_n\sup_m\tau\big((P_nXP_m)(P_nXP_m)^*\big) = \sup_n\tau(P_nXX^*P_n) = \tau(XX^*) ,
\end{align*}
where we exchanged two suprema of nonnegative numbers indexed by $(m,n)$, and used that $P_nXP_mX^*P_n$ increases to $P_nXX^*P_n$ as $m \to \infty$. Hence $\tau$ is a trace. For $X \in \cal{C}_+$ the operators $X^{\frac{1}{2}}P_nX^{\frac{1}{2}}$ increase to $X$ and $\tau(X^{\frac{1}{2}}P_nX^{\frac{1}{2}}) = \tau(P_nXP_n) \leq \norm{X}\tau(P_n) < \infty$, so $\tau$ is semifinite.

\emph{Step 5: values on functions of $Q$.} By \eqref{eq:bimod}, $k_{g(Q)} = g$ for bounded Borel functions $g \geq 0$, which gives the formula by \eqref{eq:trace}. For $g = \one_{-E}$, the substitution $y = -s$ gives $\int_{-E}\e^{-y}\d y = \int_E\e^s\d s$.

\emph{Step 6: the commutant.} Let $\cal{C}^\flat \ov{\mathrm{def}}{=} (T\cal{B}'T \cup \{\e^{\i sY} : s \in \R\})''$. By the third part of Lemma \ref{lem:change}, $\cal{C} \subset (\cal{C}^\flat)'$. We first identify $\cal{C}^\flat$ with $J_c\cal{C}J_c$. By \eqref{eq:Jc-Q}, $J_c\lambda_tJ_c = \e^{-\i tY}$, so the unitaries $\e^{\i sY}$ belong to $J_c\cal{C}J_c$. For $b \in \cal{B}$, in the Fourier picture $L_cbL_c^*$ is the multiplication by $\e^{-\i tD}b\e^{\i tD}$, and $\hat{J}$ maps the multiplication by $m(t)$ to the multiplication by $Jm(-t)J$; hence $J_cbJ_c$ is the multiplication by $J\e^{\i tD}b\e^{-\i tD}J = \e^{\i tD}(JbJ)\e^{-\i tD} = M_{JbJ}(t)$, that is $J_cbJ_c = T(JbJ)T$ by Lemma \ref{lem:change}. Since $J\cal{B}J = \cal{B}'$, we obtain $J_c\cal{C}J_c = \cal{C}^\flat$.

We now show $(\cal{C}^\flat)' \subset \cal{C}$. Let $n \geq 1$. The projection $R_n = J_cP_nJ_c$ belongs to $\cal{C}^\flat$, hence commutes with $\cal{C}$, and $P_n$ commutes with $\cal{C}^\flat$. Put $\cal{H}_n \ov{\mathrm{def}}{=} P_nR_n\cal{H}$, which contains $\xi_n$. The corner $P_n\cal{C}P_n$ acts on $\cal{H}_n$ by $X \mapsto X|_{\cal{H}_n}$, and this representation is faithful, since $X|_{\cal{H}_n} = 0$ implies $X\xi_n = 0$, hence $\tau(X^*X) = 0$ by Step 2. The vector $\xi_n$ is separating for the same reason. This representation is normal, since each of its vector functionals is the restriction of a vector functional on the original space. Its image is a von Neumann algebra, by weak compactness of the image of the unit ball and the bicommutant theorem with Kaplansky density. It is cyclic: the functions $\one_{I_n}(y)\e^{-\frac{y}{2}}\e^{\i ty}$, $t \in \R$, span a dense subspace of $\L^2(I_n)$, since a function $g \in \L^2(I_n)$ orthogonal to all of them makes the Fourier transform of the integrable function $\one_{I_n}\e^{-\frac{y}{2}}\ovl{g}$ vanish identically; applying $P_nb$, $b \in \cal{B}$, to the vectors $\lambda_t\xi_n$ and using the density of $\cal{B}\Omega_B$ in $\cal{K}$, the vectors $P_nb\lambda_tP_n\xi_n$ span a dense subspace of $P_n(\L^2(I_n) \ot \cal{K}) = \cal{H}_n$. Since $\tau$ is a trace and is the vector functional of $\xi_n$ on the corner, the closure of $X\xi_n \mapsto X^*\xi_n$ is antiunitary on $\cal{H}_n$; it is the modular conjugation of the corner for $\xi_n$, the modular operator being trivial. By Step 3 it is the restriction of $J_c$, which maps $\cal{H}_n$ onto itself since $J_cP_nR_nJ_c = R_nP_n$. By \cite[Theorem VI.1.19 p.~13]{Tak2}, the commutant of the corner acting on $\cal{H}_n$ is $J_c(P_n\cal{C}P_n)|_{\cal{H}_n}J_c = (R_n\cal{C}^\flat R_n)|_{\cal{H}_n}$.

Let $Z \in (\cal{C}^\flat)'$. The compression $P_nR_nZP_nR_n$ maps $\cal{H}_n$ into itself and commutes there with $(R_n\cal{C}^\flat R_n)|_{\cal{H}_n}$, because $P_n \in \cal{C}$ commutes with $\cal{C}^\flat$ while $R_n \in \cal{C}^\flat$ commutes with $Z$: for $W \in \cal{C}^\flat$ and $\eta \in \cal{H}_n$ we have $P_nZR_nW\eta = P_nR_nWZ\eta = R_nWP_nZ\eta$. The extra $P_n$ next to $Z$ in the compression is harmless here because $P_n$ commutes with $W$ and $R_n$ and acts identically on $\cal{H}_n$. By the bicommutant theorem, there is $X_n \in P_n\cal{C}P_n$ with $X_n|_{\cal{H}_n} = P_nR_nZ|_{\cal{H}_n}$, and $\norm{X_n} = \norm{X_n|_{\cal{H}_n}} \leq \norm{Z}$ by faithfulness. Let $X$ be a $\sigma$-weak limit point of the bounded sequence $(X_n)$ in $\cal{C}$. For $h,h' \in \cal{H}$, since $X_n = P_nX_nP_n$ commutes with $R_n$,
\[
\la X_nh,R_nh'\ra = \la X_nP_nR_nh,P_nR_nh'\ra = \la ZP_nR_nh,P_nR_nh'\ra \longrightarrow \la Zh,h'\ra ,
\]
and $|\la X_nh,h'\ra-\la X_nh,R_nh'\ra| \leq \norm{Z}\norm{h}\norm{(1-R_n)h'} \to 0$. Hence $\la Xh,h'\ra = \la Zh,h'\ra$, and $Z = X \in \cal{C}$. Therefore $(\cal{C}^\flat)' = \cal{C}$, that is $\cal{C}' = \cal{C}^\flat$.
\end{proof}

\begin{remark}
\normalfont
\label{rem:core-identification}
After the Fourier transform in $y$ and the multiplication by $\e^{-\i tD}$, the operators $b \in \cal{B}$ become the multiplications by $\sigma_{-t}^\psi(b)$ and $\lambda_s$ becomes the translation by $s$. Thus $\cal{C}$ is the crossed product $\cal{B} \rtimes_{\sigma^\psi}\R$ in its regular representation, that is the continuous core of $\cal{B}$, and $\tau$ is, up to normalization, its canonical trace. We give the normalization argument separately, since the properties of $\tau$ needed below have already been proved in Proposition \ref{prop:trace}.

Write $\widehat{\psi}$ for the dual weight, taking $\d t$ as Haar measure in the crossed product. Recall the integrated representation and the dual GNS map in \cite[Lemma X.1.8 p.~243, formulas (22)--(25) p.~244 and Theorem X.1.17(i) p.~249]{Tak2}. For $f \in C_c(\R)$ put $g(y) \ov{\mathrm{def}}{=} \int_\R f(t)\e^{\i ty}\d t$. Then $g(Q) = \int_\R f(t)\lambda_t\d t$ has dual GNS vector $t \mapsto f(t)\Omega_B$ in the regular representation, by applying these formulas to $t \mapsto f(t)1$ and using $\psi(1) = 1$. Undoing the multiplication by $\e^{-\i tD}$ leaves this vector unchanged since $D\Omega_B = 0$. The inverse Fourier transform gives $(2\pi)^{-\frac{1}{2}}g \ot \Omega_B$. Hence for $X \in \cal{C}_+$,
\[
\widehat{\psi}(g(Q)^*Xg(Q)) = \frac{1}{2\pi}\int_\R |g(y)|^2 k_X(y)\d y .
\]
For each $n \geq 1$ choose $f \in C_c(\R)$ nonnegative and supported in $[-\tfrac{1}{2n},\tfrac{1}{2n}]$ with integral one. Then $|g(y)-1| \leq \int_\R |ty|f(t)\d t \leq \tfrac{1}{2}$ on $I_n$. Put $a(y) \ov{\mathrm{def}}{=} \frac{\e^{-\frac{y}{2}}}{g(y)}$ on $I_n$ and $a(y) \ov{\mathrm{def}}{=} 0$ elsewhere. Apply the last formula to $a(Q)^*Xa(Q)$ and use \eqref{eq:bimod} to obtain
\[
\widehat{\psi}\big((P_n\e^{-\frac{Q}{2}})X(P_n\e^{-\frac{Q}{2}})\big)
= \frac{1}{2\pi}\int_{I_n}\e^{-y}k_X(y)\d y
 \to \frac{1}{2\pi}\tau(X) .
\]
Here $P_n\e^{-\frac{Q}{2}}$ denotes the bounded spectral truncation. This is the trace obtained from the dual weight by removing the density $\e^Q$, whose imaginary powers are $\lambda_t$. Indeed \cite[Theorem X.1.17(ii) p.~249]{Tak2} gives $\sigma_t^{\widehat{\psi}} = \Ad \lambda_t$ since $\R$ is unimodular and $\psi$ is invariant under $\sigma^\psi$. Thus the truncations belong to the centralizer of the dual weight. The normalization \eqref{eq:mass} is the one that makes the frequencies $E$ of a marked sheet correspond to the projection $\one_{-E}(Q)$.
\end{remark}

\begin{lemma}
\label{lem:factor}
Assume that $(\cal{B},\psi)$ is the free Araki--Woods pair of a Lebesgue sheet datum having at least one sheet of positive measure. Then $\cal{C}$ is a factor.
\end{lemma}

\begin{proof}
Let $Z \in \cal{C} \cap \cal{C}'$. As an element of $\cal{C}$, $Z$ commutes with $\e^{\i sY}$, and as an element of $\cal{C}'$ it commutes with $\lambda_t$; hence it commutes with $1 \ot \e^{\i tD} = \e^{-\i tY}\lambda_t$ for every $t$, and therefore with the spectral projection $1 \ot \one_{\{0\}}(D)$. By Lemma \ref{lem:lebesgue-sheets}, $\ker D = \Cbb\Omega_B$, so this projection is the projection onto $\cal{V}$, and $Z\cal{V} \subset \cal{V}$. On $\cal{V} \cong \L^2(\R)$, the restriction of $Z$ commutes with the multiplication operators by bounded Borel functions of $y$, so it is the multiplication by a function $g \in \L^\infty(\R)$ \cite[Theorem IV.7.10 p.~259]{Tak1}. We take a bounded Borel representative of $g$. If $N$ is Lebesgue null, then $\one_N(Q) = 0$, since $\tau(\one_N(Q)) = 0$ by Proposition \ref{prop:trace} and $\tau$ is faithful. Thus the choice of representative is immaterial. The operator $g(Q) \in \cal{C}$ acts on $\cal{V}$ by the same multiplication, so $Z-g(Q) \in \cal{C}$ vanishes on $\cal{V}$, and $Z = g(Q)$ by Lemma \ref{lem:change}. Since $Z$ also commutes with $\cal{B}$, for $f \in \L^2(\R)$ and $b \in \cal{B}$,
\[
g(Q)(f \ot b\Omega_B) = b g(Q)(f \ot \Omega_B) = gf \ot b\Omega_B = (g(Y) \ot 1)(f \ot b\Omega_B) ,
\]
and the density of $\cal{B}\Omega_B$ gives $g(Q) = g(Y) \ot 1$. Let $\Sigma_{j_0}$ be a sheet of positive measure of the Lebesgue sheet datum of $\cal{B}$, let $E' \subset \Sigma_{j_0}$ be a bounded Borel set of positive measure, and let $\zeta \in \cal{K}$ be the one-letter vector $\one_{E'}$ on the sheet $\Sigma_{j_0}$. By \eqref{eq:modular-fock}, $D$ acts on one-letter vectors as the multiplication by the variable, so that for every bounded Borel function $\phi$, $\phi(D)\zeta$ is the one-letter vector $\phi\one_{E'}$. Choosing $f(y) \ov{\mathrm{def}}{=} \e^{-y^2}$, which never vanishes, the equality $g(Q)(f \ot \zeta) = (g(Y) \ot 1)(f \ot \zeta)$ means that $(g(y+D)-g(y))\zeta = 0$ for almost every $y$, that is
\[
\int_{E'}|g(y+s)-g(y)|^2\d s = 0 \qquad \text{for almost every } y \in \R .
\]
By Tonelli's theorem, for almost every $s \in E'$ we have $g(y+s) = g(y)$ for almost every $y$. The set $\Pi$ of $s \in \R$ such that $g(\cdot+s) = g$ almost everywhere is a subgroup of $\R$, and it is closed: translation is continuous from $\R$ into $\L^1([-N,N])$ for the function $g\one_{[-N-M,N+M]}$, for all $N,M > 0$, so a limit of elements of $\Pi$ belongs to $\Pi$. A closed subgroup of $\R$ is either $\R$ or of the form $\alpha\Z$, which is a null set, and $\Pi$ contains almost every point of $E'$, a set of positive measure. Hence $\Pi = \R$. By Tonelli's theorem again, $g(y+s) = g(y)$ for almost every $(y,s) \in \R^2$, that is $g(y') = g(y)$ for almost every $(y,y') \in \R^2$, so that $g$ is almost everywhere equal to a constant $c$, and $Z = c1$.
\end{proof}


\subsection{The comparison criterion}
\label{subsec:criterion}

Let $\N^* \ov{\mathrm{def}}{=} \{1,2,\ldots\}$ and let $(e_{jk})_{j,k \in \N^*}$ be the matrix units of $\B(\ell^2(\N^*))$. For a von Neumann algebra $\cal{N}$ on $\cal{H}$ we denote by $\M_\infty(\cal{N})$ the set of bounded operators $X$ on $\ell^2(\N^*) \ot \cal{H}$ whose matrix entries $X_{jk} \ov{\mathrm{def}}{=} (e_j^* \ot 1)X(e_k \ot 1)$ belong to $\cal{N}$, where $e_k \ot 1 \co \cal{H} \to \ell^2(\N^*) \ot \cal{H}$, $h \mapsto e_k \ot h$. An operator commutes with $1 \ot y$ for every $y \in \cal{N}'$ if and only if all its matrix entries commute with $\cal{N}'$, so that $\M_\infty(\cal{N}) = (1 \ot \cal{N}')'$ is a von Neumann algebra. Moreover $\M_\infty(\cal{N})' = 1 \ot \cal{N}'$: an operator commuting with the operators $e_{jk} \ot 1 \in \M_\infty(\cal{N})$ is of the form $1 \ot y$, and if it also commutes with $e_{11} \ot x$ for every $x \in \cal{N}$, then $y \in \cal{N}'$. If $\cal{N}$ is a factor, so is $\M_\infty(\cal{N})$: its center is contained in $1 \ot \cal{N}'$ and consists of operators $1 \ot y$ with $y \in \cal{N} \cap \cal{N}' = \Cbb 1$.

\begin{lemma}
\label{lem:comparison}
Let $\cal{N}$ be a factor and let $\tilde{\tau}$ be a faithful normal trace on $\cal{N}_+$. If $p,q \in \cal{N}$ are projections with $\tilde{\tau}(p) = \tilde{\tau}(q) < \infty$, then there is a partial isometry $w \in \cal{N}$ with $w^*w = p$ and $ww^* = q$.
\end{lemma}

\begin{proof}
By Zorn's lemma there is a maximal family $(w_\alpha)$ of nonzero partial isometries of $\cal{N}$ such that the projections $w_\alpha^*w_\alpha \leq p$ are pairwise orthogonal and the projections $w_\alpha w_\alpha^* \leq q$ are pairwise orthogonal. Indeed, the union of a chain of such families has the required orthogonality properties. For every vector $\eta$, the sum of $\norm{w_\alpha\eta}^2$ over a finite set of indices is bounded by $\norm{p\eta}^2$, and the nonzero summands $w_\alpha\eta$ are orthogonal. The corresponding bounds for the adjoints use $q$. Thus the finite sums and their adjoints converge strongly, with norms at most one, and their products converge strongly to the corresponding products of the limits. The strong sum $w \ov{\mathrm{def}}{=} \sum_\alpha w_\alpha$ is a partial isometry of $\cal{N}$ with $p_0 \ov{\mathrm{def}}{=} w^*w \leq p$ and $q_0 \ov{\mathrm{def}}{=} ww^* \leq q$. Suppose that $p-p_0 \neq 0$ and $q-q_0 \neq 0$. For nonzero projections $e,f \in \cal{N}$ we have $e\cal{N}f \neq \{0\}$: otherwise the projection onto the closed span of $\cal{N}f\cal{H}$ would be invariant under $\cal{N}$ and under $\cal{N}'$, hence central and equal to $1$, while $e$ would vanish on this span. Hence there is $x \in \cal{N}$ with $y \ov{\mathrm{def}}{=} (q-q_0)x(p-p_0) \neq 0$. The partial isometry $v$ of the polar decomposition $y = v|y|$ belongs to $\cal{N}$, and $v^*v \leq p-p_0$, $vv^* \leq q-q_0$, which contradicts the maximality. Thus $p_0 = p$ or $q_0 = q$. If $p_0 = p$, then $\tilde{\tau}(q_0) = \tilde{\tau}(w^*w) = \tilde{\tau}(p) = \tilde{\tau}(q) < \infty$, so $\tilde{\tau}(q-q_0) = 0$ and $q_0 = q$ by faithfulness. The case $q_0 = q$ is symmetric.
\end{proof}

\begin{lemma}
\label{lem:unit-pieces}
Let $I$ be a finite or countable set and let $A = (A_j)_{j \in I}$ be a family of Borel subsets of $\R$ with $m_+(A) \ov{\mathrm{def}}{=} \sum_{j \in I}\int_{A_j}\e^s\d s = \infty$. There are Borel sets $A_{j,N} \subset A_j$, $j \in I$, $N \in \{0,1,2,\ldots\}$, such that for each $j$ the sets $A_{j,N}$ are pairwise disjoint with union $A_j$ up to a null set, and $\sum_{j \in I}\int_{A_{j,N}}\e^s\d s = 1$ for every $N$.
\end{lemma}

\begin{proof}
Enumerate as $(j_1,l_1),(j_2,l_2),\ldots$ the pairs $(j,l) \in I \times \Z$ such that $C_k \ov{\mathrm{def}}{=} A_{j_k} \cap [l_k,l_k+1)$ has positive measure, and put $c_k \ov{\mathrm{def}}{=} \int_{C_k}\e^s\d s \in (0,\infty)$. Then $\sum_kc_k = m_+(A) = \infty$, the omitted pieces being null sets. Put $M_k \ov{\mathrm{def}}{=} \sum_{i < k}c_i$ and $\Phi_k(x) \ov{\mathrm{def}}{=} M_k+\int_{C_k \cap (-\infty,x)}\e^s\d s$ for $x \in \R$, a continuous nondecreasing function with values in $[M_k,M_{k+1}]$. For a finite positive Borel measure $\rho$ on $\R$ with continuous distribution function $F(x) \ov{\mathrm{def}}{=} \rho((-\infty,x))$ and $0 < a < \rho(\R)$, put $x_a \ov{\mathrm{def}}{=} \inf\{x : F(x) \geq a\}$; then $x_a$ is finite since $F$ has limits $0$ and $\rho(\R)$ at the two ends of the line, $F(x_a) = a$ by continuity, $\{s : F(s) < a\} = (-\infty,x_a)$ since $F$ is nondecreasing, and $\rho(\{F < a\}) = a$. For $\rho(\R) > 0$ the same mass identity at $a = \rho(\R)$ follows by taking $a \uparrow \rho(\R)$ and using continuity from below. At $a = 0$ the strict sublevel set is empty, which also settles the case $\rho = 0$. The proof uses the first point of each level set for interior levels and therefore allows intervals of constancy. Hence the image of $\rho$ under $F$ is the Lebesgue measure on $[0,\rho(\R)]$. Applied to $\rho = \e^s\one_{C_k}\d s$, this shows that the image of $\e^s\one_{C_k}(s)\d s$ under $\Phi_k$ is the Lebesgue measure on $[M_k,M_{k+1}]$. Put
\[
A_{j,N} \ov{\mathrm{def}}{=} \bigcup_{k : j_k = j}\{s \in C_k : N \leq \Phi_k(s) < N+1\} .
\]
These are Borel sets, pairwise disjoint in $N$, and their union is $\bigcup_{k : j_k = j}C_k$, which is $A_j$ up to a null set. Finally
\[
\sum_{j \in I}\int_{A_{j,N}}\e^s\d s = \sum_k\int_{C_k}\one_{[N,N+1)}(\Phi_k(s))\e^s\d s = \sum_k\lambda\big([N,N+1) \cap [M_k,M_{k+1}]\big) = 1 ,
\]
since the intervals $[M_k,M_{k+1}]$ overlap only at their endpoints and cover $[0,\infty)$.
\end{proof}

\begin{thm}
\label{thm:criterion}
Let $(\cal{B},\psi)$ be a pair with comparison space $\cal{C}$ and trace $\tau$ as in Subsection \ref{subsec:core}, and let $A = (A_j)_{j \in I}$ and $F = (F_k)_{k \in I'}$ be oriented sheet families, with $I,I' \subset \N^*$. Put
\[
m_+(A) \ov{\mathrm{def}}{=} \sum_{j \in I}\int_{A_j}\e^s\d s ,\qquad p_A \ov{\mathrm{def}}{=} \sum_{j \in I}e_{jj} \ot \one_{-A_j}(Q) \in \M_\infty(\cal{C}) ,
\]
and define $m_+(F)$ and $p_F$ in the same way.
\begin{enumerate}
\item There exists a unitary $V \co H_A \ot \cal{K} \to H_F \ot \cal{K}$ satisfying \eqref{eq:lift-hyp} if and only if there is a partial isometry $w \in \M_\infty(\cal{C})$ with $w^*w = p_A$ and $ww^* = p_F$.
\item The formula $\tilde{\tau}(X) \ov{\mathrm{def}}{=} \sum_{j \in \N^*}\tau(X_{jj})$, $X \in \M_\infty(\cal{C})_+$, defines a faithful normal trace on $\M_\infty(\cal{C})$, and $\tilde{\tau}(p_A) = m_+(A)$. Consequently the existence of $V$ implies $m_+(A) = m_+(F)$.
\item If $\cal{C}$ is a factor, then $V$ exists if and only if $m_+(A) = m_+(F)$ in $[0,\infty]$.
\end{enumerate}
\end{thm}

\begin{proof}
1. Embed $H_A \ot \cal{K} = \bigoplus_{j \in I}\L^2(A_j;\cal{K})$ into $\ell^2(\N^*) \ot \cal{H} = \bigoplus_{j \in \N^*}\L^2(\R;\cal{K})$ by extending each function by zero and placing the $j$th component in the $j$th coordinate. Let $\iota_A$ be this isometry; its range projection is $q_A \ov{\mathrm{def}}{=} \iota_A\iota_A^* = \sum_{j \in I}e_{jj} \ot \one_{A_j}(Y)$. Under $\iota_A$, the operator $1 \ot b'$ on $H_A \ot \cal{K}$ corresponds to $1 \ot b'$ on $\ell^2(\N^*) \ot \cal{H}$, and $\e^{\i t\Lambda_A}$ corresponds to $1 \ot \lambda_t$, because $(\e^{\i t\Lambda_A}h)(s) = \e^{\i ts}\e^{\i tD}h(s)$ on each sheet. Let $\cal{C}^\sharp$ be the von Neumann algebra on $\ell^2(\N^*) \ot \cal{H}$ generated by the operators $1 \ot b'$, $b' \in \cal{B}'$, and $1 \ot \lambda_t$, $t \in \R$; the projections $q_A$ and $q_F$ commute with $\cal{C}^\sharp$. If $V$ is as in the statement, then $w_0 \ov{\mathrm{def}}{=} \iota_FV\iota_A^*$ is a partial isometry with $w_0^*w_0 = q_A$ and $w_0w_0^* = q_F$, and it commutes with the generators of $\cal{C}^\sharp$ and their adjoints, since $\iota_A^*x = x_A\iota_A^*$ and $x\iota_F = \iota_Fx_F$ for each generator $x$ and its counterparts $x_A,x_F$; hence $w_0 \in (\cal{C}^\sharp)'$. Conversely, if $w_0 \in (\cal{C}^\sharp)'$ is a partial isometry with $w_0^*w_0 = q_A$ and $w_0w_0^* = q_F$, then $V \ov{\mathrm{def}}{=} \iota_F^*w_0\iota_A$ is a unitary from $H_A \ot \cal{K}$ onto $H_F \ot \cal{K}$ satisfying \eqref{eq:lift-hyp}. Now conjugate by the unitary involution $1 \ot T$. By Lemma \ref{lem:change}, $T\lambda_tT = \e^{-\i tY}$, so that $(1 \ot T)\cal{C}^\sharp(1 \ot T) = 1 \ot (T\cal{B}'T \cup \{\e^{\i sY}\})'' = 1 \ot \cal{C}'$ by Proposition \ref{prop:trace}. Its commutant is $\M_\infty(\cal{C}'') = \M_\infty(\cal{C})$. Moreover $(1 \ot T)q_A(1 \ot T) = \sum_je_{jj} \ot \one_{A_j}(-Q) = p_A$ by Lemma \ref{lem:change}, and similarly for $F$. Hence $w_0$ exists if and only if $w \ov{\mathrm{def}}{=} (1 \ot T)w_0(1 \ot T)$ exists, which proves the first assertion.

2. The maps $X \mapsto X_{jj}$ are normal and positive, and $\tau$ is normal, so $\tilde{\tau}$ is a normal weight. For $X \in \M_\infty(\cal{C})$ we have $(X^*X)_{jj} = \sum_kX_{kj}^*X_{kj}$, the series converging strongly, so normality of $\tau$ and Tonelli's theorem for double series of nonnegative terms give
\[
\tilde{\tau}(X^*X) = \sum_{j,k}\tau(X_{kj}^*X_{kj}) = \sum_{j,k}\tau(X_{kj}X_{kj}^*) = \tilde{\tau}(XX^*) .
\]
If $\tilde{\tau}(X^*X) = 0$, then $\tau(X_{kj}^*X_{kj}) = 0$ for all $j,k$, so all entries vanish and $X = 0$. By \eqref{eq:mass}, $\tilde{\tau}(p_A) = \sum_j\tau(\one_{-A_j}(Q)) = \sum_j\int_{A_j}\e^s\d s = m_+(A)$. If $w^*w = p_A$ and $ww^* = p_F$, then $m_+(A) = \tilde{\tau}(w^*w) = \tilde{\tau}(ww^*) = m_+(F)$.

3. Assume that $\cal{C}$ is a factor, so that $\M_\infty(\cal{C})$ is a factor, and that $m_+(A) = m_+(F)$. If the common mass is zero, faithfulness gives $p_A = p_F = 0$, and we take $w = 0$. If this number is finite and positive, Lemma \ref{lem:comparison} gives $w$. If it is infinite, Lemma \ref{lem:unit-pieces} gives decompositions $A_j = \bigsqcup_NA_{j,N}$ and $F_k = \bigsqcup_NF_{k,N}$ up to null sets, with unit masses for each $N$. For each sheet a Lebesgue null remainder contributes the zero projection by \eqref{eq:mass} and faithfulness. Countable additivity of the spectral measure in the strong operator topology therefore gives the full projection in that coordinate. The projections $p_{A,N} \ov{\mathrm{def}}{=} \sum_je_{jj} \ot \one_{-A_{j,N}}(Q)$ are pairwise orthogonal, with strong sum $p_A$ and $\tilde{\tau}(p_{A,N}) = 1$, and similarly for $F$. Lemma \ref{lem:comparison} gives partial isometries $w_N \in \M_\infty(\cal{C})$ with $w_N^*w_N = p_{A,N}$ and $w_Nw_N^* = p_{F,N}$. Their initial projections are pairwise orthogonal, and so are their final projections, so that $w \ov{\mathrm{def}}{=} \sum_Nw_N$ converges strongly to a partial isometry with $w^*w = p_A$ and $ww^* = p_F$. Indeed the squared norms of the tails applied to a vector $\eta$ are $\sum_{N > l}\norm{p_{A,N}\eta}^2$ after cutting at $l$, and for the adjoints they are $\sum_{N > l}\norm{p_{F,N}\eta}^2$. Both tend to zero. With the first part, this proves the third assertion.
\end{proof}

\begin{remark}
\normalfont
\label{rem:scalar-test}
Factoriality cannot be omitted in the third part of Theorem \ref{thm:criterion}. For the trivial reserve $\cal{B} = \Cbb$ we have $\cal{K} = \Cbb$, $D = 0$, and $\cal{C} = \{\e^{\i tY}\}''$ is abelian. The intervals $E_1 \ov{\mathrm{def}}{=} (0,\log 2)$ and $E_2 \ov{\mathrm{def}}{=} (\log 2,\log 3)$ have the same mass $\int_{E_1}\e^s\d s = 1 = \int_{E_2}\e^s\d s$, but no unitary from $\L^2(E_1)$ onto $\L^2(E_2)$ intertwines the multiplications by $\e^{\i ts}$, since their spectral measures are mutually singular; equivalently, the distinct projections $\one_{-E_1}(Q)$ and $\one_{-E_2}(Q)$ of the abelian algebra $\cal{C}$ are not equivalent. If $\cal{C}$ is a factor, then $\tau(1) = \int_{\R}\e^{-y}\d y = \infty$ while, by \eqref{eq:mass}, the projections $\one_{(-\log c,\infty)}(Q)$, $c > 0$, have trace $c$; thus $\cal{C}$ is then a factor of type $\mathrm{II}_\infty$.
\end{remark}


\subsection{Changing the marking}
\label{subsec:marking}

We denote by $L_\infty$ the oriented sheet family $((0,\infty))_{j \geq 1}$. Its Lebesgue sheet datum consists of countably many copies of $\R \setminus \{0\}$, so that $(\cal{G}_{L_\infty},\omega_{L_\infty}) = (\cal{P}_\infty,\varphi_\infty)$ up to the null set $\{0\}$, and $m_+(L_\infty) = \infty$.

\begin{lemma}
\label{lem:small-piece}
Let $\Sigma_0$ be a symmetric Borel set of positive measure. There is a bounded Borel set $E \subset \Sigma_0 \cap (0,\infty)$ such that $0 < c \ov{\mathrm{def}}{=} \int_E\e^s\d s < 1$ and $(\Sigma_0 \cap (0,\infty)) \setminus E$ has positive measure.
\end{lemma}

\begin{proof}
Since $\Sigma_0$ is symmetric and $\{0\}$ is a null set, $\Sigma_0^+ \ov{\mathrm{def}}{=} \Sigma_0 \cap (0,\infty)$ has positive measure. The function $G(x) \ov{\mathrm{def}}{=} \lambda(\Sigma_0^+ \cap (0,x))$ is continuous and nondecreasing on $[0,\infty)$, from $0$ to $\lambda(\Sigma_0^+) > 0$, so there is $x_0 > 0$ with $0 < G(x_0) < \lambda(\Sigma_0^+)$ (if $\lambda(\Sigma_0^+) < \infty$, take $G(x_0) = \tfrac{1}{2}\lambda(\Sigma_0^+)$). If $\lambda(\Sigma_0^+) = \infty$, we may take $G(x_0) = 1$. Indeed $G$ is $1$-Lipschitz and its limit at infinity is $\lambda(\Sigma_0^+)$ by monotone convergence. The function $H(x) \ov{\mathrm{def}}{=} \int_{\Sigma_0^+ \cap (0,x)}\e^s\d s$ is continuous and nondecreasing on $[0,x_0]$, with $H(0) = 0$ and $H(x_0) \geq G(x_0) > 0$, and $|H(y)-H(x)| \leq \e^{x_0}|y-x|$ for $x,y \in [0,x_0]$. By the intermediate value theorem there is $x_1 \in (0,x_0]$ with $H(x_1) = \min(\tfrac{1}{2},\tfrac{1}{2}H(x_0))$. Put $E \ov{\mathrm{def}}{=} \Sigma_0^+ \cap (0,x_1)$. Then $c = H(x_1) \in (0,1)$, and $\Sigma_0^+ \setminus E$ contains $\Sigma_0^+ \cap [x_0,\infty)$, whose measure is $\lambda(\Sigma_0^+)-G(x_0) > 0$.
\end{proof}

\begin{thm}
\label{thm:relative}
Let $(\cal{B},\psi)$ be a pair whose comparison space $\cal{C}$ is a factor, and let $\Sigma$ and $\Sigma'$ be Lebesgue sheet data, each having a sheet of positive measure. There is a pointed isomorphism
\[
\Theta \co (\cal{B},\psi) \ast (\Gamma_\Sigma,\varphi_\Sigma) \to (\cal{B},\psi) \ast (\Gamma_{\Sigma'},\varphi_{\Sigma'})
\]
which restricts to the identity on the canonical copies of $\cal{B}$. Moreover, for every pair $(\cal{D},\chi)$, there is a pointed isomorphism $(\cal{B},\psi) \ast (\Gamma_\Sigma,\varphi_\Sigma) \ast (\cal{D},\chi) \to (\cal{B},\psi) \ast (\Gamma_{\Sigma'},\varphi_{\Sigma'}) \ast (\cal{D},\chi)$ restricting to the identity on the canonical copies of $\cal{B}$ and of $\cal{D}$.
\end{thm}

\begin{proof}
It suffices to construct, for every such $\Sigma$, a pointed isomorphism $\Theta_\Sigma$ from $(\cal{B},\psi) \ast (\Gamma_\Sigma,\varphi_\Sigma)$ onto $(\cal{M}_{L_\infty},\Phi_{L_\infty})$ restricting to the identity on $\cal{B}$, and then to put $\Theta \ov{\mathrm{def}}{=} \Theta_{\Sigma'}^{-1} \circ \Theta_\Sigma$.

\emph{Step 1: a small marked piece.} Let $\Sigma = (\Sigma_j)_{j \in I}$ and let $\Sigma_{j_0}$ have positive measure. Lemma \ref{lem:small-piece} gives a bounded Borel set $E \subset \Sigma_{j_0} \cap (0,\infty)$ with $0 < c = \int_E\e^s\d s < 1$. Let $A_0$ be the oriented sheet family consisting of $\Sigma_j \cap (0,\infty)$ for $j \neq j_0$ and of $(\Sigma_{j_0} \cap (0,\infty)) \setminus E$, and let $E \sqcup A_0$ be the oriented sheet family obtained by adding $E$ as a separately labelled sheet. Since $\L^2(\Sigma_{j_0}) = \L^2(E \cup (-E)) \oplus \L^2(\Sigma_{j_0} \setminus (E \cup (-E)))$, the Lebesgue sheet datum $\Sigma_{E \sqcup A_0}$ defines the same Hilbert space, operator $S_1$ and algebra as $\Sigma$, up to null sets. Thus $(\cal{B},\psi) \ast (\Gamma_\Sigma,\varphi_\Sigma) = (\cal{M}_{E \sqcup A_0},\Phi_{E \sqcup A_0})$ in the notation \eqref{eq:MA}.

\emph{Step 2: replacing $E$ by a negative half-line.} Put $F \ov{\mathrm{def}}{=} (-\infty,\log c)$. Since $c < 1$, we have $\log c < 0$, so $F \cap (-F) = \emptyset$ and $F$ is an oriented sheet family with one sheet, and $\int_F\e^u\d u = c = \int_E\e^s\d s$. In fact $\int_{-R}^{\log c}\e^u\d u = c-\e^{-R} \to c$ as $R \to \infty$ with $R > -\log c$. Both projections $\one_{-E}(Q)$ and $\one_{-F}(Q)$ have trace $c$ by \eqref{eq:mass}. Since $\cal{C}$ is a factor, the third part of Theorem \ref{thm:criterion}, applied to the one-sheet families $E$ and $F$, gives a unitary $V_1 \co \L^2(E) \ot \cal{K} \to \L^2(F) \ot \cal{K}$ satisfying \eqref{eq:lift-hyp}. Then $V \ov{\mathrm{def}}{=} V_1 \oplus \Id_{H_{A_0} \ot \cal{K}}$ is a unitary from $H_{E \sqcup A_0} \ot \cal{K}$ onto $H_{F \sqcup A_0} \ot \cal{K}$ satisfying \eqref{eq:lift-hyp}, and Lemma \ref{lem:lift} gives a pointed isomorphism $\alpha \co (\cal{M}_{E \sqcup A_0},\Phi_{E \sqcup A_0}) \to (\cal{M}_{F \sqcup A_0},\Phi_{F \sqcup A_0})$ restricting to the identity on $\cal{B}$. No assumption on the comparison space of $(\cal{B},\psi) \ast (\cal{G}_{A_0},\omega_{A_0})$ is needed, since $V$ is the identity on the letters of $A_0$.

\emph{Step 3: changing the marking.} Put $F^\sharp \ov{\mathrm{def}}{=} -F = (-\log c,\infty)$. The oriented sheet families $F \sqcup A_0$ and $F^\sharp \sqcup A_0$ are two markings of the same Lebesgue sheet datum, since $F \cup (-F) = F^\sharp \cup (-F^\sharp)$. They define the same Fock space, the same operator $S_1$, the same algebra $\cal{G}$ and the same vacuum state; only the set of fields used as generators, together with their adjoints, is changed, since $S_1$ exchanges the domain vectors supported in $F$ and in $F^\sharp$. More explicitly, a vector $f \in \L^2(F)$ automatically belongs to $\dom S_1$ because $\e^u \leq c$ on $F$. For $g \ov{\mathrm{def}}{=} S_1f$ we have $g(-u) = \e^{\frac{u}{2}}\ovl{f(u)}$ for almost every $u \in F$ and
\[
\int_{F^\sharp}\e^v|g(v)|^2\d v
= \int_F\e^{-u}\e^u|f(u)|^2\d u
= \norm{f}^2 .
\]
Thus $g \in \L^2(F^\sharp) \cap \dom S_1$, $S_1g = f$ and $W(g) = W(f)^*$. Conversely every vector of $\L^2(F^\sharp) \cap \dom S_1$ is obtained in this way by applying $S_1$ twice. This argument takes place on the distinguished sheet alone, even if $F^\sharp$ overlaps other sheets. Hence $(\cal{M}_{F \sqcup A_0},\Phi_{F \sqcup A_0}) = (\cal{M}_{F^\sharp \sqcup A_0},\Phi_{F^\sharp \sqcup A_0})$ and we let $\iota$ be the identity map. The identity acts on the entire Fock space without reflecting frequencies. In particular the modular group and the real subspace are unchanged.

\emph{Step 4: reaching infinite multiplicity.} We have $m_+(F^\sharp \sqcup A_0) \geq \int_{-\log c}^\infty\e^u\d u = \infty = m_+(L_\infty)$. Indeed $\int_{-\log c}^R\e^u\d u = \e^R-\tfrac{1}{c} \to \infty$ as $R \to \infty$. The identity in Step 3 does not implement any equivalence of the projections $\one_{-F}(Q)$ and $\one_{-F^\sharp}(Q)$, which have different traces. The new comparison is between two projections of infinite trace. The third part of Theorem \ref{thm:criterion} and Lemma \ref{lem:lift} give a pointed isomorphism $\beta \co (\cal{M}_{F^\sharp \sqcup A_0},\Phi_{F^\sharp \sqcup A_0}) \to (\cal{M}_{L_\infty},\Phi_{L_\infty})$ restricting to the identity on $\cal{B}$. The composition
\[
\cal{M}_{E \sqcup A_0} \xrightarrow{\ \alpha\ } \cal{M}_{F \sqcup A_0} \xrightarrow{\ \iota\ } \cal{M}_{F^\sharp \sqcup A_0} \xrightarrow{\ \beta\ } \cal{M}_{L_\infty}
\]
satisfies $\Phi_{F \sqcup A_0} \circ \alpha = \Phi_{E \sqcup A_0}$, $\Phi_{F^\sharp \sqcup A_0} \circ \iota = \Phi_{F \sqcup A_0}$ and $\Phi_{L_\infty} \circ \beta = \Phi_{F^\sharp \sqcup A_0}$, and each arrow restricts to the identity on $\cal{B}$. We put $\Theta_\Sigma \ov{\mathrm{def}}{=} \beta \circ \iota \circ \alpha$.

\emph{Step 5: an additional free factor.} By the fifth part of Lemma \ref{lem:free-product}, $(\cal{B},\psi) \ast (\Gamma_\Sigma,\varphi_\Sigma) \ast (\cal{D},\chi)$ is the free product of the pairs $(\cal{B},\psi) \ast (\Gamma_\Sigma,\varphi_\Sigma)$ and $(\cal{D},\chi)$, compatibly with the canonical embeddings, and similarly for $\Sigma'$. The fourth part of Lemma \ref{lem:free-product}, applied to $\Theta$ and $\Id_{\cal{D}}$, gives the last assertion.
\end{proof}

\begin{thm}
\label{thm:classification}
\begin{enumerate}
\item For every Lebesgue sheet datum $\Sigma$ having a sheet of positive measure, $(\Gamma_\Sigma,\varphi_\Sigma) \simeq (\cal{P}_\infty,\varphi_\infty)$.
\item For every nonzero $\sigma$-finite symmetric Borel measure $\mu$ on $\R$ which is absolutely continuous with respect to the Lebesgue measure and every even Borel function $m \co \R \to \{1,2,\ldots\} \cup \{\infty\}$, $(\Gamma(\mu,m)'',\varphi_{\mu,m}) \simeq (\cal{P}_\infty,\varphi_\infty)$. Equivalently, for every strongly continuous orthogonal representation $(U_t)$ of $\R$ on a nonzero separable real Hilbert space $H_\R$ whose spectral measure is absolutely continuous, $(\Gamma(H_\R,U_t)'',\varphi_U) \simeq (\cal{P}_\infty,\varphi_\infty)$.
\item If the labels of $\Sigma$ are partitioned into two sets, giving Lebesgue sheet data $\Sigma^{(1)}$ and $\Sigma^{(2)}$ which both have a sheet of positive measure, then there is a pointed isomorphism $(\Gamma_\Sigma,\varphi_\Sigma) \to (\Gamma_{\Sigma^{(1)}},\varphi_{\Sigma^{(1)}}) \ast (\cal{P}_\infty,\varphi_\infty)$ whose restriction to the subalgebra $\Gamma_{\Sigma^{(1)}} \subset \Gamma_\Sigma$ of Lemma \ref{lem:sheet-free} is the canonical embedding.
\end{enumerate}
\end{thm}

\begin{proof}
1. Let $\Sigma_{j_0}$ be a sheet of positive measure and let $E$ be given by Lemma \ref{lem:small-piece} applied to $\Sigma_0 = \Sigma_{j_0}$. Let $\Sigma^{\mathrm{res}}$ be the Lebesgue sheet datum consisting of the sheets $\Sigma_j$, $j \neq j_0$, and of $\Sigma_{j_0} \setminus (E \cup (-E))$; the last sheet has positive measure by the choice of $E$. As in Step 1 of the proof of Theorem \ref{thm:relative}, $\Gamma_\Sigma$ is the free Araki--Woods algebra of $\Sigma^{\mathrm{res}} \sqcup (E \cup (-E))$, so Lemma \ref{lem:sheet-free} gives $(\Gamma_\Sigma,\varphi_\Sigma) \simeq (\cal{B},\psi) \ast (\Gamma_{(E \cup (-E))},\varphi)$ with the reserve $(\cal{B},\psi) \ov{\mathrm{def}}{=} (\Gamma_{\Sigma^{\mathrm{res}}},\varphi_{\Sigma^{\mathrm{res}}})$. In particular the reserve has a sheet of positive measure even when $j_0$ is the only label, since the positive half of the remaining sheet contains $(\Sigma_{j_0} \cap (0,\infty)) \setminus E$. By Lemma \ref{lem:factor} the comparison space of this reserve is a factor, and Theorem \ref{thm:relative}, applied to the one-sheet datum $(E \cup (-E))$ and to the datum of $L_\infty$, gives
\[
(\Gamma_\Sigma,\varphi_\Sigma) \simeq (\cal{B},\psi) \ast (\cal{G}_{L_\infty},\omega_{L_\infty}) .
\]
By Lemma \ref{lem:sheet-free}, the right-hand side is the free Araki--Woods pair of the Lebesgue sheet datum $\Sigma^{\mathrm{res}} \sqcup \Sigma_{L_\infty}$, in which almost every point belongs to infinitely many sheets. At any such point the multiplicity is countably infinite, because both sets of labels are at most countable and the second already contributes countably many labels. Lemma \ref{lem:enumeration} identifies it with the datum having countably many sheets $\R$, that is with $(\cal{P}_\infty,\varphi_\infty)$.

2. Let $w$ be an even Borel version of $\tfrac{\d\mu}{\d\lambda}$. Since $\mu \neq 0$, the set $\{w > 0\}$ has positive measure, and so has the first sheet $\{w > 0,\ m \geq 1\} = \{w > 0\}$ in \eqref{eq:ac-to-lebesgue}. The first part gives the first assertion. The second follows from Remark \ref{rem:normal-form}, whose measure $\mu$ is absolutely continuous and nonzero in this case, and from the second and third parts of Lemma \ref{lem:sheet-model}.

3. The reserve $(\cal{B},\psi) \ov{\mathrm{def}}{=} (\Gamma_{\Sigma^{(1)}},\varphi_{\Sigma^{(1)}})$ has a factorial comparison space by Lemma \ref{lem:factor}. By Lemma \ref{lem:sheet-free}, $(\Gamma_\Sigma,\varphi_\Sigma) \simeq (\cal{B},\psi) \ast (\Gamma_{\Sigma^{(2)}},\varphi_{\Sigma^{(2)}})$, the subalgebra $\Gamma_{\Sigma^{(1)}}$ being mapped onto the canonical copy of $\cal{B}$. Theorem \ref{thm:relative} with $\Sigma' = \Sigma_{L_\infty}$ gives a pointed isomorphism onto $(\cal{B},\psi) \ast (\cal{G}_{L_\infty},\omega_{L_\infty})$ which is the identity on $\cal{B}$, and $(\cal{G}_{L_\infty},\omega_{L_\infty}) = (\cal{P}_\infty,\varphi_\infty)$.
\end{proof}

The prescribed reserve in the third part is never cancelled: the proof uses no simplification of a free product. For an arbitrary reserve we only need the classification of the additions.

\begin{cor}
\label{cor:any-reserve}
Let $(\cal{D},\chi)$ be any pair and let $\Sigma,\Sigma'$ be Lebesgue sheet data, each having a sheet of positive measure. There is a pointed isomorphism $(\cal{D},\chi) \ast (\Gamma_\Sigma,\varphi_\Sigma) \to (\cal{D},\chi) \ast (\Gamma_{\Sigma'},\varphi_{\Sigma'})$ restricting to the identity on the canonical copies of $\cal{D}$.
\end{cor}

\begin{proof}
By Theorem \ref{thm:classification} there are pointed isomorphisms $\Theta_1 \co (\Gamma_\Sigma,\varphi_\Sigma) \to (\cal{P}_\infty,\varphi_\infty)$ and $\Theta_2 \co (\Gamma_{\Sigma'},\varphi_{\Sigma'}) \to (\cal{P}_\infty,\varphi_\infty)$. The fourth part of Lemma \ref{lem:free-product}, applied to $\Id_{\cal{D}}$ and $\Theta_2^{-1} \circ \Theta_1$, gives the result.
\end{proof}

\begin{remark}
\normalfont
\label{rem:nonzero-addition}
Corollary \ref{cor:any-reserve} does not assert that, over an arbitrary reserve, equality of the masses suffices for the existence of the intertwiner of Lemma \ref{lem:lift} for a given marking: Remark \ref{rem:scalar-test} shows that this fails for the trivial reserve. The nonzero assumption on the additions cannot be dropped, even relative to a reserve. If $\Sigma'$ has only null sheets, then $\Gamma_{\Sigma'} = \Cbb$ and $(\cal{D},\chi) \ast (\Gamma_{\Sigma'},\varphi_{\Sigma'}) = (\cal{D},\chi)$. If $\Sigma$ has a sheet of positive measure and $\Theta$ were a pointed isomorphism from $(\cal{D},\chi) \ast (\Gamma_\Sigma,\varphi_\Sigma)$ onto $(\cal{D},\chi)$ restricting to the identity on $\cal{D}$, then, $\Theta$ being injective, $\cal{D}$ would be the whole free product. But for a nonzero real vector $h$ of a sheet of positive measure, $W(h)\Omega = h$ is a one-letter vector orthogonal to the closure of $\cal{D}\Omega$, so $W(h) \notin \cal{D}$.
\end{remark}


\subsection{Consequences and comments}
\label{subsec:ac-consequences}

\begin{cor}
\label{cor:oh-ac}
Let $(U_t)$ be a strongly continuous orthogonal representation of $\R$ on a nonzero separable real Hilbert space with absolutely continuous spectral measure, and let $\Theta \co \Gamma(H_\R,U_t)'' \to \cal{P}_\infty$ be a pointed isomorphism given by Theorem \ref{thm:classification}. With $\rho_j$ and $c_*$ as in \cite[Theorem~5.2]{ArhA} (see the proof of Corollary \ref{cor:oh-P1}), the map $e_j \mapsto \tfrac{2}{c_*}\rho_j \circ \Theta$ extends to a linear complete isometry from $\OH$ into the predual of $\Gamma(H_\R,U_t)''$.
\end{cor}

\begin{proof}
The map $\theta \mapsto \theta \circ \Theta$ is a complete isometry from $(\cal{P}_\infty)_*$ onto $(\Gamma(H_\R,U_t)'')_*$, since $\Theta$ and $\Theta^{-1}$ are normal unital $*$-homomorphisms, hence completely contractive. Compose it with the complete isometry of \cite[Theorem~5.2]{ArhA} for infinite multiplicity.
\end{proof}

The functionals of Corollary \ref{cor:oh-ac} are given, before multiplication by $\tfrac{2}{c_*}$, by the sums of two matrix coefficients $\rho_j(\Theta(x)) = \la x\Omega,U_\Theta^*g_j\ra+\la xU_\Theta^*g_j,\Omega\ra$ of the vacuum $\Omega$ and of the vectors $U_\Theta^*g_j$, where $U_\Theta$ is the unitary of Lemma \ref{lem:gns-intertwine}; these vectors depend on the choices made in the proofs of Theorem \ref{thm:criterion} and Lemma \ref{lem:lift}. For $\cal{P}_1$, Corollary \ref{cor:oh-P1} gives instead vectors constructed explicitly.

\begin{remark}
\normalfont
\label{rem:vaes}
In the lecture \cite[slide 13/17]{Vae16}, Vaes listed among intriguing open cases the question whether the factor $\Gamma(\lambda|_{[-a,a]},m)''$ depends on $a > 0$ or on $m \in \N$, and the question whether $\Gamma(\lambda,1)''$ and $\Gamma(\lambda+\delta_0,1)''$ are isomorphic. Theorem \ref{thm:classification} answers the first question: for all $a > 0$ and $m \in \{1,2,\ldots\} \cup \{\infty\}$,
\[
(\Gamma(\lambda|_{[-a,a]},m)'',\varphi_{\lambda|_{[-a,a]},m}) \simeq (\cal{P}_\infty,\varphi_\infty) ,
\]
so the factor depends neither on $a$ nor on $m$, and this holds even for the pairs with their free quasi-free states. The second question concerns the addition of an atom at zero. The two pairs are not pointed isomorphic, since the centralizer of the free quasi-free state is trivial for the first one and contains a diffuse abelian algebra for the second one, as observed in \cite[slide 13/17]{Vae16} (see Remark \ref{rem:atom}); the question for the factors is not addressed here. In \cite[p.~1]{Shl03}, Shlyakhtenko pointed out that it was unknown in general whether the multiplicity function matters, and \cite[Theorem 1(a) p.~2]{Shl03} shows that it does in the presence of an atom at zero (see Proposition \ref{prop:atom}). When the atoms of $\mu$ generate a nontrivial subgroup $\Lambda$ of $\R$, \cite[Theorem 4.1 p.~9]{HSV} gives a state-preserving isomorphism $\Gamma(\mu,m)'' \simeq \Gamma(\mu*\delta_\Lambda,+\infty)''$, so that the multiplicity function does not matter in that case either. Theorem \ref{thm:classification} concerns the opposite case, in which $\mu$ has no atoms at all and is absolutely continuous.
\end{remark}

\begin{remark}
\normalfont
\label{rem:priority}
If the full dual actions on the continuous cores of $\cal{P}_1$ and $\cal{P}_\infty$ are cocycle conjugate, with the same parametrization of $\R$, then $\cal{P}_1 \simeq \cal{P}_\infty$ as abstract factors. We explain the evidence in the literature for this hypothesis and the precise implication that one can draw from it. An isomorphism of the two cores alone does not supply such an intertwining of the actions. By \cite[Th\'eor\`eme 3.3 p.~937-15]{Vae04}, which reports results of Shlyakhtenko, the continuous core of $\Gamma(H_\R,U_t)''$ is isomorphic to $\L(\mathbb{F}_\infty) \otvn \B(\ell^2)$ when $(H_\R,U_t)$ is a finite or infinite multiple of the regular representation of $\R$, that is for the translation models $\cal{P}_m$; this theorem is attributed there to \cite{Shl98} and \cite{Shl04}. The identification of the core in \cite[Theorem 5.2 p.~14]{Shl04} is stated for the $n$-fold reduced free product of $(\cal{P}_1,\varphi_1)$ with itself, for every $n \geq 1$ and for $n = \infty$, that is for all the translation models (Lemma \ref{lem:sheet-free}); for infinite multiplicity it is attributed to \cite[Theorem 5.2 p.~14]{Shl04} in \cite[p.~160]{Vae05}. The sentence following \cite[Th\'eor\`eme 3.3]{Vae04} states that in \cite{Shl98} the dual action on this core, for the regular representation itself, is identified with the trace-scaling action constructed by R\u{a}dulescu \cite{Rad92}; this is restated in \cite[Example 2.1(3) p.~8]{CN26}. In the proof of \cite[Theorem 3.6(c) p.~160]{Vae05}, for the infinite multiple of the regular representation, it is stated that the model of the continuous core given in \cite[Theorem 5.2]{Shl04} corresponds to R\u{a}dulescu's model and that the dual action is precisely R\u{a}dulescu's trace-scaling action. If these two identifications are conjugacies, or even cocycle conjugacies, of the full dual actions of $\R$, then the crossed products of the two cores by their dual actions are isomorphic \cite[Proposition X.2.5 p.~263]{Tak2}, and Takesaki's duality theorem \cite[Theorem X.2.3(iii)]{Tak2}, which identifies the crossed product of the core by the dual action with the original algebra tensored with $\B(\L^2(\R))$, gives $\cal{P}_1 \otvn \B(\ell^2) \simeq \cal{P}_\infty \otvn \B(\ell^2)$, since $\B(\L^2(\R)) \simeq \B(\ell^2)$. This implies $\cal{P}_1 \simeq \cal{P}_\infty$, because every factor $\cal{M}$ of type $\mathrm{III}$ with separable predual, acting on a Hilbert space $H$, satisfies $\cal{M} \simeq \cal{M} \otvn \B(\ell^2)$; this applies to $\cal{P}_1$ and $\cal{P}_\infty$ by Lemma \ref{lem:lebesgue-sheets}. Indeed, $\cal{M}$ is $\sigma$-finite and every nonzero projection of $\cal{M}$ is infinite, so any two nonzero projections of $\cal{M}$ are equivalent \cite[Proposition V.1.39 p.~304]{Tak1}. Choose a projection $e \in \cal{M}$ with $e \neq 0,1$ and an isometry $s \in \cal{M}$ with $ss^* = 1-e$. The projections $p_n \ov{\mathrm{def}}{=} s^nes^{*n}$, $n \geq 0$, are nonzero, since $s^{*n}p_ns^n = e$, and mutually orthogonal, since for $m < n$ we have $p_n \leq s^ns^{*n} \leq s^{m+1}s^{*(m+1)} = s^m(1-e)s^{*m}$, which is orthogonal to $p_m$. Replacing $p_0$ by $p_0+1-\sum_{n \geq 0}p_n$, we get mutually orthogonal nonzero projections with $\sum_np_n = 1$. Choose $v_n \in \cal{M}$ with $v_n^*v_n = 1$ and $v_nv_n^* = p_n$. Then $v_m^*v_n = \delta_{m,n}1$, and $V(\xi \ot \delta_n) \ov{\mathrm{def}}{=} v_n\xi$ defines a unitary $V \co H \ot \ell^2 \to H$. For $y' \in \cal{M}'$, the operator $V^*y'V$ has the matrix entries $v_m^*y'v_n = y'v_m^*v_n = \delta_{m,n}y'$, so $V^*\cal{M}'V = \cal{M}' \ot 1$. Taking commutants, $V^*\cal{M}V = (\cal{M}' \ot 1)' = \cal{M} \otvn \B(\ell^2)$, and $x \mapsto V^*xV$ is the required isomorphism. We have not been able to check the original sources \cite{Rad92} and \cite{Shl98} on this point, and we claim no priority for the abstract isomorphism of the translation models. Such identifications do not by themselves give a pointed isomorphism: an isomorphism of crossed products which conjugates the dual actions may be composed with the inner automorphism of a unitary of the fixed point algebra, which can change the state. Indeed, a unitary $u$ in the fixed point algebra is fixed by every dual automorphism, so $\mathrm{Ad}(u)$ commutes with the dual action. Under the identification of the fixed point algebra with the original factor, the state changes if $u$ is outside its centralizer. Such a unitary exists since invariance under every inner automorphism would make the state tracial. Our proofs do not use these identifications. What Theorems \ref{thm:iso} and \ref{thm:classification} add, to our knowledge, is the preservation of the vacuum states, a direct proof on the Fock space, and the case of an arbitrary absolutely continuous measure and multiplicity, such as $\lambda|_{[-a,a]}$, for which we are not aware of an identification of the dual action in the literature; the dependence of $\Gamma(\lambda|_{[-a,a]},m)''$ on $a$ and $m$ is among the open cases listed in \cite[slide 13/17]{Vae16}.
\end{remark}

\begin{remark}
\normalfont
\label{rem:preserved}
Let $\Theta \co (\cal{M}_1,\varphi_1) \to (\cal{M}_2,\varphi_2)$ be a pointed isomorphism, for instance one given by Theorem \ref{thm:classification}. By Lemma \ref{lem:gns-intertwine}, the unitary $U_\Theta$ intertwines the modular operators and conjugations, and $\Theta$ intertwines the modular groups. Consequently the unitary $1 \ot U_\Theta$ from $\L^2(\R;\L^2(\cal{M}_1,\varphi_1))$ onto $\L^2(\R;\L^2(\cal{M}_2,\varphi_2))$ maps the comparison space $\cal{C}_1$ of Subsection \ref{subsec:core} onto $\cal{C}_2$, sending $b$ to $\Theta(b)$ and $\lambda_t$ to $\lambda_t$, commutes with $Y$ and with the operators $\e^{\i sY}$, and preserves the vacuum-valued functions, hence the functions $k_X$ of \eqref{eq:kX} and the traces $\tau$. Theorem \ref{thm:classification} thus gives isomorphisms of the comparison spaces which respect the distinguished copies of the algebras, the groups $(\lambda_t)$ and the traces. A pointed isomorphism maps the centralizer of $\varphi_1$ onto that of $\varphi_2$; all centralizers occurring in Theorem \ref{thm:classification} are trivial by Lemma \ref{lem:lebesgue-sheets}.
\end{remark}

\begin{remark}
\normalfont
\label{rem:first-chaos}
The isomorphisms of Theorem \ref{thm:classification} need not, and in general cannot, map the one-particle space onto the one-particle space. For instance, let $\Theta$ be a pointed isomorphism from $(\Gamma(\lambda|_{[-1,1]},1)'',\varphi)$ onto $(\cal{P}_\infty,\varphi_\infty)$. If $U_\Theta$ mapped the one-particle space $\L^2([-1,1])$ onto the one-particle space $\L^2(\R,E_\infty)$, then by Lemma \ref{lem:gns-intertwine} its restriction would intertwine the restrictions of the modular groups, which are the multiplications by $\e^{\i ts}$ on these spaces by \eqref{eq:modular-fock}; this is impossible since the corresponding spectral measures, the Lebesgue measure on $[-1,1]$ and the Lebesgue measure on $\R$, are not equivalent. This is consistent with Remark \ref{rem:lift-structure}: the lifted operations transform a letter together with a reserve vector and do not preserve tensor degrees.
\end{remark}

\begin{example}
\normalfont
\label{example:sheets}
The proof of Theorem \ref{thm:classification} uses only a bounded piece $E$ of positive measure of one sheet with $0 < \int_E\e^s\d s < 1$, and a remainder of positive measure. No assumption on interiors, closed supports or boundedness of the multiplicity is involved. For the measure $\lambda|_{[-1,1]}$ one may take $E = (0,\tfrac{1}{4})$, of mass $\e^{\frac{1}{4}}-1 < 1$. For $\lambda|_{[-2,-1] \cup [1,2]}$ one may take $E = (1,\tfrac{9}{8})$, of mass $\e(\e^{\frac{1}{8}}-1) < 1$, using $\e < 3$ and $\e^x \leq \tfrac{1}{1-x}$ for $0 \leq x < 1$. If $K \subset \R$ is a symmetric compact set with empty interior and positive measure, Lemma \ref{lem:small-piece}, applied to $\Sigma_0 = K$, gives a piece $E \subset K \cap (0,\infty)$ with $0 < \int_E\e^s\d s < 1$. For the unbounded even multiplicity $m(s) \ov{\mathrm{def}}{=} n$ for $n-1 \leq |s| < n$, $n \geq 1$, together with the finite measure $\e^{-|s|}\d s$, it suffices to cut the piece in the first sheet. Finally, for the density $w \ov{\mathrm{def}}{=} \e^{-|s|}\one_{\R \setminus K}$, with $K$ as before, the closed support of $w\d s$ is $\R$, but $(\Gamma(w\d s,1)'',\varphi)$ is the free Araki--Woods pair of the sheet $\R \setminus K$, and the missing set $K$ of positive measure plays no role in the proof. All these pairs are pointed isomorphic to $(\cal{P}_\infty,\varphi_\infty)$.
\end{example}


\section{The singular subalgebra and its recovery}
\label{sec:singular}

In this section we attach to every pair a canonical subpair, generated by the elements whose vacuum vectors have a singular spectral measure for the logarithm of the modular operator. We show that this subpair is functorial for expected pointed embeddings, and that in a free Araki--Woods pair it is exactly the free Araki--Woods pair of the singular part of the spectral measure (Theorem~\ref{thm:recover}). In particular the pointed isomorphism class of the singular subpair is an invariant. Deciding when two singular pairs are pointed isomorphic is a separate problem, treated in Section~\ref{sec:rigidity} under an additional assumption on the measure.

\subsection{Singular and absolutely continuous vectors}
\label{subsec:sing-vectors}

We shall use the Lebesgue decomposition of vectors with respect to an arbitrary reference measure, since Section~\ref{sec:rigidity} needs a reference measure other than $\lambda$. Let $T$ be a selfadjoint operator on a Hilbert space $H$, with projection-valued spectral measure $E_T$, and let $\rho$ be a $\sigma$-finite positive Borel measure on $\R$. For $\xi \in H$ we denote by $\nu_\xi(B) = \norm{E_T(B)\xi}^2$ its spectral measure. We say that $\xi$ is \emph{$\rho$-singular} if $\nu_\xi$ and $\rho$ are mutually singular, that is if there exists a Borel set $N \subset \R$ with $\rho(N) = 0$ and $\nu_\xi(\R \setminus N) = 0$, and that $\xi$ is \emph{$\rho$-absolutely continuous} if $\nu_\xi$ is absolutely continuous with respect to $\rho$. We denote by $H_{\sng}^\rho(T)$ and $H_{\ac}^\rho(T)$ the sets of $\rho$-singular and of $\rho$-absolutely continuous vectors. When $\rho = \lambda$ we drop the superscript and speak of singular and absolutely continuous vectors, in accordance with Subsection~\ref{subsec:spectral}.

\begin{lemma}
\label{lem:sing-subspace}
Let $T$, $H$ and $\rho$ be as above.
\begin{enumerate}
\item A vector $\xi \in H$ is $\rho$-singular if and only if there exists a Borel set $N$ with $\rho(N) = 0$ and $E_T(N)\xi = \xi$.
\item The set $H_{\sng}^\rho(T)$ is a closed subspace of $H$, and $H_{\ac}^\rho(T)$ is its orthogonal complement.
\item The orthogonal projection $P_{\sng}^\rho$ onto $H_{\sng}^\rho(T)$ commutes with $E_T(B)$ for every Borel set $B$. In particular both subspaces reduce $T$ and are invariant under every bounded Borel function of $T$.
\item If $P$ is an orthogonal projection on $H$ commuting with every $E_T(B)$, then $\nu_{P\xi} \leq \nu_\xi$ for every $\xi \in H$. Consequently $P$ maps $H_{\sng}^\rho(T)$ into itself and $H_{\ac}^\rho(T)$ into itself.
\item Let $T'$ be a selfadjoint operator on a Hilbert space $H'$ and let $V \co H \to H'$ be a unitary with $VE_T(B) = E_{T'}(B)V$ for every Borel set $B$. Then $\nu_{V\xi} = \nu_\xi$ for $\xi \in H$, and $V$ maps $H_{\sng}^\rho(T)$ onto $H_{\sng}^\rho(T')$ and $H_{\ac}^\rho(T)$ onto $H_{\ac}^\rho(T')$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The measure $\nu_\xi$ is concentrated on $N$ if and only if $\norm{E_T(\R \setminus N)\xi}^2 = 0$, that is if and only if $E_T(N)\xi = \xi$.

2. Let $\xi,\eta \in H_{\sng}^\rho(T)$, with Borel sets $N_1,N_2$ as in the first part, and let $\alpha,\beta \in \Cbb$. The set $N \ov{\mathrm{def}}{=} N_1 \cup N_2$ satisfies $\rho(N) = 0$, and $E_T(N)E_T(N_k) = E_T(N \cap N_k) = E_T(N_k)$ for $k = 1,2$. Hence $E_T(N)\xi = E_T(N)E_T(N_1)\xi = \xi$ and similarly $E_T(N)\eta = \eta$, so that $E_T(N)(\alpha\xi+\beta\eta) = \alpha\xi+\beta\eta$. Thus $H_{\sng}^\rho(T)$ is a linear subspace. If $(\xi_n)_{n \geq 1}$ is a sequence in $H_{\sng}^\rho(T)$ converging to $\xi$, with Borel sets $N_n$ as in the first part, then $N \ov{\mathrm{def}}{=} \bigcup_{n \geq 1}N_n$ satisfies $\rho(N) = 0$ by countable subadditivity, $E_T(N)\xi_n = \xi_n$ for every $n$ as above, and $E_T(N)\xi = \lim_{n \to \infty}E_T(N)\xi_n = \xi$. Hence the subspace is closed.

Let $\eta \in H$. If $\eta$ is orthogonal to $H_{\sng}^\rho(T)$ and $\rho(N) = 0$, then $E_T(N)H \subset H_{\sng}^\rho(T)$ by the first part, since $E_T(N)E_T(N)\zeta = E_T(N)\zeta$; hence $E_T(N)\eta = 0$ and $\nu_\eta(N) = 0$. Thus $\eta$ is $\rho$-absolutely continuous. Conversely, if $\eta$ is $\rho$-absolutely continuous and $\xi$ is $\rho$-singular with a Borel set $N$ as in the first part, then $\nu_\eta(N) = 0$ gives $E_T(N)\eta = 0$ and $\la\eta,\xi\ra = \la\eta,E_T(N)\xi\ra = \la E_T(N)\eta,\xi\ra = 0$.

3. Let $\xi \in H_{\sng}^\rho(T)$ with a Borel set $N$ as in the first part, and let $B$ be a Borel set. Since the spectral projections commute, $E_T(N)E_T(B)\xi = E_T(B)E_T(N)\xi = E_T(B)\xi$, so that $E_T(B)\xi$ is $\rho$-singular. Hence $H_{\sng}^\rho(T)$ is invariant under the selfadjoint operator $E_T(B)$, and so is its orthogonal complement. This means that $P_{\sng}^\rho$ commutes with $E_T(B)$. A closed subspace whose orthogonal projection commutes with the spectral measure reduces $T$ and is invariant under every bounded Borel function of $T$.

4. For every Borel set $B$ we have $\nu_{P\xi}(B) = \norm{E_T(B)P\xi}^2 = \norm{PE_T(B)\xi}^2 \leq \norm{E_T(B)\xi}^2 = \nu_\xi(B)$. Hence $\nu_{P\xi}$ is concentrated on every Borel set on which $\nu_\xi$ is concentrated, and vanishes on every Borel set on which $\nu_\xi$ vanishes.

5. For every Borel set $B$ we have $\nu_{V\xi}(B) = \norm{E_{T'}(B)V\xi}^2 = \norm{VE_T(B)\xi}^2 = \nu_\xi(B)$. Thus $V$ maps $\rho$-singular vectors to $\rho$-singular vectors and $\rho$-absolutely continuous vectors to $\rho$-absolutely continuous vectors, and the same holds for $V^*$, which satisfies $V^*E_{T'}(B) = E_T(B)V^*$.
\end{proof}

For a pair $(\cal{M},\varphi)$ we put
\begin{equation}
\label{eq:L2-sing}
\L^2_{\sng}(\cal{M},\varphi) \ov{\mathrm{def}}{=} H_{\sng}^\lambda(D_\varphi) ,\qquad
\L^2_{\ac}(\cal{M},\varphi) \ov{\mathrm{def}}{=} H_{\ac}^\lambda(D_\varphi) .
\end{equation}
By Lemma~\ref{lem:sing-subspace}, $\L^2(\cal{M},\varphi) = \L^2_{\sng}(\cal{M},\varphi) \oplus \L^2_{\ac}(\cal{M},\varphi)$, both summands reduce $D_\varphi$, and they are invariant under the modular unitaries $\Delta_\varphi^{\i t} = \e^{\i tD_\varphi}$. Since $D_\varphi\Omega = 0$, the spectral measure of the vacuum is the Dirac measure $\delta_0$, so that $\Omega \in \L^2_{\sng}(\cal{M},\varphi)$. We shall also use the following consequence of the relation $J_\varphi D_\varphi J_\varphi = -D_\varphi$. Since $J_\varphi$ is an antiunitary involution, $B \mapsto J_\varphi E_{D_\varphi}(B)J_\varphi$ is a projection-valued measure, and since the variable is real, the selfadjoint operator it defines is $J_\varphi D_\varphi J_\varphi = -D_\varphi$; by uniqueness of the spectral measure, $J_\varphi E_{D_\varphi}(B)J_\varphi = E_{-D_\varphi}(B) = E_{D_\varphi}(-B)$ for every Borel set $B$, hence
\begin{equation}
\label{eq:J-reflects}
\nu_{J_\varphi\xi}(B) = \norm{E_{D_\varphi}(B)J_\varphi\xi}^2 = \norm{J_\varphi E_{D_\varphi}(-B)\xi}^2 = \nu_\xi(-B) ,\qquad \xi \in \L^2(\cal{M},\varphi) .
\end{equation}

\subsection{The singular subalgebra of a pair}
\label{subsec:sigma}

\begin{defi}
\label{def:singular-algebra}
Let $X = (\cal{M},\varphi)$ be a pair. We put
\[
\cal{X}_\varphi \ov{\mathrm{def}}{=} \big\{x \in \cal{M} : x\Omega \in \L^2_{\sng}(\cal{M},\varphi)\big\}
= \big\{x \in \cal{M} : \nu_{x\Omega} \text{ and } \lambda \text{ are mutually singular}\big\} ,
\]
where $\nu_{x\Omega}$ is the spectral measure of $x\Omega$ for $D_\varphi = \log\Delta_\varphi$. We denote by $\Sigma\cal{M}$ the von Neumann subalgebra of $\cal{M}$ generated by $\cal{X}_\varphi$, and we call the pair
\[
\Sigma X \ov{\mathrm{def}}{=} \big(\Sigma\cal{M},\varphi|_{\Sigma\cal{M}}\big)
\]
the \emph{singular subpair} of $X$. We say that $X$ is \emph{singularly generated} if $\Sigma\cal{M} = \cal{M}$. When no confusion can arise we also write $\Sigma X$ for the algebra $\Sigma\cal{M}$.
\end{defi}

The elements of $\cal{X}_\varphi$ will be called the singular elements of the pair. The vacuum vector has spectral measure $\delta_0$, so that $1 \in \cal{X}_\varphi$; the von Neumann algebra generated by $\cal{X}_\varphi$ is therefore unital, and it is the bicommutant of $\cal{X}_\varphi$ once we know that $\cal{X}_\varphi$ is selfadjoint.

\begin{remark}\normalfont
\label{rem:sigma-tracial}
If the modular operator has pure point spectrum, every spectral measure is atomic, hence singular, and $\Sigma X = X$. This applies in particular to tracial pairs, for which $\Delta_\varphi = 1$, $D_\varphi = 0$ and every spectral measure is a multiple of $\delta_0$. The construction is therefore only informative for pairs with a sizeable absolutely continuous modular spectrum, such as the free Araki--Woods pairs considered below.
\end{remark}

\begin{prop}
\label{prop:sigma-intrinsic}
Let $X = (\cal{M},\varphi)$ be a pair.
\begin{enumerate}
\item The set $\cal{X}_\varphi$ is a selfadjoint linear subspace of $\cal{M}$ containing $1$, and $\sigma_t^\varphi(\cal{X}_\varphi) = \cal{X}_\varphi$ for every $t \in \R$. An element $x \in \cal{M}$ belongs to $\cal{X}_\varphi$ if and only if $x^\circ = x-\varphi(x)1$ does. In particular $\Sigma\cal{M}$ is also the von Neumann algebra generated by $\cal{X}_\varphi \cap \cal{M}^\circ$ and $1$.
\item The algebra $\Sigma\cal{M}$ is globally invariant under the modular group $(\sigma_t^\varphi)_{t \in \R}$. Consequently $\Sigma X$ is a pair, and the inclusion $\Sigma X \subset X$ is an expected pointed embedding.
\item Let $\iota \co X \to Y = (\cal{N},\psi)$ be an expected pointed embedding. Then
\[
\iota(\cal{X}_\varphi) = \cal{X}_\psi \cap \iota(\cal{M}) ,\qquad \iota(\Sigma\cal{M}) \subset \Sigma\cal{N} ,
\]
and the restriction of $\iota$ is an expected pointed embedding of $\Sigma X$ into $\Sigma Y$.
\item The construction is idempotent: $\Sigma(\Sigma X) = \Sigma X$.
\item Every pointed isomorphism $\Theta \co X \to Y$ satisfies $\Theta(\Sigma\cal{M}) = \Sigma\cal{N}$, and restricts to a pointed isomorphism $\Sigma X \to \Sigma Y$.
\end{enumerate}
\end{prop}

\begin{proof}
Write $D = D_\varphi$, $J = J_\varphi$ and $E_D$ for the spectral measure of $D$.

1. We have seen that $1 \in \cal{X}_\varphi$. Since $\L^2_{\sng}(\cal{M},\varphi)$ is a linear subspace and $x \mapsto x\Omega$ is linear, $\cal{X}_\varphi$ is a linear subspace of $\cal{M}$. Let $x \in \cal{X}_\varphi$. By \eqref{eq:tomita-vector}, $x\Omega$ belongs to the domain of $\e^{\frac{D}{2}}$ and $x^*\Omega = J\e^{\frac{D}{2}}x\Omega$. By the functional calculus, the spectral measure of $\e^{\frac{D}{2}}x\Omega$ is
\[
\nu_{\e^{\frac{D}{2}}x\Omega}(B) = \norm{E_D(B)\e^{\frac{D}{2}}x\Omega}^2 = \int_B \e^{s}\d\nu_{x\Omega}(s) ,
\]
which is absolutely continuous with respect to $\nu_{x\Omega}$, hence concentrated on any null set on which $\nu_{x\Omega}$ is concentrated. By \eqref{eq:J-reflects}, the spectral measure of $x^*\Omega = J\e^{\frac{D}{2}}x\Omega$ is the image of $\nu_{\e^{\frac{D}{2}}x\Omega}$ under $s \mapsto -s$, which is concentrated on the null set $-N$ whenever $\nu_{\e^{\frac{D}{2}}x\Omega}$ is concentrated on the null set $N$. Hence $x^* \in \cal{X}_\varphi$. For $t \in \R$, $\sigma_t^\varphi(x)\Omega = \e^{\i tD}x\e^{-\i tD}\Omega = \e^{\i tD}x\Omega$, and $\e^{\i tD}$ commutes with $E_D$, so that $\nu_{\sigma_t^\varphi(x)\Omega} = \nu_{x\Omega}$ by the fifth part of Lemma~\ref{lem:sing-subspace}. Thus $\sigma_t^\varphi(\cal{X}_\varphi) \subset \cal{X}_\varphi$ for every $t$, and equality follows by applying this to $-t$. Finally $x^\circ\Omega = x\Omega-\varphi(x)\Omega$ and $\varphi(x)\Omega \in \L^2_{\sng}(\cal{M},\varphi)$, so that $x\Omega$ and $x^\circ\Omega$ are simultaneously singular.

2. Each $\sigma_t^\varphi$ is a normal $*$-automorphism of $\cal{M}$. The inverse image $(\sigma_t^\varphi)^{-1}(\Sigma\cal{M})$ is a von Neumann subalgebra containing $\cal{X}_\varphi$ by the first part, hence contains $\Sigma\cal{M}$, that is $\sigma_t^\varphi(\Sigma\cal{M}) \subset \Sigma\cal{M}$. Applying this to $-t$ gives equality. By Lemma~\ref{lem:expectation}, there exists a normal conditional expectation $\E_{\Sigma}$ from $\cal{M}$ onto $\Sigma\cal{M}$ with $\varphi \circ \E_\Sigma = \varphi$. The algebra $\Sigma\cal{M}$ acts on the separable Hilbert space $\L^2(\cal{M},\varphi)$, hence has separable predual, and $\varphi|_{\Sigma\cal{M}}$ is a faithful normal state. Thus $\Sigma X$ is a pair, and the inclusion is a normal unital injective $*$-homomorphism preserving the states, with the expectation $\E_\Sigma$.

3. Put $\cal{Q} \ov{\mathrm{def}}{=} \iota(\cal{M})$, with vacuum $\Omega_\psi$ of $Y$ and $\L_{\cal{Q}} = \ovl{\cal{Q}\Omega_\psi}$. By assumption there is a normal conditional expectation from $\cal{N}$ onto $\cal{Q}$ preserving $\psi$, so that $\cal{Q}$ is globally invariant under $\sigma^\psi$ by Lemma~\ref{lem:expectation}. By the third part of that lemma, $(\L_{\cal{Q}},\Omega_\psi)$ is a GNS representation of $(\cal{Q},\psi|_{\cal{Q}})$ whose modular operator is the restriction of $\Delta_\psi$, and $\nu_\xi$ is the same for $D_\psi$ and for $D_{\psi|_{\cal{Q}}}$ when $\xi \in \L_{\cal{Q}}$. The map $\iota \co X \to (\cal{Q},\psi|_{\cal{Q}})$ is a pointed isomorphism. Lemma~\ref{lem:gns-intertwine} provides a unitary $U \co \L^2(\cal{M},\varphi) \to \L_{\cal{Q}}$ with $Ux\Omega = \iota(x)\Omega_\psi$ for $x \in \cal{M}$ and $\nu_{U\xi} = \nu_\xi$ for every $\xi$, where the spectral measure of $U\xi$ is computed for $D_{\psi|_{\cal{Q}}}$, equivalently for $D_\psi$. In particular the spectral measure of $x\Omega$ for $D_\varphi$ is the spectral measure of $\iota(x)\Omega_\psi$ for $D_\psi$. This gives $\iota(\cal{X}_\varphi) = \cal{X}_\psi \cap \cal{Q}$.

Since $\iota$ is a normal $*$-isomorphism of $\cal{M}$ onto the von Neumann algebra $\cal{Q}$, whose inverse $\iota^{-1} \co \cal{Q} \to \cal{M}$ is again a normal $*$-isomorphism, the inverse image under $\iota$ or under $\iota^{-1}$ of a von Neumann subalgebra is a von Neumann subalgebra. For a subset $\cal{S}$ of $\cal{M}$, the von Neumann algebra $\iota(W^*(\cal{S})) = (\iota^{-1})^{-1}(W^*(\cal{S}))$ contains $\iota(\cal{S})$, and $\iota^{-1}(W^*(\iota(\cal{S})))$ contains $\cal{S}$, so that $\iota(W^*(\cal{S})) = W^*(\iota(\cal{S}))$, where $W^*(\cdot)$ denotes the generated von Neumann algebra. Hence $\iota(\Sigma\cal{M}) = W^*(\iota(\cal{X}_\varphi)) \subset W^*(\cal{X}_\psi) = \Sigma\cal{N}$.

It remains to produce the expectation. By Lemma~\ref{lem:gns-intertwine} applied to $\iota \co X \to (\cal{Q},\psi|_{\cal{Q}})$ we have $\iota \circ \sigma_t^\varphi = \sigma_t^{\psi|_{\cal{Q}}} \circ \iota$. Moreover $\sigma_t^{\psi|_{\cal{Q}}} = \sigma_t^\psi|_{\cal{Q}}$: for $b \in \cal{Q}$ both $\sigma_t^\psi(b)$ and $\sigma_t^{\psi|_{\cal{Q}}}(b)$ belong to $\cal{Q}$, and both send $\Omega_\psi$ to $\Delta_\psi^{\i t}b\Omega_\psi$ by the third part of Lemma~\ref{lem:expectation}, so that they coincide since $\Omega_\psi$ is separating for $\cal{Q}$. Consequently, by the second part applied to $X$, $\sigma_t^\psi(\iota(\Sigma\cal{M})) = \iota(\sigma_t^\varphi(\Sigma\cal{M})) = \iota(\Sigma\cal{M})$ for every $t \in \R$. By Lemma~\ref{lem:expectation} there is a normal conditional expectation $\E$ from $\cal{N}$ onto $\iota(\Sigma\cal{M})$ with $\psi \circ \E = \psi$. Its restriction to $\Sigma\cal{N} \supset \iota(\Sigma\cal{M})$ is a normal conditional expectation from $\Sigma\cal{N}$ onto $\iota(\Sigma\cal{M})$ preserving $\psi$. The restriction of $\iota$ to $\Sigma\cal{M}$ is normal, unital, injective and preserves the states. This proves the third part.

4. By the second part, the inclusion $\Sigma X \subset X$ is an expected pointed embedding. The third part applied to it gives $\cal{X}_{\varphi|_{\Sigma\cal{M}}} = \cal{X}_\varphi \cap \Sigma\cal{M} = \cal{X}_\varphi$. Hence $\Sigma(\Sigma\cal{M}) = W^*(\cal{X}_\varphi) = \Sigma\cal{M}$.

5. A pointed isomorphism is an expected pointed embedding, the expectation being the identity. The third part applied to $\Theta$ and to $\Theta^{-1}$ gives $\Theta(\Sigma\cal{M}) \subset \Sigma\cal{N}$ and $\Theta^{-1}(\Sigma\cal{N}) \subset \Sigma\cal{M}$.
\end{proof}

The expectation in the third part of Proposition~\ref{prop:sigma-intrinsic} cannot be omitted, and a state-preserving inclusion alone does not even intertwine the modular groups.

\begin{example}\normalfont
\label{ex:no-intertwining}
Let $\cal{M} = \M_2(\Cbb)$ with $\varphi(x) = \Tr(\rho x)$ and $\rho = \diag(\tfrac{2}{3},\tfrac{1}{3})$, and let $\cal{Q}$ be the two-dimensional algebra spanned by $1$ and the flip $F = \left[\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\right]$. Since $\cal{Q}$ is abelian, $\varphi|_{\cal{Q}}$ is a trace, so that its modular group is trivial. On the other hand $\sigma_t^\varphi(x) = \rho^{\i t}x\rho^{-\i t}$, and
\[
\sigma_t^\varphi(F) = \begin{bmatrix} 0 & 2^{\i t} \\ 2^{-\i t} & 0 \end{bmatrix} ,
\]
which belongs to $\cal{Q}$ exactly when its two off-diagonal entries agree, that is when $2^{\i t} \in \{1,-1\}$. In particular, at $t = \frac{\pi}{\log 2}$ the image is $-F$, whereas at $t = \frac{\pi}{2\log 2}$ the off-diagonal entries are $\i$ and $-\i$, so the image lies outside $\cal{Q}$. Thus the state-preserving inclusion $\cal{Q} \subset \cal{M}$ does not intertwine the modular groups, and $\cal{Q}$ is not the range of a $\varphi$-preserving conditional expectation by Lemma~\ref{lem:expectation}.
\end{example}

A second example, showing that the singular subpair itself is not functorial for state-preserving inclusions without a state-preserving conditional expectation, is given in Example~\ref{ex:sigma-not-functorial} below, once the singular subpair of the translation model has been computed.


\subsection{Recovery of the singular part of a free Araki--Woods pair}
\label{subsec:recovery}

\paragraph{The canonical decomposition.} Let $\mu$ be a finite symmetric Borel measure on $\R$ and let $m \co \R \to \{1,2,\ldots\} \cup \{\infty\}$ be an even Borel function. Let $\mu = \mu_\ac+\mu_\sng$ be the Lebesgue decomposition of $\mu$, with $\mu_\ac$ absolutely continuous and $\mu_\sng$ singular with respect to $\lambda$; both are symmetric by uniqueness of the decomposition, since the reflection $s \mapsto -s$ preserves $\lambda$. Either summand may vanish. Choose a Borel null set $N_0$ with $\mu_\sng(\R \setminus N_0) = 0$ and put $N \ov{\mathrm{def}}{=} N_0 \cup (-N_0)$. Then $N$ is a symmetric null set, $\mu_\sng(\R \setminus N) = 0$ and $\mu_\ac(N) = 0$. With $\Sigma_j = \{m \geq j\}$, we have
\begin{equation}
\label{eq:ac-sing-split}
\begin{split}
H_{\mu,\Sigma} &= H_\ac \oplus H_\sng ,\\
H_\ac &\ov{\mathrm{def}}{=} \bigoplus_{j \geq 1}\L^2(\Sigma_j \setminus N,\mu) = \bigoplus_{j \geq 1}\L^2(\Sigma_j,\mu_\ac) ,\qquad
H_\sng \ov{\mathrm{def}}{=} \bigoplus_{j \geq 1}\L^2(\Sigma_j \cap N,\mu) = \bigoplus_{j \geq 1}\L^2(\Sigma_j,\mu_\sng) ,
\end{split}
\end{equation}
since $\mu$ coincides with $\mu_\ac$ on subsets of $\R \setminus N$ and with $\mu_\sng$ on subsets of $N$. Consider the sheet datum $(\mu,\Sigma')$ with $\Sigma' = (\Sigma_j \setminus N)_{j \geq 1} \sqcup (\Sigma_j \cap N)_{j \geq 1}$, whose sheets are symmetric. The unitary $H_{\mu,\Sigma} \to H_{\mu,\Sigma'}$ sending $(f_j)_j$ to $((f_j|_{\Sigma_j \setminus N})_j,(f_j|_{\Sigma_j \cap N})_j)$ commutes with $j$ and with every $h(L)$, including domains, so its second quantization identifies the fields, the algebras and the vacuum states of the two sheet data; we use this identification without further mention. Lemma~\ref{lem:sheet-free}, applied to the partition of its index set into the two families of sheets, shows that the von Neumann subalgebras
\[
\Gamma_\ac \ov{\mathrm{def}}{=} \big\{W(f) : f \in K_{\mu,\Sigma} \cap H_\ac\big\}'' ,\qquad
\Gamma_\sng \ov{\mathrm{def}}{=} \big\{W(f) : f \in K_{\mu,\Sigma} \cap H_\sng\big\}''
\]
of $\Gamma(\mu,m)''$ are free with respect to $\varphi_{\mu,m}$ and generate $\Gamma(\mu,m)''$, and that
\begin{equation}
\label{eq:AS-pairs}
A \ov{\mathrm{def}}{=} (\Gamma_\ac,\varphi_{\mu,m}|_{\Gamma_\ac}) \simeq (\Gamma(\mu_\ac,m)'',\varphi_{\mu_\ac,m}) ,\qquad
S \ov{\mathrm{def}}{=} (\Gamma_\sng,\varphi_{\mu,m}|_{\Gamma_\sng}) \simeq (\Gamma(\mu_\sng,m)'',\varphi_{\mu_\sng,m}) ,
\end{equation}
by isomorphisms sending $W(f)$ to the field of the same vector. Hence $(\Gamma(\mu,m)'',\varphi_{\mu,m}) \simeq A \ast S$, by an isomorphism compatible with the two embeddings. We call $A$ and $S$ the \emph{absolutely continuous} and the \emph{singular part} of the pair; the zero representation gives the scalar pair $(\Cbb,\Id)$. We also write $H_{\mu,\Sigma} = H$ and $K = K_{\mu,\Sigma}$. The projection of $H$ onto $H_\sng$ is the multiplication by $\one_N$, which commutes with $j$ and $\e^{\frac{L}{2}}$; therefore $S_1$ maps $\dom S_1 \cap H_\sng$ onto itself, $K = (K \cap H_\ac) \oplus (K \cap H_\sng)$, and $\dom S_1 \cap H_\sng = (K \cap H_\sng)+\i(K \cap H_\sng)$ is dense in $H_\sng$, by the first part of Lemma~\ref{lem:sheet-model} applied to the sheet datum $(\mu,(\Sigma_j \cap N)_{j \geq 1})$. The same holds with $\ac$ in place of $\sng$. We denote by $\F(H_\sng) = \Cbb\Omega \oplus \bigoplus_{n \geq 1}H_\sng^{\ot n}$ the full Fock space of $H_\sng$, regarded as a subspace of $\F(H)$.

\begin{lemma}
\label{lem:singular-fock}
With the above notation, $\ovl{\Gamma_\sng\Omega} = \F(H_\sng)$, and $\Gamma_\sng$ is globally invariant under the modular group of $\varphi_{\mu,m}$. Every vector of $H_{\epsilon_1} \ot \cdots \ot H_{\epsilon_n} \subset H^{\ot n}$, $n \geq 1$, with $\epsilon_k = \ac$ for at least one $k$, is absolutely continuous for the modular logarithm $D$ of $\varphi_{\mu,m}$. Consequently
\[
\L^2_\sng(\Gamma(\mu,m)'',\varphi_{\mu,m}) \subset \F(H_\sng) .
\]
\end{lemma}

\begin{proof}
For $f \in \dom S_1 \cap H_\sng$, the operators $\ell(f)$ and $\ell(S_1f)^*$ map $\F(H_\sng)$ into itself, so that $\F(H_\sng)$ is invariant under the unital $*$-algebra $\cal{A}_\sng$ generated by the fields $W(f)$, $f \in K \cap H_\sng$. By the Kaplansky density theorem \cite[Theorem II.4.8]{Tak1}, every $x \in \Gamma_\sng$ is the strong limit of a bounded net in $\cal{A}_\sng$, so that $\Gamma_\sng\Omega \subset \F(H_\sng)$. Conversely, for $f_1,\ldots,f_n \in K \cap H_\sng$ the vector $W(f_1) \cdots W(f_n)\Omega$ is $f_1 \ot \cdots \ot f_n$ plus a linear combination of tensors of the same form of smaller degree, as follows from $W(f)\zeta = f \ot \zeta+\ell(f)^*\zeta$ by induction on $n$. Hence all the tensors $f_1 \ot \cdots \ot f_n$ with $f_k \in K \cap H_\sng$ lie in $\ovl{\Gamma_\sng\Omega}$. Since $(K \cap H_\sng)+\i(K \cap H_\sng)$ is dense in $H_\sng$, these tensors are total in $\F(H_\sng)$.

By the fourth part of Lemma~\ref{lem:sheet-model}, $\sigma_t(W(f)) = W(\e^{\i tL}f)$, and $\e^{\i tL}$ maps $K \cap H_\sng$ onto itself, since it commutes with $S_1$ and with $\one_N(L)$. As in the proof of Proposition~\ref{prop:sigma-intrinsic}, $\Gamma_\sng$ is globally invariant.

Let $\eta_k \in H_{\epsilon_k}$, $1 \leq k \leq n$. By \eqref{eq:modular-fock}, $\e^{\i tD}$ acts on $H^{\ot n}$ as $\e^{\i tL} \ot \cdots \ot \e^{\i tL}$, so Lemma~\ref{lem:spectral-tensor} shows that the spectral measure of $\eta_1 \ot \cdots \ot \eta_n$ for $D$ is $\nu_{\eta_1} * \cdots * \nu_{\eta_n}$, where $\nu_{\eta_k}(B) = \norm{\one_B(L)\eta_k}^2$. If $\eta_k \in H_\ac$, then $\nu_{\eta_k}(B) = \sum_j\int_{B \cap \Sigma_j}|(\eta_k)_j|^2\d\mu_\ac$, which vanishes on null sets since $\mu_\ac \ll \lambda$. By Lemma~\ref{lem:spectral-tensor} the convolution is then absolutely continuous. The closed span of these simple tensors is $H_{\epsilon_1} \ot \cdots \ot H_{\epsilon_n}$, which is therefore contained in the closed subspace $\L^2_\ac(\Gamma(\mu,m)'',\varphi_{\mu,m})$ of Lemma~\ref{lem:sing-subspace}. The orthogonal complement in $\F(H)$ of all these subspaces is $\F(H_\sng)$, and singular vectors are orthogonal to absolutely continuous ones, which gives the last assertion.
\end{proof}

\begin{thm}
\label{thm:recover}
Let $\mu = \mu_\ac+\mu_\sng$ and $m$ be as above, and let $(\cal{M},\varphi) = (\Gamma(\mu,m)'',\varphi_{\mu,m})$. Then
\[
\Sigma\cal{M} = \Gamma_\sng .
\]
In particular the singular subpair of $(\cal{M},\varphi)$ is the singular part $S \simeq (\Gamma(\mu_\sng,m)'',\varphi_{\mu_\sng,m})$. If $(\cal{M}_k,\varphi_k) = (\Gamma(\mu_k,m_k)'',\varphi_{\mu_k,m_k})$, $k = 1,2$, are two such pairs with singular parts $S_k = (\Gamma_{\sng,k},\varphi_k|_{\Gamma_{\sng,k}})$, then every pointed isomorphism $\Theta \co (\cal{M}_1,\varphi_1) \to (\cal{M}_2,\varphi_2)$ satisfies $\Theta(\Gamma_{\sng,1}) = \Gamma_{\sng,2}$ and restricts to a pointed isomorphism $S_1 \to S_2$.
\end{thm}

\begin{proof}
\emph{The inclusion $\Sigma\cal{M} \subset \Gamma_\sng$.} Let $x \in \cal{X}_\varphi$. By Lemma~\ref{lem:singular-fock}, $x\Omega \in \L^2_\sng(\cal{M},\varphi) \subset \F(H_\sng) = \ovl{\Gamma_\sng\Omega}$. Since $\Gamma_\sng$ is globally invariant under $\sigma^\varphi$, Lemma~\ref{lem:expectation} provides a $\varphi$-preserving normal conditional expectation onto $\Gamma_\sng$, and its second part gives $x \in \Gamma_\sng$. Indeed, denoting this expectation by $\E_\sng$ and the orthogonal projection onto $\F(H_\sng)$ by $e_\sng$, we have $\E_\sng(x)\Omega \ov{\eqref{eq:expectation-projection}}{=} e_\sng x\Omega = x\Omega$. The separating property of $\Omega$ gives $\E_\sng(x) = x$. Hence $\cal{X}_\varphi \subset \Gamma_\sng$ and $\Sigma\cal{M} \subset \Gamma_\sng$.

\emph{The inclusion $\Gamma_\sng \subset \Sigma\cal{M}$.} Let $f \in K \cap H_\sng$. Then $W(f)\Omega = f$ lies in the one-particle space, on which $D$ acts as $L$ by \eqref{eq:modular-fock}, and its spectral measure $\nu_f(B) = \sum_j\int_{B \cap \Sigma_j}|f_j|^2\d\mu_\sng$ is concentrated on the null set $N$. Hence $W(f) \in \cal{X}_\varphi$. These fields generate $\Gamma_\sng$, so that $\Gamma_\sng \subset \Sigma\cal{M}$.

The identification of $S$ is \eqref{eq:AS-pairs}, and the last assertion follows from the fifth part of Proposition~\ref{prop:sigma-intrinsic}.
\end{proof}

The proof shows that all singular vectors, including those of the form $x\Omega$, lie in the Fock space of the singular letters. The space $\L^2_\sng(\cal{M},\varphi)$ may nevertheless be strictly smaller than $\F(H_\sng)$, because a tensor product of singular letters can have an absolutely continuous spectral measure, see the first part of Proposition~\ref{prop:separating-example}. The recovery of the subalgebra $\Gamma_\sng$ is not affected, since it is generated by its letters, which are singular.

\begin{cor}
\label{cor:ac-bit}
Let $(\cal{M},\varphi) = (\Gamma(\mu,m)'',\varphi_{\mu,m})$ with $\mu = \mu_\ac+\mu_\sng$ as above.
\begin{enumerate}
\item $\Sigma\cal{M} = \cal{M}$ if and only if $\mu_\ac = 0$.
\item $\Sigma\cal{M} = \Cbb 1$ if and only if $\mu_\sng = 0$. In particular $\Sigma\cal{P}_m = \Cbb 1$ for the translation models $(\cal{P}_m,\varphi_m)$, $1 \leq m \leq \infty$.
\end{enumerate}
Consequently, among the free Araki--Woods pairs, the property $\mu_\ac \neq 0$ is invariant under pointed isomorphisms: it is the property $\Sigma\cal{M} \neq \cal{M}$, which is invariant by the fifth part of Proposition~\ref{prop:sigma-intrinsic}.
\end{cor}

\begin{proof}
Recall that $\Sigma_1 = \R$, since $m \geq 1$.

1. If $\mu_\ac = 0$, then $H_\ac = \{0\}$ and $\Gamma_\sng = \cal{M}$. If $\mu_\ac \neq 0$, then $H_\ac = \bigoplus_j\L^2(\Sigma_j,\mu_\ac) \neq \{0\}$, so the dense subspace $(K \cap H_\ac)+\i(K \cap H_\ac)$ of $H_\ac$ contains a nonzero vector, and $K \cap H_\ac$ contains a nonzero $f$. The vector $W(f)\Omega = f \in H_\ac$ is nonzero and orthogonal to $\F(H_\sng) = \ovl{\Gamma_\sng\Omega}$. Hence $W(f) \notin \Gamma_\sng = \Sigma\cal{M}$, whereas $W(f) \in \cal{M}$.

2. If $\mu_\sng = 0$, then $H_\sng = \{0\}$ and $\Gamma_\sng = \Cbb 1$. If $\mu_\sng \neq 0$, the same argument gives a nonzero $f \in K \cap H_\sng$, and $W(f) \in \Gamma_\sng$ is not a scalar, since $W(f)\Omega = f$ is nonzero and orthogonal to $\Omega$. The translation models are of the form $\Gamma(\mu,m)''$ with $\mu$ equivalent to $\lambda$ by Subsection~\ref{subsec:lebesgue-sheets}, so that $\mu_\sng = 0$; alternatively, Lemma~\ref{lem:lebesgue-sheets} shows directly that every vector orthogonal to $\Omega$ is absolutely continuous.

The last assertion follows from the first part: a pointed isomorphism $\Theta \co (\cal{M}_1,\varphi_1) \to (\cal{M}_2,\varphi_2)$ satisfies $\Theta(\Sigma\cal{M}_1) = \Sigma\cal{M}_2$ by the fifth part of Proposition~\ref{prop:sigma-intrinsic}, so that $\Sigma\cal{M}_1 = \cal{M}_1$ if and only if $\Sigma\cal{M}_2 = \cal{M}_2$.
\end{proof}

\begin{example}\normalfont
\label{ex:sigma-not-functorial}
The singular subpair is not functorial for state-preserving inclusions without a state-preserving conditional expectation. Let $(\cal{P}_m,\varphi_m)$ be a translation model. Since $\cal{P}_m \neq \Cbb 1$, it contains a selfadjoint element which is not a scalar, hence a spectral projection $p \notin \{0,1\}$ of this element, and $0 < \varphi_m(p) < 1$ by faithfulness. The algebra $\cal{Q} = \Cbb p+\Cbb(1-p)$ is abelian, so the restricted state is a trace, and $\Sigma(\cal{Q},\varphi_m|_{\cal{Q}}) = (\cal{Q},\varphi_m|_{\cal{Q}})$ by Remark~\ref{rem:sigma-tracial}. On the other hand $\Sigma\cal{P}_m = \Cbb 1$ by Corollary~\ref{cor:ac-bit}. Thus the inclusion of $(\cal{Q},\varphi_m|_{\cal{Q}})$ into $(\cal{P}_m,\varphi_m)$ is a normal unital state-preserving embedding which does not map the singular subpair into the singular subpair. By the third part of Proposition~\ref{prop:sigma-intrinsic}, $\cal{Q}$ is not the range of a $\varphi_m$-preserving conditional expectation. There is nevertheless a faithful normal conditional expectation onto $\cal{Q}$. Indeed, putting $p_1 = p$ and $p_2 = 1-p$, the map
\[
x \mapsto \sum_{j=1}^2\frac{\varphi_m(p_jxp_j)}{\varphi_m(p_j)}p_j
\]
is normal, positive, unital and fixes $\cal{Q}$ pointwise. It is $\cal{Q}$-bimodular since each $p_j$ is a minimal projection in $\cal{Q}$. For $x \geq 0$ in its kernel both $p_jxp_j$ vanish by faithfulness, whence $x^{\frac{1}{2}}p_j = 0$ for both $j$ and $x = 0$.
\end{example}

\begin{remark}\normalfont
\label{rem:recover-precedent}
The idea of forcing generators into a canonical subalgebra by spectral disjointness already appears in the proof of \cite[Theorem 7.1 p.~18]{HSV}: there, a state-preserving isomorphism is first obtained from \cite[Theorem A p.~2]{HSV}, and the generators of the source are shown to lie in a canonical subalgebra of the target because their spectral measure is singular with respect to the measures $\eta^{*k}$, $k \geq 2$, which describe the modular spectrum on the orthogonal complement of that subalgebra. Theorem~\ref{thm:recover} applies the same mechanism with the dichotomy singular/absolutely continuous with respect to Lebesgue measure, to every pointed isomorphism, without requiring atoms (it applies to atomic and to continuous singular parts alike). Concerning embeddings into absolutely continuous models, Hayes, Jekel, Kunnawalkam Elayavalli and Nelson proved that, when the singular part of the representation has real dimension at least two, the free Araki--Woods algebra does not even embed with expectation into a free Araki--Woods algebra associated with a representation on a separable Hilbert space with absolutely continuous spectral measure \cite[Corollary 6.2(i) p.~30]{HJKN}.
\end{remark}


\section{Free products and the mixed classification}
\label{sec:free}

We compute the modular data of a reduced free product on its word spaces, prove that the singular subpair of a free product is the free product of the singular subpairs (Theorem~\ref{thm:free-sigma}), and deduce the classification of mixed free Araki--Woods pairs relative to their singular parts (Theorem~\ref{thm:mixed}) together with several absorption and cancellation statements. We use the notation of Subsection~\ref{subsec:free-products}: $(\cal{M},\varphi) = \ast_{i \in I}(\cal{M}_i,\varphi_i)$ acts on the free product Hilbert space $H$ of \eqref{eq:free-product-space}, with vacuum $\Omega$, embeddings $\lambda_i$, and word spaces $K_{i_1} \ot \cdots \ot K_{i_n}$, where $K_i = \L^2(\cal{M}_i,\varphi_i) \ominus \Cbb\Omega_i$. For a word index $w = (i_1,\ldots,i_n) \in \cal{W}_n(I)$ we write
\[
H_w \ov{\mathrm{def}}{=} K_{i_1} \ot \cdots \ot K_{i_n} ,\qquad \ovl{w} \ov{\mathrm{def}}{=} (i_n,\ldots,i_1) \in \cal{W}_n(I) ,
\]
and $P_w$ for the orthogonal projection of $H$ onto $H_w$. We denote by $\Delta_i$, $J_i$ and $D_i = \log\Delta_i$ the modular objects of $\varphi_i$ on $H_i = \L^2(\cal{M}_i,\varphi_i)$. Since $\Delta_i^{\i t}\Omega_i = \Omega_i$ and $J_i\Omega_i = \Omega_i$, the subspace $K_i$ reduces $\Delta_i$ and is invariant under $J_i$.

\subsection{Modular theory of reduced free products}
\label{subsec:free-modular}

For the two-component case the formula $\sigma_t^\varphi \circ \lambda_i = \lambda_i \circ \sigma_t^{\varphi_i}$ is classical, see Remark~\ref{rem:free-modular} and the references there. We need more precise information, namely the modular operator on each word space with its domain, because the spectral arguments below are carried out on word spaces. We first isolate a statement on tensor products of positive operators.

\begin{lemma}
\label{lem:tensor-core}
For $1 \leq k \leq n$ let $D_k$ be a selfadjoint operator on a Hilbert space $G_k$ and put $A_k \ov{\mathrm{def}}{=} \e^{D_k}$. Let $D$ be the selfadjoint operator on $G \ov{\mathrm{def}}{=} G_1 \ot \cdots \ot G_n$ with $\e^{\i tD} = \e^{\i tD_1} \ot \cdots \ot \e^{\i tD_n}$ for $t \in \R$, and put $A \ov{\mathrm{def}}{=} \e^{D}$.
\begin{enumerate}
\item If $\xi_k$ belongs to the domain of $A_k^{\frac{1}{2}}$ for $1 \leq k \leq n$, then $\xi_1 \ot \cdots \ot \xi_n$ belongs to the domain of $A^{\frac{1}{2}}$ and $A^{\frac{1}{2}}(\xi_1 \ot \cdots \ot \xi_n) = A_1^{\frac{1}{2}}\xi_1 \ot \cdots \ot A_n^{\frac{1}{2}}\xi_n$.
\item If $\cal{D}_k$ is a core for $A_k^{\frac{1}{2}}$ for $1 \leq k \leq n$, then the algebraic tensor product $\cal{D}_1 \odot \cdots \odot \cal{D}_n$ is a core for $A^{\frac{1}{2}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The operator $D$ exists by Stone's theorem, as in Lemma~\ref{lem:spectral-tensor}. For $r > 0$ let $Q_k^{(r)} \ov{\mathrm{def}}{=} E_{D_k}([-r,r])$ and $Q^{(r)} \ov{\mathrm{def}}{=} Q_1^{(r)} \ot \cdots \ot Q_n^{(r)}$. The operators $B_k^{(r)} \ov{\mathrm{def}}{=} D_kQ_k^{(r)}$ are bounded and selfadjoint, with norm at most $r$, and $\e^{\i tD_k}Q_k^{(r)} = \e^{\i tB_k^{(r)}}Q_k^{(r)}$. The projection $Q^{(r)}$ commutes with every $\e^{\i tD}$, hence with the spectral measure of $D$, and on the range $Q^{(r)}G = Q_1^{(r)}G_1 \ot \cdots \ot Q_n^{(r)}G_n$ we have
\[
\begin{aligned}
\e^{\i tD}|_{Q^{(r)}G} &= \e^{\i tB_1^{(r)}}|_{Q_1^{(r)}G_1} \ot \cdots \ot \e^{\i tB_n^{(r)}}|_{Q_n^{(r)}G_n} = \e^{\i tB^{(r)}} , \\
\quad
B^{(r)} &\ov{\mathrm{def}}{=} \sum_{k=1}^{n}1 \ot \cdots \ot B_k^{(r)}|_{Q_k^{(r)}G_k} \ot \cdots \ot 1 ,
\end{aligned}
\]
since the $n$ summands of $B^{(r)}$ are commuting bounded selfadjoint operators. Differentiating at $t = 0$ in norm shows that the restriction of $D$ to the reducing subspace $Q^{(r)}G$ is the bounded operator $B^{(r)}$, of norm at most $nr$. Consequently, on $Q^{(r)}G$,
\begin{equation}
\label{eq:truncated-factor}
A^{\frac{1}{2}}|_{Q^{(r)}G} = \e^{\frac{1}{2}B^{(r)}} = \e^{\frac{1}{2}B_1^{(r)}}|_{Q_1^{(r)}G_1} \ot \cdots \ot \e^{\frac{1}{2}B_n^{(r)}}|_{Q_n^{(r)}G_n} = A_1^{\frac{1}{2}}|_{Q_1^{(r)}G_1} \ot \cdots \ot A_n^{\frac{1}{2}}|_{Q_n^{(r)}G_n} ,
\end{equation}
a bounded operator, where we used that the exponential of a sum of commuting bounded operators is the product of the exponentials. The projections $Q_k^{(r)}$ converge strongly to $1$ as $r \to \infty$. A telescoping argument shows that $Q^{(r)}(\zeta_1 \ot \cdots \ot \zeta_n) \to \zeta_1 \ot \cdots \ot \zeta_n$ for simple tensors, and since $\norm{Q^{(r)}} \leq 1$ we get $Q^{(r)} \to 1$ strongly on $G$.

1. Put $\xi \ov{\mathrm{def}}{=} \xi_1 \ot \cdots \ot \xi_n$. By \eqref{eq:truncated-factor}, $A^{\frac{1}{2}}Q^{(r)}\xi = Q_1^{(r)}A_1^{\frac{1}{2}}\xi_1 \ot \cdots \ot Q_n^{(r)}A_n^{\frac{1}{2}}\xi_n$, which converges to $A_1^{\frac{1}{2}}\xi_1 \ot \cdots \ot A_n^{\frac{1}{2}}\xi_n$ as $r \to \infty$, again by telescoping. Since $Q^{(r)}\xi \to \xi$ and $A^{\frac{1}{2}}$ is closed, the first assertion follows.

2. For $\zeta$ in the domain of $A^{\frac{1}{2}}$ we have $Q^{(r)}\zeta \to \zeta$ and $A^{\frac{1}{2}}Q^{(r)}\zeta = Q^{(r)}A^{\frac{1}{2}}\zeta \to A^{\frac{1}{2}}\zeta$, so that $\bigcup_{r > 0}Q^{(r)}G$ is a core. On $Q^{(r)}G$ the operator $A^{\frac{1}{2}}$ is bounded, so the algebraic tensor product of the spaces $Q_k^{(r)}G_k$, which is dense in $Q^{(r)}G$, is dense in $Q^{(r)}G$ for the graph norm of $A^{\frac{1}{2}}$. It therefore suffices to approximate, in this graph norm, a simple tensor $\eta_1 \ot \cdots \ot \eta_n$ with $\eta_k \in Q_k^{(r)}G_k$ by elements of $\cal{D}_1 \odot \cdots \odot \cal{D}_n$. Each $\eta_k$ is in the domain of $A_k^{\frac{1}{2}}$, so there are $\delta_k^{(p)} \in \cal{D}_k$ with $\delta_k^{(p)} \to \eta_k$ and $A_k^{\frac{1}{2}}\delta_k^{(p)} \to A_k^{\frac{1}{2}}\eta_k$ as $p \to \infty$. By the first part, $A^{\frac{1}{2}}$ acts factorwise on the simple tensors $\delta_1^{(p)} \ot \cdots \ot \delta_n^{(p)}$ and $\eta_1 \ot \cdots \ot \eta_n$, and the telescoping identity
\[
\bigotimes_{k=1}^{n}a_k-\bigotimes_{k=1}^{n}b_k
= \sum_{k=1}^{n}a_1 \ot \cdots \ot a_{k-1} \ot (a_k-b_k) \ot b_{k+1} \ot \cdots \ot b_n ,
\]
applied with $a_k = A_k^{\frac{1}{2}}\delta_k^{(p)}$, $b_k = A_k^{\frac{1}{2}}\eta_k$ and with $a_k = \delta_k^{(p)}$, $b_k = \eta_k$, shows the convergence in graph norm.
\end{proof}

\begin{prop}
\label{prop:free-modular}
Let $(\cal{M},\varphi) = \ast_{i \in I}(\cal{M}_i,\varphi_i)$ be a free product of finitely or countably many pairs. For $w = (i_1,\ldots,i_n) \in \cal{W}_n(I)$, let $\Delta_w$ be the positive selfadjoint operator on $H_w$ with $\Delta_w^{\i t} = \Delta_{i_1}^{\i t}|_{K_{i_1}} \ot \cdots \ot \Delta_{i_n}^{\i t}|_{K_{i_n}}$ for $t \in \R$, and let $J_w \co H_w \to H_{\ovl{w}}$ be the antiunitary operator with $J_w(\xi_1 \ot \cdots \ot \xi_n) = J_{i_n}\xi_n \ot \cdots \ot J_{i_1}\xi_1$.
\begin{enumerate}
\item The modular operator of $\varphi$ is $\Delta_\varphi = 1 \oplus \bigoplus_w\Delta_w$, where $1$ acts on $\Cbb\Omega$, and the modular conjugation is $J_\varphi = J_\emptyset \oplus \bigoplus_w J_w$, where $J_\emptyset(c\Omega) = \ovl{c}\Omega$. In particular every word space $H_w$ reduces $D_\varphi$.
\item For $\xi_k \in K_{i_k}$, $1 \leq k \leq n$, the spectral measure of $\xi_1 \ot \cdots \ot \xi_n$ for $D_\varphi$ is the convolution $\nu_{\xi_1} * \cdots * \nu_{\xi_n}$, where $\nu_{\xi_k}$ is the spectral measure of $\xi_k$ for $D_{i_k}$.
\item For every $i \in I$ and $t \in \R$ we have $\sigma_t^\varphi \circ \lambda_i = \lambda_i \circ \sigma_t^{\varphi_i}$. Consequently $\lambda_i \co (\cal{M}_i,\varphi_i) \to (\cal{M},\varphi)$ is an expected pointed embedding.
\end{enumerate}
\end{prop}

\begin{proof}
1. Let $\Delta$ and $J$ denote the operators in the statement; $J$ is an antiunitary involution of $H$, since $J_{\ovl{w}}J_w$ is the identity of $H_w$, and $T \ov{\mathrm{def}}{=} J\Delta^{\frac{1}{2}}$ is a closed antilinear operator. More explicitly, writing $\zeta = c\Omega+\sum_w\zeta_w$ with $\zeta_w \in H_w$, we have $\zeta \in \dom T$ exactly when $\zeta_w \in \dom \Delta_w^{\frac{1}{2}}$ for every $w$ and $\sum_w\norm{\Delta_w^{\frac{1}{2}}\zeta_w}^2 < \infty$. In this case $T\zeta = \ovl{c}\Omega+\sum_w J_w\Delta_w^{\frac{1}{2}}\zeta_w$, with the term indexed by $w$ in $H_{\ovl{w}}$. Distinct words have distinct reversals, so these terms are orthogonal. Let $\cal{A}$ be the linear span of $1$ and of the products $\lambda_{i_1}(x_1) \cdots \lambda_{i_n}(x_n)$ with $(i_1,\ldots,i_n) \in \cal{W}_n(I)$ and $x_k \in \cal{M}_{i_k}^\circ$. Writing every element of $\cal{M}_i$ as a scalar plus a centered element and multiplying consecutive factors from the same component, one sees that $\cal{A}$ is the unital $*$-algebra generated by $\bigcup_i\lambda_i(\cal{M}_i)$; it is $\sigma$-weakly dense in $\cal{M}$.

\emph{Step 1: $S_\varphi \subset T$.} Let $y = \lambda_{i_1}(x_1) \cdots \lambda_{i_n}(x_n)$ be as above. By the first part of Lemma~\ref{lem:free-product}, $y\Omega = x_1\Omega_{i_1} \ot \cdots \ot x_n\Omega_{i_n} \in H_w$. Each $x_k\Omega_{i_k}$ belongs to the domain of $\Delta_{i_k}^{\frac{1}{2}}$, and $J_{i_k}\Delta_{i_k}^{\frac{1}{2}}x_k\Omega_{i_k} = x_k^*\Omega_{i_k}$, which lies in $K_{i_k}$ since $x_k^*$ is centered. Lemma~\ref{lem:tensor-core}, applied to the restrictions of the operators $D_{i_k}$ to $K_{i_k}$, shows that $y\Omega$ belongs to the domain of $\Delta_w^{\frac{1}{2}}$ with $\Delta_w^{\frac{1}{2}}y\Omega = \Delta_{i_1}^{\frac{1}{2}}x_1\Omega_{i_1} \ot \cdots \ot \Delta_{i_n}^{\frac{1}{2}}x_n\Omega_{i_n}$. Hence
\[
Ty\Omega = J_{i_n}\Delta_{i_n}^{\frac{1}{2}}x_n\Omega_{i_n} \ot \cdots \ot J_{i_1}\Delta_{i_1}^{\frac{1}{2}}x_1\Omega_{i_1}
= x_n^*\Omega_{i_n} \ot \cdots \ot x_1^*\Omega_{i_1}
= \lambda_{i_n}(x_n^*) \cdots \lambda_{i_1}(x_1^*)\Omega = y^*\Omega ,
\]
where we used the first part of Lemma~\ref{lem:free-product} for the alternating word $\ovl{w}$. Also $T\Omega = \Omega$. By antilinearity, $Ty\Omega = y^*\Omega$ for every $y \in \cal{A}$. Let $x \in \cal{M}$. By the Kaplansky density theorem \cite[Theorem II.4.8]{Tak1}, there is a net $(y_\alpha)$ in $\cal{A}$ with $\norm{y_\alpha} \leq \norm{x}$ converging to $x$ in the strong$^*$ topology, so that $y_\alpha\Omega \to x\Omega$ and $Ty_\alpha\Omega = y_\alpha^*\Omega \to x^*\Omega$. Since $T$ is closed, $x\Omega$ belongs to the domain of $T$ and $Tx\Omega = x^*\Omega$. Taking the closure of the graph of $x\Omega \mapsto x^*\Omega$ gives $S_\varphi \subset T$.

\emph{Step 2: $T \subset S_\varphi$.} For $i \in I$ put $\cal{D}_i \ov{\mathrm{def}}{=} \{x\Omega_i : x \in \cal{M}_i^\circ\} \subset K_i$. We claim that $\cal{D}_i$ is a core for the restriction of $\Delta_i^{\frac{1}{2}}$ to $K_i$. Let $\eta \in K_i$ be in the domain of $\Delta_i^{\frac{1}{2}}$. Since $\cal{M}_i\Omega_i$ is a core for $S_{\varphi_i}$, whose squared graph norm is $\norm{\zeta}^2+\norm{\Delta_i^{\frac{1}{2}}\zeta}^2$, there are $z_p \in \cal{M}_i$ with $z_p\Omega_i \to \eta$ and $\Delta_i^{\frac{1}{2}}z_p\Omega_i \to \Delta_i^{\frac{1}{2}}\eta$. Then $\varphi_i(z_p) = \la z_p\Omega_i,\Omega_i\ra \to \la\eta,\Omega_i\ra = 0$, and the centered elements $x_p \ov{\mathrm{def}}{=} z_p-\varphi_i(z_p)1$ satisfy $x_p\Omega_i = z_p\Omega_i-\varphi_i(z_p)\Omega_i \to \eta$ and $\Delta_i^{\frac{1}{2}}x_p\Omega_i = \Delta_i^{\frac{1}{2}}z_p\Omega_i-\varphi_i(z_p)\Omega_i \to \Delta_i^{\frac{1}{2}}\eta$. This proves the claim. By Lemma~\ref{lem:tensor-core}, $\cal{D}_{i_1} \odot \cdots \odot \cal{D}_{i_n}$ is a core for $\Delta_w^{\frac{1}{2}}$, hence for $T|_{H_w} = J_w\Delta_w^{\frac{1}{2}}$, whose graph norm is the same. By the first part of Lemma~\ref{lem:free-product}, this algebraic tensor product is contained in $\cal{A}\Omega$. If $\zeta$ is in the domain of $T$, then $\norm{\zeta}^2+\norm{T\zeta}^2 = \sum_w(\norm{P_w\zeta}^2+\norm{TP_w\zeta}^2)+2|\la\zeta,\Omega\ra|^2$, so $\zeta$ is the limit in graph norm of finite sums of its components, each of which is a graph norm limit of elements of $\cal{A}\Omega$. Since $T$ and $S_\varphi$ coincide on $\cal{A}\Omega$ by Step 1 and $S_\varphi$ is closed, $\zeta$ is in the domain of $S_\varphi$ and $S_\varphi\zeta = T\zeta$.

Thus $S_\varphi = J\Delta^{\frac{1}{2}}$. Since $\Delta^{\frac{1}{2}}$ is positive, selfadjoint and injective, and $J$ is antiunitary, the uniqueness of the polar decomposition gives $\Delta_\varphi = \Delta$ and $J_\varphi = J$.

2. By the first part, $\e^{\i tD_\varphi} = \Delta_\varphi^{\i t}$ acts on $H_w$ as $\Delta_{i_1}^{\i t}|_{K_{i_1}} \ot \cdots \ot \Delta_{i_n}^{\i t}|_{K_{i_n}}$, and Lemma~\ref{lem:spectral-tensor} applies.

3. By the first part, $\Delta_\varphi^{\i t}$ maps $H(l,i)$ onto itself and $\Delta_\varphi^{\i t}V_i = V_i(\Delta_i^{\i t} \ot \Delta_\varphi^{\i t}|_{H(l,i)})$: on vectors $\Omega_i \ot \eta$ this uses $\Delta_i^{\i t}\Omega_i = \Omega_i$, on vectors $\xi \ot \Omega$ with $\xi \in K_i$ it is the definition on words of length one, and on vectors $\xi \ot \eta$ with $\eta$ a word of length at least one not starting with $i$ it is the tensor product formula for the word $\xi \ot \eta$. Hence, for $x \in \cal{M}_i$,
\[
\sigma_t^\varphi(\lambda_i(x)) = \Delta_\varphi^{\i t}V_i(x \ot 1)V_i^*\Delta_\varphi^{-\i t} = V_i(\Delta_i^{\i t}x\Delta_i^{-\i t} \ot 1)V_i^* = \lambda_i(\sigma_t^{\varphi_i}(x)) .
\]
Thus $\lambda_i(\cal{M}_i)$ is globally invariant under $\sigma^\varphi$. Lemma~\ref{lem:expectation} gives a $\varphi$-preserving normal conditional expectation onto $\lambda_i(\cal{M}_i)$, and $\varphi \circ \lambda_i = \varphi_i$ by Lemma~\ref{lem:free-product}.
\end{proof}

The next statement makes precise which subalgebras of the components generate an expected free product inside $(\cal{M},\varphi)$: one subalgebra is chosen for each index.

\begin{prop}
\label{prop:free-subpairs}
Let $(\cal{M},\varphi) = \ast_{i \in I}(\cal{M}_i,\varphi_i)$ be as above. For each $i \in I$ let $\cal{Q}_i \subset \cal{M}_i$ be a single unital von Neumann subalgebra which is globally invariant under $\sigma^{\varphi_i}$, equivalently which is the range of a $\varphi_i$-preserving normal conditional expectation; the choice $\cal{Q}_i = \Cbb 1$ is allowed. Let $\cal{Q} \subset \cal{M}$ be the von Neumann algebra generated by $\bigcup_{i \in I}\lambda_i(\cal{Q}_i)$, and put $L_i \ov{\mathrm{def}}{=} \ovl{\cal{Q}_i\Omega_i} \ominus \Cbb\Omega_i \subset K_i$.
\begin{enumerate}
\item $\cal{Q}$ is globally invariant under $\sigma^\varphi$. Hence there is a unique $\varphi$-preserving normal conditional expectation from $\cal{M}$ onto $\cal{Q}$, and it is faithful.
\item The closed subspace $\L_{\cal{Q}} = \ovl{\cal{Q}\Omega}$ is $\Cbb\Omega \oplus \bigoplus_{n \geq 1}\bigoplus_{(i_1,\ldots,i_n) \in \cal{W}_n(I)}L_{i_1} \ot \cdots \ot L_{i_n}$.
\item There is a unique pointed isomorphism $\ast_{i \in I}(\cal{Q}_i,\varphi_i|_{\cal{Q}_i}) \to (\cal{Q},\varphi|_{\cal{Q}})$ whose composition with the canonical embedding of $\cal{Q}_i$ is the restriction of $\lambda_i$ to $\cal{Q}_i$, for every $i \in I$.
\end{enumerate}
\end{prop}

\begin{proof}
1. By the third part of Proposition~\ref{prop:free-modular}, $\sigma_t^\varphi(\lambda_i(\cal{Q}_i)) = \lambda_i(\sigma_t^{\varphi_i}(\cal{Q}_i)) = \lambda_i(\cal{Q}_i)$. As in the proof of the second part of Proposition~\ref{prop:sigma-intrinsic}, the von Neumann algebra generated by globally invariant sets is globally invariant. Lemma~\ref{lem:expectation} gives the remaining assertions.

2. The subalgebras $\lambda_i(\cal{Q}_i)$ are free with respect to $\varphi$, as subalgebras of the free subalgebras $\lambda_i(\cal{M}_i)$. As in the proof of Proposition~\ref{prop:free-modular}, the unital $*$-algebra $\cal{A}_{\cal{Q}}$ generated by $\bigcup_i\lambda_i(\cal{Q}_i)$ is spanned by $1$ and by the products $\lambda_{i_1}(x_1) \cdots \lambda_{i_n}(x_n)$ with $(i_1,\ldots,i_n) \in \cal{W}_n(I)$ and $x_k \in \cal{Q}_{i_k}^\circ$, and the latter send $\Omega$ to $x_1\Omega_{i_1} \ot \cdots \ot x_n\Omega_{i_n}$. Since $\ovl{\cal{Q}_i\Omega_i} = \Cbb\Omega_i \oplus \ovl{\cal{Q}_i^\circ\Omega_i}$, we have $L_i = \ovl{\cal{Q}_i^\circ\Omega_i}$, and the closure of $\cal{A}_{\cal{Q}}\Omega$ is the subspace displayed in the statement. By the Kaplansky density theorem, every $x \in \cal{Q}$ is a strong limit of a bounded net in $\cal{A}_{\cal{Q}}$, so that $x\Omega$ lies in this closure. Hence $\ovl{\cal{Q}\Omega} = \ovl{\cal{A}_{\cal{Q}}\Omega}$.

3. The pair $(\cal{Q},\varphi|_{\cal{Q}})$ is generated by the free subalgebras $\lambda_i(\cal{Q}_i)$. The third part of Lemma~\ref{lem:free-product} gives a pointed isomorphism from $\ast_i(\lambda_i(\cal{Q}_i),\varphi|_{\lambda_i(\cal{Q}_i)})$ onto $(\cal{Q},\varphi|_{\cal{Q}})$, and the fourth part of the same lemma, applied to the pointed isomorphisms $\lambda_i|_{\cal{Q}_i} \co (\cal{Q}_i,\varphi_i|_{\cal{Q}_i}) \to (\lambda_i(\cal{Q}_i),\varphi|_{\lambda_i(\cal{Q}_i)})$, identifies the first free product with $\ast_i(\cal{Q}_i,\varphi_i|_{\cal{Q}_i})$. Uniqueness holds since the isomorphism is prescribed on generators.
\end{proof}

\begin{remark}\normalfont
\label{rem:one-per-index}
The existence of the expectation in the first part of Proposition~\ref{prop:free-subpairs} is due to Dykema \cite[Proposition 3.3 p.~12]{Dyk97}, whose proof (p.~13) also shows that it is given on alternating products of centered letters by the product of the component expectations. Indeed, if $\E_i^{\cal{Q}}$ is the expectation onto $\cal{Q}_i$, then on $K_i$ the projection onto $L_i$ sends $x_i\Omega_i$ to $\E_i^{\cal{Q}}(x_i)\Omega_i$ for centered $x_i$, by \eqref{eq:expectation-projection}. The second part of Proposition~\ref{prop:free-subpairs} makes the projection on each word space the tensor product of these projections. The formula now follows by applying \eqref{eq:expectation-projection} to the product and using that $\Omega$ is separating. The centering matters. If both chosen subalgebras are scalar and $a$ is a nonzero centered element of the first component, the expectation of $\lambda_1(a^*)\lambda_2(1)\lambda_1(a)$ is $\varphi_1(a^*a)1$, while the product of the three expectations is zero. The restriction to one subalgebra for each index is essential for the third part. If two copies of the same nontrivial subalgebra $\cal{Q}_0 \subset \cal{M}_i$ were used for the same index, the resulting subalgebras $\lambda_i(\cal{Q}_0)$ and $\lambda_i(\cal{Q}_0)$ of $\cal{M}$ could not be free: for a nonzero centered $q \in \cal{Q}_0$, freeness would give $\varphi(\lambda_i(q^*)\lambda_i(q)) = 0$, whereas $\varphi(\lambda_i(q^*q)) = \varphi_i(q^*q) > 0$ by faithfulness. The join of several subalgebras of one component is a subalgebra of that component, and it is the single subalgebra to which the proposition applies.
\end{remark}

\subsection{Entire elements and a twisted trace identity}
\label{subsec:entire}

Let $(\cal{M},\varphi)$ be a pair. An element $a \in \cal{M}$ is \emph{entire} if the function $t \mapsto \sigma_t^\varphi(a)$ extends to a norm-holomorphic function $z \mapsto \sigma_z^\varphi(a)$ on $\Cbb$ \cite[Definition VIII.2.2]{Tak2}. By \cite[Lemma VIII.2.3]{Tak2}, the entire elements form a $*$-subalgebra of $\cal{M}$, with $\sigma_z^\varphi(ab) = \sigma_z^\varphi(a)\sigma_z^\varphi(b)$ and $\sigma_z^\varphi(a)^* = \sigma_{\ovl{z}}^\varphi(a^*)$, and for every $a \in \cal{M}$ and $r > 0$ the element
\begin{equation}
\label{eq:gauss-smoothing}
a_r \ov{\mathrm{def}}{=} \frac{r}{\sqrt{\pi}}\int_{\R}\e^{-r^2t^2}\sigma_t^\varphi(a)\d t ,
\end{equation}
where the integral converges $\sigma$-weakly, is entire. For clarity, the map $f \mapsto \int_\R f(t)\sigma_t^\varphi(a)\d t$ from $\L^1(\R)$ to $\cal{M}$ has norm at most $\norm{a}$, as is seen by pairing with the predual. For real $s$ the translate $\sigma_s^\varphi(a_r)$ is its value at $t \mapsto \frac{r}{\sqrt{\pi}}\e^{-r^2(t-s)^2}$. Replacing $s$ by $z \in \Cbb$ gives an entire $\L^1(\R)$-valued function. On every compact set of $z$ the kernel and its first two derivatives in $z$ are bounded by a constant times $(1+t^2)\e^{-r^2t^2/2}$, so differentiation is valid in $\L^1$ norm. This yields norm analyticity even when $t \mapsto \sigma_t^\varphi(a)$ is only $\sigma$-weakly continuous.

\begin{lemma}
\label{lem:entire}
Let $(\cal{M},\varphi)$ be a pair with vacuum $\Omega$.
\begin{enumerate}
\item If $a \in \cal{M}$ is entire, then $a\Omega$ belongs to the domain of $\Delta_\varphi$ and $\Delta_\varphi a\Omega = \sigma_{-\i}^\varphi(a)\Omega$.
\item If $a \in \cal{M}$ is entire, then $\varphi(az) = \varphi(z\sigma_{-\i}^\varphi(a))$ for every $z \in \cal{M}$.
\item For $a \in \cal{M}$ and $r > 0$ we have $\varphi(a_r) = \varphi(a)$ and $a_r\Omega = g_r(D_\varphi)a\Omega$ with $g_r(s) = \e^{-\frac{s^2}{4r^2}}$. In particular $a_r\Omega \to a\Omega$ as $r \to \infty$, and the vectors $a\Omega$, $a \in \cal{M}^\circ$ entire, are dense in $\L^2(\cal{M},\varphi) \ominus \Cbb\Omega$.
\item If $\iota \co (\cal{N},\psi) \to (\cal{M},\varphi)$ is a normal $*$-homomorphism with $\sigma_t^\varphi \circ \iota = \iota \circ \sigma_t^\psi$ for $t \in \R$, and $b \in \cal{N}$ is entire for $\sigma^\psi$, then $\iota(b)$ is entire for $\sigma^\varphi$ and $\sigma_z^\varphi(\iota(b)) = \iota(\sigma_z^\psi(b))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $D = D_\varphi$, $\Delta = \Delta_\varphi$ and $E_D$ for the spectral measure of $D$.

1. Put $\xi \ov{\mathrm{def}}{=} a\Omega$ and $f(z) \ov{\mathrm{def}}{=} \sigma_z^\varphi(a)\Omega$, an entire $\L^2(\cal{M},\varphi)$-valued function, since $x \mapsto x\Omega$ is bounded and linear. For real $t$, $f(t) = \Delta^{\i t}a\Delta^{-\i t}\Omega = \e^{\i tD}\xi$. Fix $r > 0$ and put $E_r \ov{\mathrm{def}}{=} E_D([-r,r])$. The functions $z \mapsto E_rf(z)$ and $z \mapsto \e^{\i zDE_r}E_r\xi$ are entire, the second one because $DE_r$ is bounded, and they coincide on $\R$. Applying continuous linear functionals and the identity theorem, they coincide on $\Cbb$. At $z = -\i$ we obtain $E_rf(-\i) = \e^{DE_r}E_r\xi$, hence
\[
\int_{[-r,r]}\e^{2s}\d\nu_\xi(s) = \norm{\e^{DE_r}E_r\xi}^2 = \norm{E_rf(-\i)}^2 \leq \norm{f(-\i)}^2 .
\]
Letting $r \to \infty$, monotone convergence gives $\int_{\R}\e^{2s}\d\nu_\xi(s) < \infty$, that is $\xi \in \dom\Delta$, and then $\Delta\xi = \lim_{r \to \infty}E_r\Delta\xi = \lim_{r \to \infty}E_rf(-\i) = f(-\i)$.

2. Let $z \in \cal{M}$. By the first part, $a\Omega \in \dom\Delta$; also $z^*\Omega \in \dom\Delta^{\frac{1}{2}}$ with $J\Delta^{\frac{1}{2}}z^*\Omega = z\Omega$, and $J\Delta^{\frac{1}{2}}a\Omega = a^*\Omega$, where $J = J_\varphi$. Using that $J$ is antiunitary,
\begin{align*}
\varphi(z\sigma_{-\i}^\varphi(a))
&= \la\sigma_{-\i}^\varphi(a)\Omega,z^*\Omega\ra
= \la\Delta a\Omega,z^*\Omega\ra
= \la\Delta^{\frac{1}{2}}a\Omega,\Delta^{\frac{1}{2}}z^*\Omega\ra \\
&= \la J\Delta^{\frac{1}{2}}z^*\Omega,J\Delta^{\frac{1}{2}}a\Omega\ra
= \la z\Omega,a^*\Omega\ra
= \varphi(az) .
\end{align*}

3. Since $\varphi \circ \sigma_t^\varphi = \varphi$ and $\varphi$ is normal, $\varphi(a_r) = \tfrac{r}{\sqrt{\pi}}\int_{\R}\e^{-r^2t^2}\varphi(a)\d t = \varphi(a)$. For $\eta \in \L^2(\cal{M},\varphi)$, the normal functional $x \mapsto \la x\Omega,\eta\ra$ gives
\begin{align*}
\la a_r\Omega,\eta\ra
&= \frac{r}{\sqrt{\pi}}\int_{\R}\e^{-r^2t^2}\la\e^{\i tD}a\Omega,\eta\ra\d t
= \int_{\R}\Big(\frac{r}{\sqrt{\pi}}\int_{\R}\e^{-r^2t^2}\e^{\i ts}\d t\Big)\d\nu_{a\Omega,\eta}(s) \\
&= \int_{\R}\e^{-\frac{s^2}{4r^2}}\d\nu_{a\Omega,\eta}(s) ,
\end{align*}
where $\nu_{a\Omega,\eta}(B) = \la E_D(B)a\Omega,\eta\ra$ is a complex measure of finite total variation, Fubini's theorem applies since the absolute value of the normalized kernel is $\frac{r}{\sqrt{\pi}}\e^{-r^2t^2}$, whose integral with respect to $\d t$ is $1$, and we used the Fourier transform of the Gaussian. This proves $a_r\Omega = g_r(D)a\Omega$. Since $0 < g_r \leq 1$ and $g_r(s) \to 1$ for every $s$ as $r \to \infty$, dominated convergence gives $\norm{a_r\Omega-a\Omega}^2 = \int_{\R}|g_r(s)-1|^2\d\nu_{a\Omega}(s) \to 0$. If $a \in \cal{M}^\circ$, then $a_r$ is entire and centered. Since the vectors $a\Omega$, $a \in \cal{M}^\circ$, are dense in $\L^2(\cal{M},\varphi) \ominus \Cbb\Omega$, the last assertion follows.

4. The function $z \mapsto \iota(\sigma_z^\psi(b))$ is norm-holomorphic, since $\iota$ is bounded and linear, and it coincides with $t \mapsto \sigma_t^\varphi(\iota(b))$ on $\R$.
\end{proof}

\subsection{The singular subpair of a free product}
\label{subsec:free-sigma}

Let $(\cal{M},\varphi) = \ast_{i \in I}(\cal{M}_i,\varphi_i)$ be a free product of finitely or countably many pairs. By the second part of Proposition~\ref{prop:sigma-intrinsic}, each $\Sigma\cal{M}_i$ is globally invariant under $\sigma^{\varphi_i}$, so that Proposition~\ref{prop:free-subpairs} applies to the choice $\cal{Q}_i = \Sigma\cal{M}_i$. We denote the resulting expected subalgebra of $\cal{M}$ by $\ast_i\Sigma\cal{M}_i$; by the third part of Proposition~\ref{prop:free-subpairs} it is canonically pointed isomorphic to the free product of the pairs $\Sigma X_i$, where $X_i = (\cal{M}_i,\varphi_i)$.

\begin{thm}
\label{thm:free-sigma}
Inside the free product $(\cal{M},\varphi) = \ast_{i \in I}(\cal{M}_i,\varphi_i)$, with the inherited state,
\begin{equation}
\label{eq:free-sigma}
\Sigma\Big(\ast_{i \in I}\cal{M}_i\Big) = \ast_{i \in I}\Sigma\cal{M}_i .
\end{equation}
\end{thm}

\begin{proof}
Write $\cal{Q} \ov{\mathrm{def}}{=} \ast_i\Sigma\cal{M}_i$ and $L_i \ov{\mathrm{def}}{=} \ovl{(\Sigma\cal{M}_i)\Omega_i} \ominus \Cbb\Omega_i$.

\emph{The inclusion $\cal{Q} \subset \Sigma\cal{M}$.} By the third part of Proposition~\ref{prop:free-modular}, each $\lambda_i$ is an expected pointed embedding, so that $\lambda_i(\Sigma\cal{M}_i) \subset \Sigma\cal{M}$ by the third part of Proposition~\ref{prop:sigma-intrinsic}. Hence $\cal{Q} \subset \Sigma\cal{M}$.

\emph{The inclusion $\Sigma\cal{M} \subset \cal{Q}$.} Since $\Sigma\cal{M}$ is generated by $\cal{X}_\varphi$, it suffices to show $\cal{X}_\varphi \subset \cal{Q}$. Let $x \in \cal{X}_\varphi$ and $\xi \ov{\mathrm{def}}{=} x\Omega \in \L^2_{\sng}(\cal{M},\varphi)$. We shall prove that $\xi \in \L_{\cal{Q}}$. Since $\cal{Q}$ is the range of a $\varphi$-preserving normal conditional expectation by Proposition~\ref{prop:free-subpairs}, the second part of Lemma~\ref{lem:expectation} then gives $x \in \cal{Q}$. By the second part of Proposition~\ref{prop:free-subpairs},
\[
\L_{\cal{Q}} = \Cbb\Omega \oplus \bigoplus_{n \geq 1}\bigoplus_{w = (i_1,\ldots,i_n) \in \cal{W}_n(I)}L_w ,\qquad L_w \ov{\mathrm{def}}{=} L_{i_1} \ot \cdots \ot L_{i_n} .
\]
Since $\xi = \la\xi,\Omega\ra\Omega+\sum_w P_w\xi$, it suffices to prove $P_w\xi \in L_w$ for every word index $w = (i_1,\ldots,i_n)$. Fix $w$ and put $\xi_w \ov{\mathrm{def}}{=} P_w\xi$. By the first part of Proposition~\ref{prop:free-modular}, $P_w$ commutes with the spectral measure of $D_\varphi$, so that $\xi_w$ is singular by the fourth part of Lemma~\ref{lem:sing-subspace}.

\emph{Step 1: spectral reduction.} For $i \in I$, the subspace $K_i$ reduces $D_i$, and we put $K_{i,\sng} \ov{\mathrm{def}}{=} K_i \cap \L^2_{\sng}(\cal{M}_i,\varphi_i)$ and $K_{i,\ac} \ov{\mathrm{def}}{=} K_i \cap \L^2_{\ac}(\cal{M}_i,\varphi_i)$. Since $\Omega_i$ is singular, the projection $P_\sng$ onto $\L^2_\sng(\cal{M}_i,\varphi_i)$ fixes $\Omega_i$ and is selfadjoint, so it commutes with the projection onto $\Cbb\Omega_i$, hence with the projection onto $K_i$; by the second part of Lemma~\ref{lem:sing-subspace}, $K_i = K_{i,\sng} \oplus K_{i,\ac}$. Hence $H_w$ is the orthogonal sum of the $2^n$ subspaces $K_{i_1,\epsilon_1} \ot \cdots \ot K_{i_n,\epsilon_n}$, $\epsilon \in \{\sng,\ac\}^n$. Suppose that $\epsilon_k = \ac$ for some $k$. For a simple tensor $\eta_1 \ot \cdots \ot \eta_n$ with $\eta_l \in K_{i_l,\epsilon_l}$, the second part of Proposition~\ref{prop:free-modular} shows that its spectral measure for $D_\varphi$ is $\nu_{\eta_1} * \cdots * \nu_{\eta_n}$, which is absolutely continuous by Lemma~\ref{lem:spectral-tensor}, since $\nu_{\eta_k}$ is absolutely continuous and convolution of finite measures is commutative and associative. Thus these simple tensors belong to the closed subspace $\L^2_{\ac}(\cal{M},\varphi)$, and so does their closed span $K_{i_1,\epsilon_1} \ot \cdots \ot K_{i_n,\epsilon_n}$. Since $\xi_w$ is singular, it is orthogonal to $\L^2_{\ac}(\cal{M},\varphi)$ by Lemma~\ref{lem:sing-subspace}, and therefore
\begin{equation}
\label{eq:xi-w-singular}
\xi_w \in H_w^{\sng} \ov{\mathrm{def}}{=} K_{i_1,\sng} \ot \cdots \ot K_{i_n,\sng} .
\end{equation}

\emph{Step 2: bounded slices.} Fix a position $h \in \{1,\ldots,n\}$ and put $i \ov{\mathrm{def}}{=} i_h$. For $j \in I$ let $\cal{T}_j$ be the set of centered elements of $\cal{M}_j$ which are entire for $\sigma^{\varphi_j}$; by the third part of Lemma~\ref{lem:entire}, $\cal{T}_j\Omega_j$ is dense in $K_j$. Choose $u_k \in \cal{T}_{i_k}$ for $1 \leq k < h$ and $v_k \in \cal{T}_{i_k}$ for $h < k \leq n$, and put
\begin{align*}
u &\ov{\mathrm{def}}{=} \lambda_{i_1}(u_1) \cdots \lambda_{i_{h-1}}(u_{h-1}) ,\qquad
v \ov{\mathrm{def}}{=} \lambda_{i_{h+1}}(v_{h+1}) \cdots \lambda_{i_n}(v_n) ,\\
\alpha &\ov{\mathrm{def}}{=} u_1\Omega_{i_1} \ot \cdots \ot u_{h-1}\Omega_{i_{h-1}} ,\qquad
\beta \ov{\mathrm{def}}{=} v_{h+1}\Omega_{i_{h+1}} \ot \cdots \ot v_n\Omega_{i_n} ,
\end{align*}
with the conventions that an empty product of operators is $1$ and that an empty tensor product is the unit vector $1 \in \Cbb$, omitted from the notation. Let $C_{\alpha,\beta} \co H_w \to K_i$ be the bounded linear map determined by
\[
\la C_{\alpha,\beta}\zeta,\gamma\ra = \la\zeta,\alpha \ot \gamma \ot \beta\ra ,\qquad \zeta \in H_w ,\ \gamma \in K_i ;
\]
it exists by the Riesz representation theorem, with $\norm{C_{\alpha,\beta}} \leq \norm{\alpha}\norm{\beta}$. On simple tensors, $C_{\alpha,\beta}(\eta_1 \ot \cdots \ot \eta_n) = c\eta_h$ with $c = \prod_{k < h}\la\eta_k,u_k\Omega_{i_k}\ra\prod_{k > h}\la\eta_k,v_k\Omega_{i_k}\ra$. Since $K_{i,\sng}$ is closed and $C_{\alpha,\beta}$ is bounded, it follows that $C_{\alpha,\beta}(H_w^{\sng}) \subset K_{i,\sng}$, hence $C_{\alpha,\beta}\xi_w \in K_{i,\sng}$ by \eqref{eq:xi-w-singular}.

We now identify $C_{\alpha,\beta}\xi_w$ with the vector of a bounded element. Let $b \in \cal{M}_i^\circ$. The product $u\lambda_i(b)v$ is an alternating product of centered elements with indices $i_1,\ldots,i_n$, so that $u\lambda_i(b)v\Omega = \alpha \ot b\Omega_i \ot \beta \in H_w$ by the first part of Lemma~\ref{lem:free-product}. Therefore
\[
\la C_{\alpha,\beta}\xi_w,b\Omega_i\ra = \la\xi_w,\alpha \ot b\Omega_i \ot \beta\ra = \la x\Omega,u\lambda_i(b)v\Omega\ra = \varphi(v^*\lambda_i(b^*)u^*x) .
\]
By the third part of Proposition~\ref{prop:free-modular} and the fourth part of Lemma~\ref{lem:entire}, each $\lambda_{i_k}(v_k^*)$ is entire for $\sigma^\varphi$, hence so is $v^* = \lambda_{i_n}(v_n^*) \cdots \lambda_{i_{h+1}}(v_{h+1}^*)$. The second part of Lemma~\ref{lem:entire}, applied to $a = v^*$ and $z = \lambda_i(b^*)u^*x$, gives
\[
\varphi(v^*\lambda_i(b^*)u^*x) = \varphi\big(\lambda_i(b^*)u^*x\sigma_{-\i}^\varphi(v^*)\big) .
\]
Let $\E_i$ be the $\varphi$-preserving normal conditional expectation of $\cal{M}$ onto $\lambda_i(\cal{M}_i)$, and let $y \in \cal{M}_i$ be defined by $\lambda_i(y) = \E_i(u^*x\sigma_{-\i}^\varphi(v^*))$. In particular $\norm{y} \leq \norm{u}\norm{x}\norm{\sigma_{-\i}^\varphi(v^*)}$, since $\lambda_i$ is isometric and $\E_i$ is contractive. This bound is required only for the chosen letters. By the module property of $\E_i$, $\varphi \circ \E_i = \varphi$ and $\varphi \circ \lambda_i = \varphi_i$,
\[
\varphi\big(\lambda_i(b^*)u^*x\sigma_{-\i}^\varphi(v^*)\big) = \varphi\big(\lambda_i(b^*)\lambda_i(y)\big) = \varphi_i(b^*y) = \la y\Omega_i,b\Omega_i\ra = \la y^\circ\Omega_i,b\Omega_i\ra ,
\]
where the last equality uses $\la\Omega_i,b\Omega_i\ra = \ovl{\varphi_i(b)} = 0$. Since the vectors $b\Omega_i$, $b \in \cal{M}_i^\circ$, are dense in $K_i$ and both $C_{\alpha,\beta}\xi_w$ and $y^\circ\Omega_i$ belong to $K_i$, we conclude that
\[
C_{\alpha,\beta}\xi_w = y^\circ\Omega_i .
\]
By Step 1 and the contraction calculation in Step 2, $y^\circ\Omega_i$ is singular, so that $y^\circ \in \cal{X}_{\varphi_i} \subset \Sigma\cal{M}_i$ and $C_{\alpha,\beta}\xi_w = y^\circ\Omega_i \in L_i$.

\emph{Step 3: conclusion.} Let $\gamma \in K_i \ominus L_i$. By Step 2, $\la\xi_w,\alpha \ot \gamma \ot \beta\ra = \la C_{\alpha,\beta}\xi_w,\gamma\ra = 0$ whenever all the letters of $\alpha$ and $\beta$ are of the form $u_k\Omega_{i_k}$, $v_k\Omega_{i_k}$ with $u_k,v_k$ centered and entire. The map $(\alpha_1,\ldots,\alpha_{h-1},\beta_{h+1},\ldots,\beta_n) \mapsto \la\xi_w,\alpha_1 \ot \cdots \ot \alpha_{h-1} \ot \gamma \ot \beta_{h+1} \ot \cdots \ot \beta_n\ra$ is antilinear in each variable and bounded in absolute value by $\norm{\xi_w}\norm{\gamma}\prod_{k < h}\norm{\alpha_k}\prod_{k > h}\norm{\beta_k}$. It vanishes when every variable lies in the dense subset $\cal{T}_{i_k}\Omega_{i_k}$ of $K_{i_k}$. Extending successively in each variable, the other variables being fixed in these dense subsets and then arbitrary, the joint bound shows that it vanishes identically. Thus $\xi_w$ is orthogonal to the closed span of the simple tensors of $H_w$ whose $h$-th letter lies in $K_i \ominus L_i$, that is $\xi_w$ belongs to the range of the projection
\[
R_h \ov{\mathrm{def}}{=} 1 \ot \cdots \ot 1 \ot e_{L_{i_h}} \ot 1 \ot \cdots \ot 1 ,
\]
where $e_{L_{i_h}}$ is the orthogonal projection of $K_{i_h}$ onto $L_{i_h}$, placed in the $h$-th position. The projections $R_1,\ldots,R_n$ commute and their product is the orthogonal projection of $H_w$ onto $L_w$. Hence $\xi_w = R_1 \cdots R_n\xi_w \in L_w$, which completes the proof.
\end{proof}

\begin{remark}\normalfont
\label{rem:free-sigma-comments}
1. Every singular vector of the form $x\Omega$, $x \in \cal{M}$, lies in $\L_{\cal{Q}}$. In fact, put $B_i = \ovl{\{a\Omega_i : a \in \cal{X}_{\varphi_i} \cap \cal{M}_i^\circ\}}$. Then $B_i \subset K_{i,\sng} \cap L_i$, and Step 2 gives $C_{\alpha,\beta}\xi_w \in B_i$ for every choice of the analytic letters. Repeating Step 3 with $B_i$ in place of $L_i$ gives $P_w x\Omega \in B_{i_1} \ot \cdots \ot B_{i_n}$. In particular the proof never needs an approximation of arbitrary vectors in $K_{i,\sng}$ by singular vectors of bounded elements. No reverse statement is asserted: the space $\L_{\cal{Q}}$ may contain absolutely continuous vectors, even when all the components are singularly generated, see the first part of Proposition~\ref{prop:separating-example}.

2. The decisive point is Step 2. A Hilbert space projection of $x\Omega$ onto a word space produces no bounded element by itself; the twisted trace identity of Lemma~\ref{lem:entire}, with the shift $\sigma_{-\i}^\varphi$ applied to the analytic suffix $v^*$, and the expectation onto one component produce the bounded element $y$ whose centered part represents the partial contraction. For $n = 1$, both the prefix and the suffix are empty, and the formula reduces to $P_{(i)}x\Omega = y^\circ\Omega_i$ under the identification $H_{(i)} = K_i$, with $\lambda_i(y) = \E_i(x)$.

3. For almost periodic parts instead of singular parts, the analogous formula for two components is due to Garcia Guinto, Giritlioglu, Kumar R., Lee and Nelson \cite[Proposition 3.2 p.~10]{GGKLN26}. Their proof uses that the modular group is weakly mixing on the orthogonal complement of the free product of the almost periodic parts. For singularity with respect to Lebesgue measure, a tensor product of two singular vectors can have an absolutely continuous spectral measure. A separate issue arises in the reverse inclusion of \eqref{eq:free-sigma}. The spectral argument alone places the letters in $K_{i,\sng}$, whereas membership in $\L_{\cal{Q}}$ requires the letters to lie in $L_i$. The bounded slices give this conclusion for $x\Omega$ without assuming $K_{i,\sng} \subset L_i$.
\end{remark}


\subsection{Free products of free Araki--Woods pairs}
\label{subsec:faw-products}

We record the concrete form of free products of free Araki--Woods pairs given by different measures. It only uses the elementary identifications of Subsection~\ref{subsec:faw}.

\begin{lemma}
\label{lem:faw-free-product}
Let $R$ be a nonempty finite or countable set and, for $r \in R$, let $\mu_r$ be a finite symmetric Borel measure on $\R$ and $m_r \co \R \to \{1,2,\ldots\} \cup \{\infty\}$ an even Borel function. Choose $c_r > 0$ with $\sum_rc_r\mu_r(\R) < \infty$, put $\mu' \ov{\mathrm{def}}{=} \sum_rc_r\mu_r$, let $w_r$ be an even Borel version of $\d\mu_r/\d\mu'$, and put $m'(s) \ov{\mathrm{def}}{=} \max\big(1,\sum_rm_r(s)\one_{\{w_r > 0\}}(s)\big)$. Here $m_r(s)\one_{\{w_r > 0\}}(s)$ is zero when $w_r(s) = 0$, even if $m_r(s) = \infty$. There is a pointed isomorphism
\[
\Psi \co \ast_{r \in R}(\Gamma(\mu_r,m_r)'',\varphi_{\mu_r,m_r}) \to (\Gamma(\mu',m')'',\varphi_{\mu',m'}) .
\]
The Lebesgue decomposition of $\mu'$ is $\mu'_\ac = \sum_rc_r\mu_{r,\ac}$, $\mu'_\sng = \sum_rc_r\mu_{r,\sng}$, and $\Psi$ maps the free product of the singular parts of the components, embedded as in Proposition~\ref{prop:free-subpairs}, onto the singular part $\Gamma_\sng$ of $\Gamma(\mu',m')''$.
\end{lemma}

\begin{proof}
Each $\mu_r$ is absolutely continuous with respect to $\mu'$, since $\mu_r \leq c_r^{-1}\mu'$, and $w_r$ can be chosen even by the parenthetical remark in Lemma~\ref{lem:density-change}. Consider the index set $I \ov{\mathrm{def}}{=} \{(r,j) : r \in R,\ j \geq 1\}$, partitioned into the sets $I_r = \{r\} \times \{1,2,\ldots\}$, and the sheet datum $(\mu',\Sigma')$ with $\Sigma'_{(r,j)} \ov{\mathrm{def}}{=} \{m_r \geq j\} \cap \{w_r > 0\}$. By Lemma~\ref{lem:density-change}, $(\Gamma(\mu_r,m_r)'',\varphi_{\mu_r,m_r})$ is pointed isomorphic to the pair of the sheet datum $(\mu',(\Sigma'_{(r,j)})_{j \geq 1})$, by the second quantization of the multiplication by $w_r^{\frac{1}{2}}$. By Lemma~\ref{lem:sheet-free} and the fourth part of Lemma~\ref{lem:free-product}, the free product of these pairs is pointed isomorphic to $(\Gamma_{\mu',\Sigma'},\varphi_{\mu',\Sigma'})$. The number of sheets through $s$ is $\sum_rm_r(s)\one_{\{w_r > 0\}}(s)$, and the set where it vanishes is $\mu'$-null, since $\mu'(\{w_r = 0 \text{ for all } r\}) \leq \sum_rc_r\mu_r(\{w_r = 0\}) = \sum_r c_r\int_{\{w_r = 0\}}w_r\d\mu' = 0$. After enumerating $I$ by positive integers, Lemma~\ref{lem:enumeration} identifies $(\Gamma_{\mu',\Sigma'},\varphi_{\mu',\Sigma'})$ with $(\Gamma(\mu',m')'',\varphi_{\mu',m'})$, the sheets $\{m' \geq k\}$ and $\{s : \sum_rm_r(s)\one_{\{w_r > 0\}}(s) \geq k\}$ differing by a $\mu'$-null set. This gives $\Psi$.

The Lebesgue decomposition is additive: $\sum_rc_r\mu_{r,\ac}$ is absolutely continuous and $\sum_rc_r\mu_{r,\sng}$ is carried by the union of countably many null sets. Choose a symmetric null set $N$ carrying $\mu'_\sng$ and all the $\mu_{r,\sng}$, by taking a countable union and adjoining its reflection. On the direct sum of the spaces of letters the changes of density and the enumeration intertwine the multiplication operators $h(L)$, in particular multiplication by $\one_N$, as well as $j$. They therefore identify the singular and the absolutely continuous letters separately. Under the free product identification of Lemma~\ref{lem:sheet-free}, each field of a singular real letter of one component maps to the field of the corresponding letter in the direct sum. Conversely, a singular real letter $f$ in the target can have components from several components. Write $f = \sum_{r \in R}f_r$ in the transported orthogonal decomposition. Each $f_r$ is a singular real letter because the projections onto the summands commute with $\one_N(L)$ and preserve the fixed space of $S_1$. For finite $F \subset R$, the field estimate of Lemma~\ref{lem:sheet-model} gives
\[
\norm{W(f)-\sum_{r \in F}W(f_r)}
= \norm{W\Big(f-\sum_{r \in F}f_r\Big)}
\leq 2\norm{f-\sum_{r \in F}f_r} \to 0
\]
as $F$ increases to $R$. Hence the images of the fields of the singular real letters of the components generate $\Gamma_\sng$. Their generated algebra in the free product is the free product of the singular parts by Proposition~\ref{prop:free-subpairs}.
\end{proof}

In particular, with $R = \{1,2,\ldots\}$ and $(\mu_r,m_r) = (\mu_0,\infty)$ for a finite symmetric measure $\mu_0$ equivalent to $\lambda$, we obtain $\mu'$ equivalent to $\lambda$ and $m' = \infty$ $\mu'$-almost everywhere, so that, by Subsection~\ref{subsec:lebesgue-sheets},
\begin{equation}
\label{eq:P-free-power}
\ast_{r \geq 1}(\cal{P}_\infty,\varphi_\infty) \simeq (\cal{P}_\infty,\varphi_\infty) ,\qquad
(\cal{P}_\infty,\varphi_\infty) \ast (\cal{P}_\infty,\varphi_\infty) \simeq (\cal{P}_\infty,\varphi_\infty) ,
\end{equation}
and similarly for any finite number $\geq 2$ of copies. These identifications do not use the classification of absolutely continuous pairs. We write $P \ov{\mathrm{def}}{=} (\cal{P}_\infty,\varphi_\infty)$ and $P_1 \ov{\mathrm{def}}{=} (\cal{P}_1,\varphi_1)$.

\subsection{Classification relative to the singular part}
\label{subsec:mixed}

For a free Araki--Woods pair $M = (\Gamma(\mu,m)'',\varphi_{\mu,m})$ we use the canonical decomposition of Subsection~\ref{subsec:recovery}: $M \simeq A \ast S$, where $A$ and $S$ are the absolutely continuous and the singular parts, realized as the subalgebras $\Gamma_\ac$ and $\Gamma_\sng$. The next theorem uses the classification of nonzero absolutely continuous free Araki--Woods pairs, Theorem~\ref{thm:classification}, which states that every such pair is pointed isomorphic to $P$.

\begin{thm}
\label{thm:mixed}
For $k = 1,2$ let $M_k = (\Gamma(\mu_k,m_k)'',\varphi_k)$ be a free Araki--Woods pair whose absolutely continuous part $\mu_{k,\ac}$ is nonzero, with singular part $S_k = (\Gamma_{\sng,k},\varphi_k|_{\Gamma_{\sng,k}})$.
\begin{enumerate}
\item There is a pointed isomorphism $F_k \co M_k \to P \ast S_k$ with $F_k(x) = \lambda_{S_k}(x)$ for every $x \in \Gamma_{\sng,k}$, where $\lambda_{S_k}$ is the canonical embedding of $S_k$ into $P \ast S_k$.
\item $M_1 \simeq M_2$ if and only if $S_1 \simeq S_2$.
\item Every pointed isomorphism $\Theta \co M_1 \to M_2$ restricts to a pointed isomorphism $S_1 \to S_2$. Conversely, every pointed isomorphism $\theta \co S_1 \to S_2$ is the restriction of the pointed isomorphism
\[
\Theta_\theta \ov{\mathrm{def}}{=} F_2^{-1} \circ (\Id_P \ast \theta) \circ F_1 \co M_1 \to M_2 .
\]
In particular the restriction map from pointed isomorphisms $M_1 \to M_2$ to pointed isomorphisms $S_1 \to S_2$ is surjective. When $M_1 = M_2$ and $F_1 = F_2$, the map $\theta \mapsto \Theta_\theta$ is a group homomorphism from the group of pointed automorphisms of $S_1$ to that of $M_1$, and a right inverse of the restriction map.
\end{enumerate}
\end{thm}

\begin{proof}
1. By Subsection~\ref{subsec:recovery} and the third part of Lemma~\ref{lem:free-product}, there is a pointed isomorphism $\Psi_k \co A_k \ast S_k \to M_k$ with $\Psi_k(\lambda_{A_k}(y)) = y$ for $y \in \Gamma_{\ac,k}$ and $\Psi_k(\lambda_{S_k}(x)) = x$ for $x \in \Gamma_{\sng,k}$. The pair $A_k$ is pointed isomorphic to $(\Gamma(\mu_{k,\ac},m_k)'',\varphi_{\mu_{k,\ac},m_k})$ by \eqref{eq:AS-pairs}, and $\mu_{k,\ac}$ is a nonzero finite symmetric measure absolutely continuous with respect to $\lambda$. Theorem~\ref{thm:classification} gives a pointed isomorphism $\alpha_k \co A_k \to P$. The fourth part of Lemma~\ref{lem:free-product} gives the pointed isomorphism $\alpha_k \ast \Id_{S_k} \co A_k \ast S_k \to P \ast S_k$, which satisfies $(\alpha_k \ast \Id_{S_k}) \circ \lambda_{S_k} = \lambda_{S_k}$. Put $F_k \ov{\mathrm{def}}{=} (\alpha_k \ast \Id_{S_k}) \circ \Psi_k^{-1}$. For $x \in \Gamma_{\sng,k}$ we get $F_k(x) = (\alpha_k \ast \Id_{S_k})(\lambda_{S_k}(x)) = \lambda_{S_k}(x)$.

3. The first assertion is Theorem~\ref{thm:recover}. Let $\theta \co S_1 \to S_2$ be a pointed isomorphism. By the fourth part of Lemma~\ref{lem:free-product}, $\Id_P \ast \theta \co P \ast S_1 \to P \ast S_2$ is a pointed isomorphism with $(\Id_P \ast \theta) \circ \lambda_{S_1} = \lambda_{S_2} \circ \theta$. Hence $\Theta_\theta$ is a pointed isomorphism, as a composition of pointed isomorphisms, and for $x \in \Gamma_{\sng,1}$,
\[
\Theta_\theta(x) = F_2^{-1}\big((\Id_P \ast \theta)(\lambda_{S_1}(x))\big) = F_2^{-1}\big(\lambda_{S_2}(\theta(x))\big) = \theta(x) ,
\]
by the first part applied to $F_1$ and $F_2$. If $M_1 = M_2$ and $F_1 = F_2 = F$, then $\Id_P \ast (\theta\theta') = (\Id_P \ast \theta)(\Id_P \ast \theta')$ by the uniqueness in the fourth part of Lemma~\ref{lem:free-product}, so $\theta \mapsto F^{-1}(\Id_P \ast \theta)F$ is a group homomorphism, and it is a right inverse of the restriction by the computation above.

2. If $\Theta \co M_1 \to M_2$ is a pointed isomorphism, its restriction is a pointed isomorphism $S_1 \to S_2$ by the third part. Conversely a pointed isomorphism $\theta \co S_1 \to S_2$ gives $\Theta_\theta$.
\end{proof}

\begin{remark}\normalfont
\label{rem:mixed-scope}
1. The restriction of arbitrary pointed isomorphisms and the implication from $M_1 \simeq M_2$ to $S_1 \simeq S_2$ only use Theorem~\ref{thm:recover}. The first part, the converse implication and the extension of prescribed isomorphisms use Theorem~\ref{thm:classification} for the absolutely continuous parts. If the two absolutely continuous parts are already known to be pointed isomorphic to each other, for instance if $\mu_{1,\ac}$ and $\mu_{2,\ac}$ are equivalent and $m_1 = m_2$ almost everywhere on their common carrier, Lemma~\ref{lem:density-change} can replace Theorem~\ref{thm:classification} in the converse implication of the second part and in the extension of prescribed isomorphisms: one uses $\alpha \ast \theta \co A_1 \ast S_1 \to A_2 \ast S_2$ for a pointed isomorphism $\alpha \co A_1 \to A_2$ instead of $\Id_P \ast \theta$. The first part still requires $A_k \simeq P$.

2. No assertion is made that an arbitrary pointed isomorphism $\Theta \co M_1 \to M_2$ maps $\Gamma_{\ac,1}$ onto $\Gamma_{\ac,2}$: only the isomorphisms $\Theta_\theta$ are constructed to follow the chosen decompositions. Theorem~\ref{thm:mixed} classifies the pairs $M$ with $\mu_\ac \neq 0$ relative to their singular parts; it does not classify the singular parts themselves.
\end{remark}

\begin{cor}
\label{cor:P-absorbs-faw}
Let $N = (\Gamma(\nu,n)'',\varphi_{\nu,n})$ be a free Araki--Woods pair, where $\nu$ is a finite symmetric Borel measure, possibly zero, and $n$ an even multiplicity function. Then $P \ast N \simeq P$ if and only if $\nu$ is absolutely continuous with respect to $\lambda$.
\end{cor}

\begin{proof}
Realize $P$ as $(\Gamma(\mu_0,\infty)'',\varphi_{\mu_0,\infty})$ for a finite symmetric measure $\mu_0$ equivalent to $\lambda$, as in Subsection~\ref{subsec:lebesgue-sheets}. Suppose that $\nu \ll \lambda$. Lemma~\ref{lem:faw-free-product}, with $R = \{0,1\}$, $(\mu_0,m_0) = (\mu_0,\infty)$ and $(\mu_1,m_1) = (\nu,n)$, gives $P \ast N \simeq (\Gamma(\mu',m')'',\varphi_{\mu',m'})$ with $\mu' = c_0\mu_0+c_1\nu$ equivalent to $\lambda$. Since $\mu_0 \ll \mu'$ and $\mu' \ll \lambda \sim \mu_0$, the derivative $w_0 = \d\mu_0/\d\mu'$ is positive $\mu'$-almost everywhere, so that $m' = \infty$ $\mu'$-almost everywhere. Hence $P \ast N \simeq (\Gamma(\mu',\infty)'',\varphi_{\mu',\infty}) \simeq P$ by Subsection~\ref{subsec:lebesgue-sheets}. If $\nu = 0$, $N$ is the scalar pair and the assertion is trivial. The identification uses Lemmas~\ref{lem:density-change}, \ref{lem:sheet-free} and~\ref{lem:enumeration} together with functoriality of the free product, independently of Theorem~\ref{thm:classification}.

Conversely, suppose that $\Theta \co P \ast N \to P$ is a pointed isomorphism. By Theorem~\ref{thm:free-sigma} and Corollary~\ref{cor:ac-bit},
\[
\Sigma(\cal{P}_\infty \ast \Gamma(\nu,n)'') = \big(\lambda_P(\Sigma\cal{P}_\infty) \cup \lambda_N(\Sigma\Gamma(\nu,n)'')\big)'' = \lambda_N(\Sigma\Gamma(\nu,n)'') ,
\]
since $\Sigma\cal{P}_\infty = \Cbb 1$. By the fifth part of Proposition~\ref{prop:sigma-intrinsic}, $\Theta$ maps this algebra onto $\Sigma\cal{P}_\infty = \Cbb 1$. Since $\lambda_N$ is injective, $\Sigma\Gamma(\nu,n)'' = \Cbb 1$, and the second part of Corollary~\ref{cor:ac-bit} gives $\nu_\sng = 0$.
\end{proof}

\begin{remark}\normalfont
\label{rem:absorption-precedents}
For $\nu = \delta_0$ with $n = 1$, that is the adjunction of a single semicircular element in its vacuum state, the failure of state-preserving absorption by an algebra whose one-particle group has no eigenvector was observed by Shlyakhtenko after \cite[Theorem 6.10 p.~366]{Shl97}: the centralizer of the vacuum state is trivial on one side and contains the semicircular element on the other side. Shlyakhtenko also proved that $\Gamma(\lambda,1)''$ is not isomorphic, even abstractly, to its free product with the free group factor $\L(\mathbb{F}_\infty)$ \cite[Theorem 1(b) p.~2]{Shl03}. Corollary~\ref{cor:P-absorbs-faw} concerns pointed isomorphisms only, and its necessity part covers all singular additions, atomic or continuous. For a separable representation with absolutely continuous spectral measure, \cite[Proposition 6.1(a) p.~29]{HJKN} gives a choice of a second pair such that the continuous core of the free product is isomorphic to $\L(\mathbb{F}_\infty) \bar{\otimes} \B(\ell^2)$.
\end{remark}

\begin{cor}
\label{cor:mixed-absorption}
Let $M = (\Gamma(\mu,m)'',\varphi_{\mu,m})$ and $N = (\Gamma(\nu,n)'',\varphi_{\nu,n})$ be free Araki--Woods pairs with singular parts $S$ and $T$. Then
\[
M \ast N \simeq M \quad\Longleftrightarrow\quad S \ast T \simeq S \ \text{ and } \ \big(\mu_\ac \neq 0 \ \text{ or } \ \nu_\ac = 0\big) .
\]
In particular every $M$ with $\mu_\ac \neq 0$ satisfies $M \ast N \simeq M$ for every $N$ with $\nu \ll \lambda$, and $P_1 \ast P_1 \simeq P_1$.
\end{cor}

\begin{proof}
By Lemma~\ref{lem:faw-free-product}, $M \ast N$ is pointed isomorphic to a free Araki--Woods pair $Q = (\Gamma(\mu',m')'',\varphi_{\mu',m'})$ with $\mu'_\ac = c_0\mu_\ac+c_1\nu_\ac$, so that $\mu'_\ac \neq 0$ if and only if $\mu_\ac \neq 0$ or $\nu_\ac \neq 0$, and whose singular part is pointed isomorphic to $S \ast T$; by Theorem~\ref{thm:free-sigma} and Theorem~\ref{thm:recover}, it is also the singular subpair of $M \ast N$.

If $\mu_\ac \neq 0$, then $\mu'_\ac \neq 0$, and the second part of Theorem~\ref{thm:mixed}, applied to $Q$ and $M$, shows that $M \ast N \simeq M$ if and only if $S \ast T \simeq S$. If $\mu_\ac = \nu_\ac = 0$, then $M = S$ and $N = T$ as pairs, by the first part of Corollary~\ref{cor:ac-bit}, and the equivalence is a tautology. If $\mu_\ac = 0$ and $\nu_\ac \neq 0$, the right-hand side fails. So does the left-hand side: $\Sigma\Gamma(\mu,m)'' = \Gamma(\mu,m)''$ by Corollary~\ref{cor:ac-bit}, whereas the singular subalgebra of $Q$ is proper by the same corollary, since $\mu'_\ac \neq 0$; a pointed isomorphism $Q \to M$ would map the singular subalgebra of $Q$ onto that of $M$ by Proposition~\ref{prop:sigma-intrinsic}, hence would map a proper subalgebra onto the whole algebra.

If $\nu \ll \lambda$, then $T$ is the scalar pair and $S \ast T = S$, since the free product with the scalar pair adds no word space. Taking $M = N = P_1$ gives $P_1 \ast P_1 \simeq P_1$; this case also follows from Lemma~\ref{lem:sheet-free}, which gives $P_1 \ast P_1 \simeq (\cal{P}_2,\varphi_2)$, and from Theorem~\ref{thm:iso}.
\end{proof}

\begin{remark}\normalfont
\label{rem:complete-invariant}
On the class of all free Araki--Woods pairs $(\Gamma(\mu,m)'',\varphi_{\mu,m})$, with $\mu$ finite symmetric and $m$ an even multiplicity function, a complete invariant for pointed isomorphism is the pointed isomorphism class of the singular subpair $\Sigma M$ together with the bit $[\Sigma\cal{M} \neq \cal{M}]$, which is the bit $[\mu_\ac \neq 0]$ by Corollary~\ref{cor:ac-bit}. Indeed, both are invariants by Proposition~\ref{prop:sigma-intrinsic}. If both pairs have $\mu_\ac \neq 0$, Theorem~\ref{thm:mixed} applies. If both have $\mu_\ac = 0$, the singular subpair is the whole pair. This reduces the classification of free Araki--Woods pairs to that of the singular ones, which remains open in general; the third part of Theorem~\ref{thm:first-chaos} solves it, for singular pairs as well as for mixed ones, under a disjointness assumption on the convolution powers.
\end{remark}

\subsection{Cancellation of the translation model}
\label{subsec:cancel}

\begin{thm}
\label{thm:cancel}
Let $R = (\cal{R},\psi)$ be a pair with $\Sigma\cal{R} = \Cbb 1$, for instance $R = P$ or $R = P_1$.
\begin{enumerate}
\item For every pair $Y = (\cal{Y},\varphi_Y)$, the singular subalgebra of $R \ast Y$ is $\lambda_Y(\Sigma\cal{Y})$.
\item Let $Y$ and $Z$ be singularly generated pairs. Then $R \ast Y \simeq R \ast Z$ if and only if $Y \simeq Z$. More precisely, every pointed isomorphism $\Theta \co R \ast Y \to R \ast Z$ satisfies $\Theta(\lambda_Y(\cal{Y})) = \lambda_Z(\cal{Z})$ and restricts to the pointed isomorphism $\lambda_Z^{-1} \circ \Theta \circ \lambda_Y \co Y \to Z$, and every pointed isomorphism $\theta \co Y \to Z$ extends to $\Id_R \ast \theta$.
\item Let $Y$ and $Z$ be singularly generated pairs. There is an expected pointed embedding $Y \to Z$ if and only if there is an expected pointed embedding $R \ast Y \to R \ast Z$.
\item Suppose that $R = P$, and let $Y = B \ast C$, where $B$ is singularly generated and $C$ is a pair with $P \ast C \simeq P$. Then $\Sigma Y$ is pointed isomorphic to $B$ and $P \ast Y \simeq P \ast B$. Consequently, for two pairs $Y,Y'$ of this form, $P \ast Y \simeq P \ast Y'$ if and only if $\Sigma Y \simeq \Sigma Y'$.
\end{enumerate}
\end{thm}

\begin{proof}
1. By Theorem~\ref{thm:free-sigma}, the singular subalgebra of $R \ast Y$ is generated by $\lambda_R(\Sigma\cal{R}) = \Cbb 1$ and $\lambda_Y(\Sigma\cal{Y})$, and the latter is a von Neumann algebra as the image of a von Neumann algebra by a normal injective $*$-homomorphism. For $R = P$ and $R = P_1$, $\Sigma\cal{R} = \Cbb 1$ by Corollary~\ref{cor:ac-bit}.

2. Since $\Sigma\cal{Y} = \cal{Y}$ and $\Sigma\cal{Z} = \cal{Z}$, the first part shows that the singular subalgebras of $R \ast Y$ and $R \ast Z$ are $\lambda_Y(\cal{Y})$ and $\lambda_Z(\cal{Z})$. By the fifth part of Proposition~\ref{prop:sigma-intrinsic}, a pointed isomorphism $\Theta$ maps the first onto the second. Then $\theta \ov{\mathrm{def}}{=} \lambda_Z^{-1} \circ \Theta \circ \lambda_Y$ is a normal unital $*$-isomorphism of $\cal{Y}$ onto $\cal{Z}$, and $\varphi_Z \circ \theta = \varphi_{R \ast Z} \circ \Theta \circ \lambda_Y = \varphi_{R \ast Y} \circ \lambda_Y = \varphi_Y$, using $\varphi_{R \ast Z} \circ \lambda_Z = \varphi_Z$ and $\varphi_{R \ast Y} \circ \lambda_Y = \varphi_Y$ from Lemma~\ref{lem:free-product}. Conversely, $\Id_R \ast \theta$ is a pointed isomorphism by the fourth part of Lemma~\ref{lem:free-product}, and it extends $\theta$ in the sense that $(\Id_R \ast \theta) \circ \lambda_Y = \lambda_Z \circ \theta$.

3. Let $\iota \co Y \to Z$ be an expected pointed embedding. The subalgebra $\iota(\cal{Y}) \subset \cal{Z}$ is globally invariant under $\sigma^{\varphi_Z}$ by Lemma~\ref{lem:expectation}. Proposition~\ref{prop:free-subpairs}, applied to $R \ast Z$ with the subalgebras $\cal{R}$ and $\iota(\cal{Y})$ of the two components, shows that the von Neumann algebra $\cal{Q}$ generated by $\lambda_R(\cal{R})$ and $\lambda_Z(\iota(\cal{Y}))$ is the range of a state-preserving normal conditional expectation and that there is a pointed isomorphism $\Xi \co R \ast (\iota(\cal{Y}),\varphi_Z|_{\iota(\cal{Y})}) \to (\cal{Q},\varphi_{R \ast Z}|_{\cal{Q}})$ compatible with the embeddings. Composing $\Xi$ with the pointed isomorphism $\Id_R \ast \iota \co R \ast Y \to R \ast (\iota(\cal{Y}),\varphi_Z|_{\iota(\cal{Y})})$ of Lemma~\ref{lem:free-product} gives an expected pointed embedding $R \ast Y \to R \ast Z$. Conversely, let $\kappa \co R \ast Y \to R \ast Z$ be an expected pointed embedding. By the third part of Proposition~\ref{prop:sigma-intrinsic} and the first part of the theorem, $\kappa$ restricts to an expected pointed embedding of $(\lambda_Y(\cal{Y}),\varphi_{R \ast Y}|)$ into $(\lambda_Z(\cal{Z}),\varphi_{R \ast Z}|)$. Composing with the pointed isomorphisms $\lambda_Y \co Y \to (\lambda_Y(\cal{Y}),\varphi_{R \ast Y}|)$ and $\lambda_Z^{-1}$, and transporting the conditional expectation by $\lambda_Z^{-1}$, we obtain an expected pointed embedding $Y \to Z$. Explicitly, let $\E$ denote the state-preserving expectation from $\lambda_Z(\cal{Z})$ onto $\kappa(\lambda_Y(\cal{Y}))$ supplied by the restriction. Then $\lambda_Z^{-1} \circ \E \circ \lambda_Z$ is a normal conditional expectation from $\cal{Z}$ onto $(\lambda_Z^{-1} \circ \kappa \circ \lambda_Y)(\cal{Y})$, and $\varphi_Z \circ \lambda_Z^{-1} \circ \E \circ \lambda_Z = \varphi_{R \ast Z} \circ \E \circ \lambda_Z = \varphi_Z$.

4. Let $\Theta_0 \co P \ast C \to P$ be a pointed isomorphism. By the first part, the singular subalgebra of $P \ast C$ is $\lambda_C(\Sigma C)$, and by the fifth part of Proposition~\ref{prop:sigma-intrinsic}, $\Theta_0$ maps it onto $\Sigma\cal{P}_\infty = \Cbb 1$. Hence $\lambda_C(\Sigma C) = \Theta_0^{-1}(\Cbb 1) = \Cbb 1$, and $\Sigma C = \Cbb 1$ since $\lambda_C$ is injective. Theorem~\ref{thm:free-sigma} then shows that the singular subalgebra of $Y = B \ast C$ is generated by $\lambda_B(\Sigma B) = \lambda_B(B)$ and $\lambda_C(\Cbb 1) = \Cbb 1$, so that $\Sigma Y = (\lambda_B(B),\varphi_Y|) \simeq B$. Next, the fifth part of Lemma~\ref{lem:free-product}, applied to the family $(P,B,C)$ indexed by $\{1,2,3\}$ with the partitions $\{1\} \sqcup \{2,3\}$ and $\{1,3\} \sqcup \{2\}$, gives
\[
P \ast Y = P \ast (B \ast C) \simeq (P \ast C) \ast B \simeq P \ast B ,
\]
the last isomorphism being $\Theta_0 \ast \Id_B$. Finally, if $Y = B \ast C$ and $Y' = B' \ast C'$ are of this form, then $P \ast Y \simeq P \ast Y'$ if and only if $P \ast B \simeq P \ast B'$, which by the second part holds if and only if $B \simeq B'$, that is if and only if $\Sigma Y \simeq \Sigma Y'$.
\end{proof}

\begin{remark}\normalfont
\label{rem:cancel-limits}
1. Cancellation fails without an assumption on $Y$ and $Z$: by \eqref{eq:P-free-power}, $P \ast P \simeq P \simeq P \ast (\Cbb,\Id)$, whereas $P$ is not pointed isomorphic to the scalar pair. Theorem~\ref{thm:cancel} uses neither Theorem~\ref{thm:classification} nor any classification of singular measures: it rests on Theorem~\ref{thm:free-sigma} and on $\Sigma\cal{P}_\infty = \Cbb 1$.

2. The class described in the fourth part contains every free Araki--Woods pair, by the canonical decomposition $M \simeq A \ast S$ and Corollary~\ref{cor:P-absorbs-faw}, but it is not known which pairs $C$ satisfy $P \ast C \simeq P$ beyond the criterion of Theorem~\ref{thm:free-component} below.
\end{remark}


\section{Rigidity of the singular first chaos}
\label{sec:rigidity}

The recovery theorem identifies the singular subalgebra of a free Araki--Woods pair, but not the individual singular letters: a pointed isomorphism of singular parts could a priori mix the first chaos with higher tensor degrees. We show that this does not happen when the singular measure is disjoint from its higher convolution powers, and that this disjointness is itself an invariant. Under this assumption the mixed pairs are classified by the measure class and the multiplicity of their singular part (Theorem~\ref{thm:first-chaos}). We then construct examples with Riesz products.

\subsection{Spectral types and multiplicities}
\label{subsec:spectral-types}

Two finite positive Borel measures on $\R$ are \emph{equivalent}, written $\alpha \sim \beta$, if they have the same null sets. If $\alpha \sim \alpha'$ and $\beta \sim \beta'$, then $\alpha * \beta \sim \alpha' * \beta'$: indeed $\alpha \ot \beta$ and $\alpha' \ot \beta'$ are equivalent on $\R^2$, the density of one with respect to the other being the product of the two densities, and $(\alpha*\beta)(B) = (\alpha \ot \beta)(\{(x,y) : x+y \in B\})$. For a finite positive Borel measure $\nu$ and $p \geq 1$ we write $\bigvee_{n \geq p}\nu^{*n}$ for the equivalence class of the measures $\sum_{n \geq p}c_n\nu^{*n}$, where $c_n > 0$ and $\sum_nc_n\nu(\R)^n < \infty$, for instance $c_n = 2^{-n}(1+\nu(\R))^{-n}$; all these measures have the same null sets, namely the Borel sets $B$ with $\nu^{*n}(B) = 0$ for every $n \geq p$. The zero measure is allowed. Since convolution is bilinear and $\sigma$-additive in each variable,
\begin{equation}
\label{eq:square-of-vee}
\Big(\sum_{n \geq 1}c_n\nu^{*n}\Big) * \Big(\sum_{k \geq 1}c_k\nu^{*k}\Big) = \sum_{p \geq 2}\Big(\sum_{n+k = p}c_nc_k\Big)\nu^{*p} \in \bigvee_{p \geq 2}\nu^{*p} .
\end{equation}
We say that a mutual singularity $\nu \perp \bigvee_{n \geq 2}\nu^{*n}$ holds if $\nu$ is singular with respect to one, equivalently every, measure of this class. This holds if and only if $\nu \perp \nu^{*n}$ for every $n \geq 2$: if $\nu$ is carried by Borel sets $N_n$ with $\nu^{*n}(N_n) = 0$, it is carried by $\bigcap_nN_n$, which is null for every $\nu^{*n}$.

Let $T$ be a selfadjoint operator on a separable Hilbert space $H$. A \emph{maximal spectral type} of $T$ is a finite positive Borel measure $\rho_T$ such that $\rho_T(B) = 0$ if and only if $E_T(B) = 0$, for every Borel set $B$. If $(\xi_k)_{k \geq 1}$ is a dense sequence in the unit sphere of $H$, then $\rho_T \ov{\mathrm{def}}{=} \sum_k2^{-k}\nu_{\xi_k}$ is such a measure, since $E_T(B) = 0$ if and only if $E_T(B)\xi_k = 0$ for every $k$; we take $\rho_T = 0$ if $H = \{0\}$. Two maximal spectral types are equivalent, and every spectral measure $\nu_\xi$ is absolutely continuous with respect to $\rho_T$. If $V \co H \to H'$ is a unitary with $VE_T(B) = E_{T'}(B)V$ for every Borel set $B$, then $\rho_T \sim \rho_{T'}$. For a finite positive Borel measure $\rho$ we denote by $M_\rho^\infty$ the operator of multiplication by the variable on $\L^2(\R,\rho;\ell^2)$, the space of square integrable functions with values in $\ell^2 = \ell^2(\{1,2,\ldots\})$; it has maximal spectral type $\rho$. Unitary equivalence of selfadjoint operators means intertwining of the spectral measures by a unitary.

\begin{lemma}
\label{lem:uniform-mult}
Let $T$ be a selfadjoint operator on a separable Hilbert space $H$, and let $\rho$ be a finite positive Borel measure.
\begin{enumerate}
\item If $\rho' \sim \rho$, then $M_\rho^\infty$ and $M_{\rho'}^\infty$ are unitarily equivalent.
\item If $\nu_\xi \ll \rho$ for every $\xi \in H$, then $T$ is unitarily equivalent to the restriction of $M_\rho^\infty$ to a reducing subspace.
\item If $H = H_0 \oplus H_1$ with reducing subspaces $H_0,H_1$, the restriction of $T$ to $H_0$ is unitarily equivalent to $M_\rho^\infty$, and $\nu_\xi \ll \rho$ for every $\xi \in H_1$, then $T$ is unitarily equivalent to $M_\rho^\infty$.
\item If $H = \bigoplus_{n \geq 1}H_n$ is a finite or countable orthogonal sum of reducing subspaces and the restriction of $T$ to $H_n$ is unitarily equivalent to $M_{\rho_n}^\infty$ for finite measures $\rho_n$, then $T$ is unitarily equivalent to $M_\rho^\infty$ for every finite measure $\rho$ equivalent to $\sum_n2^{-n}(1+\rho_n(\R))^{-1}\rho_n$.
\item If $B$ is a Borel set and $T$ is unitarily equivalent to $M_\rho^\infty$, then the restriction of $T$ to $E_T(B)H$ is unitarily equivalent to $M_{\rho|_B}^\infty$, where $\rho|_B(C) = \rho(B \cap C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Let $w$ be a version of $\d\rho/\d\rho'$; it is positive $\rho'$-almost everywhere. The map $f \mapsto w^{\frac{1}{2}}f$ is a unitary from $\L^2(\R,\rho;\ell^2)$ onto $\L^2(\R,\rho';\ell^2)$, with inverse $g \mapsto w^{-\frac{1}{2}}g$, and it commutes with the multiplications by bounded Borel functions.

2. Let $(\eta_n)_{n \geq 1}$ be a dense sequence in $H$. For $\xi \in H$ let $Z(\xi)$ be the closure of $\{g(T)\xi : g \text{ bounded Borel}\}$, a closed subspace invariant under every $g(T)$, hence reducing. Define inductively $\xi_n \ov{\mathrm{def}}{=} (1-P_{n-1})\eta_n$, where $P_{n-1}$ is the orthogonal projection onto $Z(\xi_1) \oplus \cdots \oplus Z(\xi_{n-1})$ ($P_0 = 0$). Since $P_{n-1}$ commutes with every $g(T)$, $Z(\xi_n) \subset (1-P_{n-1})H$, so the subspaces $Z(\xi_n)$ are mutually orthogonal, and $\eta_n = P_{n-1}\eta_n+\xi_n \in Z(\xi_1) \oplus \cdots \oplus Z(\xi_n)$. Hence $H = \bigoplus_nZ(\xi_n)$. By the spectral theorem, $g(T)\xi_n \mapsto g$ extends to a unitary from $Z(\xi_n)$ onto $\L^2(\R,\nu_{\xi_n})$ intertwining $T$ with the multiplication by the variable, since $\norm{g(T)\xi_n}^2 = \int|g|^2\d\nu_{\xi_n}$ and bounded Borel functions are dense in $\L^2(\R,\nu_{\xi_n})$. Let $E_n \ov{\mathrm{def}}{=} \{\d\nu_{\xi_n}/\d\rho > 0\}$ for a version of the derivative. As in the first part, $\L^2(\R,\nu_{\xi_n})$ is unitarily equivalent to $\L^2(\R,\rho|_{E_n})$, which is the reducing subspace of $\L^2(\R,\rho)$ of functions vanishing outside $E_n$. Placing the $n$th summand in the $n$th coordinate of $\ell^2$ gives a unitary from $H$ onto a reducing subspace of $\L^2(\R,\rho;\ell^2)$ intertwining $T$ with $M_\rho^\infty$.

3. By the second part, the restriction of $T$ to $H_1$ is unitarily equivalent to $\bigoplus_{k \in K}M_{\rho|_{E_k}}$ for a finite or countable set $K$ and Borel sets $E_k$, where $M_{\rho|_{E_k}}$ is the multiplication by the variable on $\L^2(\R,\rho|_{E_k}) = \one_{E_k}\L^2(\R,\rho)$. If $K$ is empty there is nothing to prove. Otherwise write $\L^2(\R,\rho;\ell^2) = \bigoplus_{k \in K}\bigoplus_{p \geq 1}\L^2(\R,\rho)$, using a bijection of $\{1,2,\ldots\}$ with $K \times \{1,2,\ldots\}$. For each $k$, using $\L^2(\R,\rho) = \one_{E_k}\L^2(\R,\rho) \oplus \one_{\R \setminus E_k}\L^2(\R,\rho)$ and the shift $p \mapsto p+1$ of the summation index,
\[
\one_{E_k}\L^2 \oplus \bigoplus_{p \geq 1}\L^2
= \Big(\bigoplus_{p \geq 0}\one_{E_k}\L^2\Big) \oplus \Big(\bigoplus_{p \geq 1}\one_{\R \setminus E_k}\L^2\Big)
\cong \Big(\bigoplus_{p \geq 1}\one_{E_k}\L^2\Big) \oplus \Big(\bigoplus_{p \geq 1}\one_{\R \setminus E_k}\L^2\Big)
= \bigoplus_{p \geq 1}\L^2 ,
\]
with $\L^2 = \L^2(\R,\rho)$, all identifications commuting with the multiplications by bounded Borel functions. Summing over $k \in K$ proves the claim.

4. Put $\rho' \ov{\mathrm{def}}{=} \sum_n2^{-n}(1+\rho_n(\R))^{-1}\rho_n$; by the first part we may assume $\rho = \rho'$. Each $\rho_n$ is absolutely continuous with respect to $\rho$; let $E_n$ be the set where a version of $\d\rho_n/\d\rho$ is positive. As in the first part, $M_{\rho_n}^\infty$ is unitarily equivalent to the multiplication by the variable on $\L^2(\R,\rho|_{E_n};\ell^2)$. The set $\R \setminus \bigcup_nE_n$ is $\rho$-null, since it is $\rho_n$-null for every $n$. Let $G_n \ov{\mathrm{def}}{=} E_n \setminus \bigcup_{k < n}E_k$. Then $\L^2(\R,\rho|_{E_n};\ell^2) = \L^2(\R,\rho|_{G_n};\ell^2) \oplus \L^2(\R,\rho|_{E_n \setminus G_n};\ell^2)$, and $\bigoplus_n\L^2(\R,\rho|_{G_n};\ell^2) = \L^2(\R,\rho;\ell^2)$ because the $G_n$ form a partition of a $\rho$-conull set. The remaining summands have spectral measures absolutely continuous with respect to $\rho$, and the third part applies.

5. The unitary carries $E_T(B)H$ onto $\one_B\L^2(\R,\rho;\ell^2) = \L^2(\R,\rho|_B;\ell^2)$.
\end{proof}

The multiplicity function of a free Araki--Woods pair can be read off from the one-particle space, as follows.

\begin{lemma}
\label{lem:multiplicity-invariant}
For $k = 1,2$ let $\mu_k$ be a finite Borel measure, let $m_k \co \R \to \{1,2,\ldots\} \cup \{\infty\}$ be a Borel function, and let $L_k$ be the multiplication by the variable on $H_k \ov{\mathrm{def}}{=} \bigoplus_{j \geq 1}\L^2(\{m_k \geq j\},\mu_k)$. If $V \co H_1 \to H_2$ is a unitary with $Vh(L_1) = h(L_2)V$ for every bounded Borel function $h$, then $\mu_1 \sim \mu_2$ and $m_1 = m_2$ almost everywhere for $\mu_1$.
\end{lemma}

\begin{proof}
Since $\{m_k \geq 1\} = \R$, the operator $\one_B(L_k)$ vanishes if and only if $\mu_k(B) = 0$, and $V\one_B(L_1)V^* = \one_B(L_2)$; hence $\mu_1 \sim \mu_2$. For $f \in H_k$ and $s \in \R$ let $f(s) \ov{\mathrm{def}}{=} (f_j(s))_{j \leq m_k(s)}$, a vector of the Hilbert space $\Cbb^{m_k(s)}$ (of $\ell^2$ if $m_k(s) = \infty$), defined for $\mu_k$-almost every $s$. Then $\la h(L_k)f,g\ra = \int h(s)\la f(s),g(s)\ra\d\mu_k(s)$ for bounded Borel $h$. Fix $p \geq 1$ and a Borel set $B$. We claim that $m_k \geq p$ $\mu_k$-almost everywhere on $B$ if and only if there are $f^{(1)},\ldots,f^{(p)} \in H_k$ with
\begin{equation}
\label{eq:p-frame}
\la h(L_k)f^{(a)},f^{(b)}\ra = \delta_{a,b}\int_Bh\d\mu_k \quad\text{for all bounded Borel } h \text{ and } 1 \leq a,b \leq p .
\end{equation}
If $m_k \geq p$ on $B$ up to a $\mu_k$-null set, take $f^{(a)}$ equal to $\one_B$ in the $a$th sheet and $0$ elsewhere. Conversely, \eqref{eq:p-frame} means $\int h(s)\la f^{(a)}(s),f^{(b)}(s)\ra\d\mu_k(s) = \delta_{a,b}\int_Bh\d\mu_k$ for every bounded Borel $h$, hence $\la f^{(a)}(s),f^{(b)}(s)\ra = \delta_{a,b}\one_B(s)$ for $\mu_k$-almost every $s$. For almost every $s \in B$ this gives $p$ orthonormal vectors in $\Cbb^{m_k(s)}$, so that $m_k(s) \geq p$. To transport \eqref{eq:p-frame}, put $w \ov{\mathrm{def}}{=} \d\mu_1/\d\mu_2$, chosen finite and strictly positive off a set null for both $\mu_1$ and $\mu_2$. Given a frame for $k = 1$, put $g^{(a)} \ov{\mathrm{def}}{=} Vf^{(a)}$ for $1 \leq a \leq p$. By unitarity and intertwining, for every bounded Borel function $h$,
\[
\int_\R h(s)\la g^{(a)}(s),g^{(b)}(s)\ra\d\mu_2(s)
= \delta_{a,b}\int_B h(s)w(s)\d\mu_2(s) .
\]
Thus the pointwise Gram matrix is $w\one_B I_p$ almost everywhere for $\mu_2$. Taking $\tilde g^{(a)}(s) \ov{\mathrm{def}}{=} w(s)^{-\frac{1}{2}}g^{(a)}(s)$ there and zero on the exceptional set gives the required frame for $k = 2$. Indeed $\norm{\tilde g^{(a)}}^2 = \mu_2(B) < \infty$, even when the multiplier is unbounded. The reverse implication uses $V^*$ and $\d\mu_2/\d\mu_1$. Hence, for every $p$ and $B$, $m_1 \geq p$ almost everywhere on $B$ if and only if $m_2 \geq p$ almost everywhere on $B$. Applying this to $B = \{m_1 \geq p\}$ and to $B = \{m_2 \geq p\}$ shows that the sets $\{m_1 \geq p\}$ and $\{m_2 \geq p\}$ coincide up to null sets for every $p$, hence $m_1 = m_2$ almost everywhere.
\end{proof}

\subsection{An intrinsic test for the first chaos}
\label{subsec:first-chaos}

Let $X = (\cal{M},\varphi)$ be a pair and $\Sigma X = (\Sigma\cal{M},\varphi|)$ its singular subpair. By Proposition~\ref{prop:sigma-intrinsic} and Lemma~\ref{lem:expectation}, the subspace $\L_{\Sigma\cal{M}} = \ovl{(\Sigma\cal{M})\Omega}$ reduces $D_\varphi$, and so does
\[
\L_{\Sigma}^\circ \ov{\mathrm{def}}{=} \L_{\Sigma\cal{M}} \ominus \Cbb\Omega .
\]
Let $\rho_X$ be a maximal spectral type of the restriction of $D_\varphi$ to $\L_\Sigma^\circ$. We define
\begin{equation}
\label{eq:K-X}
\cal{K}_X \ov{\mathrm{def}}{=} \big\{\xi \in \L_\Sigma^\circ : \nu_\xi \perp \rho_X * \rho_X\big\} ,\qquad
\Lambda\cal{M} \ov{\mathrm{def}}{=} \big\{x \in \Sigma\cal{M} : x\Omega \in \cal{K}_X\big\}'' .
\end{equation}
By Lemma~\ref{lem:sing-subspace}, applied to the restriction of $D_\varphi$ to $\L_\Sigma^\circ$ with the reference measure $\rho_X*\rho_X$, the set $\cal{K}_X$ is a closed subspace reducing $D_\varphi$; it does not depend on the choice of $\rho_X$ within its equivalence class. The generating set in the second definition is selfadjoint. Indeed $J_\varphi$ preserves $\L_\Sigma^\circ$ and reverses the sign of $D_\varphi$, so reflection preserves the class of $\rho_X$ and that of $\rho_X*\rho_X$. For $x\Omega \in \cal{K}_X$, the spectral measure of $\Delta_\varphi^{\frac{1}{2}}x\Omega$ is $\e^s\d\nu_{x\Omega}(s)$, a finite measure since $x\Omega \in \dom S_\varphi$. Its reflection is the spectral measure of $x^*\Omega$, which is therefore still singular with respect to $\rho_X*\rho_X$.

\begin{lemma}
\label{lem:K-invariant}
Let $\Theta \co X_1 \to X_2$ be a pointed isomorphism. Then $U_\Theta(\cal{K}_{X_1}) = \cal{K}_{X_2}$ and $\Theta(\Lambda\cal{M}_1) = \Lambda\cal{M}_2$. In particular the property $\Lambda\cal{M} = \Sigma\cal{M}$ is invariant under pointed isomorphisms.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:sigma-intrinsic}, $\Theta(\Sigma\cal{M}_1) = \Sigma\cal{M}_2$, so that $U_\Theta$ maps $(\Sigma\cal{M}_1)\Omega_1$ onto $(\Sigma\cal{M}_2)\Omega_2$, $\L_{\Sigma\cal{M}_1}$ onto $\L_{\Sigma\cal{M}_2}$, and, since $U_\Theta\Omega_1 = \Omega_2$, the space $\L_{\Sigma,1}^\circ$ onto $\L_{\Sigma,2}^\circ$. By Lemma~\ref{lem:gns-intertwine}, $U_\Theta$ intertwines the spectral measures of $D_{\varphi_1}$ and $D_{\varphi_2}$, so $\rho_{X_1} \sim \rho_{X_2}$, hence $\rho_{X_1}*\rho_{X_1} \sim \rho_{X_2}*\rho_{X_2}$, and the fifth part of Lemma~\ref{lem:sing-subspace} gives $U_\Theta(\cal{K}_{X_1}) = \cal{K}_{X_2}$. For $x \in \Sigma\cal{M}_1$, $\Theta(x)\Omega_2 = U_\Theta x\Omega_1$, so $x\Omega_1 \in \cal{K}_{X_1}$ if and only if $\Theta(x)\Omega_2 \in \cal{K}_{X_2}$. Hence $\Theta$ maps the generating set of $\Lambda\cal{M}_1$ onto that of $\Lambda\cal{M}_2$.
\end{proof}

For a free Araki--Woods pair we now compute these objects. Let $M = (\Gamma(\mu,m)'',\varphi_{\mu,m})$ with the canonical decomposition of Subsection~\ref{subsec:recovery}, so that $\Sigma\cal{M} = \Gamma_\sng$, $\L_{\Sigma\cal{M}} = \F(H_\sng)$ and $\L_\Sigma^\circ = \bigoplus_{n \geq 1}H_\sng^{\ot n}$ by Theorem~\ref{thm:recover} and Lemma~\ref{lem:singular-fock}. We write $\mu_\sng^{*n}$ for the $n$-fold convolution power.

\begin{lemma}
\label{lem:K-compute}
Let $M$ be as above.
\begin{enumerate}
\item For $n \geq 1$ and a Borel set $B$, $E_{D}(B)$ vanishes on $H_\sng^{\ot n}$ if and only if $\mu_\sng^{*n}(B) = 0$. Consequently $\rho_M \in \bigvee_{n \geq 1}\mu_\sng^{*n}$ and $\rho_M*\rho_M \in \bigvee_{n \geq 2}\mu_\sng^{*n}$.
\item There is a symmetric Borel set $N_1$ with $\rho_M*\rho_M(N_1) = 0$ such that $\cal{K}_M = \one_{N_1}(L)H_\sng = \bigoplus_{j \geq 1}\L^2(\Sigma_j \cap N_1,\mu_\sng)$, a subspace of the first chaos. Moreover $\mu_\sng(\R \setminus N_1) = 0$ if and only if $\mu_\sng \perp \bigvee_{n \geq 2}\mu_\sng^{*n}$.
\item $\Lambda\cal{M}$ is the von Neumann algebra generated by the fields $W(f)$, $f \in K \cap \cal{K}_M$, and $\Lambda\cal{M} = \Sigma\cal{M}$ if and only if $\mu_\sng \perp \bigvee_{n \geq 2}\mu_\sng^{*n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. By \eqref{eq:tensor-sheets}, $H_\sng^{\ot n}$ is the subspace of $H^{\ot n}$ consisting of the families of functions supported in the sets $(\Sigma_{j_1} \cap N) \times \cdots \times (\Sigma_{j_n} \cap N)$; since $\mu^{\ot n}$ coincides with $\mu_\sng^{\ot n}$ on subsets of $N^n$, we have $H_\sng^{\ot n} = \bigoplus_{(j_1,\ldots,j_n)}\L^2(\Sigma_{j_1} \times \cdots \times \Sigma_{j_n},\mu_\sng^{\ot n})$, and by \eqref{eq:modular-fock} $E_D(B)$ acts on each summand as the multiplication by $\one_B(s_1+\cdots+s_n)$. This multiplication vanishes on the summand if and only if $\mu_\sng^{\ot n}(\{s \in \Sigma_{j_1} \times \cdots \times \Sigma_{j_n} : s_1+\cdots+s_n \in B\}) = 0$. For $j_1 = \cdots = j_n = 1$, the sheet $\Sigma_1 = \R$ gives the condition $\mu_\sng^{*n}(B) = 0$, since $\mu_\sng^{*n}$ is the image of $\mu_\sng^{\ot n}$ under $(s_1,\ldots,s_n) \mapsto s_1+\cdots+s_n$; this condition implies the vanishing on all the other summands, whose sheets are smaller. Hence $E_D(B)$ vanishes on $\L_\Sigma^\circ$ if and only if $\mu_\sng^{*n}(B) = 0$ for all $n \geq 1$, which proves the second assertion, and the third follows from the stability of equivalence under convolution and from \eqref{eq:square-of-vee}. We also record that, by the same computation, every vector of $H_\sng^{\ot n}$ has a spectral measure absolutely continuous with respect to $\mu_\sng^{*n}$.

2. The measures $\mu_\sng^{*n}$ are symmetric, since $\mu_\sng$ is and the reflection is a group automorphism of $\R$, so we may choose $\rho_M = \sum_{n \geq 1}c_n\mu_\sng^{*n}$ symmetric, and then $\rho \ov{\mathrm{def}}{=} \rho_M*\rho_M$ is symmetric. Let $\mu_\sng = \mu'+\mu''$ be the Lebesgue decomposition of $\mu_\sng$ with respect to $\rho$, with $\mu' \perp \rho$ and $\mu'' \ll \rho$. Both are symmetric by uniqueness. Choose a Borel set $N_2$ with $\rho(N_2) = 0$ and $\mu'(\R \setminus N_2) = 0$, and put $N_1 \ov{\mathrm{def}}{=} N_2 \cap (-N_2)$. Then $\rho(N_1) = 0$, $\mu'(\R \setminus N_1) \leq \mu'(\R \setminus N_2)+\mu'(-(\R \setminus N_2)) = 0$, and $\mu''(N_1) = 0$. Let $\xi \in \cal{K}_M$ and let $\xi_n$ be its component in $H_\sng^{\ot n}$. The projection onto $H_\sng^{\ot n}$ commutes with $E_D$, so $\nu_{\xi_n} \leq \nu_\xi$ by Lemma~\ref{lem:sing-subspace}, hence $\nu_{\xi_n} \perp \rho$. For $n \geq 2$, $\nu_{\xi_n} \ll \mu_\sng^{*n} \ll \rho$ by the first part. A measure which is both singular and absolutely continuous with respect to $\rho$ vanishes, so $\xi_n = 0$ for $n \geq 2$, and $\cal{K}_M \subset H_\sng$. For $f \in H_\sng$, $\nu_f(B) = \sum_j\int_{B \cap \Sigma_j}|f_j|^2\d\mu_\sng$. If $f = \one_{N_1}(L)f$, then $\nu_f$ is carried by the $\rho$-null set $N_1$, so $f \in \cal{K}_M$. Conversely, if $f \in \cal{K}_M$, then $g \ov{\mathrm{def}}{=} \one_{\R \setminus N_1}(L)f$ satisfies $\nu_g \leq \nu_f \perp \rho$, and $\nu_g$ is absolutely continuous with respect to the restriction of $\mu_\sng$ to $\R \setminus N_1$, which is $\mu''$ restricted to $\R \setminus N_1$, hence $\nu_g \ll \rho$. Thus $\nu_g = 0$, $g = 0$ and $f = \one_{N_1}(L)f$. Finally $\mu_\sng(\R \setminus N_1) = \mu''(\R \setminus N_1) = \mu''(\R)$, which vanishes if and only if $\mu_\sng \perp \rho$, that is if and only if $\mu_\sng \perp \bigvee_{n \geq 2}\mu_\sng^{*n}$ by the first part.

3. Let $x \in \Sigma\cal{M}$ with $f \ov{\mathrm{def}}{=} x\Omega \in \cal{K}_M$. Then $f \in H_\sng$ lies in the first chaos. The vector $x\Omega$ is in the domain of $S_\varphi = J\Delta^{\frac{1}{2}}$, and by \eqref{eq:modular-fock} the first chaos reduces $\Delta$, on which $\Delta^{\frac{1}{2}} = \e^{\frac{L}{2}}$ and $J = \Rev_1 = j$. Hence $f \in \dom\e^{\frac{L}{2}} = \dom S_1$, the field $W(f)$ belongs to $\cal{M}$ and $W(f)\Omega = f = x\Omega$ by Lemma~\ref{lem:sheet-model}, so that $x = W(f)$ since $\Omega$ is separating. Conversely, for $f \in \cal{K}_M \cap \dom S_1$, the set $N_1$ being symmetric, $S_1f \in \cal{K}_M$, and $f = f_1+\i f_2$ with $f_1,f_2 \in K \cap \cal{K}_M$; thus $W(f) \in \Gamma_\sng = \Sigma\cal{M}$ and $W(f)\Omega = f \in \cal{K}_M$. Therefore the generating set of $\Lambda\cal{M}$ is $\{W(f) : f \in \cal{K}_M \cap \dom S_1\}$, which generates the same algebra as $\{W(f) : f \in K \cap \cal{K}_M\}$ by linearity of $W$.

If $\mu_\sng \perp \bigvee_{n \geq 2}\mu_\sng^{*n}$, then $\cal{K}_M = H_\sng$ by the second part, and $\Lambda\cal{M} = \Gamma_\sng = \Sigma\cal{M}$. Otherwise $\one_{\R \setminus N_1}(L)H_\sng$ is a nonzero subspace, whose orthogonal projection preserves $\dom S_1$ and commutes with $S_1$ there by symmetry of $N_1$, and as in the proof of Corollary~\ref{cor:ac-bit} it contains a nonzero $g \in K$. The fields $W(f)$, $f \in K \cap \cal{K}_M$, leave $\F(\cal{K}_M) \subset \F(H)$ invariant, so, as in the proof of Lemma~\ref{lem:singular-fock}, $(\Lambda\cal{M})\Omega \subset \F(\cal{K}_M)$. The vector $W(g)\Omega = g$ is nonzero and orthogonal to $\F(\cal{K}_M)$, since it lies in the first chaos and is orthogonal to $\cal{K}_M$. Hence $W(g) \in \Sigma\cal{M} \setminus \Lambda\cal{M}$.
\end{proof}

\begin{thm}
\label{thm:first-chaos}
For $k = 1,2$ let $M_k = (\Gamma(\mu_k,m_k)'',\varphi_k)$ be a free Araki--Woods pair, where $\mu_k$ is a finite symmetric Borel measure and $m_k$ is an even Borel multiplicity function. Write the Lebesgue decomposition as $\mu_k = \mu_{k,\ac}+\mu_{k,\sng}$, and denote the singular letters by $H_{k,\sng}$ and the singular part by $S_k = (\Gamma_{\sng,k},\varphi_k|)$. Consider the condition
\begin{equation}
\label{eq:primitive}
\mu_{k,\sng} \perp \bigvee_{n \geq 2}\mu_{k,\sng}^{*n} .
\end{equation}
\begin{enumerate}
\item Condition \eqref{eq:primitive} is intrinsic: it holds for $\mu_{k,\sng}$ if and only if $\Lambda\cal{M}_k = \Sigma\cal{M}_k$. In particular, if $M_1 \simeq M_2$, then \eqref{eq:primitive} holds for $k = 1$ if and only if it holds for $k = 2$.
\item Assume \eqref{eq:primitive} for $k = 1$ and let $\Theta \co M_1 \to M_2$ be a pointed isomorphism. Then $U_\Theta$ maps the singular first chaos $H_{1,\sng}$ onto $H_{2,\sng}$, and its restriction $V \co H_{1,\sng} \to H_{2,\sng}$ commutes with $j$ and with every $h(L)$ for bounded Borel functions $h$. Consequently $V$ restricts to an orthogonal equivalence between the singular parts of the orthogonal representations, $\Theta(W(f)) = W(Vf)$ for every $f \in \dom S_1 \cap H_{1,\sng}$, and the restriction of $U_\Theta$ to $\F(H_{1,\sng})$ is the second quantization $\F(V)$ of $V$. Moreover $\mu_{1,\sng} \sim \mu_{2,\sng}$ and $m_1 = m_2$ almost everywhere for $\mu_{1,\sng}$.
\item Assume that \eqref{eq:primitive} holds for $k = 1,2$. If $\mu_{1,\ac}$ and $\mu_{2,\ac}$ are both nonzero or both zero, then $M_1 \simeq M_2$ if and only if $\mu_{1,\sng} \sim \mu_{2,\sng}$ and $m_1 = m_2$ almost everywhere for $\mu_{1,\sng}$. If exactly one of them vanishes, then $M_1 \not\simeq M_2$ by Corollary~\ref{cor:ac-bit}, without \eqref{eq:primitive}.
\item Condition \eqref{eq:primitive} holds whenever $\mu_{k,\sng} * \mu_{k,\sng}$ is absolutely continuous with respect to $\lambda$.
\end{enumerate}
\end{thm}

\begin{proof}
1. The equivalence is the third part of Lemma~\ref{lem:K-compute}, and the invariance follows from Lemma~\ref{lem:K-invariant}.

2. By the first part, \eqref{eq:primitive} also holds for $k = 2$, and the second part of Lemma~\ref{lem:K-compute} gives $\cal{K}_{M_k} = H_{k,\sng}$ for $k = 1,2$. By Lemma~\ref{lem:K-invariant}, $U_\Theta(H_{1,\sng}) = H_{2,\sng}$. Let $V$ be the restriction. By Lemma~\ref{lem:gns-intertwine}, $U_\Theta$ intertwines the spectral measures of the modular logarithms and the modular conjugations. On the first chaos, the modular logarithm is $L$ and the modular conjugation is $j$, by \eqref{eq:modular-fock}. Hence $Vh(L) = h(L)V$ for bounded Borel $h$ and $Vj = jV$. In particular the measures of $f$ and $Vf$ for the respective one-particle generators coincide. Integrating $\min(\e^s,N)$ against these measures and letting $N \to \infty$ gives equality of the squared norms of the images under the square roots, allowing infinity. On the finite domain the intertwining follows by taking the norm limit of the truncated multipliers $\min(\e^{s/2},\sqrt N)$. It follows that $V$ maps $\dom\e^{\frac{L}{2}} \cap H_{1,\sng}$ onto $\dom\e^{\frac{L}{2}} \cap H_{2,\sng}$ and commutes with $S_1 = j\e^{\frac{L}{2}}$, so that $V(K \cap H_{1,\sng}) = K \cap H_{2,\sng}$, and that $V$ maps the real space $\{f \in H_{1,\sng} : jf = f\}$ onto the corresponding real space while intertwining the groups $\e^{-\i tL}$, which is an orthogonal equivalence of the singular parts of the representations of the second part of Lemma~\ref{lem:sheet-model}. For $f \in \dom S_1 \cap H_{1,\sng}$ the fields $W(f) \in \Gamma_{\sng,1}$ and $W(Vf) \in \Gamma_{\sng,2}$ satisfy
\[
\Theta(W(f))\Omega_2 = U_\Theta W(f)\Omega_1 = Vf = W(Vf)\Omega_2 ,
\]
hence $\Theta(W(f)) = W(Vf)$ since $\Omega_2$ is separating. The second quantization $\F(V) \co \F(H_{1,\sng}) \to \F(H_{2,\sng})$ fixes $\Omega$ and satisfies $\F(V)\ell(f)\F(V)^* = \ell(Vf)$, hence $\F(V)W(f)\F(V)^* = W(Vf)$ on these Fock spaces, since $VS_1 = S_1V$. For $f_1,\ldots,f_n \in K \cap H_{1,\sng}$,
\[
U_\Theta W(f_1) \cdots W(f_n)\Omega_1 = W(Vf_1) \cdots W(Vf_n)\Omega_2 = \F(V)W(f_1) \cdots W(f_n)\Omega_1 ,
\]
and the input vectors $W(f_1)\cdots W(f_n)\Omega_1$, including the empty product, are total in $\F(H_{1,\sng})$ by the proof of Lemma~\ref{lem:singular-fock}; thus $U_\Theta|_{\F(H_{1,\sng})} = \F(V)$. Finally, Lemma~\ref{lem:multiplicity-invariant}, applied to $V$ on the spaces $H_{k,\sng} = \bigoplus_j\L^2(\{m_k \geq j\},\mu_{k,\sng})$, gives $\mu_{1,\sng} \sim \mu_{2,\sng}$ and $m_1 = m_2$ almost everywhere for $\mu_{1,\sng}$.

3. The direct implication is the second part. Conversely, assume $\mu_{1,\sng} \sim \mu_{2,\sng}$ and $m_1 = m_2$ almost everywhere for $\mu_{1,\sng}$. By \eqref{eq:AS-pairs} and Lemma~\ref{lem:density-change}, applied with $\mu = \mu_{1,\sng}$ and $\mu_1 = \mu_{2,\sng}$, the singular part $S_1$ is pointed isomorphic to the pair of the sheet datum $(\mu_{2,\sng},(\{m_1 \geq j\} \cap \{w > 0\})_j)$, where $w$ is an even Borel version of $\d\mu_{1,\sng}/\d\mu_{2,\sng}$. Since $w > 0$ and $m_1 = m_2$ almost everywhere for $\mu_{2,\sng}$, these sheets coincide with $\{m_2 \geq j\}$ up to $\mu_{2,\sng}$-null sets, so that $S_1 \simeq S_2$. If $\mu_{1,\ac}$ and $\mu_{2,\ac}$ are nonzero, the second part of Theorem~\ref{thm:mixed} gives $M_1 \simeq M_2$. If $\mu_{1,\ac} = \mu_{2,\ac} = 0$, then $\Gamma_{\sng,k}$ is the whole algebra by the first part of Corollary~\ref{cor:ac-bit}, so that $M_k = S_k$ as pairs and $M_1 \simeq M_2$; this case uses neither Theorem~\ref{thm:mixed} nor Theorem~\ref{thm:classification}. The last assertion holds because $\Sigma\cal{M}_k = \cal{M}_k$ if and only if $\mu_{k,\ac} = 0$, and this property is invariant under pointed isomorphisms.

4. If $\mu_{k,\sng}*\mu_{k,\sng} \ll \lambda$, then $\mu_{k,\sng}^{*n} = \mu_{k,\sng}^{*(n-2)}*(\mu_{k,\sng}*\mu_{k,\sng}) \ll \lambda$ for every $n \geq 2$ by Lemma~\ref{lem:spectral-tensor}, where $\mu^{*0} = \delta_0$. Hence every measure of $\bigvee_{n \geq 2}\mu_{k,\sng}^{*n}$ is absolutely continuous, and it is singular with respect to the singular measure $\mu_{k,\sng}$.
\end{proof}

\begin{remark}\normalfont
\label{rem:first-chaos-scope}
1. The first, second and fourth parts, and the third part when $\mu_{1,\ac} = \mu_{2,\ac} = 0$, use neither Theorem~\ref{thm:mixed} nor Theorem~\ref{thm:classification}; they only use the recovery of the singular part, a spectral computation inside it and Lemma~\ref{lem:density-change}. In particular, singular pairs satisfying \eqref{eq:primitive} are classified up to pointed isomorphism by the measure class and the multiplicity function. The third part with nonzero absolutely continuous parts uses Theorem~\ref{thm:mixed}, hence Theorem~\ref{thm:classification}.

2. The test distinguishes the recovery of a subalgebra from the recovery of individual letters. Under \eqref{eq:primitive}, the subspace $\cal{K}_M$ of the centered singular space whose spectral measures are singular to the convolution square of the maximal type is exactly the first chaos of the singular part. When \eqref{eq:primitive} fails, the bounded elements with vectors in $\cal{K}_M$ generate a proper subalgebra of the singular part, and the first chaos is no longer detected by this test; Remark~\ref{rem:control-cases} shows that a pointed automorphism may then indeed move the first chaos.
\end{remark}


\subsection{Riesz products}
\label{subsec:riesz}

Let $\T \ov{\mathrm{def}}{=} \R/2\pi\Z$ with its normalized Haar measure $h$, and let $q \co \R \to \T$ be the quotient map. The Fourier coefficients of a finite complex Borel measure $\omega$ on $\T$ are $\widehat{\omega}(k) \ov{\mathrm{def}}{=} \int_{\T}\e^{-\i kt}\d\omega(t)$, $k \in \Z$; they determine $\omega$, and $\widehat{\omega_1*\omega_2} = \widehat{\omega_1}\widehat{\omega_2}$. We call an integer $k$ \emph{admissible} if $k = \sum_{j \geq 1}\epsilon_j4^j$ for a finitely supported sequence $\epsilon = (\epsilon_j)_{j \geq 1}$ with values in $\{-1,0,1\}$, called the digits of $k$.

\begin{lemma}
\label{lem:riesz}
1. Every admissible integer has a unique sequence of digits.

2. Let $b = (b_j)_{j \geq 1}$ be a sequence in $[0,1]$. There is a unique Borel probability measure $\omega_b$ on $\T$ such that $\widehat{\omega_b}(k) = \prod_{j : \epsilon_j \neq 0}\tfrac{b_j}{2}$ if $k$ is admissible with digits $\epsilon$, and $\widehat{\omega_b}(k) = 0$ otherwise. It is the weak$^*$ limit of the probability measures $P_Jh$, where $P_J(t) \ov{\mathrm{def}}{=} \prod_{j=1}^{J}(1+b_j\cos(4^jt))$, and it is invariant under $t \mapsto -t$. The sequence $b = 0$ gives $\omega_0 = h$.

3. For every integer $r \geq 1$, $\omega_b^{*r} = \omega_{b^{(r)}}$ with $b^{(r)}_j \ov{\mathrm{def}}{=} 2(\tfrac{b_j}{2})^r \in [0,1]$.

4. If $b$ and $c$ are sequences in $[0,1]$ with $\sum_{j \geq 1}(b_j-c_j)^2 = \infty$, then $\omega_b \perp \omega_c$. In particular $\omega_b \perp h$ if $\sum_jb_j^2 = \infty$.

5. If $\sum_jb_j^2 < \infty$, then $\omega_b$ is absolutely continuous with respect to $h$, with a density in $\L^2(\T,h)$.

6. If some convolution power $\omega_b^{*r}$, $r \geq 2$, is absolutely continuous with respect to $h$, then $\omega_b$ has no atom. If $\omega_b^{*r} \ll h$, then $\omega_b^{*r'} \ll h$ for every $r' \geq r$.
\end{lemma}

\begin{proof}
1. If $\sum_j\epsilon_j4^j = \sum_j\epsilon'_j4^j$ with different digit sequences, let $k$ be the largest index with $\delta_k \ov{\mathrm{def}}{=} \epsilon_k-\epsilon'_k \neq 0$. Then $|\delta_k| \geq 1$ and $|\delta_j| \leq 2$, so
\[
4^k \leq |\delta_k4^k| = \Big|\sum_{j=1}^{k-1}\delta_j4^j\Big| \leq 2\sum_{j=1}^{k-1}4^j = \frac{2(4^k-4)}{3} < 4^k ,
\]
a contradiction.

2. Since $0 \leq b_j \leq 1$, each factor of $P_J$ is nonnegative. Writing $1+b_j\cos(4^jt) = 1+\tfrac{b_j}{2}\e^{\i 4^jt}+\tfrac{b_j}{2}\e^{-\i 4^jt}$ and expanding,
\[
P_J(t) = \sum_{\epsilon \in \{-1,0,1\}^J}\Big(\prod_{j \leq J : \epsilon_j \neq 0}\frac{b_j}{2}\Big)\e^{\i(\sum_{j \leq J}\epsilon_j4^j)t} .
\]
By the first part, distinct $\epsilon$ give distinct frequencies. Hence $\widehat{P_Jh}(k)$ is the product $\prod_{j : \epsilon_j \neq 0}\tfrac{b_j}{2}$ if $k$ is admissible with digits supported in $\{1,\ldots,J\}$, and $0$ otherwise; in particular $\int P_J\d h = 1$. For $k = 0$ the coefficient is one for every $J$. For a fixed $k \neq 0$, this coefficient is constant for $J$ larger than the largest index of a nonzero digit of $k$, and it is $0$ for every $J$ if $k$ is not admissible, by uniqueness of the digits. Thus $\int g P_J\d h$ converges for every trigonometric polynomial $g$. Trigonometric polynomials are uniformly dense in the continuous functions on $\T$ and the $P_Jh$ are probability measures, so $\int gP_J\d h$ converges for every continuous $g$, to a positive linear functional taking the value $1$ at $1$. The Riesz representation theorem gives a probability measure $\omega_b$, whose Fourier coefficients are the limits computed above; it is unique since Fourier coefficients determine measures. The coefficients are real and satisfy $\widehat{\omega_b}(-k) = \widehat{\omega_b}(k)$, the digits of $-k$ being the opposites of those of $k$, so the image of $\omega_b$ under $t \mapsto -t$ has the same coefficients as $\omega_b$. For $b = 0$ all coefficients vanish except $\widehat{\omega_0}(0) = 1$.

3. We have $\widehat{\omega_b^{*r}}(k) = \widehat{\omega_b}(k)^r$, which is $\prod_{j : \epsilon_j \neq 0}(\tfrac{b_j}{2})^r = \prod_{j : \epsilon_j \neq 0}\tfrac{b^{(r)}_j}{2}$ for admissible $k$ and $0$ otherwise. Moreover $0 \leq b^{(r)}_j \leq 2^{1-r} \leq 1$. Uniqueness in the second part gives the claim.

4. Put $X_j(t) \ov{\mathrm{def}}{=} \cos(4^jt)$. Since $\pm4^j$ are admissible with a single nonzero digit, $\int X_j\d\omega_b = \tfrac{1}{2}(\widehat{\omega_b}(4^j)+\widehat{\omega_b}(-4^j)) = \tfrac{b_j}{2}$. For $j \neq l$, the integers $\pm(4^j+4^l)$ and $\pm(4^j-4^l)$ are admissible with exactly two nonzero digits, at the positions $j$ and $l$, so that
\[
\int X_jX_l\d\omega_b = \frac{1}{2}\int\big(\cos((4^j+4^l)t)+\cos((4^j-4^l)t)\big)\d\omega_b(t) = \frac{1}{2}\Big(\frac{b_jb_l}{4}+\frac{b_jb_l}{4}\Big) = \frac{b_j}{2}\cdot\frac{b_l}{2} .
\]
Thus the variables $X_j$ are pairwise uncorrelated under $\omega_b$, with variances at most $\int X_j^2\d\omega_b \leq 1$, and the same holds for $\omega_c$. For $J \geq 1$ put $A_J \ov{\mathrm{def}}{=} \sum_{j=1}^{J}(b_j-c_j)^2$ and
\[
Z_J \ov{\mathrm{def}}{=} \sum_{j=1}^{J}(b_j-c_j)\Big(X_j-\frac{b_j+c_j}{4}\Big) .
\]
Its mean under $\omega_b$ is $\sum_{j \leq J}(b_j-c_j)(\tfrac{b_j}{2}-\tfrac{b_j+c_j}{4}) = \tfrac{A_J}{4}$, its mean under $\omega_c$ is $-\tfrac{A_J}{4}$, and its variance under either measure is at most $A_J$ by uncorrelatedness. Since $A_J$ increases to $\infty$, we can choose $J_1 < J_2 < \cdots$ with $A_{J_p} \geq p^2$. Chebyshev's inequality gives
\[
\omega_b\Big(Z_{J_p} \leq \frac{A_{J_p}}{8}\Big) \leq \omega_b\Big(\Big|Z_{J_p}-\frac{A_{J_p}}{4}\Big| \geq \frac{A_{J_p}}{8}\Big) \leq \frac{64}{A_{J_p}} \leq \frac{64}{p^2} ,
\]
and, since $Z_{J_p} \geq -A_{J_p}/8$ implies $|Z_{J_p}+A_{J_p}/4| \geq A_{J_p}/8$, the same variance bound around the negative mean gives $\omega_c(Z_{J_p} \geq -\tfrac{A_{J_p}}{8}) \leq \tfrac{64}{p^2}$. By the Borel--Cantelli lemma, for $\omega_b$-almost every $t$ we have $Z_{J_p}(t) > 0$ for all large $p$, and for $\omega_c$-almost every $t$ we have $Z_{J_p}(t) < 0$ for all large $p$. The Borel set $E$ of the $t$ with $Z_{J_p}(t) > 0$ for all but finitely many $p$ satisfies $\omega_b(E) = 1$ and $\omega_c(E) = 0$. The last assertion is the case $c = 0$.

5. By Parseval for the finite products and monotone convergence,
\[
\sum_{k \in \Z}|\widehat{\omega_b}(k)|^2 = \lim_{J \to \infty}\sum_{\epsilon \in \{-1,0,1\}^J}\prod_{j \leq J : \epsilon_j \neq 0}\frac{b_j^2}{4} = \lim_{J \to \infty}\prod_{j=1}^{J}\Big(1+\frac{b_j^2}{2}\Big) = \prod_{j=1}^{\infty}\Big(1+\frac{b_j^2}{2}\Big) ,
\]
which is bounded by $\exp(\tfrac{1}{2}\sum_{j \geq 1} b_j^2)$ and is finite when $\sum_jb_j^2 < \infty$. Then $g \ov{\mathrm{def}}{=} \sum_k\widehat{\omega_b}(k)\e^{\i kt}$ converges in $\L^2(\T,h)$, and the measure $gh$ has the same Fourier coefficients as $\omega_b$, so $\omega_b = gh$.

6. If $\omega_b(\{t_0\}) = \alpha > 0$, then $\omega_b^{*r}(\{rt_0\}) \geq \alpha^r > 0$, which is impossible for a measure absolutely continuous with respect to $h$. If $\beta \ll h$ and $\alpha$ is a finite measure, then $(\alpha*\beta)(B) = \int\beta(B-t)\d\alpha(t) = 0$ for every $h$-null Borel set $B$, by invariance of $h$; apply this to $\omega_b^{*r'} = \omega_b^{*(r'-r)}*\omega_b^{*r}$.
\end{proof}

To transfer these measures to $\R$, let $\theta \co [-\pi,\pi) \to \T$ be the restriction of $q$, a Borel isomorphism carrying the restriction of $\tfrac{1}{2\pi}\lambda$ to $h$. For a probability measure $\omega$ on $\T$ without atoms, let $\omega^\R$ be its image under $\theta^{-1}$, a probability measure on $\R$ carried by $[-\pi,\pi)$.

\begin{lemma}
\label{lem:transfer}
Let $\omega$ be a probability measure on $\T$ without atoms and $r \geq 1$.
\begin{enumerate}
\item $q_*((\omega^\R)^{*r}) = \omega^{*r}$, and $\omega^\R$ is symmetric if $\omega$ is invariant under $t \mapsto -t$. It has no atoms.
\item If $\omega^{*r} \perp h$, then $(\omega^\R)^{*r} \perp \lambda$; if $\omega^{*r} \ll h$, then $(\omega^\R)^{*r} \ll \lambda$.
\item If $\omega \perp \omega^{*2}$, then $\omega^\R \perp (\omega^\R)^{*2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\zeta = \omega^\R$. Since $q \circ \theta^{-1}$ is the identity, $q_*\zeta = \omega$, and $\zeta(q^{-1}(E)) = \omega(E)$ for Borel $E \subset \T$. The map $q$ is a group homomorphism, so $q_*(\alpha*\beta) = q_*\alpha*q_*\beta$, both sides being the image of $\alpha \ot \beta$ under $(x,y) \mapsto q(x)+q(y) = q(x+y)$; this gives the first assertion. If $\omega$ is invariant under $t \mapsto -t$, then $\zeta(-B) = \zeta(B)$ for Borel sets $B \subset (-\pi,\pi)$, because $\theta$ intertwines the reflections of $(-\pi,\pi)$ and of $\T \setminus \{q(\pi)\}$, and $\zeta(\{-\pi\}) = \omega(\{q(\pi)\}) = 0$; hence $\zeta$ is symmetric. Its atoms would be atoms of $\omega$.

If $E \subset \T$ is an $h$-null Borel set, then $q^{-1}(E) = \bigcup_{n \in \Z}(\theta^{-1}(E)+2\pi n)$ is a null set. If $B \subset \R$ is a null Borel set, then $E \ov{\mathrm{def}}{=} \bigcup_{n \in \Z}\theta((B-2\pi n) \cap [-\pi,\pi))$ is an $h$-null Borel set with $B \subset q^{-1}(E)$.

2. If $\omega^{*r}$ is carried by an $h$-null Borel set $E$, then $\zeta^{*r}$ is carried by $q^{-1}(E)$, since $\zeta^{*r}(\R \setminus q^{-1}(E)) = \omega^{*r}(\T \setminus E) = 0$, and $q^{-1}(E)$ is a null set. If $\omega^{*r} \ll h$ and $B$ is a null Borel set, choose $E$ as above; then $\zeta^{*r}(B) \leq \zeta^{*r}(q^{-1}(E)) = \omega^{*r}(E) = 0$.

3. Let $E$ be a Borel set with $\omega(\T \setminus E) = 0$ and $\omega^{*2}(E) = 0$. Then $\zeta(\R \setminus q^{-1}(E)) = 0$ and $\zeta^{*2}(q^{-1}(E)) = \omega^{*2}(E) = 0$.
\end{proof}

\begin{prop}
\label{prop:riesz}
1. There is a symmetric probability measure $\zeta$ on $\R$ without atoms, singular with respect to $\lambda$, such that $\zeta*\zeta$ is absolutely continuous with respect to $\lambda$.

2. There is a symmetric probability measure $\eta$ on $\R$ without atoms, singular with respect to $\lambda$, such that $\eta*\eta$ is singular with respect to $\lambda$ and to $\eta$, and $\eta^{*n}$ is absolutely continuous with respect to $\lambda$ for every $n \geq 3$. In particular $\eta \perp \bigvee_{n \geq 2}\eta^{*n}$, whereas $\eta+\eta*\eta$ is not singular with respect to $\bigvee_{n \geq 2}(\eta+\eta*\eta)^{*n}$.
\end{prop}

\begin{proof}
1. Take $b_j = (j+1)^{-\frac{1}{2}}$ and $\zeta \ov{\mathrm{def}}{=} \omega_b^\R$. Since $\sum_jb_j^2 = \sum_j(j+1)^{-1} = \infty$, $\omega_b \perp h$. By the third part of Lemma~\ref{lem:riesz}, $\omega_b^{*2} = \omega_{b^{(2)}}$ with $b^{(2)}_j = \tfrac{b_j^2}{2}$, and $\sum_j(b^{(2)}_j)^2 = \tfrac{1}{4}\sum_j(j+1)^{-2} < \infty$, so that $\omega_b^{*2} \ll h$. By the sixth part of Lemma~\ref{lem:riesz}, $\omega_b$ has no atoms, and Lemma~\ref{lem:transfer} gives the assertions for $\zeta$.

2. Take $b_j = (j+1)^{-\frac{1}{4}}$ and $\eta \ov{\mathrm{def}}{=} \omega_b^\R$. Since $\sum_jb_j^2 = \sum_j(j+1)^{-\frac{1}{2}} = \infty$, $\omega_b \perp h$. Next $\omega_b^{*2} = \omega_{b^{(2)}}$ with $b^{(2)}_j = \tfrac{b_j^2}{2}$ and $\sum_j(b^{(2)}_j)^2 = \tfrac{1}{4}\sum_j(j+1)^{-1} = \infty$, so $\omega_b^{*2} \perp h$. Since $0 \leq b_j \leq 1$, we have $b_j-\tfrac{b_j^2}{2} \geq \tfrac{b_j}{2}$, hence $\sum_j(b_j-b^{(2)}_j)^2 \geq \tfrac{1}{4}\sum_jb_j^2 = \infty$ and $\omega_b \perp \omega_b^{*2}$ by the fourth part of Lemma~\ref{lem:riesz}. Finally $\omega_b^{*3} = \omega_{b^{(3)}}$ with $b^{(3)}_j = \tfrac{b_j^3}{4}$ and $\sum_j(b^{(3)}_j)^2 = \tfrac{1}{16}\sum_j(j+1)^{-\frac{3}{2}} < \infty$, so $\omega_b^{*3} \ll h$, and $\omega_b^{*n} \ll h$ for every $n \geq 3$. The measure $\omega_b$ has no atoms, and Lemma~\ref{lem:transfer} transfers all these properties to $\eta$.

For $n \geq 3$, $\eta^{*n} \ll \lambda$ and $\eta \perp \lambda$ give $\eta \perp \eta^{*n}$; together with $\eta \perp \eta^{*2}$ this gives $\eta \perp \bigvee_{n \geq 2}\eta^{*n}$ by Subsection~\ref{subsec:spectral-types}. On the other hand, $\nu \ov{\mathrm{def}}{=} \eta+\eta*\eta$ satisfies $\nu \geq \eta*\eta$ and $\nu*\nu \geq \eta*\eta$, and $\eta*\eta \neq 0$; a nonzero measure dominated by two measures cannot be singular with respect to itself, so $\nu$ and $\nu*\nu$ are not mutually singular.
\end{proof}

\subsection{Two examples}
\label{subsec:examples}

\begin{prop}
\label{prop:separating-example}
1. Let $\zeta$ be as in the first part of Proposition~\ref{prop:riesz} and $M = (\Gamma(\zeta,2)'',\varphi_{\zeta,2})$, with constant multiplicity $2$. Then $M$ is singularly generated, but there are $x,y \in \cal{X}_{\varphi_{\zeta,2}}$ with $xy \notin \cal{X}_{\varphi_{\zeta,2}}$. In particular $\cal{X}_{\varphi_{\zeta,2}}$ is not an algebra, and $\L^2_\sng(\Gamma(\zeta,2)'',\varphi_{\zeta,2})$ is a proper subspace of $\L^2(\Gamma(\zeta,2)'',\varphi_{\zeta,2})$.

2. Let $\eta$ be as in the second part of Proposition~\ref{prop:riesz}, let $\gamma$ be the standard Gaussian probability measure on $\R$, and put
\[
\mu_1 \ov{\mathrm{def}}{=} \gamma+\eta ,\qquad \mu_2 \ov{\mathrm{def}}{=} \gamma+\eta+\eta*\eta ,\qquad M_k \ov{\mathrm{def}}{=} (\Gamma(\mu_k,\infty)'',\varphi_k) ,\quad k = 1,2 .
\]
Then the centralizers of $\varphi_1$ and $\varphi_2$ are trivial, and there is a unitary $V \co \L^2(M_1) \to \L^2(M_2)$ with $V\Omega_1 = \Omega_2$, $V\Delta_{\varphi_1}^{\i t}V^* = \Delta_{\varphi_2}^{\i t}$ for every $t \in \R$ and $VJ_{\varphi_1}V^* = J_{\varphi_2}$, so that also $VS_{\varphi_1}V^* = S_{\varphi_2}$. Nevertheless $M_1$ and $M_2$ are not pointed isomorphic.
\end{prop}

\begin{proof}
1. The measure $\zeta$ is singular, so $\mu_\ac = 0$ and $M$ is singularly generated by Corollary~\ref{cor:ac-bit}. Here $\Sigma_1 = \Sigma_2 = \R$ and $H = \L^2(\R,\zeta) \oplus \L^2(\R,\zeta)$. Let $a(s) = (\tfrac{2}{1+\e^s})^{\frac{1}{2}}$, a bounded function with $\e^{\frac{s}{2}}a(s) = a(-s)$, and put $f \ov{\mathrm{def}}{=} (a,0)$ and $g \ov{\mathrm{def}}{=} (0,a)$. Then $f,g \in \dom S_1$ and $S_1f = \e^{-\frac{s}{2}}\ovl{a(-s)} = a(s)$ in the first sheet, so $f \in K$, and the identical scalar equality on the second sheet gives $S_1g = g$, hence $g \in K$. The fields $x \ov{\mathrm{def}}{=} W(f)$ and $y \ov{\mathrm{def}}{=} W(g)$ satisfy $x\Omega = f$ and $y\Omega = g$, whose spectral measures $\nu_f = \nu_g = a^2\zeta$ are carried by a null set carrying $\zeta$; hence $x,y \in \cal{X}_{\varphi_{\zeta,2}}$. Since $\la g,S_1f\ra = \la g,f\ra = 0$, we get $xy\Omega = W(f)g = f \ot g+\ell(f)^*g = f \ot g$. By Lemma~\ref{lem:spectral-tensor} and \eqref{eq:modular-fock}, its spectral measure is $\nu_f*\nu_g$, which is absolutely continuous with respect to $\zeta*\zeta$, since $\nu_f \ot \nu_g \ll \zeta \ot \zeta$, hence absolutely continuous with respect to $\lambda$; it is nonzero, with total mass $\norm{f}^2\norm{g}^2$. Thus $xy\Omega$ is a nonzero absolutely continuous vector, and $xy \notin \cal{X}_{\varphi_{\zeta,2}}$.

2. The measures $\gamma$, $\eta$ and $\eta*\eta$ have no atoms (for the last one, $(\eta*\eta)(\{x\}) = \int\eta(\{x-t\})\d\eta(t) = 0$), so $\mu_1$ and $\mu_2$ have no atoms, and neither have their convolution powers. By \eqref{eq:modular-fock}, as in the first part of Lemma~\ref{lem:K-compute}, every vector of $H_k^{\ot n}$, $n \geq 1$, has a spectral measure absolutely continuous with respect to $\mu_k^{*n}$, hence without atom at $0$. Thus $\ker D_{\varphi_k} = \Cbb\Omega$, and the centralizer is trivial by Lemma~\ref{lem:centralizer-kernel}.

\emph{The modular operators.} With $m = \infty$ all sheets are $\R$ and $H_k = \bigoplus_{j \geq 1}\L^2(\R,\mu_k)$. The space $H_k^{\ot n}$ is the orthogonal sum, over $(j_1,\ldots,j_n) \in \{1,2,\ldots\}^n$, of copies of $\L^2(\R^n,\mu_k^{\ot n})$ on which $D_{\varphi_k}$ acts as the multiplication by $s_1+\cdots+s_n$. In one copy, the closed span of the functions $u(s_1+\cdots+s_n)$, $u$ bounded Borel, is unitarily equivalent to $\L^2(\R,\mu_k^{*n})$ with the multiplication by the variable, since $\int|u(s_1+\cdots+s_n)|^2\d\mu_k^{\ot n} = \int|u|^2\d\mu_k^{*n}$; and all spectral measures in the copy are absolutely continuous with respect to $\mu_k^{*n}$. Since there are infinitely many copies, the third part of Lemma~\ref{lem:uniform-mult} shows that the restriction of $D_{\varphi_k}$ to $H_k^{\ot n}$ is unitarily equivalent to $M^\infty_{\mu_k^{*n}}$, and the fourth part shows that its restriction to $\L^2(M_k) \ominus \Cbb\Omega$ is unitarily equivalent to $M^\infty_{\rho_k}$ with $\rho_k \ov{\mathrm{def}}{=} \sum_{n \geq 1}2^{-n}(1+\mu_k(\R))^{-n}\mu_k^{*n}$. We claim that $\rho_1 \sim \rho_2$. Since $\mu_1 \leq \mu_2$, $\mu_1^{*n} \leq \mu_2^{*n}$ for every $n$. Conversely $\mu_2 \leq \mu_1+\mu_1^{*2}$, because $\eta \leq \mu_1$ gives $\eta*\eta \leq \mu_1^{*2}$, so that $\mu_2^{*n} \leq (\mu_1+\mu_1^{*2})^{*n} = \sum_{l=0}^{n}\binom{n}{l}\mu_1^{*(n+l)}$, which is absolutely continuous with respect to $\rho_1$. More explicitly, on a $\rho_1$-null Borel set every term $\mu_1^{*(n+l)}$ with $0 \leq l \leq n$ vanishes. Hence all the $\mu_2^{*n}$ vanish there. The reverse implication uses $\mu_1^{*n} \leq \mu_2^{*n}$ term by term, without comparing the normalizing coefficients in the two sums.

\emph{Matching the conjugations.} Write $\L^2_k \ov{\mathrm{def}}{=} \L^2(M_k) \ominus \Cbb\Omega_k$ and $E_k$ for the spectral measure of $D_{\varphi_k}$. Since $\ker D_{\varphi_k} = \Cbb\Omega_k$, $\L^2_k = E_k((0,\infty))\L^2_k \oplus E_k((-\infty,0))\L^2_k$, and $J_{\varphi_k}$ maps the first summand onto the second, since $J_{\varphi_k}E_k(B)J_{\varphi_k} = E_k(-B)$. By the fifth and first parts of Lemma~\ref{lem:uniform-mult}, the restrictions of $D_{\varphi_1}$ and $D_{\varphi_2}$ to $E_k((0,\infty))\L^2_k$ are both unitarily equivalent to $M^\infty_{\rho_1|_{(0,\infty)}}$, so there is a unitary $V_+ \co E_1((0,\infty))\L^2_1 \to E_2((0,\infty))\L^2_2$ intertwining the spectral measures. Put $V_- \ov{\mathrm{def}}{=} J_{\varphi_2}V_+J_{\varphi_1}$ on $E_1((-\infty,0))\L^2_1$, a unitary onto $E_2((-\infty,0))\L^2_2$ as a product of two antiunitaries and a unitary, and let $V$ be $\Omega_1 \mapsto \Omega_2$ on $\Cbb\Omega_1$, $V_+$ and $V_-$ on the two summands. For a bounded Borel function $u$, $J_{\varphi_k}u(D_{\varphi_k})J_{\varphi_k} = \ovl{u}(-D_{\varphi_k})$, hence
\[
V_-u(D_{\varphi_1}) = J_{\varphi_2}V_+\ovl{u}(-D_{\varphi_1})J_{\varphi_1} = J_{\varphi_2}\ovl{u}(-D_{\varphi_2})V_+J_{\varphi_1} = u(D_{\varphi_2})V_- ,
\]
so $V$ intertwines the modular operators. On the positive part $VJ_{\varphi_1} = V_-J_{\varphi_1} = J_{\varphi_2}V_+ = J_{\varphi_2}V$, on the negative part $VJ_{\varphi_1} = V_+J_{\varphi_1} = J_{\varphi_2}V_-$, using $J_{\varphi_2}^2 = 1$, and both conjugations fix the vacua. Since $S_{\varphi_k} = J_{\varphi_k}\Delta_{\varphi_k}^{\frac{1}{2}}$, also $VS_{\varphi_1}V^* = S_{\varphi_2}$.

\emph{Non-isomorphism.} The Lebesgue decompositions are $\mu_{1,\ac} = \mu_{2,\ac} = \gamma$, $\mu_{1,\sng} = \eta$ and $\mu_{2,\sng} = \eta+\eta*\eta$. By Proposition~\ref{prop:riesz}, condition \eqref{eq:primitive} holds for $\mu_{1,\sng}$ and fails for $\mu_{2,\sng}$. By the first part of Theorem~\ref{thm:first-chaos}, $M_1$ and $M_2$ are not pointed isomorphic.
\end{proof}

\begin{remark}\normalfont
\label{rem:separating-comments}
1. The non-isomorphism in the second part uses only the first part of Theorem~\ref{thm:first-chaos}, hence neither Theorem~\ref{thm:classification} nor any classification of singular measures. It concerns pointed isomorphisms: we do not know whether the factors $\Gamma(\mu_1,\infty)''$ and $\Gamma(\mu_2,\infty)''$ are isomorphic.

2. This example uses the same spectral separation idea as the proof of \cite[Theorem 7.1 p.~18]{HSV}, where Houdayer, Shlyakhtenko and Vaes consider $\mu = \delta_\Lambda+\eta$ and $\nu = \delta_\Lambda+\eta+\eta*\eta$ for a countable subgroup $\Lambda \neq \{0\}$ of $\R$ and a continuous symmetric measure $\eta$ with $\eta \sim \eta*\delta_\Lambda$ whose convolution powers are pairwise singular, and prove that $\Gamma(\mu,1)''$ and $\Gamma(\nu,1)''$ are not isomorphic although $\bigvee_{k}\mu^{*k} \sim \bigvee_k\nu^{*k}$. Their argument goes through a state-preserving isomorphism provided by \cite[Theorem A p.~2]{HSV}, which requires a nonzero atom different from $0$. In Proposition~\ref{prop:separating-example} there are no atoms, the higher convolution powers become absolutely continuous, the modular conjugations are matched as well, and the conclusion is restricted to pointed isomorphisms.

3. By the first part, even when $\Sigma X = X$ the singular vectors may form a proper subspace of $\L^2$; this does not happen for tracial pairs, for which every vector is singular by Remark~\ref{rem:sigma-tracial}. The recovery of Theorem~\ref{thm:recover} concerns the generated algebra, not the singular subspace.
\end{remark}

\begin{remark}\normalfont
\label{rem:control-cases}
We list some control cases for the singular subpair.

1. For a tracial pair, and more generally when $\Delta_\varphi$ has pure point spectrum, $\Sigma X = X$ by Remark~\ref{rem:sigma-tracial}.

2. Let $M = (\Gamma(\delta_0,1)'',\varphi_{\delta_0,1})$, generated by a single field $w = W(h)$ with $h = 1$ the real unit vector of $H = \L^2(\{0\},\delta_0) = \Cbb$. By Lemma~\ref{lem:semicircle}, $w$ has the semicircular law $\tfrac{1}{2\pi}(4-t^2)^{\frac{1}{2}}\one_{[-2,2]}(t)\d t$ in the vacuum state, and $M$ is abelian and singularly generated. Let $g(t) \ov{\mathrm{def}}{=} t$ for $|t| \leq 1$ and $g(t) \ov{\mathrm{def}}{=} -t$ for $|t| > 1$. Since the semicircular law is symmetric, $g$ preserves it and $g \circ g = \Id$, so the map $u(w) \mapsto u(g(w))$, $u$ bounded Borel, is a pointed automorphism $\theta$ of $M$, identified with $\L^\infty([-2,2])$ for the semicircular law. The vector $\theta(w)\Omega = g(w)\Omega$ is not in the first chaos $\Cbb h = \Cbb w\Omega$: otherwise $g(w) = cw$ by separation, that is $g(t) = ct$ almost everywhere for the semicircular law, which is false. By the fourth part of Lemma~\ref{lem:free-product}, $\Id_P \ast \theta$ is a pointed automorphism of $P \ast M$, a free Araki--Woods pair with $\mu_\ac \neq 0$ and $\mu_\sng = \delta_0$, which does not preserve the singular first chaos. Here $\delta_0*\delta_0 = \delta_0$, so \eqref{eq:primitive} fails.

3. For a pair of opposite atoms $\mu = \delta_c+\delta_{-c}$, $c \neq 0$, the one-particle space contains eigenvectors of $L$ with eigenvalues $c$ and $-c$, namely the indicators $f_\pm$ of $\{\pm c\}$, and the element $x = W(f_+)W(f_-)$ satisfies $\sigma_t(x) = W(\e^{\i tc}f_+)W(\e^{-\i tc}f_-) = x$ by Lemma~\ref{lem:sheet-model}, while $x\Omega = f_+ \ot f_-+\la f_-,S_1f_+\ra\Omega$ has a nonzero component of degree two. Thus the centralizer is not trivial.

4. If $\mu_\sng$ is nonzero and has no atoms, every nonzero tensor degree has an atomless spectral type, so that the centralizer of the vacuum state is trivial, as in the proof of Proposition~\ref{prop:separating-example}. Nevertheless $\Sigma\cal{M} \neq \Cbb 1$ by Corollary~\ref{cor:ac-bit}, and $P \ast M \not\simeq P$ by Corollary~\ref{cor:P-absorbs-faw}. A trivial centralizer therefore does not imply absorption by $P$. If $\mu$ is nonzero and absolutely continuous, then $\Sigma\cal{M} = \Cbb 1$ and $P \ast M \simeq P$.

5. Without \eqref{eq:primitive}, the measure class of the singular part need not be an invariant. For a purely atomic symmetric measure $\mu$ with an atom different from $0$, the one-particle group is almost periodic and nontrivial, and Shlyakhtenko proved that the pair $(\Gamma(\mu,m)'',\varphi_{\mu,m})$ depends, up to pointed isomorphism, only on the subgroup of $(0,\infty)$ generated by the point spectrum of the positive generator $A$ in the convention $U_t = A^{\i t}$ \cite[Theorem 6.4 pp.~360--361]{Shl97}. For instance $\mu = \delta_1+\delta_{-1}$ and $\mu' = \delta_1+\delta_{-1}+\delta_2+\delta_{-2}$, with multiplicity one, give pointed isomorphic singular pairs, although $\mu \not\sim \mu'$; by the fourth part of Lemma~\ref{lem:free-product}, the same holds for their free products with $P$, which are free Araki--Woods pairs with nonzero absolutely continuous parts by Lemma~\ref{lem:faw-free-product}. Here \eqref{eq:primitive} fails, since $\mu^{*3}$ charges the atoms $\pm 1$.
\end{remark}


\section{Free absorption by the translation model}
\label{sec:absorption}

In this section $P = (\cal{P}_\infty,\varphi_\infty)$ is the translation model of infinite multiplicity. Corollary~\ref{cor:P-absorbs-faw} decides which free Araki--Woods pairs are absorbed by $P$. For arbitrary pairs we give a structural criterion (Theorem~\ref{thm:free-component}) and show that no criterion in terms of the modular spectrum alone can be complete (Theorem~\ref{thm:tensor-obstruction}).

\subsection{Free components}
\label{subsec:free-component}

\begin{defi}
\label{def:free-component}
A pair $Y = (\cal{Y},\varphi_Y)$ is a \emph{pointed free component} of a pair $(\cal{N},\psi)$ if there are a normal unital injective $*$-homomorphism $\iota \co \cal{Y} \to \cal{N}$ with $\psi \circ \iota = \varphi_Y$ and a unital von Neumann subalgebra $\cal{Z} \subset \cal{N}$ such that $\iota(\cal{Y})$ and $\cal{Z}$ are free with respect to $\psi$ and together generate $\cal{N}$ as a von Neumann algebra. The pair $(\cal{Z},\psi|_{\cal{Z}})$ is then called a free complement of $Y$.
\end{defi}

By the third part of Lemma~\ref{lem:free-product}, $(\cal{N},\psi)$ is then pointed isomorphic to $Y \ast (\cal{Z},\psi|_{\cal{Z}})$, and by the third part of Proposition~\ref{prop:free-modular}, $\iota$ is an expected pointed embedding. No condition is imposed on the isomorphism class of the complement.

\begin{thm}
\label{thm:free-component}
For a pair $Y = (\cal{Y},\varphi_Y)$ the following are equivalent:
\begin{enumerate}
\item[(a)] $P \ast Y \simeq P$;
\item[(b)] $Y$ is a pointed free component of $P$;
\item[(c)] $P \ast (\ast_{j \in J}Y) \simeq P$ for every nonempty finite or countable set $J$;
\item[(d)] $P \ast (\ast_{j \in J}Y) \simeq P$ for some nonempty finite or countable set $J$.
\end{enumerate}
Moreover:
\begin{enumerate}
\item If $Y_k$, $k \in K$, is a nonempty finite or countable family of pairs with $P \ast Y_k \simeq P$ for every $k$, then $P \ast (\ast_{k \in K}Y_k) \simeq P$.
\item If $P \ast Y \simeq P$, then every vector of $\L^2(\cal{Y},\varphi_Y) \ominus \Cbb\Omega_Y$ is absolutely continuous for $D_{\varphi_Y}$. In particular $\Sigma\cal{Y} = \Cbb 1$ and the centralizer of $\varphi_Y$ is trivial.
\end{enumerate}
\end{thm}

\begin{proof}
We use repeatedly that free products of pointed isomorphic families are pointed isomorphic (fourth part of Lemma~\ref{lem:free-product}), that they can be regrouped (fifth part of the same lemma), and that a bijection between two index sets induces a pointed isomorphism of the corresponding free products of the same pairs (third part of the same lemma, the canonical copies being free and generating).

(a) $\Rightarrow$ (b). Let $\Theta \co P \ast Y \to P$ be a pointed isomorphism. Put $\iota \ov{\mathrm{def}}{=} \Theta \circ \lambda_Y$ and $\cal{Z} \ov{\mathrm{def}}{=} \Theta(\lambda_P(\cal{P}_\infty))$. By the first part of Lemma~\ref{lem:free-product}, $\lambda_Y(\cal{Y})$ and $\lambda_P(\cal{P}_\infty)$ are free and generate $P \ast Y$, and $\varphi_{P \ast Y} \circ \lambda_Y = \varphi_Y$. Applying $\Theta$ gives (b).

(b) $\Rightarrow$ (c). Let $Z$ be a free complement. By the third part of Lemma~\ref{lem:free-product}, $P \simeq Y \ast Z$. By \eqref{eq:P-free-power}, $P \simeq \ast_{r \geq 1}P \simeq \ast_{r \geq 1}(Y \ast Z)$, and regrouping the index set $\{1,2,\ldots\} \times \{1,2\}$ (where $1$ labels $Y$ and $2$ labels $Z$, even if $Y = Z$) gives
\[
P \simeq \Big(\ast_{r \geq 1}Y\Big) \ast \Big(\ast_{r \geq 1}Z\Big) .
\]
Let $J$ be a nonempty finite or countable set. Then
\[
P \ast \Big(\ast_{j \in J}Y\Big) \simeq \Big(\ast_{r \in \{1,2,\ldots\} \sqcup J}Y\Big) \ast \Big(\ast_{r \geq 1}Z\Big) \simeq \Big(\ast_{r \geq 1}Y\Big) \ast \Big(\ast_{r \geq 1}Z\Big) \simeq P ,
\]
where the middle isomorphism comes from a bijection of $\{1,2,\ldots\} \sqcup J$ onto $\{1,2,\ldots\}$.

(c) $\Rightarrow$ (d) follows by taking $J = \{1\}$.

(d) $\Rightarrow$ (a). Let $\Theta \co P \ast (\ast_{j \in J}Y) \to P$ be a pointed isomorphism and fix $j_0 \in J$. By regrouping, the canonical copy of the $j_0$th factor $Y$ and the von Neumann algebra generated by the canonical copies of $P$ and of the other factors are free and generate $P \ast (\ast_{j \in J}Y)$. Applying $\Theta$ shows that $Y$ is a pointed free component of $P$, and (b) $\Rightarrow$ (c) with $J = \{1\}$ gives (a).

1. By \eqref{eq:P-free-power} (or the identity if $K$ has one element), $P \simeq \ast_{k \in K}P$. Regrouping and the isomorphisms $P \ast Y_k \simeq P$ give
\[
P \ast \Big(\ast_{k \in K}Y_k\Big) \simeq \Big(\ast_{k \in K}P\Big) \ast \Big(\ast_{k \in K}Y_k\Big) \simeq \ast_{k \in K}(P \ast Y_k) \simeq \ast_{k \in K}P \simeq P .
\]

2. Let $\Theta \co P \ast Y \to P$ be a pointed isomorphism. By the third part of Proposition~\ref{prop:free-modular} and the third part of Lemma~\ref{lem:expectation}, the closed subspace $\L_{\lambda_Y(\cal{Y})} = \ovl{\lambda_Y(\cal{Y})\Omega}$ of $\L^2(P \ast Y)$ is a GNS space of $(\lambda_Y(\cal{Y}),\varphi_{P \ast Y}|)$ on which the modular logarithm is the restriction of $D_{\varphi_{P \ast Y}}$; transporting by $\lambda_Y$ and using Lemma~\ref{lem:gns-intertwine}, the spectral measure of $x\Omega_Y$ for $D_{\varphi_Y}$ equals that of $\lambda_Y(x)\Omega$ for $D_{\varphi_{P \ast Y}}$, for every $x \in \cal{Y}$, and hence the spectral measure of any $\xi \in \L^2(\cal{Y},\varphi_Y) \ominus \Cbb\Omega_Y$ is that of a vector of $\L^2(P \ast Y) \ominus \Cbb\Omega$. By Lemma~\ref{lem:gns-intertwine} again, $U_\Theta$ maps $\L^2(P \ast Y) \ominus \Cbb\Omega$ onto $\L^2(\cal{P}_\infty,\varphi_\infty) \ominus \Cbb\Omega$ and preserves spectral measures. In the realization of Definition~\ref{def:translation} by a Lebesgue sheet datum, every vector orthogonal to $\Omega$ is absolutely continuous by Lemma~\ref{lem:lebesgue-sheets}. This proves the first assertion. If $x \in \cal{X}_{\varphi_Y}$, then $x^\circ\Omega_Y$ is both singular and absolutely continuous, hence zero, so that $x$ is a scalar; thus $\Sigma\cal{Y} = \Cbb 1$. A vector of $\ker D_{\varphi_Y}$ orthogonal to $\Omega_Y$ has a spectral measure carried by $\{0\}$, hence vanishes; Lemma~\ref{lem:centralizer-kernel} gives the triviality of the centralizer.
\end{proof}

\begin{remark}\normalfont
\label{rem:free-component-scope}
The criterion of Theorem~\ref{thm:free-component} is structural: it requires a realization of $Y$ inside $P$ together with some free complement, and it does not tell which expected subpairs of $P$ admit a free complement. The class of pairs absorbed by $P$ contains the nonzero absolutely continuous free Araki--Woods pairs (Corollary~\ref{cor:P-absorbs-faw}) and is closed under finite or countable free products by the first part. By the second part, absolute continuity of the centered modular representation is necessary. Theorem~\ref{thm:tensor-obstruction} below shows that it is not sufficient, even together with unitary equivalence of the centered modular representation with that of $P$.
\end{remark}

\subsection{Noninjectivity of the translation model}
\label{subsec:noninjective}

Recall that a von Neumann algebra $\cal{N}$ is injective if it has the extension property for completely positive maps of \cite[Definition XV.1.2]{Tak3}; this property is invariant under $*$-isomorphisms, and, for a von Neumann algebra $\cal{N}$ acting on a Hilbert space $H$, it is equivalent to the existence of a projection of norm one from $\B(H)$ onto $\cal{N}$ \cite[Corollary XV.1.3]{Tak3}. That $\cal{P}_\infty$ is not injective, and more generally that $\Gamma(H_\R,U_t)''$ is a nonamenable factor when $\dim H_\R \geq 2$, is recorded in \cite[p.~28, item (II)]{HJKN} with references to the literature; since the obstruction below depends on it, we give a direct proof.

\begin{prop}
\label{prop:P-noninjective}
The von Neumann algebra $\cal{P}_\infty$ is not injective. Consequently, by Theorem~\ref{thm:iso}, no $\cal{P}_m$, $1 \leq m \leq \infty$, is injective.
\end{prop}

\begin{proof}
\emph{Step 1: Haar unitaries asymptotically centralizing the state.} Let $(\cal{N},\psi)$ be a pair with vacuum $\Omega$, and let $z \in \cal{N}$ be such that $z\Omega \in E_{D_\psi}([-\delta,\delta])\L^2(\cal{N},\psi)$ for some $\delta > 0$. Then $z\Omega$ is in the domain of $\Delta_\psi$ and $\norm{(\Delta_\psi-1)z\Omega} \leq (\e^\delta-1)\norm{z\Omega}$, since $|\e^s-1| \leq \e^\delta-1$ for $|s| \leq \delta$. For $b \in \cal{N}$, using $z\Omega \in \dom\Delta_\psi$, $b^*\Omega \in \dom\Delta_\psi^{\frac{1}{2}}$ and $J_\psi\Delta_\psi^{\frac{1}{2}}y\Omega = y^*\Omega$,
\[
\psi(zb) = \la b\Omega,z^*\Omega\ra = \la J_\psi\Delta_\psi^{\frac{1}{2}}b^*\Omega,J_\psi\Delta_\psi^{\frac{1}{2}}z\Omega\ra = \la\Delta_\psi^{\frac{1}{2}}z\Omega,\Delta_\psi^{\frac{1}{2}}b^*\Omega\ra = \la\Delta_\psi z\Omega,b^*\Omega\ra ,
\]
while $\psi(bz) = \la z\Omega,b^*\Omega\ra$. Hence
\begin{equation}
\label{eq:almost-central}
|\psi(zb)-\psi(bz)| \leq (\e^\delta-1)\norm{z}\norm{b} .
\end{equation}

Realize $\cal{P}_\infty$ on $\F(H)$, $H = \bigoplus_{j \geq 1}\L^2(\R)$, as in Subsection~\ref{subsec:lebesgue-sheets}. For $n \geq 1$ let $h_n \ov{\mathrm{def}}{=} c_na\one_{[-1/n,1/n]}$ in the first sheet and $0$ in the others, where $a(s) = (\tfrac{2}{1+\e^s})^{\frac{1}{2}}$ and $c_n > 0$ is chosen so that $\norm{h_n} = 1$. Since $\e^{-\frac{s}{2}}a(-s) = a(s)$ and the interval is symmetric, $S_1h_n = h_n$, that is $h_n \in K$. Let $w_n \ov{\mathrm{def}}{=} W(h_n)$, a selfadjoint element of norm at most $\norm{h_n}+\norm{S_1h_n} = 2$, and let $u_n \ov{\mathrm{def}}{=} \exp(2\pi\i\Phi(w_n))$ be the unitary of Lemma~\ref{lem:semicircle}, where $\Phi$ is the distribution function of the semicircular law; it satisfies $\varphi_\infty(u_n^k) = 0$ for $k \neq 0$. In fact $a(s)^2+a(-s)^2 = 2$, so $\int_{-1/n}^{1/n}a(s)^2\d s = 2/n$ and $c_n = \sqrt{n/2}$. Since $W(h_n)$ maps the span of $h_n^{\ot l}$, $l \leq d$, into the span of $h_n^{\ot l}$, $l \leq d+1$, for every polynomial $p$ of degree at most $d$ the vector $p(w_n)\Omega$ is a combination of the tensors $h_n^{\ot l}$, $0 \leq l \leq d$, whose spectral measures for the modular logarithm are carried by $[-\tfrac{l}{n},\tfrac{l}{n}]$ by \eqref{eq:modular-fock}. Hence $p(w_n)\Omega \in E_D([-\tfrac{d}{n},\tfrac{d}{n}])\L^2$. Let $\epsilon > 0$. The function $t \mapsto \e^{2\pi\i\Phi(t)}$ is continuous on $[-2,2]$, so the Weierstrass theorem gives a polynomial $p$ with $|\e^{2\pi\i\Phi(t)}-p(t)| \leq \epsilon$ on $[-2,2]$; the spectrum of $w_n$ is contained in $[-2,2]$, so $\norm{u_n-p(w_n)} \leq \epsilon$ and $\norm{p(w_n)} \leq 1+\epsilon$.

\emph{Step 2: three free components.} By \eqref{eq:P-free-power}, $P \simeq P \ast P \ast P$, and since injectivity is invariant under $*$-isomorphisms it suffices to prove that $(\cal{M},\varphi) \ov{\mathrm{def}}{=} \ast_{i=1}^{3}(\cal{P}_\infty,\varphi_\infty)$, acting on its free product Hilbert space $\cal{H}$, is not injective. Put $u_{i,n} \ov{\mathrm{def}}{=} \lambda_i(u_n)$, a unitary of $\cal{M}$, and
\[
\delta_{i,n} \ov{\mathrm{def}}{=} \sup\big\{|\varphi(u_{i,n}b)-\varphi(bu_{i,n})| : b \in \cal{M},\ \norm{b} \leq 1\big\} .
\]
By the first part of Proposition~\ref{prop:free-modular}, the vector $\lambda_i(p(w_n))\Omega$, which lies in $\Cbb\Omega \oplus K_i$, has the same spectral measure for $D_\varphi$ as $p(w_n)\Omega$ for the modular logarithm of $\varphi_\infty$. Choose an integer $d \geq 1$ bounding the degree of the polynomial chosen for this $\epsilon$, independently of $n$. Applying \eqref{eq:almost-central} in $(\cal{M},\varphi)$ to $z = \lambda_i(p(w_n))$ with $\delta = \tfrac{d}{n}$, we get for $\norm{b} \leq 1$
\[
\begin{aligned}
|\varphi(u_{i,n}b)-\varphi(bu_{i,n})|
&\leq 2\norm{u_{i,n}-\lambda_i(p(w_n))}+|\varphi(\lambda_i(p(w_n))b)-\varphi(b\lambda_i(p(w_n)))| \\
&\leq 2\epsilon+(\e^{\frac{d}{n}}-1)(1+\epsilon) .
\end{aligned}
\]
Since $d$ depends only on $\epsilon$, $\limsup_n\delta_{i,n} \leq 2\epsilon$ for every $\epsilon > 0$, that is $\delta_{i,n} \to 0$ as $n \to \infty$.

\emph{Step 3: three orthogonal projections.} Assume that there is a projection of norm one $\E \co \B(\cal{H}) \to \cal{M}$. By \cite[Theorem III.3.4]{Tak1}, $\E$ is positive and $\cal{M}$-bimodular, so $\Psi \ov{\mathrm{def}}{=} \varphi \circ \E$ is a state on $\B(\cal{H})$ with $\Psi(uTu^*) = \varphi(u\E(T)u^*)$ for unitaries $u \in \cal{M}$ and $T \in \B(\cal{H})$. For $y \in \cal{M}$ and a unitary $u \in \cal{M}$, put $c \ov{\mathrm{def}}{=} yu^*$; then $|\varphi(uyu^*)-\varphi(y)| = |\varphi(uc)-\varphi(cu)|$. Hence
\[
|\Psi(u_{i,n}Tu_{i,n}^*)-\Psi(T)| \leq \delta_{i,n}\norm{T} ,\qquad T \in \B(\cal{H}) .
\]
For $i \in \{1,2,3\}$ let $p_i$ be the orthogonal projection of $\cal{H}$ onto the closed span of the words with first index $i$, so that $(1-p_i)\cal{H} = \cal{H}(l,i)$. By \eqref{eq:left-action}, for every $\eta \in \cal{H}(l,i)$ we have $u_{i,n}\eta = \varphi_\infty(u_n)\eta+(u_n\Omega)^\circ \ot \eta = (u_n\Omega)^\circ \ot \eta$, a vector in $p_i\cal{H}$, because $u_n$ is centered. Thus $u_{i,n}(1-p_i)\cal{H} \subset p_i\cal{H}$, that is $u_{i,n}(1-p_i)u_{i,n}^* \leq p_i$. By positivity of $\Psi$,
\[
\Psi(p_i) \geq \Psi(u_{i,n}(1-p_i)u_{i,n}^*) \geq \Psi(1-p_i)-\delta_{i,n} = 1-\Psi(p_i)-\delta_{i,n} ,
\]
and letting $n \to \infty$ gives $\Psi(p_i) \geq \tfrac{1}{2}$ for $i = 1,2,3$. Since the projections $p_1,p_2,p_3$ are mutually orthogonal, $1 \geq \Psi(p_1+p_2+p_3) \geq \tfrac{3}{2}$, a contradiction.
\end{proof}

\subsection{A tensor product with the modular spectrum of the translation model}
\label{subsec:tensor}

\begin{lemma}
\label{lem:tensor-modular}
Let $(\cal{M},\varphi)$ and $(\cal{N},\psi)$ be pairs. The vector $\Omega_\varphi \ot \Omega_\psi$ is cyclic and separating for $\cal{M} \otvn \cal{N}$ acting on $\L^2(\cal{M},\varphi) \ot \L^2(\cal{N},\psi)$, so that $\varphi \ot \psi$ is faithful and $(\cal{M} \otvn \cal{N},\varphi \ot \psi)$ is a pair with this GNS space. Its modular conjugation is $J_\varphi \ot J_\psi$ and its modular operator is the positive selfadjoint operator $\Delta$ with $\Delta^{\i t} = \Delta_\varphi^{\i t} \ot \Delta_\psi^{\i t}$. For a faithful normal state $\beta$ on $\cal{N}$ there is a faithful normal conditional expectation $R_\beta$ of $\cal{M} \otvn \cal{N}$ onto $\cal{M} \ot 1$ with $R_\beta(x \ot y) = \beta(y)x \ot 1$.
\end{lemma}

\begin{proof}
The vector $\Omega \ov{\mathrm{def}}{=} \Omega_\varphi \ot \Omega_\psi$ is cyclic for the algebraic tensor product $\cal{M} \odot \cal{N}$ and for $\cal{M}' \odot \cal{N}'$, which commutes with $\cal{M} \otvn \cal{N}$; hence it is separating for $\cal{M} \otvn \cal{N}$, and $\varphi \ot \psi = \la \cdot \Omega,\Omega\ra$ is faithful. The Tomita operator is computed exactly as in the proof of the first part of Proposition~\ref{prop:free-modular}, without reversal of the order: let $T \ov{\mathrm{def}}{=} (J_\varphi \ot J_\psi)\Delta^{\frac{1}{2}}$. For $x \in \cal{M}$ and $y \in \cal{N}$, Lemma~\ref{lem:tensor-core} gives $T(x\Omega_\varphi \ot y\Omega_\psi) = x^*\Omega_\varphi \ot y^*\Omega_\psi = (x \ot y)^*\Omega$; the Kaplansky density theorem for the $*$-algebra $\cal{M} \odot \cal{N}$ gives $S_{\varphi \ot \psi} \subset T$; and the second part of Lemma~\ref{lem:tensor-core}, with the cores $\cal{M}\Omega_\varphi$ and $\cal{N}\Omega_\psi$, gives $T \subset S_{\varphi \ot \psi}$. Uniqueness of the polar decomposition concludes.

For the last assertion, realize $\beta$ as the vector state of $\Omega_\beta$ on $\L^2(\cal{N},\beta)$, so that $\cal{M} \otvn \cal{N}$ acts on $\L^2(\cal{M},\varphi) \ot \L^2(\cal{N},\beta)$, and let $V\xi \ov{\mathrm{def}}{=} \xi \ot \Omega_\beta$. The map $z \mapsto V^*zV$ is normal and completely positive, sends $x \ot y$ to $\beta(y)x$, and takes values in $\cal{M}$, because $V^*zV$ commutes with every $x' \in \cal{M}'$: indeed $(x' \ot 1)V = Vx'$ and $z$ commutes with $x' \ot 1$. Put $R_\beta(z) \ov{\mathrm{def}}{=} V^*zV \ot 1$. It is a normal projection of norm one onto $\cal{M} \ot 1$. It is faithful, since $(\varphi \ot \beta)(z) = \varphi(V^*zV)$ for $z$ in $\cal{M} \odot \cal{N}$, hence for all $z$ by normality, and $\varphi \ot \beta$ is faithful by the first assertion.
\end{proof}

\begin{thm}
\label{thm:tensor-obstruction}
Let $Y \ov{\mathrm{def}}{=} (\cal{P}_\infty \otvn \cal{P}_\infty,\varphi_\infty \ot \varphi_\infty)$.
\begin{enumerate}
\item There is a unitary $V \co \L^2(Y) \to \L^2(\cal{P}_\infty,\varphi_\infty)$ with $V(\Omega \ot \Omega) = \Omega$ and $V\Delta_Y^{\i t}V^* = \Delta_{\varphi_\infty}^{\i t}$ for every $t \in \R$. In particular the centered modular representation of $Y$ is absolutely continuous.
\item There is no faithful normal conditional expectation from $\cal{P}_\infty$ onto a von Neumann subalgebra $\cal{N} \subset \cal{P}_\infty$ which is $*$-isomorphic to $\cal{P}_\infty \otvn \cal{P}_\infty$.
\item The von Neumann algebra of $P \ast Y$ is not $*$-isomorphic to $\cal{P}_\infty$. In particular $P \ast Y \not\simeq P$, and $Y$ is not a pointed free component of $P$.
\end{enumerate}
\end{thm}

\begin{proof}
1. Let $\gamma$ be the standard Gaussian probability measure. In the realization of Subsection~\ref{subsec:lebesgue-sheets}, the first chaos of $\cal{P}_\infty$ is $\bigoplus_{j \geq 1}\L^2(\R) = \L^2(\R,\lambda;\ell^2)$, on which the modular logarithm is the multiplication by the variable; the unitary $f \mapsto (\d\lambda/\d\gamma)^{\frac{1}{2}}f$ from $\L^2(\R,\lambda;\ell^2)$ onto $\L^2(\R,\gamma;\ell^2)$ commutes with the multiplications by bounded Borel functions, so this restriction is unitarily equivalent to $M^\infty_\gamma$. The other vectors orthogonal to $\Omega$ are absolutely continuous by Lemma~\ref{lem:lebesgue-sheets}, that is their spectral measures are absolutely continuous with respect to $\gamma$. By the third part of Lemma~\ref{lem:uniform-mult}, the modular logarithm of $\varphi_\infty$ restricted to $\L^2(\cal{P}_\infty) \ominus \Cbb\Omega$ is unitarily equivalent to $M^\infty_\gamma$. By Lemma~\ref{lem:tensor-modular}, the centered space of $Y$ is
\[
\L^2(Y) \ominus \Cbb(\Omega \ot \Omega) = \big(\L^2_\circ \ot \Omega\big) \oplus \big(\Omega \ot \L^2_\circ\big) \oplus \big(\L^2_\circ \ot \L^2_\circ\big) ,\qquad \L^2_\circ \ov{\mathrm{def}}{=} \L^2(\cal{P}_\infty) \ominus \Cbb\Omega ,
\]
three subspaces reducing $\Delta_Y$. On the first one $\Delta_Y^{\i t}$ acts as $\Delta_{\varphi_\infty}^{\i t} \ot 1$, so the restriction of $D_Y$ is unitarily equivalent to $M^\infty_\gamma$. On the second one the spectral measures are those of $\L^2_\circ$, and on the third one the spectral measures of simple tensors are convolutions of absolutely continuous measures by Lemma~\ref{lem:spectral-tensor}, hence absolutely continuous, and so are all spectral measures of that closed span, by Lemma~\ref{lem:sing-subspace}. The third part of Lemma~\ref{lem:uniform-mult} shows that the restriction of $D_Y$ to the centered space of $Y$ is unitarily equivalent to $M^\infty_\gamma$. Composing the two unitaries and sending $\Omega \ot \Omega$ to $\Omega$ gives $V$.

2. Suppose that $\Xi \co \cal{P}_\infty \otvn \cal{P}_\infty \to \cal{N} \subset \cal{P}_\infty$ is a $*$-isomorphism and $\E \co \cal{P}_\infty \to \cal{N}$ a faithful normal conditional expectation. Put $\cal{A} \ov{\mathrm{def}}{=} \Xi(\cal{P}_\infty \ot 1)$ and $\cal{B} \ov{\mathrm{def}}{=} \Xi(1 \ot \cal{P}_\infty)$; they commute. Fix a faithful normal state $\beta$ on $\cal{P}_\infty$, and let $R_\beta$ and $R'_\beta$ be the faithful normal conditional expectations of $\cal{P}_\infty \otvn \cal{P}_\infty$ onto $\cal{P}_\infty \ot 1$ and onto $1 \ot \cal{P}_\infty$ given by Lemma~\ref{lem:tensor-modular} and its symmetric version. Then $\E_{\cal{A}} \ov{\mathrm{def}}{=} \Xi R_\beta\Xi^{-1}\E$ and $\E_{\cal{B}} \ov{\mathrm{def}}{=} \Xi R'_\beta\Xi^{-1}\E$ are faithful normal conditional expectations of $\cal{P}_\infty$ onto $\cal{A}$ and $\cal{B}$, as compositions of faithful normal projections of norm one, $\Xi$ being normal as a $*$-isomorphism of von Neumann algebras.

Realize $\cal{P}_\infty$ as $\Gamma(\L^2(\R,E_\infty^\R),\tau_t)''$ as in Definition~\ref{def:translation}; the real Hilbert space has infinite dimension, and the translation group $\tau$ is a strongly continuous orthogonal representation. Apply \cite[Theorem 6.1 p.~502]{HT21} to the trivial group $G = \{e\}$, which is countable and virtually abelian, with its trivial representation $\pi$, which is faithful and commutes with $\tau$. With the definition of \cite[p.~475]{HT21}, $\Gamma(\tau,\pi)''$ is the crossed product of $\cal{P}_\infty$ by the trivial group, that is $\cal{P}_\infty$ itself. Hence $\cal{P}_\infty$ is semisolid: for every von Neumann subalgebra $\cal{Q} \subset \cal{P}_\infty$ with expectation, in the sense of the existence of a faithful normal conditional expectation \cite[p.~478]{HT21}, which has no nonzero type I direct summand, the relative commutant $\cal{Q}' \cap \cal{P}_\infty$ is amenable \cite[p.~502]{HT21}. Here we use amenability in its usual von Neumann algebra sense, equivalently injectivity (for background see \cite{Con76}, and for the norm-one projection criterion see \cite[Corollary XV.1.3 p.~155]{Tak3}). Thus $\cal{Q}' \cap \cal{P}_\infty$ is injective. The algebra $\cal{A}$ is isomorphic to $\cal{P}_\infty$, a factor of type $\mathrm{III}_1$ by Lemma~\ref{lem:lebesgue-sheets}; it has no nonzero type I direct summand. Thus $\cal{A}' \cap \cal{P}_\infty$ is injective. It contains $\cal{B}$, and the restriction of $\E_{\cal{B}}$ to $\cal{A}' \cap \cal{P}_\infty$ is a projection of norm one onto $\cal{B}$. If $\cal{P}_\infty$ acts on $H$ and $\Phi$ is a projection of norm one from $\B(H)$ onto $\cal{A}' \cap \cal{P}_\infty$, then $\E_{\cal{B}} \circ \Phi$ is a projection of norm one from $\B(H)$ onto $\cal{B}$. By \cite[Corollary XV.1.3]{Tak3}, $\cal{B}$ is injective, hence so is the isomorphic algebra $\cal{P}_\infty$, contradicting Proposition~\ref{prop:P-noninjective}.

3. By the third part of Proposition~\ref{prop:free-modular}, the canonical copy $\lambda_Y(\cal{P}_\infty \otvn \cal{P}_\infty)$ in the von Neumann algebra of $P \ast Y$ is the range of a faithful normal conditional expectation. A $*$-isomorphism $\Upsilon$ of this algebra onto $\cal{P}_\infty$ would transport it to a faithful normal conditional expectation of $\cal{P}_\infty$ onto $\Upsilon(\lambda_Y(\cal{P}_\infty \otvn \cal{P}_\infty))$, which is $*$-isomorphic to $\cal{P}_\infty \otvn \cal{P}_\infty$, contradicting the second part. The remaining assertions follow from Theorem~\ref{thm:free-component}.
\end{proof}

\begin{remark}\normalfont
\label{rem:tensor-comments}
1. As in the proof of Proposition~\ref{prop:separating-example}, one can moreover choose $V$ in the first part so that it intertwines the modular conjugations. Indeed both centered maximal types are equivalent to $\gamma$, so neither centered space has a zero-frequency summand. Choose the intertwiner first on the positive half-line and extend it on the negative half-line by $J_{\varphi_\infty} V_+ (J_{\varphi_\infty} \ot J_{\varphi_\infty})$, where $V_+$ is the chosen positive-frequency unitary. Thus the whole modular data of the vacuum, including the conjugation and the vacuum vector, does not decide absorption by $P$.

2. The direct proof of noninjectivity in Proposition~\ref{prop:P-noninjective} avoids using a statement extracted from a proof. For an expected pointed embedding of $Y$ into $P$, that is when $\Xi$ is state-preserving and $\E$ preserves $\varphi_\infty$, a different argument is provided by \cite[Theorem C p.~3]{HR15}. In that case $\varphi_\infty \circ \Xi = \varphi_\infty \ot \varphi_\infty$, whose modular group preserves $\cal{P}_\infty \ot 1$ by Lemma~\ref{lem:tensor-modular}, so that $\cal{A}$ is a nonscalar von Neumann subalgebra of $\cal{P}_\infty$ globally invariant under $\sigma^{\varphi_\infty}$, by the third part of Lemma~\ref{lem:expectation}. The translation representation is weakly mixing, having no finite-dimensional invariant subspace, so \cite[Theorem C p.~3]{HR15} gives $\cal{A}' \cap \cal{P}_\infty^\omega = \Cbb 1$ for a free ultrafilter $\omega$, which contradicts $\cal{B} \subset \cal{A}' \cap \cal{P}_\infty$. The second part of Theorem~\ref{thm:tensor-obstruction} excludes all faithful normal conditional expectations, without any condition on states.
\end{remark}

\subsection{Logical dependence and comparison with the literature}
\label{subsec:precedents}

\paragraph{Dependence on the absolutely continuous classification.} The following results of Sections~\ref{sec:singular}--\ref{sec:absorption} do not use Theorem~\ref{thm:classification}: Proposition~\ref{prop:sigma-intrinsic}, Theorem~\ref{thm:recover} and Corollary~\ref{cor:ac-bit}, Propositions~\ref{prop:free-modular} and~\ref{prop:free-subpairs}, Theorem~\ref{thm:free-sigma}, Corollary~\ref{cor:P-absorbs-faw}, Theorem~\ref{thm:cancel}, the first, second and fourth parts of Theorem~\ref{thm:first-chaos} and its third part when $\mu_{1,\ac} = \mu_{2,\ac} = 0$ or when exactly one of them vanishes, Propositions~\ref{prop:riesz} and~\ref{prop:separating-example}, Theorem~\ref{thm:free-component}, Proposition~\ref{prop:P-noninjective} for $\cal{P}_\infty$, and Theorem~\ref{thm:tensor-obstruction}. Among their inputs are the elementary identifications of Subsection~\ref{subsec:faw}, modular theory and, in Theorem~\ref{thm:tensor-obstruction}, the semisolidity theorem of Houdayer and Trom \cite[Theorem 6.1 p.~502]{HT21} together with the fact that $\cal{P}_\infty$ is a factor of type $\mathrm{III}_1$, which rests on \cite[Theorem 6.10 p.~366]{Shl97} through Lemma~\ref{lem:lebesgue-sheets}. The first part of Theorem~\ref{thm:mixed}, the implication from $S_1 \simeq S_2$ to $M_1 \simeq M_2$ and the extension of prescribed isomorphisms, the case $\mu_\ac \neq 0$ of Corollary~\ref{cor:mixed-absorption}, Remark~\ref{rem:complete-invariant} and the third part of Theorem~\ref{thm:first-chaos} when $\mu_{1,\ac}$ and $\mu_{2,\ac}$ are nonzero use Theorem~\ref{thm:classification} through Theorem~\ref{thm:mixed}. The extension of Proposition~\ref{prop:P-noninjective} to $\cal{P}_m$ uses Theorem~\ref{thm:iso}.

\paragraph{Comparison with the literature.} We do not claim novelty for the general ideas used above: spectral disjointness of generators, regrouping of words in free products, Riesz products and measurable enumerations of fibres are classical tools. The following results are closely related to ours.
\begin{enumerate}
\item The mechanism of Theorem~\ref{thm:recover}, forcing generators into a canonical subalgebra by disjointness of spectral measures, already appears in the proof of \cite[Theorem 7.1 p.~18]{HSV}, see Remark~\ref{rem:recover-precedent} and the second part of Remark~\ref{rem:separating-comments}.
\item For almost periodic parts instead of singular parts, the analogue of Theorem~\ref{thm:free-sigma} for two components is \cite[Proposition 3.2 p.~10]{GGKLN26}; see Remark~\ref{rem:free-sigma-comments}. The existence of the conditional expectation onto a free product of expected subalgebras, one for each component, is \cite[Proposition 3.3 p.~12]{Dyk97}.
\item The necessity part of Corollary~\ref{cor:P-absorbs-faw} can also be derived from known results. If the singular part of the representation has real dimension at least two, then $\Gamma(\nu,n)''$ does not even embed with expectation into a free Araki--Woods factor with absolutely continuous spectral measure \cite[Corollary 6.2 p.~30]{HJKN}, whereas $N$ embeds with expectation into $P \ast N$. If it has real dimension one, it is a single fixed vector, $\nu_\sng = c\delta_0$ with multiplicity one, and the centralizer argument of Shlyakhtenko after \cite[Theorem 6.10 p.~366]{Shl97} applies. Our proof through Theorem~\ref{thm:free-sigma} is different and also gives the recovery of the singular part for every pointed isomorphism.
\item For abstract isomorphisms and free products with nonamenable $\mathrm{II}_1$ factors $(A,\tau)$, $(B,\tau)$, Houdayer, Shlyakhtenko and Vaes proved that $(\Gamma(\mu,\infty)'',\varphi_{\mu,\infty}) \ast (A,\tau)$ and $(\Gamma(\mu,\infty)'',\varphi_{\mu,\infty}) \ast (B,\tau)$ are isomorphic if and only if $A \simeq B^t$ for some $t > 0$, for every nonzero continuous finite symmetric measure $\mu$ \cite[Theorem F p.~3]{HSV}. Tracial pairs are singularly generated by Remark~\ref{rem:sigma-tracial}, so the second part of Theorem~\ref{thm:cancel} gives the pointed counterpart for $R = P$: $P \ast (A,\tau) \simeq P \ast (B,\tau)$ if and only if $(A,\tau) \simeq (B,\tau)$, for arbitrary tracial pairs.
\item Houdayer and Raum proved that, for a weakly mixing orthogonal representation on a separable real Hilbert space of dimension at least two, every von Neumann subalgebra of the free Araki--Woods factor which is globally invariant under the modular group of the free quasi-free state is either trivial or a full nonamenable factor of type $\mathrm{III}_1$ with trivial relative commutant in the ultrapower \cite[Theorem C p.~3]{HR15}; see the second part of Remark~\ref{rem:tensor-comments}.
\end{enumerate}

\paragraph{Two prescribed inclusions.} Finally, we present the two following results.

\begin{prop}
\label{prop:complement-embedding}
Let $\pi \co \cal{P}_\infty \to \cal{P}_1$ be the embedding constructed with the isometries of the proof of Lemma~\ref{lem:isometries} in the proof of Theorem~\ref{thm:embed}. Its range has a free complement in $(\cal{P}_1,\varphi_1)$ pointed isomorphic to $(\cal{P}_1,\varphi_1)$. The complement can be chosen to contain the band algebra $\cal{B}$.
\end{prop}

\begin{proof}
Use the reserve $(\cal{B},\psi)$ and the notation of the proof of Theorem~\ref{thm:iso} with $m = 1$. Thus $A$ consists of countably many copies of $(0,\infty)$, $F$ has the single sheet $(6,\infty)$, and
\[
i_0 \co H_A \ot \cal{K} \to H_F \ot \cal{K} ,\quad
(i_0(f\delta_j \ot \zeta))(u) = b_j(f,u)\zeta
\]
is an intertwining isometry. Our aim is to complete this particular isometry to a unitary by adding a further summand to its source.

\emph{Step 1.} In the proof of Lemma~\ref{lem:isometries} we obtained $v_j = u_1^ju_2$ for $j \geq 1$. Put $v_0 = u_2$. Then $v_0^*v_0 = 1$, $v_0^*v_j = (u_2^*u_1)u_1^{j-1}u_2 = 0$ for $j \geq 1$, and $v_0\Omega_B \in \cal{K}_{(-\infty,-4]}$. For $f \in C_c^\infty((6,\infty))$, extended by zero, put $b_0(f,u) = v_0[f(u+\cdot)]$. By Lemma~\ref{lem:filter},
\[
b_0(f,u)\Omega_B = f(u+D_B)v_0\Omega_B = 0 \quad (u \leq 10),
\]
since $u+r \leq 6$ whenever $u \leq 10$ and $r \leq -4$. Separation gives $b_0(f,u) = 0$ for $u \leq 10$. Thus the computation of \eqref{eq:plancherel-band} applies also to index $0$ provided its test functions are supported in $(6,\infty)$. Indeed the integrands vanish below $6$, and the products of the isometries after Plancherel are $v_i^*v_j = \delta_{ij}1$ for all $i,j \geq 0$. It follows that
\[
(i_1(f \ot \zeta))(u) = b_0(f,u)\zeta ,\quad u > 6 ,
\]
defines an isometry of $H_F \ot \cal{K}$ into $\cal{D} = (H_F \ot \cal{K}) \ominus i_0(H_A \ot \cal{K})$. It intertwines $1 \ot b'$ for $b' \in \cal{B}'$ since $b_0(f,u) \in \cal{B}$, and the total unitary groups by the same change of variable as in \eqref{eq:filter-covariance}.

\emph{Step 2.} The space $\cal{D}$ reduces both families of operators since $i_0$ and its adjoint intertwine. Its inclusion into $H_F \ot \cal{K}$ is an intertwining isometry in the other direction. We spell out the shift argument of Steps 3 and 4 of the proof of Theorem~\ref{thm:iso}. Regard $i_1$ as an operator on $H_F \ot \cal{K}$ via the inclusion. Write $D_0 = i_0(H_A \ot \cal{K})$ and $D_n = i_1^nD_0$ for every integer $n \geq 1$. For $m > n \geq 0$ and $\xi,\eta \in D_0$,
\[
\la i_1^n\xi,i_1^m\eta\ra = \la \xi,i_1^{m-n}\eta\ra = 0
\]
since $i_1^{m-n}\eta \in \cal{D}$. Each $D_n$ reduces both families by intertwining, including for the adjoints. Hence on the orthogonal sum $\cal{L} = \bigoplus_{n \geq 0}D_n$ the isometry $i_1$ has range $\bigoplus_{n \geq 1}D_n$, and $\cal{L}^\perp$ reduces both families as well. Taking $V_1$ equal to $i_1$ on $\cal{L}$ and to the identity on $\cal{L}^\perp$ gives an intertwining unitary $V_1 \co H_F \ot \cal{K} \to \cal{D}$. Consequently
\[
V = i_0 \oplus V_1 \co (H_A \oplus H_F) \ot \cal{K} \to H_F \ot \cal{K}
\]
is a unitary satisfying \eqref{eq:lift-hyp}, with the two orthogonal ranges identified with their sum. Lemma~\ref{lem:lift} yields a pointed isomorphism $\Theta = \Ad\cal{U}$ from the pair of $\cal{M}_{A \sqcup F}$ onto that of $\cal{M}_F$, fixing $\cal{B}$. By Lemma~\ref{lem:sheet-free} the target is $(\cal{P}_1,\varphi_1)$, with the original band and outside sheets.

\emph{Step 3.} We verify that $\Theta$ agrees on the $A$ component with the given $\pi$. Fix $j \geq 1$ and $f \in C_c^\infty((0,\infty))$. In Step 4 of the proof of Lemma~\ref{lem:lift}, the column for the letter $f\delta_j$ is
\[
(T_{f\delta_j}\zeta)(u) = b_j(f,u)\zeta ,\quad u > 6 .
\]
Under the target slot identification, $C_{f\delta_j}$ of \eqref{eq:transport-C} prepends a positive outside letter at frequency $u$ and applies $b_j(f,u)$ to the old slot $0$. By the first part of Lemma~\ref{lem:slots}, this is precisely the action of $b_j(f,u)$ on the whole old vector. Thus on a simple slot tensor $\eta$ the new vector has value $b_j(f,u)\eta$ in the coordinates of $\cal{X}_+$ of Lemma~\ref{lem:creation}. This gives $C_{f\delta_j} = L_j(f)$ by \eqref{eq:LR-def} and density.

For the reflected creation, $H_0(u) = b_j(f,u)\Omega_B$ in \eqref{eq:graph-relation}. Hence for almost every $u > 6$,
\[
\cal{G}(-u) = G(u)
\ov{\eqref{eq:graph-relation}}{=} \e^{\frac{u}{2}}S_BH_0(u)
= \e^{\frac{u}{2}}b_j(f,u)^*\Omega_B .
\]
The prefix in \eqref{eq:transport-P} consists of this band vector followed by the outside letter at $-u$, with the entire old vector left unchanged. In the coordinates of $\cal{X}_-$ the value of $P_{\cal{G}}\eta$ at $-u$ is therefore $\e^{\frac{u}{2}}b_j(f,u)^*\Omega_B \ot \eta$, so $P_{\cal{G}} = R_j(f)$. This proves
\[
\Theta(W(f\delta_j)) = L_j(f)+R_j(f)^* = X_j(f) = \pi(W(f\delta_j)) .
\]
These fields and their adjoints generate the $A$ component. By normality the two maps agree on this component.

Finally the $A$ component is free in the source from the algebra generated by the reserve and the additional $F$ component, and together they generate the source, by Lemmas~\ref{lem:sheet-free} and~\ref{lem:free-product}. The latter algebra with its state is pointed isomorphic to $(\cal{B},\psi) \ast (\cal{G}_F,\omega_F) \simeq (\cal{P}_1,\varphi_1)$. Its image under $\Theta$ is the required complement and contains $\cal{B}$.
\end{proof}

\begin{prop}
\label{prop:even-range}
There is a proper expected pointed inclusion into $P$ whose range has no free complement.
\end{prop}

\begin{proof}
Write $P = (\cal{P}_\infty,\varphi_\infty)$ and put $\varphi = \varphi_\infty$. On the Fock space let $U$ act by $(-1)^n$ on tensors of length $n$ for every integer $n \geq 0$. It fixes $\Omega$ and conjugates every creation operator to its negative, hence also every field to its negative. Thus $\alpha = \Ad U$ restricts to a state-preserving involution of $\cal{P}_\infty$. Its fixed algebra $\cal{Q}$ is the range of the faithful normal $\varphi$-preserving conditional expectation $\E = (\Id+\alpha)/2$. For a real unit letter $h$ with $S_1 h = h$, $W(h)$ is nonzero and odd, so $\cal{Q}$ is proper. The element $a = W(h)^2-1$ belongs to $\cal{Q}$ and $a\Omega = h \ot h$, so it is centered and nonzero.

Suppose that a subalgebra $\cal{Z}$ free from $\cal{Q}$ together with $\cal{Q}$ generates $\cal{P}_\infty$. Since $\cal{Q}$ is proper, take a nonzero centered $z \in \cal{Z}$. For every $b \in \cal{Q}$, splitting $b^*$ into its scalar and centered parts and using freeness gives
\[
\varphi(b^*z) = \varphi(b^*zaz) = 0.
\]
For either $x = z$ or $x = zaz$ we may take $b = \E(x)$, since $\varphi(b^*x) = \varphi(b^*\E(x))$. Faithfulness gives $\E(z) = \E(zaz) = 0$. But $\alpha(z) = -z$, whence $\alpha(zaz) = zaz$ and $zaz = \E(zaz) = 0$. On the other hand, the reduced word decomposition of Lemma~\ref{lem:free-product} gives
\[
\norm{zaz\Omega} = \norm{z\Omega}^2\norm{a\Omega} > 0.
\]
This contradiction concerns the fixed inclusion. It does not exclude a different realization of $(\cal{Q},\varphi|_{\cal{Q}})$ as a pointed free component.
\end{proof}

\paragraph{AI statement.} The author acknowledges having used a calculator.

\paragraph{Competing interests.} The author declares that he has no competing interests.

\paragraph{Data availability.} No data sets were generated or analysed during the current study.

{\footnotesize

\vspace{0.2cm}

\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{https://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\
ORCID: 0000-0002-5179-6972

}

\end{document}